\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[left=23.5mm,right=23.5mm,top=24.5mm,bottom=24.5mm,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calI}{\mathcal{I}}

\newcommand{\calK}{\mathcal{K}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}

\newcommand{\calX}{\mathcal{X}}

\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\frakK}{\mathfrak{K}}
\newcommand{\frakM}{\mathfrak{M}}
\newcommand{\frakg}{\mathfrak{g}}
\newcommand{\frakh}{\mathfrak{h}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\frakn}{\mathfrak{n}}
\newcommand{\frakp}{\mathfrak{p}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Quot}{\operatorname{Quot}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\UU}{\operatorname{U}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Trd}{\operatorname{Trd}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\age}{\operatorname{age}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\MC}{\operatorname{MC}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\Kum}{\operatorname{Kum}}
\newcommand{\HD}{\operatorname{HD}}

\newcommand{\KS}{\operatorname{KS}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\dual}{\widehat{A}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\Eorb}{E_{\mathrm{orb}}}
\newcommand{\etale}{\'etale}
\newcommand{\git}{/\!\!/}

\newcommand{\s}{\mathrm{s}}
\newcommand{\ssloc}{\mathrm{ss}}

\newcommand{\red}{\mathrm{red}}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\mat}{\mathrm{mat}}
\newcommand{\geom}{\mathrm{geom}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\tame}{\mathrm{tame}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\up}{\mathrm{up}}
\newcommand{\down}{\mathrm{down}}

\newcommand{\sep}{\mathrm{sep}}

\numberwithin{equation}{section}
\allowdisplaybreaks
\hypersetup{
  pdftitle={Stringy E-functions of Albanese fibres of sheaf moduli on abelian surfaces},
  pdfauthor={Taejun Kim},
  bookmarksnumbered=true
}

\title[Stringy $E$-functions of Albanese fibres]{Stringy $E$-functions of Albanese fibres\\ of sheaf moduli on abelian surfaces}
\author{Taejun Kim}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $(A,\Theta)$ be a principally polarized abelian surface over a
number field embedded in $\C$, with geometric N\'eron--Severi group
$\Z\Theta$. For every $m\ge1$, we compute the ordinary stringy
$E$-function of the complex coarse Albanese fibre of the moduli
space of $\Theta$-Gieseker semistable pure sheaves of Mukai vector
$(0,m\Theta,0)$. We recover the ordinary integral from character-weighted
integrals by separating exact Brauer orders and tracking both
determinants. The resulting two-variable divisor formula yields a
positive recursion for the stringy Euler number and a common
denominator for arbitrary $m$. When $m$ has at most three prime
factors counted with multiplicity, we determine the reduced
denominator. In the cases $m=p^2q$ and $m=pqr$, with distinct prime
letters, we give the multiplicity of each cyclotomic factor;
isolated simple poles are decided by an arithmetic residue test.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $(A,\Theta)$ be a principally polarized abelian surface over a number
field $K_0\hookrightarrow\C$ with $\NS(A_{\overline{K_0}})=\Z\Theta$.
For $m\ge1$ consider $\Theta$-Gieseker semistable pure sheaves $E$ of
Mukai vector $(0,m\Theta,0)$. Fixing $\det E$ and $\det\Phi_A(E)$,
where $\Phi_A$ is the Fourier--Mukai transform, defines the complex
coarse Albanese fibre $K_m$.

The first condition fixes the support linear system $|m\Theta|$.
Over a smooth $C$ in this system the second cuts $\Pic^{m^2}(C)$
down to a torsor under $\ker(\Jac(C)\to A)$ of dimension $m^2-1$.
Thus even on a fixed support the transformed determinant matters.

\smallskip\noindent
\textbf{The divisor formula.}
Theorem~\ref{thm:main} computes the ordinary stringy $E$-function
of $K_m$ for every $m$. To the primitive orbifold polynomial $B_m$
it adds a correction for each $b\mid d\mid m$, $d>1$, proportional
to $B_{m/d}(u^b,v^b)[b]_u^4[b]_v^4$ over $\Q(uv)$.
The input $B_r$ comes from a smooth fibre at Euler characteristic $1$
with its torsion action. At $m=2$ the corrections raise the Euler
value from $1{,}408$ to $1{,}920$.

We compare integrals by exact Brauer order $a$. Primitive character
values sum to $\mu(a)$ and the unweighted multiplicity is $\varphi(a)$.
Lattice-chain descent and M\"obius inversion give the correction
(Theorem~\ref{thm:flag-descent} and Proposition~\ref{prop:mobius}).
At size $m/d$ the two determinants have a joint target $\eta\in B=A\times\dual$
subject to $(d/b)N_b(\eta)=0$, where $N_b$ is the Frobenius norm.
Split $B[m]$ supplies rational translations identifying each such
mass with the zero-target mass (Proposition~\ref{prop:transfer}).
Counting the targets gives $(d/b)^8$ times a point-count ratio
for $B$ whose Hodge realization is $[b]_u^4[b]_v^4$.

\smallskip\noindent
\textbf{The reduced denominator.}
Let $\Omega(m)$ count prime factors with multiplicity, so $\Omega(1)=0$.
Subsection~\ref{subsec:poles-general} gives a common denominator and
finite reduction in $\Q[u,v]$ for every $m$. Theorem~\ref{thm:poles-euler}
gives closed formulas for $\Omega(m)\le2$ and identifies the reduced
denominator for prime cubes with the least common multiple of the
reduced kernel denominators. Theorem~\ref{thm:mixed} extends this
equality to $p^2q$ and $pqr$ and gives each cyclotomic exponent.
For these shapes, after multiplication by $Z^2=(1-u)^4(1-v)^4$,
ties at the highest Laurent degree $N$ among maximal poles are
resolved at $N-1$ (Subsection~\ref{subsec:mixed-proof}).
An arithmetic residue test decides isolated simple poles.

Corollary~\ref{cor:euler-all} gives a positive Euler recursion for
every $m$. Euler specialization can miss poles. For instance
$\Est(K_3)$ has a pole along $1+(uv)^2=0$ and Euler value $74{,}358$.

\smallskip\noindent
\textbf{Relation to earlier work.}
Yoshioka and Perego--Rapagnetta study the Albanese map and its
fibres \cite{Yoshioka01,PR23}. The resolution at $m=2$ belongs to
the deformation family of O'Grady's sixfold \cite{OG03,PR13}.
Its Hodge numbers \cite{MRS18} provide an independent check in
Proposition~\ref{prop:og6}.

Choy--Kiem use ordinary stringy functions to study crepant
resolutions of rank-two sheaf moduli on K3 and abelian surfaces
\cite{CKK3,CKA}. On abelian surfaces they prove nonexistence for
the full moduli spaces with vector $2(1,0,-n)$, $n\ge2$, under
their genericity assumption, and indicate how the argument extends
to the zero Albanese fibre \cite[Thm.~1.3 and Rem.~4.4]{CKA}.
Our calculation concerns the full two-variable invariant of an
Albanese fibre with vector $m(0,\Theta,0)$, without a restriction
on the multiplicity in the divisor formula.

For the primitive term we use Gulbrandsen's Fourier--Mukai
construction \cite{Gul} and identify the torsion action on the
configuration space in Proposition~\ref{prop:primitive}. The
partition sum \eqref{eq:Br} specializes Thaddeus's formula
\cite[Thm.~7.1]{Tha}. Related results include the cohomology of
smooth generalized Kummer varieties \cite{GoSo} and Kim's
description of the dual fibration and polarization kernel
\cite[Props.~5.14, 5.16]{Kim25}.

Maulik--Shen prove cohomological $\chi$-independence for
one-dimensional sheaves on toric del Pezzo surfaces \cite{MS23}.
For projective symplectic surfaces,
Davison--Hennecart--Kinjo--Schiffmann--Vasserot
\cite[Thm.~1.2]{DHKSV26} prove $\chi$-independence for the perverse
cohomology of the BPS pushforward to the Chow variety.
Groechenig--Wyss--Ziegler \cite[Thm.~5.1]{GWZ26} prove a support
comparison by $p$-adic integration for ample base-point-free
classes on surfaces with trivial canonical bundle. Both
pushforwards sum over the transformed determinant; our
comparison fixes it.

The integrand also differs. Groechenig--Wyss--Ziegler
\cite{GWZ20,GWZ24} explain the role of gerbe characters in
$p$-adic integration, and the integral in
\cite[Rem.~4.6]{GWZ26} retains the obstruction character.
Groechenig--Sundbo \cite[Thm.~4.2]{GS26} identify a
gerbe-corrected stringy function with a BPS polynomial under
hypotheses on an extension-closed open substack in a
$2$-Calabi--Yau category. The two determinant conditions here
instead impose a closed condition of codimension four.
Proposition~\ref{prop:H3} establishes the character-weighted
comparison for this fibre using dual Pryms; \eqref{eq:MI}
then recovers the ordinary integral from the weighted ones.

\smallskip\noindent
\textbf{Organization.}
Section~\ref{sec:primitive} computes $B_r$ over $\C$.
Sections~\ref{sec:atlas}--\ref{sec:mobius} compare local volumes and
transfer masses. Section~\ref{sec:prym-hodge} recovers the two-variable
invariant. Section~\ref{sec:patterns} derives the denominators and Euler formulas.

\subsection{The two determinants}\label{subsec:setup}

Write $\dual=\Pic^0(A)$, $B=A\times\dual$, and $t_x$ for translation by $x$.
The polarization and its dual give inverse isomorphisms
$\varphi_\Theta:A\to\dual$, $x\mapsto t_x^*\OO_A(\Theta)\otimes\OO_A(-\Theta)$,
and $\varphi_{\widehat\Theta}:\dual\to A$. Here $\Theta^2=2$ and
$\widehat\Theta$ is the dual polarization.
For the projections $p_1,p_2$ from $B$ and normalized Poincar\'e
bundle $\calP$, use Mukai's equivalence \cite{Mukai81}
\[
 \Phi_A(-)=Rp_{2,*}\bigl(p_1^*(-)\otimes\calP\bigr):D^b(A)\xrightarrow{\sim}D^b(\dual).
\]
The dual transform $\Phi_{\dual}$ uses the identification
$\kappa:A\xrightarrow{\sim}\widehat{\dual}$, $x\mapsto\calP_x$.

For $i\ge1$ and $s\in\Z$, let $\frakM_{i,s}$ be the Artin stack of
$\Theta$-Gieseker semistable pure one-dimensional sheaves $E$ on $A$
of Mukai vector $(0,i\Theta,s)$, so $\det E\in\Pic^{i\Theta}(A)$
and $\chi(E)=s$. Write $M_{i,s}$ for the projective moduli space of
$S$-equivalence classes. A coarse fibre means a fibre on this quotient.
We drop the index $s$ when $s=0$. In the arithmetic comparison we use fibres of sizes $i\mid m$.
The individual stable factors can have any size $1\le k\le m$.

Over a finite extension $K/K_0$ as in Lemma~\ref{lem:shear},
translate $\Theta$ to be symmetric and choose a Weierstrass point
$p_0\in\Theta(K)\cap A[2]$. For the inclusion $\iota:\Theta\hookrightarrow A$
put $S_*=\iota_*\OO_\Theta(p_0)$ and
$\delta_*=\det\Phi_A(S_*)\in\Pic^{-\widehat\Theta}(\dual)(K)$.
Using these references, define
\begin{equation}\label{eq:two-det}
 \lambda_{i,s}:\frakM_{i,s}\longrightarrow B,\qquad
 \lambda_{i,s}(E):=\bigl(\det\Phi_A(E)\otimes\delta_*^{-i},\;\det E\otimes\OO_A(-i\Theta)\bigr)=(\delta,b).
\end{equation}
The first entry uses the alternating determinant of a perfect complex.
Both entries are line bundle classes without trivializations. They
multiply in short exact sequences, making \eqref{eq:two-det} additive
with indices added whenever the terms belong to the indicated stacks.
Write $\lambda_i=\lambda_{i,0}$.

\begin{defn}[Target fibres and primitive references]\label{def:targets}
For $\eta_i\in B(K)$ let $\frakK_{i,\eta_i}=\lambda_i^{-1}(\eta_i)$
and let $K_{i,\eta_i}$ be its adequate moduli space, of dimension $2i^2-2$.
Omit $\eta_i$ for the zero target. We use the same symbols after base change.
For $r\ge1$, the primitive fibres $K'_r\subset M_{r,1}$ and
$X_{r,-1}\subset M_{r,-1}$ are smooth and projective. Both have determinant
$\OO_A(r\Theta)$. Their transformed determinants are, respectively, a fixed
$\Delta'_r\in\Pic^{-r\widehat\Theta}(\dual)(K)$ and
$\Delta_r=\det\Phi_A(\OO_C)$ for $C\in|r\Theta|$, independent of $C$
by the divisor sequence. One can take $\Delta'_r=\Delta_r$.
Other specified choices in the arithmetic argument concern only
$r\mid m$. Here $\OO_C$ only supplies a determinant
reference, since $\chi(\OO_C)=-r^2$. Tensoring by $\dual[r]$ acts symplectically
on both. Put $Y_r=X_{r,-1}/\dual[r]$. At $r=1$ the three spaces
$K_1,K'_1,Y_1$ are points.
\end{defn}

\begin{rem}[Changing the target and the Albanese convention]\label{rem:det-compare}
Reordering the two determinants leaves the fibres unchanged.
By adjunction and the Weierstrass property, $\OO_\Theta(\Theta)=\omega_\Theta\simeq\OO_\Theta(2p_0)$.
For $C\in|i\Theta|$ the divisor sequence and the filtration of
$\OO_{i\Theta}$ give in $K_0(A)$
\[
 [\OO_C]=[\OO_{i\Theta}]
 =\sum_{j=0}^{i-1}[\iota_*\OO_\Theta(-2jp_0)]
 =i[S_*]-i^2[k_{p_0}],
\]
since the $j$-th quotient differs from $[S_*]$ by $-(2j+1)[k_{p_0}]$.
Thus $\Phi_A(k_{p_0})=\calP_{p_0}$ gives
$\Delta_i=\delta_*^i\otimes\kappa(-i^2p_0)$.
Its first coordinate in \eqref{eq:two-det} is zero for even $i$ and $p_0$
for odd $i$.

For $(x,L)\in B$,
$T_{(x,L)}(E)=t_x^*E\otimes L$ increments $(\delta,b)$ by
\begin{equation}\label{eq:shear-intro}
 (-sx-i\varphi_{\widehat{\Theta}}(L),\;i\varphi_\Theta(x)).
\end{equation}
Indeed, up to a base line, the transform becomes
$t_L^*\Phi_A(E)\otimes\kappa(-x)$ by Mukai's intertwining formula.
The virtual rank $s$ gives $-sx$. The increment is an isogeny of $B$.
Lifts of target differences differ by its finite kernel and identify
fibres preserving scalar inertia, Brauer classes and Mukai forms
(Lemma~\ref{lem:shear}). The shift $(-i^2p_0,0)$ lifts to
$(0,\varphi_\Theta(ip_0))$ already over the field of (E1).
Over $\C$ lifts always exist, so the ordinary stringy invariant is
independent of the target. For finitely many other targets we adjoin
lifts in (E2). Proposition~\ref{prop:transfer} gives rational lifts for targets
satisfying the norm condition over finite fields.

For the zero-cycle convention $\beta(E)=\Sigma c_2(E)\in A$,
where $\Sigma$ sums a cycle in the group law, take a reference
$E_0$ of the same vector at $(\delta,b)=(0,0)$. Then
\begin{equation}\label{eq:basechange}
 \beta(E)-\beta(E_0)=-\delta(E)-i\varphi_{\widehat{\Theta}}(b(E)).
\end{equation}
Indeed, at equal determinant the difference in the Grothendieck group
is a sum $\sum_z a_z[k_z]$ of skyscraper classes of total degree zero
by equality of Euler characteristics. Each $k_z$ contributes $\calP_z$
to the transformed determinant and $-z$ to $\beta$. For general $b$
choose $i\varphi_\Theta(x)=b$ over the algebraic closure and compare
$E$ with $t_x^*E_0$. Translation changes $(\delta,\beta)$ by
$(-sx,-(i^2-s)x)$ since $\deg c_2=i^2-s$, proving \eqref{eq:basechange}.
Thus fixing both coordinates gives the same fibres under this shear.
\end{rem}

\subsection{The formula and its coefficients}\label{subsec:main-thm}

Write $\Est$ for Batyrev's ordinary stringy $E$-function and $\Eorb$
for the orbifold polynomial, with conventions \eqref{eq:snc} and
\eqref{eq:orb} below. Set
\[
 t:=uv,\qquad [a]_x:=\frac{1-x^a}{1-x}=1+x+\cdots+x^{a-1},\qquad [a]:=[a]_t,
\]
\[
 T_b(u,v):=[b]_u^4[b]_v^4=\frac{(1-u^b)^4(1-v^b)^4}{(1-u)^4(1-v)^4},\qquad (\psi_b F)(u,v):=F(u^b,v^b).
\]

For $r\ge1$ put $B_r=\Eorb([K'_r/\dual[r]])$. The rational functions
$V^{(r)}_{d,b}$ are defined by \eqref{eq:F-rec}--\eqref{eq:V-kernel} below.

\begin{thm}[Stringy $E$-function of the two-determinant fibre]\label{thm:main}
Let $(A,\Theta)/K_0$ be a principally polarized abelian surface over a
number field with $\NS(A_{\overline{K_0}})=\Z\Theta$, and fix
$K_0\hookrightarrow\C$. For each integer $m\ge1$, let $K_m$ be the
complex coarse fibre of \eqref{eq:two-det} at $(0,0)$ for
$(i,s)=(m,0)$. It is irreducible with rational Gorenstein canonical
singularities. Its ordinary stringy $E$-function in $\Q(u,v)$ is
\begin{equation}\label{eq:unified}
 \boxed{\displaystyle
 \Est(K_m;u,v)
 =B_m(u,v)
  +\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}
   V^{(m/d)}_{d,b}(uv)\left(\frac{d}{b}\right)^8
   T_b(u,v)\,B_{m/d}(u^b,v^b).}
\end{equation}
Here $B_r=\Est(Y_r)$ is the polynomial in \eqref{eq:Br}, with $B_1=1$.
\end{thm}

Remark~\ref{rem:det-compare} gives the same answer at every complex
Albanese value. The quotient by torsion occurs only in the primitive
input, at sheaf Euler characteristic $1$ or $-1$.
For fixed $m$ the proof chooses a finite extension $K/K_0$ and an
integer $N_0$ as in Subsection~\ref{subsec:scope}. These choices
work simultaneously for $i\mid m$ and may vary with $m$.

\smallskip\noindent
\emph{Hodge conventions.}
For any complex variety $W$, write
\[
 E(W;u,v)=E_c(W;u,v):=\sum_{k,p,q}(-1)^k h^{p,q}\bigl(\Gr^W_{p+q}H_c^k(W,\Q)\bigr)\,u^p v^q\in\Z[u,v]
\]
for its compactly supported Hodge--Deligne polynomial with cohomological signs. Here $W_\bullet$ denotes the weight filtration. For a projective normal Gorenstein canonical variety $W$ with a strong log resolution $\pi:\widetilde{W}\to W$ having simple normal crossings exceptional divisor $\bigcup_{j\in I}D_j$ and discrepancies $a_j\in\Z_{\ge 0}$ ($\omega_{\widetilde{W}}\cong\pi^*\omega_W(\sum a_j D_j)$), Batyrev's ordinary stringy $E$-function \cite{Batyrev98} is
\begin{equation}\label{eq:snc}
 \Est(W;u,v):=\sum_{J\subseteq I}E(D_J^\circ;u,v)\prod_{j\in J}\frac{t-1}{t^{a_j+1}-1}\in\Q(u,v),
\end{equation}
where $D_J^\circ:=\bigcap_{j\in J}D_j\setminus\bigcup_{k\notin J}D_k$ ($D_\emptyset:=\widetilde{W}$), and its Euler specialization is $e_{\st}(W):=\Est(W;1,1)$ via removable limits. For a smooth projective variety $X$ with a symplectic finite abelian group action by $\Gamma$, the orbifold $E$-polynomial \cite{Batyrev99,CorB,Yasuda04} is
\begin{equation}\label{eq:orb}
 \Eorb([X/\Gamma];u,v):=\sum_{\gamma\in\Gamma}\sum_{c\ge 0}t^c\,E\bigl(X^\gamma_{\age=c}/\Gamma;u,v\bigr)\in\Z[u,v].
\end{equation}
Here $X^\gamma_{\age=c}$ is the union of components of the fixed
locus $X^\gamma$ of age $c$, half their codimension by symplecticity.
For a nonabelian finite symplectic action the corresponding formula
sums over conjugacy class representatives and divides each fixed
locus by the centralizer of its representative.

\smallskip\noindent
\emph{Primitive polynomial.}
Write $\mu$ for the arithmetic M\"obius function, $\varphi$ for Euler's
totient and $\mathbf 1$ for an indicator. Put $Z=(1-u)^2(1-v)^2$ and set
\begin{equation}\label{eq:S-J4}
 \sum_{n\ge 0}S_n(u,v)\,z^n:=\exp\!\left(\sum_{a\ge 1}\frac{\psi_a Z}{a}\,z^a\right),\qquad
 J_4(b):=\sum_{a\mid b}\mu(b/a)\,a^4.
\end{equation}
For a partition $\lambda=(j^{a_j})\vdash r^2$ let
$l(\lambda)=\sum a_j$ and $c(\lambda)=\gcd\{j:a_j>0\}$.
Proposition~\ref{prop:primitive} gives
\begin{equation}\label{eq:Br}
 B_r(u,v):=\sum_{\lambda\vdash r^2}t^{r^2-l(\lambda)}\frac{\prod_j S_{a_j}(u,v)}{Z}\,c(\lambda)^4\sum_{b\mid\gcd(c(\lambda),r^2/c(\lambda))}\frac{J_4(b)}{b}.
\end{equation}
The exponential in \eqref{eq:S-J4} is a product of integer powers of
$1-u^iv^jz$ by expanding $Z$ into monomials. Thus $S_n\in\Z[u,v]$.
For $n>0$ it is divisible by $Z$ since each $\psi_a Z$ is.
Also $b\mid c(\lambda)$ in the inner sum, so \eqref{eq:Br} is integral.

\smallskip\noindent
\emph{Rational kernels.}
For positive integers $r,d,b,h,N$ with $b\mid d$, put
$i_h(t)=h^{-1}\sum_{a\mid h}\mu(h/a)(t^a-1)$ and
$F^r_{1,1}(N;t)=t^{N-1}$. For $d>1$ define
\begin{equation}\label{eq:F-rec}
 F^r_{d,b}(N;t):=\frac{\mathbf{1}_{b=d}}{d}
 +\sum_{\substack{h\mid b\\ e\mid(d/b)}}\frac{i_h(t)}{e}
 \sum_{\substack{1\le j<eN\\ (j,e)=1}}
 t^{-(j/e)(dr)^2(1-1/(eh))}\,F^r_{d/(eh),b/h}(j;t^h).
\end{equation}
The term $eh=1$ uses only smaller $N$, and all others use smaller $d$.
Proposition~\ref{prop:mobius} gives a unique finite expansion
$F^r_{d,b}(N;t)=\sum_{a\in\Z,\,a\le1}z^{(r)}_{d,b,a}(t)t^{a(N-1)}$.
Only the coefficient at $a=1$ enters the formula. Set
\begin{equation}\label{eq:V-kernel}
 V^{(r)}_{d,b}(t):=d\,\frac{(t-1)\,t^{(dr)^2}}{(t^b-1)\,t^{br^2}}\,z^{(r)}_{d,b,1}(t)\in\Q(t).
\end{equation}

\subsection{Prime coefficients, paths and consequences}\label{subsec:compat-cor}

For a prime $d$ and $r\ge 1$, set
\begin{equation}\label{eq:lower-params}
 R_d:=(d-1)r^2,\qquad A_d:=dR_d,\qquad h_d:=A_d-d+1=(d-1)(dr^2-1),
\end{equation}
and define
\begin{equation}\label{eq:ad-bd}
 a_d(t):=\frac{t^{h_d}[A_d]}{[d][h_d]},\qquad
 b_d(t):=\frac{t^{A_d+h_d-(d-2)(R_d-1)}[d-1]_{t^{R_d-1}}}{[h_d]}
\end{equation}
(where $[1]_{t^0}:=1$ when $d=2,r=1$).

For the path description take $d\ge2$ and a positive integer $K$
(a matrix parameter here). States are $x=(a,c)$ with $c\mid a\mid d$.
Write $o=(d,1)$, $\mathrm{first}(x)=a$, $s(x)=a/c$ and
$H^{(K)}_s=Kd(d-s)-d/s+1$.
For $1\le j\le d$, start $L_j^{(K)}$ at the identity. In row $(a,c)$
with $c\mid j$, put $k=\gcd(a,j)$ and add
\[
 \frac{t^a-1}{t^k-1}\sum_{c\mid l\mid b}\mu(b/l)(t^l-1)
 \quad\text{in each column }(k,b),\quad c\mid b\mid k.
\]
Then multiply every row $(a,c)$ by
$t^{K(a\mathbf 1_{c\mid j}-d)-\mathbf 1_{d\mid j}}$.
Set $P^{(K)}=L_d^{(K)}\cdots L_1^{(K)}$.
A strict path follows nonzero off-diagonal entries of $P^{(K)}$.
Each step decreases $s$, so the sum below is finite.
The empty path contributes at $g=d$.
\begin{equation}\label{eq:period-paths}
 W^{(K)}_{d,g}(t):=\frac{t^{Kd(d-1)}}{[d]}\sum_{\substack{o=x_0\to\cdots\to x_\nu\\ \mathrm{first}(x_\nu)=g}}
 \prod_{\alpha=1}^\nu\frac{P^{(K)}_{x_{\alpha-1},x_\alpha}}{1-t^{-H^{(K)}_{s(x_\alpha)}}}\in\Q(t)\qquad(g\mid d).
\end{equation}

\begin{thm}[Primitive quotients and the path formula]\label{thm:compat}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,nosep]
\item \emph{(Primitive targets)} Let $(A,\Theta)$ be a complex
principally polarized abelian surface with $\NS(A)=\Z\Theta$.
For every $r\ge 1$,
\[
 \begin{aligned}
 \Eorb\bigl([K'_r/\dual[r]];u,v\bigr)
 &=\Est\bigl(K'_r/\dual[r];u,v\bigr)
  =\Est(Y_r;u,v)\\
 &=\Est(V_r/\Gamma_r;u,v)
  =B_r(u,v),
 \end{aligned}
\]
where $V_r=\ker(\sum:\dual^{r^2}\to\dual)$ and $\Gamma_r=\mathfrak{S}_{r^2}\times\dual[r]$. The actions are by permutations and diagonal translations.
For the generalized Kummer variety $\Kum_{r^2-1}(A)$, the zero fibre
of summation on $\Hilb^{r^2}(A)$, one also has
$\Eorb([K'_r/\dual[r]])=\Eorb([\Kum_{r^2-1}(A)/A[r]])$.
This last equality is independent of the proof of Theorem~\ref{thm:main}.
\item \emph{(Kernels)} For $d\ge2$, $r\ge1$ and $g\mid d$, in $\Q(t)$,
\begin{equation}\label{eq:kernel-period}
 V^{(r)}_{d,g}(t)=W^{(r^2)}_{d,g}(t).
\end{equation}
For $d=p$ prime, $V^{(r)}_{p,p}=a_p$ and $V^{(r)}_{p,1}=b_p$.
In particular $V^{(1)}_{2,2}=t$ and $V^{(1)}_{2,1}=t^3$.
At $r=1$ we recover the endpoint function
$V_g(t)=W^{(1)}_{m,g}(t)=V^{(1)}_{m,g}(t)$ for $g\mid m$, $m\ge2$.
\end{enumerate}
\end{thm}

With $\tau(d)$ the number of positive divisors of $d$, counting
$(d,b)$ in \eqref{eq:unified} gives $\tau_3(m)=\sum_{d\mid m}\tau(d)$
terms including $B_m$. For $p,p^2,pq,p^3,p^2q,pqr$ there are respectively
$3,6,9,10,18,27$ terms, with distinct letters denoting distinct primes.
The supplement gives the divisor blocks and term counts for all six
cases. At $m=1$ the answer is $1$.
Use $r=m/d$ in the coefficients $a_d,b_d$ for each prime divisor $d$.
For $m=p$ prime this gives
\[
 \Est(K_p)=B_p+a_p(t)T_p+p^8 b_p(t),
 \qquad \Est(K_2)=B_2+tT_2+256t^3
\]
in agreement at $2$ with Proposition~\ref{prop:og6}. For $\Omega(m)=2$
and $\Pi(m)$ the set of prime divisors of $m$, one gets
\[
 \Est(K_m)=B_m+\sum_{d\in\Pi(m)}\bigl(a_d(t)T_d\psi_d B_{m/d}+d^8 b_d(t)B_{m/d}\bigr)+\sum_{g\mid m}(m/g)^8 T_g V^{(1)}_{m,g}(t).
\]

\smallskip\noindent
\emph{Common and reduced denominators.}
Under the hypotheses of Theorem~\ref{thm:main}, reduce
$\Est(K_m;u,v)$ in $\Q[u,v]$ before any specialization.
Write $\calD_m(t)$ for its monic denominator and $\operatorname{den}_t$
for the monic reduced denominator in $\Q[t]$. For every $m\ge1$,
Lemma~\ref{lem:V-regular} gives
\begin{equation}\label{eq:common-bound}
 \calD_m(t)\ \mid\
 \underbrace{\operatorname*{lcm}_{\substack{1<d\mid m\\ b\mid d}}
 \operatorname{den}_t V^{(m/d)}_{d,b}(t)}_{\displaystyle \calL_m(t)}
 \ \mid\
 \underbrace{[m]\prod_{1<E\mid m}[h_m(E)]}_{\displaystyle \calU_m(t)},
 \qquad h_m(E)=(E-1)(m^2/E-1).
\end{equation}
The empty least common multiple and product are $1$.
At $m=2$ we have $\calU_2=[2]$ and $\calD_2=\calL_2=1$.
To obtain $\calD_m$ from $\calL_m$ one must also check for
cancellation in the sum.

For example, $\calU_3=[3][4]$, while \eqref{eq:ad-bd} gives
\[
 \Est(K_3;u,v)-B_3(u,v)
 =\frac{t^4(1-t+t^2)T_3(u,v)+3^8t^9}{1+t^2}.
\]
Set $v=t/u$ and reduce the numerator modulo $1+t^2$.
Since $T_3(u,t/u)$ is monic of Laurent degree $8$ in $u$, the
coefficient of $u^8$ is $-t\ne0$ after reduction. Thus
$\calD_3=\calL_3=1+t^2$. Lemma~\ref{lem:laurent-pole} uses the
same test at a pole of any order.

\begin{thm}[Reduced denominators through two factors and for prime cubes]\label{thm:poles-euler}
Let $K_m$ be as in Theorem~\ref{thm:main}.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item For $\Omega(m)\le 2$ and $h=(m-1)^2$, we have
\begin{equation}\label{eq:den-lower}
 \calD_m(t)=
 \begin{cases}
 1,& m=1,2,\\
 [p-1]_{t^{p-1}},& m=p\text{ odd prime},\\
 [p^3-1]_{t^{p-1}}\,[h/(p-1)]_{t^{p-1}},& m=p^2,\\[1mm]
 \displaystyle\operatorname{lcm}_{d=p,q}\bigl([d(m/d)^2-1]_{t^{d-1}}\bigr)\prod_{\substack{j\mid h,\ j>1\\ j\nmid(p-1),\ j\nmid(q-1)}}\Phi_j(t),& m=pq\ (p<q),
 \end{cases}
\end{equation}
where $\Phi_j$ is the $j$-th cyclotomic polynomial and multiplication after the $\operatorname{lcm}$ retains repeated factors. In particular, $m=2$ is the unique polynomial case with $1\le\Omega(m)\le 2$.
\item For every prime cube $m=p^3$,
$\calD_{p^3}(t)=\calL_{p^3}(t)$. Indeed, after $v=t/u$ the nine
Laurent factors $T_b\psi_b B_{m/d}$ for $1<d\mid m$, $b\mid d$ have
pairwise distinct leading $u$-degrees $\nu(d,b)=2b((m/d)^2+1)-4$.
Thus the maximal pole order of the kernels at each factor survives
summation.
\end{enumerate}
\end{thm}

For the two other shapes with three factors, fix $n>1$ and put
$H_E=h_m(E)$ for $E\mid m$. Call $E>1$ \emph{resonant} if $n\mid H_E$
and \emph{isolated} if it is resonant with no resonant proper divisor.
Put $\epsilon_x=\mathbf1_{n\nmid x-1}$ for a prime $x\mid m$.
At an isolated $d$, $I_n^m(d)$ is the integer test
\eqref{eq:trace-test} below. Its sum ranges over all labels $b\mid d$.

\begin{thm}[Mixed multipliers with three prime factors]\label{thm:mixed}
Under the hypotheses of Theorem~\ref{thm:main}, let $m=p^2q$ for
distinct primes $p,q$, or $m=pqr$ with three distinct primes. Then
\begin{equation}\label{eq:mixed-den}
 \calD_m(t)=\calL_m(t)=
 \prod_{\substack{n>1\\ n\mid H_E\ \mathrm{for\ some}\ 1<E\mid m}}
 \Phi_n(t)^{e_n}.
\end{equation}
The following rules determine the exponents.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item If $n\mid m^2$ or $n=2$, then $e_n=0$.
\item Otherwise, if $n\nmid H_m$, take the maximum of zero and the
following numbers, one for each resonant proper divisor.
\[
\begin{array}{c|l}
 \text{divisor}&\text{number}\\ \hline
 x\text{ prime}&\epsilon_x\\
 p^2\ (m=p^2q)&
 \mathbf1_{n\mid H_p}\epsilon_p+
 \mathbf1_{n\nmid (p-1)\gcd(q^2,p+1)}\\
 xy\ (x,y\text{ distinct primes})&
 I_n^m(xy)\ \text{if isolated},\quad \epsilon_x+\epsilon_y\ \text{otherwise}
\end{array}
\]
\item Otherwise $n\mid H_m$. Put $s=\prod_{L^j\parallel n}L^{\lceil j/2\rceil}$
over primes $L$. Count the prime factors of $m$ equal to $1\bmod s$,
with multiplicity. Then
\[
 e_n=\begin{cases}
 \sum_{x\mid m,\ x\ {\rm prime}}v_x(m)\epsilon_x & \text{three},\\
 1+\epsilon_a & \text{one, namely }a,\\
 I_n^m(m) & \text{none}.
 \end{cases}
\]
\end{enumerate}
\end{thm}

There is no ordering condition. In the square row the gcd is $3$
for $p=2,q=3$ and $1$ for $p=2,q>3$. For $q=2$ it is $2$ or $4$
according as $p\equiv1$ or $3\bmod4$. Any prime in $pqr$ may be $2$.
For even $m$ of either shape in Theorem~\ref{thm:mixed} there is no
triple pole. The second rule gives at most two, and in the last rule
$n$ is odd and $2\not\equiv1\bmod s$. Divisibility determines all
multiple poles in these two shapes.
The tests distinguishing a simple pole from complete cancellation
at isolated indices are part of the formula.

\begin{cor}[Euler recursion for every multiplier]\label{cor:euler-all}
Under the hypotheses of Theorem~\ref{thm:main}, write $\sigma_1(n)=\sum_{a\mid n}a$ and set $\beta_i:=B_i(1,1)=i^6\sum_{b\mid i}J_4(b)\sigma_1(i^2/b^2)$. For each $m\ge1$, the Euler specialization $e_{\st}(K_m)=\Est(K_m;1,1)$ satisfies
\begin{equation}\label{eq:euler-general}
 e_{\st}(K_m)=\beta_m+\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}\frac{d^9}{b}\,z^{(m/d)}_{d,b,1}(1)\,\beta_{m/d},
\end{equation}
where $z^{(r)}_{d,b,1}(1)\in\Q$ is computed directly by the $t\to 1$ limit recurrence of Proposition~\ref{prop:euler-limit}.
Proposition~\ref{prop:positive-euler} gives a positive recursion
on the divisors of $m$ alone.
For $m=1$ the value is $1$. For $1\le\Omega(m)\le 2$, \eqref{eq:euler-general} simplifies in closed form to $e_{\st}(K_2)=1{,}920$, $e_{\st}(K_p)=p^7(p^3+p+1)+2p^8/(p-1)$ ($p$ odd), and \eqref{eq:compeuler} for $m=p^2,pq$.
\end{cor}

\subsection{Scope of the argument}\label{subsec:scope}

Fixing $m$ fixes a finite list of divisor sizes and polystable types.
We can choose the extension $K/K_0$ and the base $\OO_K[1/N_0]$
anew for each $m$ (Lemma~\ref{lem:shear}).
In particular the torsion of $B[m]$ is split, $m!\mid N_0$ and
additional primes are excluded for the models and comparisons.
The inequality $P>m$ alone does not guarantee a good place.
The rank-one hypothesis concerns the geometric generic fibre.
Only bounded-degree effective classes have to be controlled on
the reductions (Lemma~\ref{lem:humbert}). The number-field hypothesis
belongs to the comparison for arbitrary $m$. Section~\ref{sec:primitive},
including the independent calculation at $m=2$, works over $\C$.

The arithmetic recursion works with all marked rows up to size $m$,
even over the ramified fields arising in successive steps. Its
geometric interpretation is needed only for rows of actual residue
points over the original good places and their unramified extensions.
Theorem~\ref{thm:main} uses \eqref{eq:F-rec} and \eqref{eq:V-kernel}
directly. The auxiliary polynomial $D(Q)$ of Lemma~\ref{lem:H4}(3)
clears the resolution and kernel denominators in the trace identity
before Hodge realization. Its construction uses no path formula or
pole calculation.
A strict path in \eqref{eq:period-paths} has length at most $\Omega(d)$,
since each step replaces its ratio by a proper divisor. The proof
of \eqref{eq:den-lower} uses at most one intermediate ratio.
For prime cubes we separate Laurent degrees. For mixed triples we
first determine the maximal kernel order and then prove its survival
in two variables (Subsection~\ref{subsec:mixed-proof}).
We make no assertion that $\calD_m=\calL_m$ for arbitrary $m$.

\section{The primitive quotients and the case of multiplicity two}\label{sec:primitive}

Over $\C$ we relate the two primitive fibres to a configuration
space on $\dual$. Its orbifold polynomial is a specialization of
Thaddeus's formula \cite[Thm.~(7.1)]{Tha}. We give the comparison
of determinant targets and torsion actions and derive the partition
weights in our notation. This computation enters the proof of
Theorem~\ref{thm:main} after the Hodge comparison in
Section~\ref{sec:prym-hodge}. The geometric N\'eron--Severi hypothesis
of that theorem passes to $\C$ because the connected components of
the Picard scheme over an algebraically closed field are unchanged
under algebraically closed extension.

\subsection{The polynomial $B_r(u,v)$}\label{subsec:Br}

\begin{prop}[Primitive orbifold and stringy $E$-polynomial]\label{prop:primitive}
Let $(A,\Theta)$ be a complex principally polarized abelian surface with $\NS(A)=\Z\Theta$. For every integer $r\ge 1$, put $N:=r^2$, $D:=\dual$, $V_r:=\ker(\sum:D^N\to D)$, and $\Gamma_r:=\mathfrak{S}_N\times D[r]$ acting on $V_r$ by permutations and simultaneous translations. Then
\begin{equation}\label{eq:prim-all}
 \Eorb\bigl([K'_r/D[r]];u,v\bigr)
 =\Est\bigl(K'_r/D[r];u,v\bigr)
 =\Est(Y_r;u,v)
 =\Est(V_r/\Gamma_r;u,v)
 =B_r(u,v),
\end{equation}
where $B_r(u,v)\in\Z[u,v]$ is the polynomial defined in \eqref{eq:Br}.
\end{prop}

\begin{proof}
For $r=1$ the unique divisor in $|\Theta|$ is integral by primitivity
and the rank-one assumption. It is smooth of genus two by adjunction.
Indeed, a singularity would leave normalization genus at most one,
whereas $A$ contains no rational curves and an elliptic curve would
be a translate of an abelian subvariety of square zero. Pure sheaves
of cycle $\Theta$ are pushforwards of line bundles on this curve.
Its ideal kills the sheaf generically, hence everywhere by purity.
On each Picard torsor the transformed determinant varies by a
homomorphism $\Jac(\Theta)\to A$ whose composite with restriction
$D\to\Jac(\Theta)$ is $-\varphi_{\widehat\Theta}$ by
\eqref{eq:shear-intro}. Both maps are isomorphisms since the three
abelian varieties have dimension two. Thus the fixed fibres are points
for $s=0,\pm1$. They are reduced since stable sheaf moduli on $A$ are
smooth and the differential of \eqref{eq:shear-intro} is invertible.
All actions in \eqref{eq:prim-all} are trivial in this case and
$B_1=1$. Suppose henceforth that $r\ge2$.

\emph{Step~1. The two primitive fibres.}
For $s=\pm 1$, the Mukai vector $v=(0,r\Theta,s)$ is primitive with $v^2=2r^2\ge 8$. Strict semistability would give a subsheaf of cycle class $k\Theta$ ($0<k<r$) and Euler characteristic $\chi'$ with $r\chi'=ks$, impossible since $\gcd(r,s)=1$. Thus the polarization is $v$-generic and semistability implies stability. The vector is positive in the sense of \cite[Def.~0.1]{Yoshioka01} since $r\Theta$ is effective and $s\ne 0$. By \cite[Thm.~0.2(1), \S4]{Yoshioka01} and the target changes in \eqref{eq:shear-intro}, $K'_r$ and $X_{r,-1}$ are smooth projective irreducible holomorphic symplectic varieties of dimension $2N-2$ (see also \cite[Thm.~1.10(2), Cor.~3.7]{PR23}).

The system $|r\Theta|$ is basepoint free. Indeed, $r$ general
translates of $\Theta$ whose parameters sum to zero can all avoid
a prescribed point. Bertini and ampleness give a nonempty open
$U$ of smooth connected curves. On each such curve $C$ start with
a line bundle of degree $N+s$. Its pushforward has ordinary
determinant $\OO_A(C)$, and tensoring by an element of $D$ adjusts
the transformed determinant by the surjective map
$-r\varphi_{\widehat\Theta}$ of \eqref{eq:shear-intro}.
Thus the two opens above $U$ are nonempty and hence dense.

Pulling back along the isogeny in \eqref{eq:shear-intro} identifies
the moduli space over this cover with the product of $B$ and the
chosen fibre, by translation and tensor product. The Mukai form
on this product has no mixed component since the irreducible
symplectic fibre has no holomorphic one-forms. Its restriction to
the fibre is therefore symplectic. Tensoring by $D[r]$ preserves
both determinants and the trace pairing defining this form. It
acts freely over $U$. Indeed, for $C\in U$ and nontrivial $L\in D$,
$H^0(A,L)=H^1(A,L(-C))=0$ by numerical triviality, Serre duality
and Kodaira vanishing. Hence $L|_C$ cannot be trivial.
The moving tangent eigenvalues occur in reciprocal pairs, so each nonidentity fixed locus has positive even codimension. Thus the quotients $K'_r/D[r]$ and $Y_r$ have no divisorial ramification, trivial reflexive canonical sheaf and Gorenstein canonical singularities by the crepant finite-cover criterion \cite[Prop.~5.20]{KM98} and rationality. Batyrev's finite-quotient theorem \cite[Thm.~7.5]{Batyrev99} with the abelianization correction \cite[Thm.~2]{CorB} applies to $K'_r$ with zero branch divisor, giving $\Est(K'_r/D[r])=\Eorb([K'_r/D[r]])$.

On a smooth curve $\iota:C\hookrightarrow A$ in $U$, the involution $M\mapsto\omega_C\otimes M^{-1}$ exchanges line bundles of degrees $N-1$ and $N+1$, hence Euler characteristics $-1$ and $1$. Grothendieck--Mukai duality \cite[(3.8)]{Mukai81} gives
\[
 \Phi_A(\iota_*\omega_C)\cong(-1_D)^*\,R\mathcal{H}om\bigl(\Phi_A(\iota_*\OO_C),\OO_D\bigr)[-1],
\]
with determinant $(-1_D)^*\Delta_r=\Delta_r$ by the divisor sequence and symmetry of $\Theta$. The same duality with $\OO_C$ replaced by $M$ takes the transformed determinant to its pullback by $-1_D$ and preserves the ordinary determinant $\OO_A(C)$. We correct the fixed difference of targets by a lift under \eqref{eq:shear-intro} over $\C$. The resulting birational map $K'_r\dashrightarrow X_{r,-1}$ intertwines tensoring by $\xi\in D[r]$ with tensoring by $-\xi$, so it descends to $K'_r/D[r]\dashrightarrow Y_r$.

\emph{Step~2. A configuration model.}
Following \cite[\S3, Lemmas~3.3--3.4]{Gul}, put $L:=\OO_D(r\widehat{\Theta})$. Let $W\subset D$ be the reduced subscheme given by a tuple in $V_r$ with distinct entries, with ideal sheaf $I_W$. Apply $\Phi_D$ to $0\to I_W L\to L\to L|_W\to 0$. Ample vanishing for all algebraically trivial twists of $L$, Riemann--Roch and base change identify $\Phi_D(L)\to\Phi_D(L|_W)$ with evaluation between rank-$N$ vector bundles on $A$, with target $\bigoplus_{z\in W}\calP_z\otimes L_z$ where $\calP_z=\calP|_{A\times\{z\}}$. Choose $N$ points successively imposing independent conditions on $H^0(D,L)$ and translate them to have sum zero, absorbing the translation in a degree-zero twist of $L$. Thus the evaluation determinant is a nonzero section for general $W$.

On this nonempty open, evaluation is injective as a sheaf map. The
cokernels $F_W$ form a flat family by the fibrewise criterion for
injectivity between flat families. Each $F_W$ has projective
dimension~$1$ at points of its support, hence is pure of dimension~$1$
by the depth inequality. Fourier inversion \cite[Thm.~2.3]{Gul} gives
\[
 \Phi_D(I_W L)=F_W[-1],\qquad
 \Phi_A(F_W)=(-1_D)^*(I_W L)[-1],\qquad
 v(F_W)=(0,r\Theta,-1).
\]
For stability, first observe that a proper subsheaf of the same degree has smaller Euler characteristic. A destabilizer $F'\subset F_W$ of class $k\Theta$ with $0<k<r$ would satisfy $\chi(F')/k\ge -1/r$, hence $\chi(F')\ge 0$. Left exactness of $\calH^0\Phi_A$ and the support dimension put $\Phi_A(F')$ in degree~$1$, with rank $-\chi(F')\le 0$, necessarily zero. Thus $\calH^1(\Phi_A(F'))$ is torsion. For $F''=F_W/F'$, $\calH^0(\Phi_A(F''))$ is
torsion-free because $p_1^*F''\otimes\calP$ is flat over the second factor,
so multiplication by any nonzero local function there is injective
and remains injective under $p_{2,*}$. The transform's long exact
sequence injects this torsion-free sheaf into $\calH^1(\Phi_A(F'))$
because $\calH^0(\Phi_A(F_W))=0$. Thus $\calH^0(\Phi_A(F''))=0$,
and $\calH^1(\Phi_A(F'))$ injects into $(-1_D)^*(I_W L)$, forcing
$\calH^1(\Phi_A(F'))=0$ and therefore $F'=0$ by Fourier--Mukai equivalence.

Since $\sum_{z\in W}z=0$ and $\det I_W=\OO_D$, the determinant classes are
\[
 \det F_W=(\det\Phi_D(L))^{-1},\qquad
 \det\Phi_A(F_W)=\bigl((-1_D)^*L\bigr)^{-1}.
\]
A fixed lift under \eqref{eq:shear-intro} over $\C$ places the
family in $X_{r,-1}$. Undo this lift and recover $I_W L$ by inversion.
The quotient $(I_W L)^{\vee\vee}/(I_W L)$ recovers $W$, giving a generically injective rational map $V_r/\mathfrak{S}_N\dashrightarrow X_{r,-1}$ between irreducible varieties of dimension $2N-2$, hence a birational map. For $\xi\in D[r]$, the relation $t_{-\xi}^*L\cong L$ and the Poincar\'e translation rule send $W+\xi$ to $F_W\otimes\calP_\xi$. Thus $V_r/\Gamma_r\dashrightarrow Y_r$ is birational.

The sum of the invariant two-forms on $D^N$ restricts nondegenerately to $V_r$. The $\Gamma_r$-action is faithful since a general sum-zero tuple has distinct entries and no nonzero translation permutes them. It is symplectic and has no pseudoreflections, so $V_r/\Gamma_r$ is normal projective Gorenstein canonical with trivial canonical sheaf. On a common smooth projective resolution dominating $K'_r/D[r]$, $Y_r$, and $V_r/\Gamma_r$, the pullbacks of the three volume generators are regular top forms. Since any regular top form upstairs descends off codimension~$\ge 2$ on each normal quotient into its trivial reflexive canonical line, all three pullbacks are nonzero scalar multiples of one another, hence have identical discrepancy divisors on a common snc refinement. Use the union of exceptional divisors for the three maps on this
refinement. Any additional divisor of discrepancy zero contributes
factor $1$ in \eqref{eq:snc}, so resolution independence
\cite{Batyrev98} gives $\Est(K'_r/D[r])=\Est(Y_r)=\Est(V_r/\Gamma_r)$.

\emph{Step~3. Counting fixed components and their cohomology.}
Apply \cite[Thm.~7.5]{Batyrev99} and \cite[Thm.~2]{CorB} to $V_r$ under $\Gamma_r$ with zero branch divisor. We sum over conjugacy classes, taking the quotient of each fixed locus by its centralizer. Fix $(\sigma,\xi)\in\mathfrak{S}_N\times D[r]$. Let $\lambda=(j^{a_j})$ be the cycle type of $\sigma$, with lengths $n_1,\dots,n_l$ and $c:=\gcd(n_1,\dots,n_l)$. A fixed tuple must satisfy $c\xi=0$, or equivalently $\xi\in D[g]$ for $g:=\gcd(c,r)$. Starting at $z_j$ in cycle $j$, successive entries differ by $\xi$, and the sum-zero constraint becomes
\[
 y:=\sum_{j=1}^l\frac{n_j}{c}\,z_j,\qquad cy=-\sum_{j=1}^l\binom{n_j}{2}\xi.
\]
Here $2\sum_j\binom{n_j}{2}=\sum_j n_j^2-r^2$ is divisible by $g^2$ since $g$ divides $r$ and all $n_j$. Thus $g\mid\sum_j\binom{n_j}{2}$ also when $2\mid g$, and the right side vanishes. As $\gcd_j(n_j/c)=1$, an integral change of coordinates shows that $(z_j)\mapsto y$ is surjective with connected kernel $V_\lambda$ of dimension $2(l-1)$. There are $c^4$ translates indexed by $y\in D[c]$. Symplectic pairing of the moving eigenvalues gives $\age(\sigma,\xi)=N-l$.

Cycle rotations shift $y$ by $\langle(n_j/c)\xi:1\le j\le l\rangle=\langle\xi\rangle$, diagonal translations by $(N/c)D[r]$, and aligned permutations of equal cycles preserve $y$. Put $a:=c/g$. At each prime $\ell$, let $w=v_\ell(c)$ and $s=v_\ell(r)$. Since $0\le w\le 2s$ and $\min(w,s)-\max(0,w-s)=\min(w,2s-w)$, we have
\[
 (N/c)D[r]=D[a]\subset D[g],\qquad g/a=\gcd(c,N/c).
\]
For each $b\mid(g/a)$, the quotient $D[g]/D[a]\cong D[g/a]$ has $J_4(b)$ elements of exact order $b$ by M\"obius inversion. Each has $a^4$ lifts $\xi\in D[g]$, each contributing $c^4/(a^4 b)$ centralizer orbits of components. Summing over $b$ yields the exact orbit count $c^4\sum_{b\mid\gcd(c,N/c)}J_4(b)/b$.

On a single component labelled by $y$, choose as origin a constant tuple $(z,\dots,z)$ of the $l$ cycle starting points with $(N/c)z=y$. Aligned permutations $\prod_j\mathfrak{S}_{a_j}$ act linearly, while all other stabilizing rotations and translations act by translations on the connected abelian variety $V_\lambda$ and therefore trivially on rational cohomology. Adding the diagonal gives an equivariant isogeny $V_\lambda\times D\to D^l$ via $(v,z)\mapsto v+(z,\dots,z)$, since the weighted sum on the diagonal is multiplication by $N/c$. Since a finite quotient has the invariant rational cohomology with compatible mixed Hodge structures, each component orbit contributes $\prod_j E(\Sym^{a_j}D)/E(D)=\prod_j S_{a_j}/Z$ before the age shift $t^{N-l}$ (a $d$-cycle on the graded tensor power of $H^*(D)$ has signed trace $\psi_d Z$ by the Koszul rule, and averaging over $\mathfrak{S}_{a_j}$ produces the exponential series \eqref{eq:S-J4}). Summing over partitions $\lambda\vdash N$ yields \eqref{eq:prim-all}.
\end{proof}

\smallskip\noindent
\emph{Comparison with the configuration formula.}
In \cite[\S7]{Tha} take the abelian group $D$, the group
$\mathrm{SL}(N)/\mu_r$ and Thaddeus's parameters $l=m=r$, $d=4$
for $r\ge2$. The abelian variety with Weyl action there is $V_r/D[r]$.
His coefficient $\tau^{c,4}_{r,r}$ counts annihilating pairs in
$(\Z/c)^4$ and its dual, each killed by $g$. With $a=c/g$ as above,
write these elements as $ax,ay$ for $x,y\in(\Z/g)^4$. The pairing
has exponent $a(x\cdot y)/g$ modulo $\Z$. Its two radicals have
order $a^4$ since $a\mid g$. For an element of order $b$ modulo
the left radical there are $g^4/b$ annihilators on the right.
The number of choices on the left is $a^4J_4(b)$, giving exactly
the coefficient $c^4\sum_{b\mid g/a}J_4(b)/b$ of \eqref{eq:Br}.

\begin{lem}[Leading Laurent degrees and Euler specialization of $B_r$]\label{lem:prim-band}
Let $r,b\ge 1$ be integers.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item In Laurent coordinates $(u,t)$ with $v=t/u$, the highest $u$-powers in $B_r(u,t/u)$, $T_b(u,t/u)$, and $T_b(u,t/u)B_r(u^b,(t/u)^b)$ are respectively $2r^2-2$, $4(b-1)$, and $2b(r^2+1)-4$, each with leading coefficient~$1$.
\item Writing $\sigma_1(n):=\sum_{a\mid n}a$, the Euler specialization $\beta_r:=B_r(1,1)$ is
\begin{equation}\label{eq:beta}
 \beta_r=r^6\sum_{b\mid r}J_4(b)\,\sigma_1(r^2/b^2).
\end{equation}
In particular, $\beta_1=1$ and $\beta_p=p^7(p^3+p+1)$ for every prime $p$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) From \eqref{eq:S-J4}, $Z=(1-u)^2(1-t/u)^2=u^2+\cdots$ and $\psi_d Z=u^{2d}+\cdots$, so every cycle product in $S_a$ has top $u$-degree $2a$ with coefficient~$1$. Averaging over permutations preserves that coefficient. Thus a partition $\lambda\vdash r^2$ of length $l$ reaches $u$-degree $2l-2$ after dividing by $Z$. Only $(1^{r^2})$ reaches $2r^2-2$, with multiplicity~$1$. For $T_b=[b]_u^4[b]_{t/u}^4$, the top $u$-power is $4(b-1)$ with coefficient~$1$. Combining gives $4(b-1)+b(2r^2-2)=2b(r^2+1)-4$.

(2) At $(u,v)=(1,1)$, $\psi_d Z/Z\to d^4$, while any product of two or more cycle factors vanishes after dividing by $Z$. Hence only single-part-size partitions $(c^{r^2/c})$ survive, and only through a single full cycle of length $a=r^2/c$ with weight $1/a$, contributing $a^3$. Thus $\beta_r=r^6\sum_{c\mid r^2}c\sum_{b\mid\gcd(c,r^2/c)}J_4(b)/b$. Substituting $c=be$ leaves $b^2\mid r^2$ (i.e.\ $b\mid r$) and $e\mid(r^2/b^2)$, giving \eqref{eq:beta}.
\end{proof}

\subsection{The O'Grady sixfold}\label{subsec:og6}

\begin{prop}[An independent computation at $m=2$]\label{prop:og6}
Let $(A,\Theta)$ be any complex principally polarized abelian surface with $\NS(A)=\Z\Theta$ (not necessarily defined over a number field). Via O'Grady's projective crepant symplectic resolution $\widetilde{K}_2\to K_2$ \cite{LS06,PR13,MRS18},
\begin{equation}\label{eq:og6}
 \Est(K_2;u,v)=E(\widetilde{K}_2;u,v)=B_2(u,v)+tT_2(u,v)+256t^3,\qquad e_{\st}(K_2)=1{,}920.
\end{equation}
This agrees with the $m=2$ specialization of Theorem~\ref{thm:main}, where $V^{(1)}_{2,2}(t)=t$ and $V^{(1)}_{2,1}(t)=t^3$.
\end{prop}

\begin{proof}
To apply the resolution theorem even in its formulation with nonzero
Euler characteristic, tensor by $\OO_A(\Theta)$. This shifts the
reduced Hilbert polynomial by translation of its argument and takes
the vector to $2w$ with $w=(0,\Theta,2)$ primitive of square two.
The ordinary determinant is unchanged. At fixed ordinary determinant
and vector, differences of sheaf classes are sums of skyscraper
classes in the Grothendieck group, as in \eqref{eq:basechange}.
Twisting fixes all these differences, so the transformed determinant
changes by a fixed translation. This identifies the corresponding
fibres as varieties, with the inverse given by tensoring by
$\OO_A(-\Theta)$. Every polystable summand has vector proportional to $w$ by
the rank-one hypothesis and equality of reduced polynomials. Thus
the polarization is primitive and generic, and the resolution of
\cite{LS06} restricts to a projective symplectic resolution of
O'Grady sixfold type \cite[Def.~1.5, Thm.~1.6(2)]{PR13}.
Crepancy gives $\Est(K_2;u,v)=E(\widetilde{K}_2;u,v)$ by
\cite[Thm.~3.12]{Batyrev98}. For $r=2$, the five partitions of $4$ in \eqref{eq:Br} yield
\[
 B_2=S_4/S_1+tS_2+t^2 S_1+136t^2 S_2/S_1+256t^3.
\]
Expanding via $a S_a=\sum_{d=1}^a(\psi_d Z)S_{a-d}$, the polynomial $B_2+tT_2+256t^3$ has zero odd rows and, in total degrees $0,2,4,6$ (in increasing $u$-degree), coefficient rows
\[
 (1),\qquad (1,6,1),\qquad (1,12,173,12,1),\qquad (1,6,173,1144,173,6,1),
\]
with upper rows given by Poincar\'e duality. These are precisely the Hodge numbers of $\widetilde{K}_2$ computed in \cite[Thm.~1.1]{MRS18}. Evaluating at $(1,1)$ via \eqref{eq:beta} gives $\beta_2=1{,}408$ and $e_{\st}(K_2)=1{,}408+2^8+256=1{,}920$.
\end{proof}

\subsection{Generalized Kummer varieties over $\C$}\label{subsec:kum}

Write $\Kum_{N-1}(A)$ for the zero fibre of summation $\Hilb^N(A)\to A$ on the Hilbert scheme of length-$N$ subschemes. The proof of Theorem~\ref{thm:main} does not use the following interpretation of $B_r$.

\begin{cor}[Generalized Kummer quotient]\label{cor:kummer}
Let $(A,\Theta)$ be a complex principally polarized abelian surface with $\NS(A)=\Z\Theta$. For every $r\ge 1$,
\[
 \Eorb\bigl([K'_r/\dual[r]];u,v\bigr)
 =\Eorb\bigl([\Kum_{r^2-1}(A)/A[r]];u,v\bigr)
 =B_r(u,v).
\]
\end{cor}

\begin{proof}
The case $r=1$ is immediate. Put $N=r^2$ and $D=\dual$ for $r\ge 2$. The Hilbert--Chow morphism restricts to
\[
 \Kum_{N-1}(D)\longrightarrow V_r/\mathfrak{S}_N.
\]
It is an isomorphism over the dense open of distinct points with sum zero. In Beauville's construction the source is smooth, projective, irreducible and symplectic of dimension $2N-2$. Translation by $\xi\in D[r]$ preserves summation since $N\xi=0$, and preserves the symplectic form, as one sees on this open. The morphism is equivariant. In fact Steps~1 and~2 of Proposition~\ref{prop:primitive} identify $K'_r$ birationally with $\Kum_{N-1}(D)$, with tensoring by $\xi$ corresponding to translation by $-\xi$.

The action is faithful on the open of distinct points by Step~2. Symplecticity excludes pseudoreflections. Thus the quotient is Gorenstein canonical with trivial canonical sheaf, and is birational to $V_r/\Gamma_r$. As in Step~2, the volume forms pull back to proportional forms on a common resolution. The relative canonical divisors therefore agree. By \cite[Thm.~1.5, Cor.~3.16]{Yasuda04} the two quotients have the same orbifold Hodge structures. Their quotient stacks give the corresponding orbifolds since the actions are free in codimension one. Identifying $D$ with $A$ via the principal polarization and applying Step~3 gives the claim.
\end{proof}

\section{An integral atlas for both determinants}\label{sec:atlas}

Fix any integer $m\ge1$. The aim is to replace each
residue tube of $K_i$ ($i\mid m$) by a tube in a quadratic quotient
while preserving the Brauer class of each stable point
(Theorem~\ref{thm:atlas}). One finite extension $K/K_0$ and one
localization $R_0=\OO_K[1/N_0]$ suffice for all $i$ and all finite
unramified extensions $F'/K_\frakp$ at $\frakp\nmid N_0$.
We take $m!\mid N_0$, so the residue characteristic $P$ exceeds $m$.
Both $K$ and $N_0$ may depend on $m$, the surface, the determinant
references and the models. The condition $P>m$ alone does not ensure
that a place is usable. In particular, the stable labels needed below
range over \emph{all} sizes $1\le k\le m$, even though the fibres
being compared have sizes $i\mid m$. For each $i$ there are finitely
many multisets of pairs $(k_j,n_j)$ with $\sum_j k_jn_j=i$.
Their label permutations include all possible Frobenius types.
For twisted quiver models and gerbe-weighted tube integrals see
\cite[Prop.~3.7, Cor.~4.1]{GWZ26}. Here we cut out both determinants,
choose rational frames and spread pointed \etale{} charts with
the scalar action fixed, so that we can separate masses by Brauer order.

\subsection{Choice of field and determinant fibres}\label{subsec:shear-humbert}

\begin{lem}[Finite extension, shear equivalence, and adequate moduli descent]\label{lem:shear}
Write $\s$ and $\ssloc$ as superscripts for the stable and semistable loci. Inside $\C$ choose finite extensions $K_0\subset K_{\mathrm{aux}}\subset K$ as follows.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item[\textnormal{(E1)}] Over $K_{\mathrm{aux}}$, choose a translation by $a_*\in A(K_{\mathrm{aux}})$ making $\Theta':=t_{a_*}^*\Theta$ symmetric ($[-1]_A^*\Theta'=\Theta'$, rename $\Theta'\mapsto\Theta$) and a Weierstrass point $p_0\in\Theta(K_{\mathrm{aux}})\cap A[2]$, defining $S_*:=\iota_*\OO_\Theta(p_0)$ and symmetric $\delta_*:=\det\Phi_A(S_*)\in\Pic^{-\widehat{\Theta}}(\dual)(K_{\mathrm{aux}})$ ($[-1]_{\dual}^*\delta_*=\delta_*$).
\item[\textnormal{(E2)}] Enlarge $K_{\mathrm{aux}}$ so that $B[m]\subset B(K_{\mathrm{aux}})$
(hence $\mu_m\subset K_{\mathrm{aux}}^\times$ by the principal Weil pairing on $A[m]$).
Write $\Phi_{\mathrm{pol}}(x,L):=(-\varphi_{\widehat{\Theta}}(L),\varphi_\Theta(x))$,
an automorphism of $B$. For the finitely many prescribed target
shifts $\eta_i$ ($i\mid m$), take
$b_i\in B(K_{\mathrm{aux}})$ with $i\Phi_{\mathrm{pol}}(b_i)=\eta_i$.
Include the chosen transformed determinant classes $\Delta'_i$
for $K'_i$ with ordinary determinant $\OO_A(i\Theta)$.
If comparing with other prescribed primitive targets, adjoin
the corresponding lifts under \eqref{eq:shear-intro} for $s=1$.
\item[\textnormal{(E3)}] Over $K_{\mathrm{aux}}$ construct the strata
$P_{\tau,\alpha}$, torsors $S_1,S$ and smooth pieces $U_\beta$ of
Lemmas~\ref{lem:strata} and~\ref{lem:rat-roof}. Take $K/K_{\mathrm{aux}}$ splitting all
their geometric irreducible components.
\item[\textnormal{(E4)}] Choose $K$ also to split the geometric
components $D_j$ ($j\in I$) of the exceptional divisor of the strong
log resolution $\pi_{K_{\mathrm{aux}}}:\widetilde K_{m,K_{\mathrm{aux}}}\to K_{m,K_{\mathrm{aux}}}$
of $(K_{m,K_{\mathrm{aux}}},K_{m,K_{\mathrm{aux}}}\setminus K_{m,K_{\mathrm{aux}}}^\s)$ constructed over
$K_{\mathrm{aux}}$ in Lemma~\ref{lem:H4}.
\end{enumerate}
Use $\calA,\widehat{\calA},\calB=\calA\times\widehat{\calA}$ for the abelian schemes extending $A,\dual,B$. Let $R_{\mathrm{good}}:=\OO_K[1/N_{\mathrm{good}}]$ ($m!\mid N_{\mathrm{good}}$) be a good-reduction base for $(\calA,\Theta,\widehat{\calA},\calP,\sigma_A,S_*,\{b_i\})$, where $\sigma_A$ generates $H^0(\calA,\omega_{\calA/R_{\mathrm{good}}})$. For $b=(x,L)\in\calB(R)$ over an $R_{\mathrm{good}}$-algebra $R$ and $S\in\frakM_a(R)$, the operation $T_b(S):=t_x^*S\otimes L$ satisfies $\lambda_a(T_b(S))=\lambda_a(S)+a\Phi_{\mathrm{pol}}(b)$ for every $a\ge 1$. Fix $i\mid m$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item For each chosen preimage $b_i=(x_i,L_i)\in B(K)$ solving $i\Phi_{\mathrm{pol}}(b_i)=\eta_i$ (unique only up to $B[i]$), $\tau_{b_i}:=T_{b_i}:\frakK_{i,0}\xrightarrow{\sim}\frakK_{i,\eta_i}$ (inverse $T_{b_i}^{-1}(F):=t_{-x_i}^*(F\otimes L_i^{-1})$) is a lift-dependent stack isomorphism over $R_{\mathrm{good}}$ preserving $\G_m$-inertia, Brauer classes, and Mukai forms.
\item $\widetilde{\rho}:\calB\times\frakK_i\xrightarrow{\sim}\calB\times_{\calB,i\Phi_{\mathrm{pol}}}\frakM_i$, $(b,E)\mapsto(b,T_b(E))$, is a stack equivalence (inverse $(b,F)\mapsto(b,T_b^{-1}(F))$), making $\rho:\calB\times\frakK_i\to\frakM_i$ a Cartesian finite \'etale $B[i]$-torsor with free deck action $t\cdot(b,E)=(b+t,T_{b+t}^{-1}T_b(E))$ preserving scalars identically. Thus $\Aut_{\frakK_i}(E)=\Aut_{\frakM_i}(E)$.
\item Whenever $\frakM_i\to\calM_i$ is an adequate moduli space over $R$
with $\calM_i$ a projective $R$-scheme,
$\lambda_i$ descends uniquely to $\bar{\lambda}_i:\calM_i\to\calB$.
Put $\calK_i:=\bar{\lambda}_i^{-1}(0)$. The induced map
$\calB\times\calK_i\xrightarrow{\sim}\calB\times_{\calB,i\Phi_{\mathrm{pol}}}\calM_i$
is a $\calB$-isomorphism. Projection to $\calM_i$ gives a finite
\'etale $B[i]$-torsor $\bar{\rho}$ of degree $i^8$, and
$\frakK_i\to\calK_i$ is an adequate moduli space over $R$.
\end{enumerate}
\end{lem}

\begin{proof}
Since $\NS(A_{\overline{K_0}})=\Z\Theta$ and $\Theta^2=2$, $\Theta$ is integral of arithmetic genus~$2$. A singular $\Theta$ would have normalization of genus $\le 1$, producing either a rational curve (absent in an abelian variety) or an elliptic translate (self-intersection $0\neq 2$). Hence $\Theta$ is smooth of genus~$2$. Translating $\Theta$ to be symmetric makes $[-1]_A|_\Theta$ the hyperelliptic involution, whose six fixed points form $\Theta\cap A[2]$, supplying $p_0$ after a finite extension. Since $i\Phi_{\mathrm{pol}}$ and the $s=1$ shear \eqref{eq:shear-intro} are finite \'etale isogenies on $B$ (surjective on $\overline{K_0}$-points, though not in general on $K_0$-points), choosing preimages for the finitely many named target shifts in (E2) together with splitting $B[m]$ requires only a finite extension $K_{\mathrm{aux}}/K_0$ satisfying (E1)--(E2). The constructions used in (E3)--(E4) require only (E1)--(E2)
in characteristic zero. Their finitely many geometric components
are defined over a common finite extension $K/K_{\mathrm{aux}}$.
After good reduction and inversion of $m!$, the group scheme
$\calB[m]$ is finite \'etale. Its generic splitting extends over
the normal base, so all the $i$-torsion for $i\mid m$ is rational
at every remaining residue field and stays so under unramified
extension. The same holds for $\mu_m$. None of these statements
asserts surjectivity of $[i]$ on finite groups of rational points.

Use the biduality map $\kappa(x)=\calP_x$ over the good base. Twisting $S$ by a base line bundle leaves both $\det(S)$ and $\det\Phi_{\calA}(S)$ unchanged because $\rk(S)=0=\chi(S)$ and the relative Picard scheme quotients out base line bundles. Since $c_1(S)=a\Theta$ and $c_1(\Phi_{\calA}(S))=-a\widehat{\Theta}$ with $\rk(\Phi_{\calA}(S))=0$, Mukai's intertwining $\Phi_{\calA}(t_x^*S\otimes L)\cong t_L^*\Phi_{\calA}(S)\otimes\kappa(-x)$ (up to a base line bundle) \cite[(3.1)]{Mukai81} gives $\det(T_b(S))=\det(S)\otimes\varphi_{a\Theta}(x)$ and $\det\Phi_{\calA}(T_b(S))=\det\Phi_{\calA}(S)\otimes\varphi_{-a\widehat{\Theta}}(L)$, proving the shear formula. Pullback by translation and tensoring with a line bundle preserve scalar automorphisms and the Serre trace against the translation-invariant $\sigma_A$, hence preserve the band, its Brauer class and the Mukai form. Since $[-1]_A^*\Theta=\Theta$ and $-p_0=p_0$, $[-1]_A^*S_*\cong S_*$ gives $[-1]_{\dual}^*\delta_*=\delta_*$.

For $b=(x,L)$ and $c=(y,M)$, $T_b\circ T_c$ can differ from $T_{b+c}$ by a base Poincar\'e line bundle $\calP(x,M)$. However, the composites $T_b^{-1}(T_b(E))\cong E$ and $T_b(T_b^{-1}(F))\cong F$ are canonical with no Poincar\'e factor. Since $i\in R^\times$, $i\Phi_{\mathrm{pol}}:\calB\to\calB$ is finite \'etale with kernel $B[i]$. Transporting the free deck action $(b,F)\mapsto(b+t,F)$ on $\calB\times_{\calB,i\Phi_{\mathrm{pol}}}\frakM_i$ across $\widetilde{\rho}^{-1}$ yields $t\cdot(b,E)=(b+t,T_{b+t}^{-1}T_b(E))$, which is linear on morphisms and preserves scalars identically.

For (3), since $\calB$ is separated over the affine base $\Spec R$ (hence locally separated), $\lambda_i:\frakM_i\to\calB$ factors uniquely through $\bar{\lambda}_i:\calM_i\to\calB$ \cite[Thm.~7.2.1]{Alper14}. Over the smooth base $\calB$, $\calB\times\frakM_i\to\calB\times\calM_i$ is an adequate moduli space by flat base change \cite[Prop.~5.2.9(1)]{Alper14}. Since $\calB\times\calM_i$ is also separated over $\Spec R$, universality \cite[Thm.~7.2.1]{Alper14} applied to the $\calB$-stack isomorphism $\Psi:(b,S)\mapsto(b,T_b(S))$ and its inverse induces a $\calB$-isomorphism $\overline{\Psi}:\calB\times\calM_i\xrightarrow{\sim}\calB\times\calM_i$ covering $(b,y)\mapsto(b,y+i\Phi_{\mathrm{pol}}(b))$. Restricting to $\calB\times\calK_i=(\id\times\bar{\lambda}_i)^{-1}(\calB\times\{0\})$ yields the degree-$1$ $\calB$-isomorphism $\overline{\Psi}|_{\calB\times\calK_i}:\calB\times\calK_i\xrightarrow{\sim}\calB\times_{\calB,i\Phi_{\mathrm{pol}}}\calM_i$, whose projection to $\calM_i$ is the finite \'etale $B[i]$-torsor $\bar{\rho}$. By flat base change along finite \'etale $i\Phi_{\mathrm{pol}}$ \cite[Prop.~5.2.9(1)]{Alper14}, $\calB\times\frakK_i\to\calB\times\calK_i$ is an adequate moduli space, and faithfully flat descent along the smooth surjective projection $\calB\times\calK_i\to\calK_i$ \cite[Prop.~5.2.9(2)]{Alper14} proves that $\frakK_i\to\calK_i$ is an adequate moduli space over $R$.
\end{proof}

\subsubsection{Geometric fibres and exceptional primes}\label{par:geom-fibres}
First work in characteristic zero. We have $\NS(A_\C)=\Z\Theta$.
Indeed a line bundle over $\C$ spreads over a connected finite-type
$\overline{K_0}$-scheme. Its value at a closed point represents
the same class modulo algebraic equivalence after extension to $\C$.
For $v=(0,i\Theta,s)$, $s=0,1,-1$, any nonzero subsheaf of equal
reduced Hilbert polynomial in a semistable sheaf of vector $v$ has
cycle class $k\Theta$ and Euler characteristic $ks/i$. Thus its
vector lies in $\Q v$. This verifies generality of $\Theta$ in
\cite[Def.~2.8(2), Lem.~2.9(1)]{PR23}, including $s=0$.

With reference $S_*^{\oplus i}$, the two determinants for $s=0$
give Yoshioka's morphism of \cite[\S2.2.1]{PR23}. For $s=\pm1$ the
target differs at most by translation from the one defined by a
reference sheaf, and \eqref{eq:shear-intro} identifies the fibres
geometrically. In the notation of \cite[Thm.~1.10(2)]{PR23} the
types (multiplicity, half the square of the primitive vector) are
$(i,1)$ and $(1,i^2)$, respectively. For $i\ge2$ the theorem
therefore gives normal irreducible projective fibres, including
$(2,1)$. In the primitive cases every semistable sheaf is stable
and the fibres are smooth. The dimension in each case is
$v^2-2=2i^2-2$ by the moduli dimension formula and the four-dimensional
target. These properties over $\C$ imply the geometric assertions
over $K$. The point at $i=1$ is treated separately below.

We need a different assertion for the reductions. The next lemma
only controls the classes of divisors that can occur in a proper
factor or component. It allows the geometric Picard number to jump.

\begin{lem}[Divisor classes of bounded degree]\label{lem:humbert}
There are only finitely many finite places $\frakp$ of $R_{\mathrm{good}}$ at which $A_{\overline{\kappa(\frakp)}}$ admits an effective Cartier divisor $D>0$ with $D\cdot\Theta<2m$ and $[D]\notin\Z\Theta$ in the N\'eron--Severi group. After inverting these finitely many primes, for every remaining place $\frakp$ and every $i\mid m$, every Jordan--H\"older stable factor $S_j$ of multiplicity $n_j$ in every $E\in\frakK_i(\overline{\kappa(\frakp)})$ has Mukai vector $(0,k_j\Theta,0)$ with $k_j\in\Z_{>0}$ and $\sum_j k_j n_j=i$.
\end{lem}

\begin{proof}
Every effective divisor $D>0$ on an abelian surface over an algebraically closed field is nef by translation invariance, so $D^2=2d\ge 0$ is even and the Hodge Index Theorem gives $0\le 2d\le a^2/2$ where $a:=D\cdot\Theta$, with equality $a^2=4d$ iff $a=2k$ is even and $D=k\Theta$ in torsion-free $\NS$. By Riemann--Roch, $\OO_D$ has $\Theta$-Hilbert polynomial $P_{a,d}(t)=at-d$. For each $(a,d)$ with $1\le a\le 2m-1$, $0\le d\le\lfloor a^2/4\rfloor$, and $(a,d)\neq(2k,k^2)$, the locus $\Div^{a,d}_{\calA/R_{\mathrm{good}}}\subset\Hilb^{P_{a,d}}_{\calA/R_{\mathrm{good}}}$ of relative effective Cartier divisors is open by flatness and Nakayama's lemma.

These finitely many open Hilbert loci are of finite type and miss
the geometric generic fibre since $\NS(A_{\overline K})=\Z\Theta$.
Their images are constructible \cite[Thm.~1.8.4]{EGAIV1}, hence finite
on the one-dimensional Noetherian integral base since they omit its
generic point.

After we invert these primes, any strictly semistable $E\in\frakK_i(\overline{\kappa(\frakp)})$ has Jordan--H\"older factors $S_j$ with effective Fitting divisors $D_j=c_1(S_j)$ obeying $0<D_j\cdot\Theta<2i\le 2m$, forcing $D_j=k_j\Theta$ ($k_j\ge 1$) and $\chi(S_j)=0$ by matching reduced Hilbert polynomial~$t$. For stable $E$ the assertion follows from its prescribed vector.

These classes also give the required classes of the transformed
determinants. Indeed, for a geometric factor of vector $(0,k\Theta,0)$
its rational cohomological Chern character agrees with that of
$S_*^{\oplus k}$ in $\ell$-adic cohomology for $\ell\ne P$.
Grothendieck--Riemann--Roch for the Poincar\'e transform gives the same
first Chern class for their transforms. The Kummer sequence and
torsion-freeness of the N\'eron--Severi group of an abelian variety
then identify the divisor class with $-k\widehat\Theta$.
This argument also applies to the prescribed vector of the entire
sheaf, whose degree can reach $2m$.
\end{proof}

\subsubsection{The determinant differential}
\begin{prop}[Serre-duality adjointness for both determinants]\label{prop:rel-adj}
Fix $1\le i\le m$, allowing the sizes of individual stable labels. Let $k$ be any field over $R_{\mathrm{good}}$ and $E$ a pure one-dimensional sheaf of Mukai vector $(0,i\Theta,0)$ on $A_k$.
Here $\lambda_i$ also denotes the two determinant classes on
deformations of $E$, defined by \eqref{eq:two-det} whether or not
$E$ is semistable. Write $\widehat E=\Phi_A(E)$ and let $\sigma_{\dual}$ be the generator corresponding to $\sigma_A$ under Serre duality and $\Phi_A$. Let $t=(t_1,t_2):\Ext^1(E,E)\to T_0 B_k$ be $d\lambda_{i,E}$ ($t_2=\tr_E$, $t_1=\tr_{\widehat{E}}\circ\Phi_*$) and $\iota:=\KS_B(E):T_0 B_k\to\Ext^1(E,E)$ be the Kodaira--Spencer map of $b\mapsto T_b(E)$ at $0\in B_k$. Write $\iota_1,\iota_2$ for its restrictions to the two summands. Then
\[
 t\circ\iota=i\cdot d\Phi_{\mathrm{pol}}\quad(\text{an isomorphism}),\qquad
 \omega_E(\iota(v),\xi)=\langle v,t(\xi)\rangle_{B,\sigma_A},
\]
where $\omega_E(\eta,\xi):=\sigma_A(\tr_E(\eta\cup\xi))$ is the Serre pairing and $\langle(u,\alpha),(a,\beta)\rangle_{B,\sigma_A}:=\langle\alpha,\beta\rangle_{\sigma_A}+\langle -d\kappa(u),a\rangle_{\sigma_{\dual}}$ is unimodular on $T_0 B_k$. The component pairings are cup products on $H^1(\OO)$ evaluated against the indicated forms. In particular, $\ker(t)=\iota(T_0 B_k)^\perp$ and $\iota^*\omega_E=i\cdot\omega_B$, where $\omega_B:=\iota_{S_*}^*\omega_{S_*}$ is unimodular on $T_0 B$.
\end{prop}

\begin{proof}
Both $E$ and $\widehat E=\Phi_A(E)$ are perfect, since $A_k$ and
$\dual_k$ are smooth. Take the constant lifts over the dual numbers
as origins for first-order deformations. The relative Fourier--Mukai
transform carries a deformation of class $\xi$ to one of class
$\Phi_*\xi$, by base change and application of the transform to
the extension triangle. By Lieblich--Olsson
\cite[Thm.~1.6(ii)]{LO22}, taking the determinant of a deformation
of a perfect complex sends its class to its trace. Applying this to
both complexes gives
\[
 d\lambda_{i,E}(\xi)
 =\bigl(\tr_{\widehat E}(\Phi_*\xi),\tr_E(\xi)\bigr)=t(\xi).
\]
Differentiating the shear formula of Lemma~\ref{lem:shear}, which
uses only the vector, gives $t\circ\iota=i\cdot d\Phi_{\mathrm{pol}}$,
an isomorphism since $i\in R_{\mathrm{good}}^\times$.

Since $\tr_E((\alpha\cdot\id_E)\cup\xi)=\alpha\cup\tr_E(\xi)$ for $\alpha\in H^1(A,\OO_A)=T_0\dual$, we obtain $\omega_E(\iota_2(\alpha),\xi)=\langle\alpha,t_2(\xi)\rangle_{\sigma_A}$. Mukai's equivalence $\Phi_A$ intertwines Serre functors and gives $\Phi_*\circ\iota_1(u)=(-d\kappa(u))\cdot\id_{\widehat{E}}$, yielding $\omega_E(\iota_1(u),\xi)=\langle-d\kappa(u),t_1(\xi)\rangle_{\sigma_{\dual}}$. Unimodularity of both pairings gives $\ker(t)=\iota(T_0 B_k)^\perp$, and comparing with $i=1$ at $S_*$ gives $\iota^*\omega_E=i\cdot\omega_B$.
\end{proof}

\subsection{Unordered strata and two connected torsors}\label{subsec:strata}

The determinant condition applies to the whole polystable sheaf.
For distinct stable factors $S_j$ of sizes $k_j$ and multiplicities
$n_j$ it reads
\[
 \lambda_i\Bigl(\bigoplus_j S_j^{\oplus n_j}\Bigr)
 =\sum_j n_j\lambda_{k_j}(S_j)=0\quad\text{in }B.
\]
Take the labels in the full stable spaces $M_{k_j}^\s$ and impose
this single joint equation in $B$, of codimension four. We record the
permutations of the labels because Frobenius may permute the
summands of a rational coarse point.

\begin{lem}[Integral moduli, strata and symplectic frames]\label{lem:strata}
There is a multiple $N_1>0$ of $N_{\mathrm{good}}$ inverting all
primes of Lemma~\ref{lem:humbert} such that the following hold over
$R_1:=\OO_K[1/N_1]$.

At $i=1$, $\calK_1=\Spec R_1$ is represented by the single stable sheaf $S_*$ with trivial $\G_m$-gerbe, type $R=((1,1,1))$, and normalized mass~$1$.

For $i\mid m$, $i\ge2$, we have the following description.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item \emph{(Moduli)} Choose $d\gg0$ uniformly for $1\le k\le m$.
In $\Quot(\OO_{\calA}(-d\Theta)^{\oplus 2dk},2kt)$ let
$\calQ_k^\ssloc$ be the locally closed locus of pure Gieseker-semistable
quotients $S$ with $\det S\in\Pic^{k\Theta}(\calA/R_1)$ and
$\det\Phi_{\calA}(S)\in\Pic^{-k\widehat\Theta}(\widehat{\calA}/R_1)$
such that
\[
 H^1(S(d\Theta))=0,\qquad
 H^0(\OO_{\calA}^{\oplus 2dk})\xrightarrow{\sim}H^0(S(d\Theta)).
\]
Then $\frakM_k=[\calQ_k^\ssloc/\GL_{2dk}]$ has projective
adequate moduli space $\calM_k$. The zero fibre $\calQ_{i,0}^\ssloc$
of $\lambda_i$ gives $\frakK_i=[\calQ_{i,0}^\ssloc/\GL_{2di}]$ with
projective adequate moduli space $\calK_i$ over $R_1$.
Each $\calM_k^\s$ is smooth of relative dimension $2k^2+2$ over $R_1$.
The quasi-projective $\PGL_{2dk}$-torsor
$\calQ_k^\s\to\calM_k^\s$ carries a universal stable sheaf $\calU_k$.
\item \emph{(Unordered labels)} Fix an ordering of each multiset
$\tau=((k_j,n_j))_{j=1}^l$ with $k_j,n_j>0$ and $\sum_j k_jn_j=i$.
Put $m_{k,n}=\#\{j:(k_j,n_j)=(k,n)\}$ and let
$W_\tau^{\mathrm{perm}}=\prod_{k,n}\mathfrak S_{m_{k,n}}$ permute
indices of equal type. Remove every diagonal $S_j=S_{j'}$ for
$j\ne j'$ with $k_j=k_{j'}$, even if $n_j\ne n_{j'}$.
Writing $\Delta$ for their union, set
\[
 \widetilde P_\tau=
 \Bigl(\Bigl(\prod_j\calM_{k_j}^\s\Bigr)\setminus\Delta\Bigr)
 \times_{\calB}\{0\}
 \quad\text{via }\sum_j n_j\lambda_{k_j},\qquad
 P_\tau=\widetilde P_\tau/W_\tau^{\mathrm{perm}}.
\]
Then $P_\tau$ is smooth over $R_1$ and admits a direct-sum
morphism $\Sigma_\tau:P_\tau\to\calK_i$. Marking one label of type
$(k,n)$ gives a finite \'etale cover $L_{k,n}\to P_\tau$ of degree
$m_{k,n}$ with evaluation map to $\calM_k^\s$.

There are finite decompositions into smooth locally closed pieces
\[
 P_\tau=\bigsqcup_\alpha P_{\tau,\alpha},\qquad
 \calK_i=\bigsqcup_{\tau,\alpha}\calZ_{\tau,\alpha},\qquad
 \Sigma_\tau:P_{\tau,\alpha}\xrightarrow{\sim}\calZ_{\tau,\alpha}
\]
over $R_1$. The pieces partition the geometric points at every
place of $R_1$. Over any finite residue field extension $\F_{Q'}$,
each $x\in\calK_i(\F_{Q'})$ belongs to a unique piece. Its label
covers recover the unordered type $R(x)=((k_a,n_a,f_a))_a$, where
$a$ runs over Frobenius orbits of labels, $f_a$ is the orbit
length and $(k_a,n_a)$ is the common type on that orbit.
\item \emph{(Frames)} Over each $\calZ_{\tau,\alpha}$, Weil restriction
defines a smooth torsor
\[
 S_1:=\prod_{k,n}\Res_{L_{k,n}/\calZ_{\tau,\alpha}}\bigl(\calQ_k^\s\times_{\calM_k^\s}L_{k,n}\bigr)\longrightarrow\calZ_{\tau,\alpha}
\]
under the connected smooth group
$\Gamma_1:=\prod_{k,n}\Res_{L_{k,n}/\calZ_{\tau,\alpha}}(\PGL_{2dk})$.
Use $L_{k,n}$ also for its pullback to $S_1$, $\pi_{k,n}$ for its
projection (also after product with $\calA$), and $\calS_{k,n}$ for
the pullback of $\calU_k$ via the universal lift to $\calQ_k^\s$.
The $S_1$-flat polystable family
$\calE:=\bigoplus_{k,n}\pi_{k,n,*}(\calS_{k,n}^{\oplus n})$
satisfies $\lambda_i(\calE)=0$.

For the matrix model, $\calA_{S_1}$ now denotes a matrix algebra.
Write $M_k$ for the algebra of $k\times k$ matrices and $Z_J(-)$
for the centralizer in $J$. Set
\[
 \Lambda_{S_1}:=\prod_{k,n}\Res_{L_{k,n}/S_1}(M_k),\qquad
 \calA_{S_1}:=\mathcal{E}nd\Bigl(\bigoplus_{k,n}\pi_{k,n,*}\OO_{L_{k,n}}^{kn}\Bigr),\qquad
 \calC_{S_1}:=Z_{\calA_{S_1}}(\Lambda_{S_1}),
\]
where $M_k$ acts on the first factor of $\OO^k\otimes\OO^n$.
Then $G_{S_1}:=\underline{\Aut}(\calE)=\calC_{S_1}^\times$.
Use superscript $0$ for the kernel of the ambient trace $\Tr_{\calA}$.
On $W_{S_1}:=(\calA_{S_1}^0)^{\oplus 2}\oplus(\calC_{S_1}^0)^{\oplus 2}$
and on the full space use the form
\[
 \omega_W\bigl((X_1,Y_1,X_2,Y_2),(X'_1,Y'_1,X'_2,Y'_2)\bigr)
 =\Tr_{\calA}(X_1Y'_1-X'_1Y_1)+\Tr_{\calA}|_{\calC}(X_2Y'_2-X'_2Y_2).
\]
Here and below $\mathcal{E}xt^1$ denotes relative Ext over the parameter scheme and the subscript $0$ on it denotes the kernel of the determinant differential. Fixing a unimodular Darboux basis of $(T_0\calB,\omega_B)$ over $R_1$, define $S\to S_1$ to be the scheme of blockwise $G_{S_1}$-equivariant symplectic isomorphisms of the \emph{full} bundle
\[
 \widetilde{\psi}_1:\mathcal{E}xt^1(\calE,\calE)\xrightarrow{\;\sim\;}\calA_{S_1}^{\oplus 2}\oplus\calC_{S_1}^{\oplus 2}
\]
respecting the label-block decomposition over $L:=\bigsqcup_{k,n}L_{k,n}$ subject to these conditions.
\par\noindent (a) On each diagonal block $(k,n)$ over $L_{k,n}$, $\widetilde{\psi}_1$ maps $\iota_{\calS_{k,n}}(T_0\calB)\otimes\End(\OO^n)$ onto $(1_k)^{\oplus 4}\otimes\End(\OO^n)$ via the fixed Darboux basis tensored with $\id_{\End(\OO^n)}$.
\par\noindent (b) On each diagonal primitive block $\mathcal{E}xt^1(\calS_{k,n},\calS_{k,n})_0\otimes\End(\OO^n)$, $\widetilde{\psi}_1$ has the exact tensor form $f_{k,n}\otimes\id_{\End(\OO^n)}$ for a symplectic isomorphism $f_{k,n}:\mathcal{E}xt^1(\calS_{k,n},\calS_{k,n})_0\xrightarrow{\sim}\End^0(\OO^k)^{\oplus 2}$ over $L_{k,n}$.
\par\noindent (c) On each off-diagonal pair over $D=(L\times_{S_1}L)\setminus\Delta(L)$, $\widetilde{\psi}_1$ has the form $f_{j,j'}\otimes\id_{\Hom(\OO^{n_j},\OO^{n_{j'}})}$ compatible with Serre/trace duality between opposite rectangles.

Let $\sigma$ swap the two labels and $Q_c$ run over connected components
of $Q=D/\langle\sigma\rangle$. Write $D_c$ for the double cover over
$Q_c$, and $k,k'$ for the corresponding label sizes ($k=k'$ on
nonsplit components). Then $S\to S_1$ is a smooth surjective torsor
under the connected reductive group scheme
\[
 \Gamma_2=\prod_{k,n}\Res_{L_{k,n}/S_1}(\Sp_{2k^2-2})\times\prod_{\text{split }c}\Res_{Q_c/S_1}(\GL_{2kk'})\times\prod_{\text{nonsplit }c}\Res_{Q_c/S_1}(\UU_{2k^2}(D_c/Q_c)).
\]
Restricting $\widetilde{\psi}_1$ to $\ker(d\lambda_i)=\iota_{\calE}(T_0\calB)^\perp$ yields a $G_{S_1}$-equivariant symplectic isomorphism $\psi_1:\mathcal{E}xt^1(\calE,\calE)\cap\ker(d\lambda_i)\xrightarrow{\sim}W_{S_1}$ intertwining $\xi\mapsto\xi\cup\xi$ with $\mu_0(X_1,Y_1,X_2,Y_2):=\operatorname{proj}_{\calC}([X_1,Y_1]+[X_2,Y_2])$ under Serre/trace duality with $\frakg=\calC$. Here $\operatorname{proj}_{\calC}$ is the trace-orthogonal projection and the sign is $+1$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Base case $i=1$.} Since $\Theta$ is smooth of genus~$2$ (Lemma~\ref{lem:shear}), fixing $\det S=\OO_A(\Theta)$ forces $S=\iota_*L$ with $L\in\Pic^1(\Theta)$ ($\chi(S)=0$). By Lemma~\ref{lem:shear}, tensoring by $\dual$ maps $\dual\to\Pic^0(\Theta)$ with trivial kernel (since $1\cdot\Phi_{\mathrm{pol}}$ is an isomorphism) between $2$-dimensional abelian varieties, hence is an isomorphism. Thus $K_1=\Spec K$ is represented by $S_*$ with trivial $\G_m$-gerbe, type $((1,1,1))$, and normalized mass~$1$, spreading over $R_1$.

(1) We may use a fixed very ample multiple of $\Theta$ in the
boundedness and quotient constructions, taking $d$ divisible by that
multiple. This rescales the variable in the Hilbert polynomials and
preserves semistability. Langer's mixed-characteristic boundedness and
projective moduli construction \cite[Thms.~4.4, 0.2]{Langer04a},
\cite{Langer04b} apply to pure sheaves of dimension one on our abelian
scheme over a localization of the ring of integers. For the finite
list $2kt$, $1\le k\le m$, take $d$ large enough for generation,
cohomology vanishing and the GIT construction for every $k$. The
framed Quot presentations give adequate moduli spaces. Indeed, on
the affine invariant charts this follows from geometric reductivity
\cite{Seshadri77} and \cite[Thm.~9.1.4]{Alper14}.

The two prescribed Picard components are open and closed, as
translates of the dual abelian schemes by $\OO_{\calA}(k\Theta)$
and $\OO_{\widehat{\calA}}(-k\widehat\Theta)$, respectively.
The conditions are invariant under forming the associated graded,
by multiplicativity of determinants. Thus they select an open and
closed part of the quotient. We get projective $\calM_k$ and,
by Lemma~\ref{lem:shear}(3), projective $\calK_i$ with the stated
adequate moduli morphisms. For a stable $S$ the trace
$\Ext^2(S,S)\to H^2(A,\OO_A)$ is dual to the scalar isomorphism.
By Lieblich--Olsson \cite[Thm.~1.6(i)]{LO22}, this trace sends
the obstruction to lifting $S$ across a square-zero thickening to
the obstruction to lifting $\det S$. The latter vanishes by
smoothness of the corresponding Picard component.
Consequently the stable moduli in characteristic zero are smooth
of dimension $2k^2+2$ by Riemann--Roch. The stable frame map is
a $\PGL_{2dk}$-torsor since the only stabilizers are scalars.
These smoothness and torsor assertions persist after one further
localization, by finite presentation. We may also choose the
Darboux basis in (3) over the fraction field and clear the
denominators of the basis and its inverse.

(2) Varying the $j$-th stable label by $B$ in the map
$\sum_j n_j\lambda_{k_j}:\prod_j\calM_{k_j}^\s\to\calB$
gives differential $n_j k_j\,d\Phi_{\mathrm{pol}}$ by
Proposition~\ref{prop:rel-adj}. This is invertible since
$1\le n_j k_j\le i\le m$. Thus $\widetilde{P}_\tau$ is smooth. The group $W_\tau^{\mathrm{perm}}$ has order dividing $m!$ and acts freely off $\Delta$, yielding smooth $P_\tau$ and finite \'etale $L_{k,n}\to P_\tau$. Pulling back $\calQ_{k_j}^\s$ to $\widetilde{P}_\tau$ defines $\bigoplus_j\calS_j^{\oplus n_j}$ on a smooth surjective torsor over $\widetilde{P}_\tau$. Local frame changes twist summands by base line bundles and induce the same morphism to separated $\calK_i$. Faithfully flat descent and $W_\tau^{\mathrm{perm}}$-invariance yield $\Sigma_\tau:P_\tau\to\calK_i$. Over every $\kappa(\frakp)$ outside Lemma~\ref{lem:humbert}, the adequate moduli space of $\frakK_{i,\kappa(\frakp)}$ maps to $\calK_{i,\kappa(\frakp)}$ by a universal homeomorphism \cite[Prop.~5.2.9, Thm.~5.3.1]{Alper14}, hence bijectively on $\overline{\kappa(\frakp)}$-points. Jordan--H\"older uniqueness and Lemma~\ref{lem:humbert} make $\bigsqcup_\tau\Sigma_\tau$ geometrically bijective on every fibre. Over $K$ (char~$0$), Noetherian induction decomposes $P_{\tau,K}=\bigsqcup_\alpha P_{\tau,\alpha,K}$ and $K_{i,K}=\bigsqcup_{\tau,\alpha}Z_{\tau,\alpha,K}$ into finitely many smooth locally closed isomorphisms $\Sigma_\tau:P_{\tau,\alpha,K}\xrightarrow{\sim}Z_{\tau,\alpha,K}$. Spreading these subschemes, isomorphisms, and inverses \cite[Thm.~8.8.2, 8.10.5]{EGAIV3} and inverting the finite Chevalley images \cite[Thm.~1.8.4]{EGAIV1} of empty-generic-fibre complements and overlaps yields $N_1$.

(3) Since $\calQ_k^\s\to\calM_k^\s$ is quasi-projective and $L_{k,n}\to\calZ_{\tau,\alpha}$ is finite \'etale, $S_1$ is representable \cite[\S7.6, Thm.~4]{BLR90} and a smooth $\Gamma_1$-torsor. Adjunction gives universal stable sheaves $\calS_{k,n}$ on $\calA\times(L_{k,n}\times_{\calZ_{\tau,\alpha}}S_1)$. Finite \'etale pushforward yields $\calE=\bigoplus_{k,n}\pi_{k,n,*}(\calS_{k,n}^{\oplus n})$ with $\lambda_i(\calE)=0$ (checked on the splitting cover), $\underline{\Aut}(\calE)=\calC_{S_1}^\times$, and $\mathcal{E}xt^1(\calE,\calE)=\iota_{\calE}(T_0\calB\otimes\OO_{S_1})\oplus^\perp\ker(d\lambda_i)$ by Proposition~\ref{prop:rel-adj}. To see the ranks and base change explicitly, split the labels
\'etale locally. The stable sheaves $S_j$ are pairwise nonisomorphic
of the same reduced Hilbert polynomial. On geometric fibres we have
\[
 \dim\Hom(S_j,S_{j'})=\dim\Ext^2(S_j,S_{j'})=\delta_{jj'},
 \qquad
 \dim\Ext^1(S_j,S_{j'})=2k_j k_{j'}+2\delta_{jj'}
\]
by stability, Serre duality and Riemann--Roch. Thus all relative
Ext sheaves are vector bundles and commute with base change,
by cohomology and base change for the perfect relative Hom complexes
on the smooth parameter scheme. Repetitions of a label tensor
these bundles with the corresponding Hom spaces between
multiplicity spaces.

On a split diagonal block $(j,j)$ ($U_j=\OO^{k_j}$, $V_j=\OO^{n_j}$),
\[
 \Tr_{\calA}\bigl((1_{U_j}\otimes X)(1_{U_j}\otimes Y)\bigr)=k_j\,\tr_{n_j}(XY),\qquad
 \Tr_{\calA}(1_j^2)=k_j n_j.
\]
Splitting $\End(U_j)=\OO\cdot 1_{U_j}\oplus^\perp\End^0(U_j)$ ($k_j\in R_1^\times$) matches $\iota_{S_j}(T_0\calB)\otimes\End(V_j)$ identically with $(1_{U_j}\cdot\OO)^{\oplus 4}\otimes\End(V_j)$ and matches $\Ext^1(S_j,S_j)_0\otimes\End(V_j)$ (dimension $2k_j^2-2$ per factor) with $\End^0(U_j)^{\oplus 2}\otimes\End(V_j)$ via $f_{k,n}\otimes\id_{\End(V_j)}$. Because $\widetilde{\psi}_1$ is defined on the \emph{full} bundle $\mathcal{E}xt^1(\calE,\calE)$, it carries $\iota_{\calE}(T_0\calB)$ isomorphically onto $(1_{\calA})^{\oplus 2}\oplus(1_{\calC})^{\oplus 2}$ and restricts on the orthogonal complement $\ker(d\lambda_i)$ to $\psi_1:\ker(d\lambda_i)\xrightarrow{\sim}W_{S_1}$. On off-diagonal pairs over $D=(L\times_{S_1}L)\setminus\Delta(L)\to Q=D/\langle\sigma\rangle$, matching the unimodular Serre pairing between opposite rectangles with $\omega_W$ produces $\Res(\GL_{2kk'})$ on split components and skew-Hermitian unitary groups $\Res(\UU_{2k^2}(D_c/Q_c))$ on degree-$2$ components (including reversed pairs in even orbits, since $P>m\ge 2$ is odd). After splitting labels, dual frames on opposite rectangles and Darboux frames on primitive blocks exist locally. Every factor of $\Gamma_2$ is smooth with connected geometric fibres. Graded cyclicity of Serre trace gives $\frac12\omega_E([Z,\xi],\xi)=+\sigma_A(\tr_E(Z(\xi\cup\xi)))$ and $\frac12\omega_W([Z,w],w)=+\Tr_{\calA}(Z\mu_0(w))$ for all $Z\in\frakg=\calC$.
\end{proof}

\subsection{From formal slices to an integral atlas}\label{subsec:roof-atlas}

\begin{lem}[An equivariant slice over the field of the generic point]\label{lem:rat-roof}
For this lemma $K$ can equally well be $K_{\mathrm{aux}}$.
Let $U_0\subset S_K$ be an irreducible smooth locally closed subscheme with generic point $\eta=\Spec F_\eta$ ($F_\eta=K(U_0)$), universal sheaf $E_\eta\in\frakK_i(F_\eta)$, stabilizer $G_\eta=\Aut(E_\eta)$, frame $\psi_{1,\eta}\in S(F_\eta)$, and quadratic slice $Z_\eta=\mu_{0,\eta}^{-1}(0)=\Spec C_Z$ over $F_\eta$. Let $x_\eta$ be the moduli point of $E_\eta$, and set $N=2di$. Write $\git$ for the affine invariant-theory quotient.
The following data exist over $F_\eta$ itself.
\begin{itemize}[leftmargin=1.8em,nosep]
\item An affine scheme $V_\eta$ with $v_\eta\in V_\eta(F_\eta)$ and \'etale morphisms $K_{i,F_\eta}\xleftarrow{\bar{f}_\eta}V_\eta\xrightarrow{\bar{g}_\eta}Z_\eta\git G_\eta$ sending $v_\eta\mapsto(x_\eta,0)$.
\item A $G_\eta$-equivariant Luna slice $W_\eta\subset(\calQ_{i,0}^\ssloc)_{F_\eta}$ at a basis point $p_\eta\in(\calQ_{i,0}^\ssloc)(F_\eta)$
(denoted $0$ in $W_\eta$), a factorization of $\bar f_\eta$
through $W_\eta\git G_\eta$, and a $G_\eta$-equivariant isomorphism $\Phi_\eta:V_\eta\times_{W_\eta\git G_\eta}W_\eta\xrightarrow{\sim}X_{1,\eta}:=V_\eta\times_{Z_\eta\git G_\eta}Z_\eta$ fixing $(v_\eta,0)$ with differential $d\Phi_{\eta,(v_\eta,0)}=\psi_{1,\eta}$.
\item An explicit $(G_\eta\times\GL_N)$-bi-torsor $B_\eta$ over $V_\eta$ between $X_{1,\eta}$ and $X_{2,\eta}:=(\calQ_{i,0}^\ssloc)_{F_\eta}\times_{K_{i,F_\eta}}V_\eta$ (inducing $\alpha_\eta:[X_{1,\eta}/G_\eta]\xrightarrow{\sim}\frakK_{i,F_\eta}\times_{K_{i,F_\eta}}V_\eta$), with a $(G_\eta\times\GL_N)$-equivariant frame isomorphism $\gamma_\eta:B_\eta|_{(v_\eta,0)}\xrightarrow{\sim}P_{E_\eta}:=\underline{\Isom}_{F_\eta}(F_\eta^N,H^0(E_\eta(d\Theta)))$ inducing $\id_{G_\eta}$ on inertia.
\end{itemize}
\end{lem}

\begin{proof}
We compare ordinary deformation spaces before imposing equivariance.
This lets us prescribe the differential, cut out both determinants
and descend the result over the original field.

\emph{Step~1 (Luna slice in the Quot scheme over $F_\eta$).} Choosing an $F_\eta$-basis of $H^0(E_\eta(d\Theta))\cong F_\eta^N$ gives $p_\eta\in\calQ_{i,0}^\ssloc(F_\eta)$ with closed $\GL_N$-orbit and stabilizer $G_\eta$. Let $U\subset(\calQ_{i,0}^\ssloc)_{F_\eta}$ be the preimage of an affine open of $K_{i,F_\eta}$ containing $x_\eta$.
The scheme $U$ is affine because the good quotient map is affine. Choose a closed $\GL_N$-equivariant embedding of the affine $U$ into a $\GL_N$-representation $V$, choose a $G_\eta$-invariant complement $N_\perp\subset V$ to $T_{p_\eta}(\GL_N\cdot p_\eta)$, and put $W_V:=p_\eta+N_\perp$. Apply Luna's fundamental lemma \cite[\S II.2]{Luna73} to $\GL_N\times^{G_\eta}W_V\to V$ over $\overline{F_\eta}$. The orbit through $p_\eta$ is closed in $V$,
the stabilizers agree and the differential there is an isomorphism
by the choice of $N_\perp$. The resulting strongly \'etale
neighbourhood over the quotient is defined over a finite Galois
extension $L/F_\eta$ after shrinking to a principal open.
Intersect its Galois translates and choose a principal affine neighbourhood $D(h)$ of the orbit in $(\GL_N\times^{G_\eta}W_V)\git\GL_N$ defined over $F_\eta$ inside the intersection. The two defining properties of strong \'etaleness (an \'etale
quotient map and a Cartesian square) descend faithfully flatly.
As invariants in characteristic zero are exact and commute with
flat base change, the quotient of the invariant closed subscheme
$U$ is closed in $V\git\GL_N$ and the square stays Cartesian
after restricting to it. Pullback along $U\hookrightarrow V$ produces a strongly \'etale Cartesian slice $W_\eta=\Spec A_W$ over $F_\eta$ with $W_\eta\git G_\eta\to K_{i,F_\eta}$ \'etale, $\GL_N\times^{G_\eta}W_\eta\xrightarrow{\sim}(W_\eta\git G_\eta)\times_{K_{i,F_\eta}}U$, $[W_\eta/G_\eta]\xrightarrow{\sim}(W_\eta\git G_\eta)\times_{K_{i,F_\eta}}\frakK_{i,F_\eta}$, and $0\mapsto p_\eta$ inducing $\id_{G_\eta}$.

\emph{Step~2 (The prescribed differential over $\C$).} Embed $F_\eta\hookrightarrow\C$ and in this step write $E,G,W,Z$ for the complex base changes
of $E_\eta,G_\eta,W_\eta,Z_\eta$. Here $W$ denotes the Luna slice.
Let $\Def_E$ be the deformation functor of $E$. Set $\widehat{R}_1:=\widehat{\OO}_{B\times W,(0,0)}$ and $\widehat{R}_2:=\widehat{\OO}_{T_0B\times Z,(0,0)}$. By Step~1 and Lemma~\ref{lem:shear}(2), $[(B\times W)/G]\to\frakM_i\subset\Coh(A)$ is \'etale ($G$ acting trivially on $B$), so $B\times W\to\Coh(A)$ is smooth with zero $G$-orbit differential at $(0,0)$ and tangent isomorphism $T_0B\oplus T_0W\xrightarrow{\sim}\iota_E(T_0B)\oplus\ker(d\lambda_i)=\Ext^1(E,E)$. Thus $\Spec\widehat{R}_1$ is a miniversal hull of $\Def_E$.

Because $A_\C$ is a complex projective surface with $\omega_{A_\C}\cong\OO_{A_\C}$ and $E_\C$ is polystable with linearly reductive automorphism group $\Aut(E_\C)=\prod_j\GL_{n_j}(\C)$, Bandiera--Manetti--Meazzini \cite[Thm.~5.1]{BMM21} directly establish formality of the differential graded Lie algebra $R\Hom_A(E,E)$. For the usual deformation functor with marked special fibre,
quasi-isomorphism invariance gives $\Def_E\cong\Def_H$ for
$H=\Ext^*(E,E)$ with zero differential. The completion at zero of
$\MC_H=\{\xi\in\Ext^1(E,E):\xi\cup\xi=0\}$ is a second hull.
Indeed the map to gauge classes is formally smooth, since a gauge
change $\exp(H^0\otimes\frakm)$ lifts across any surjection of
local Artin algebras with residue field $\C$, and its tangent map
is bijective since infinitesimal gauge changes act trivially at
first order. For $\xi=\iota_E(v)+\xi_0$ ($v\in T_0B$, $\xi_0\in\ker d\lambda_i$) and every $Z_0\in\frakg$, $[Z_0,\iota_E(v)]=0$ and $[Z_0,\xi_0]\in\ker(d\lambda_i)=\iota_E(T_0B)^\perp$, so $\sigma_A(\tr_E(Z_0(\xi\cup\xi)))=\frac12\omega_E([Z_0,\xi_0],\xi_0)=\sigma_A(\tr_E(Z_0(\xi_0\cup\xi_0)))$, forcing $\xi\cup\xi=\xi_0\cup\xi_0$. Thus $1\oplus\psi_1$ identifies $\MC_H$ with $T_0B\times Z$, making $\Spec\widehat{R}_2$ a hull of $\Def_E$.

Write $\frakm_j$ for the maximal ideal of $\widehat R_j$ ($j=1,2$). Uniqueness of hulls gives a local isomorphism $\varphi^*:\widehat{R}_2\xrightarrow{\sim}\widehat{R}_1$. Modulo $\frakm_1^3$ the tautological family lifts the universal
tangent vector over $\widehat R_1/\frakm_1^2$. Its Yoneda square
therefore vanishes in $\Ext^2(E,E)\otimes(\frakm_1^2/\frakm_1^3)$.
In the coordinates $1\oplus\psi_1$ this places the quadratic primary obstruction ideal $I_2=(\mu_0(w))$ of $T_0B\times Z$ inside the homogeneous tangent-cone ideal $I_1$ of $\TC_{(0,0)}(B\times W)$. Equal Hilbert series from $\Gr(\widehat{R}_2)\cong\Gr(\widehat{R}_1)$ force $I_2=I_1$. Hence $L:=(1\oplus\psi_1)\circ(d\varphi)^{-1}\in\GL(T_0B\oplus T_0Z)$ preserves $T_0B\times Z$ and lifts to a global linear automorphism $\widehat{L}^*$ of $\widehat{R}_2$. By contravariance, $\widetilde{\varphi}:=L\circ\varphi$ has differential $L\circ d\varphi=1\oplus\psi_1=:\theta_1$, so the ring isomorphism $\widetilde{\varphi}^*:=\varphi^*\circ\widehat{L}^*:\widehat{R}_2\xrightarrow{\sim}\widehat{R}_1$ realizes the prescribed tangent map $\theta_1$.

\emph{Step~3 (Equivariant jets over $F_\eta$).}
Take the two completed local rings of Step~2 over $F_\eta$, using
$W_\eta,Z_\eta$, $G=G_\eta$ and $\theta_1=1\oplus\psi_{1,\eta}$.
For $R_{j,n}=\widehat R_j/\frakm_j^{n+1}$, $n\ge1$, take pointed maps
with the indicated cotangent maps
\[
 U_n=\underline{\Aut}_{\id}(R_{2,n}),\qquad
 \calI_n=\underline{\Isom}_{\theta_1^*}(R_{2,n},R_{1,n}).
\]
Finite jets commute with field extension, so Step~2 gives complex
points of $\calI_n$. Thus $\calI_n$ is a right $U_n$-torsor with
compatible $G$-action by conjugation. Images from higher jets are
closed for the groups and hence for their torsors by geometric
translation. They stabilize by Noetherianity, giving surjective
transitions on $\bar U_n,\overline{\calI}_n$.
For $\id+D$ in the kernel $K_n$ on stabilized groups from $n+1$ to $n$,
$D$ vanishes on $\frakm_2^2$. Hence $\id+D\mapsto D$ embeds $K_n$
additively in $\Hom(\frakm_2/\frakm_2^2,\frakm_2^{n+1}/\frakm_2^{n+2})$,
so $K_n$ is a vector group in characteristic zero.

Starting at $\theta_1^*$, the fibre over a $G$-fixed rational jet
is a $K_n$-torsor, with rational origin since $H^1(F_\eta,K_n)=0$.
The affine $G$-action linearizes on $F_\eta\oplus K_n$. Linear
reductivity (Lemma~\ref{lem:strata}(3), characteristic zero) splits
the projection to $F_\eta$, giving a fixed rational lift over $1$.
The inverse limit gives a $G$-equivariant isomorphism
\[
 \Phi^*_{\rm big}:\widehat{\OO}_{Z_\eta,0}[\![t_1,\dots,t_4]\!]
 \xrightarrow{\sim}\widehat{\OO}_{W_\eta,0}[\![s_1,\dots,s_4]\!].
\]

\emph{Step~4 (Cutting out both determinants).}
Write $\frakm_Z,\frakm_W$ for the origin ideals. By
Lemma~\ref{lem:shear}(2), setting the invariant parameters $s_r$
of $B$ to zero cuts out the determinant fibre formally.
Choose matching linear coordinates $t_r$ on $T_0B$. Then
$\alpha(s_r)=\Phi^*_{\rm big}(t_r)\equiv s_r\bmod(\frakm_W+(s))^2$
defines an equivariant automorphism over $\widehat{\OO}_{W_\eta,0}$
by formal inversion. Thus $\alpha^{-1}\Phi^*_{\rm big}$ descends
modulo $(t)$ and $(s)$ to
$\widehat\phi^*:\widehat{(C_Z)}_{\frakm_Z}\xrightarrow{\sim}
\widehat{(A_W)}_{\frakm_W}$ with differential $\psi_{1,\eta}$.

\emph{Step~5 (Completion of covariants and Artin approximation).}
For either affine slice $(A,\frakm)=(A_W,\frakm_W)$ or $(C_Z,\frakm_Z)$,
the origin is an $F_\eta$-rational fixed point.
Write $G=G_\eta$,
$\frakn=\frakm\cap A^G$, and $R_{\mathrm{inv}}=\widehat{(A^G)}_{\frakn}$.
The group $G=\prod_{k,n}\Res_{L_{k,n,\eta}/F_\eta}\GL_n$
is linearly reductive by Lemma~\ref{lem:strata}(3) and characteristic
zero. Indeed it splits into general linear groups over $\overline F_\eta$
and invariants commute with flat field extension.
For a finite-dimensional irreducible $G$-module $V$ over $F_\eta$,
the functor $M_V(-)=\Hom_G(V,-)=(V^\vee\otimes -)^G$
is exact on algebraic representations and commutes with direct sums.

We need cofinality of $\frakn^k M_V(A)$ and $M_V(\frakm^k)$.
To control all degrees at once, form the Rees algebra
$\mathcal R=\bigoplus_{n\ge0}\frakm^n T^n\subset A[T]$ with $T$
fixed by $G$. It is of finite type over $F_\eta$, generated over $A$ by generators of $\frakm$ times $T$. By Hilbert--Nagata,
$\mathcal R^G$ is finitely generated, as is its degree-zero part
$A^G$ (one may extend scalars to $\overline F_\eta$ and descend).
Also $M_V(\mathcal R)$ is finite over $\mathcal R^G$. Indeed,
the $\mathcal R$-span of these covariants in $V^\vee\otimes\mathcal R$
has finitely many generators among them by Noetherianity. Applying
the Reynolds projection to an expression for a covariant replaces
each coefficient by its invariant part, since multiplication by
each invariant generator is $G$-equivariant.

Take homogeneous generators, with degree bounds $D\ge1$ for the
algebra and $C\ge0$ for the module (empty lists allowed).
Every positive-degree invariant generator has coefficient in
$\frakm\cap A^G=\frakn$. A module monomial of degree $n\ge C+kD$
contains at least $k$ such factors. Comparing coefficients of $T^n$
therefore gives
\[
 M_V(\frakm^n)\ \subseteq\ \frakn^k M_V(A)
 \subseteq\ M_V(\frakm^k)\qquad(n\ge C+kD).
\]
This uses only the fixed origin and requires no locality assumption
on the fibre of the affine quotient.

Let $(\widehat A_{\frakm})^{G\text{-fin}}$ be the union of the
finite-dimensional algebraic $G$-subrepresentations on which every
jet projection is equivariant. Each embeds in some jet, since the
kernels on it decrease to zero. The natural homomorphism
\[
 \Psi:A\otimes_{A^G}R_{\mathrm{inv}}
 \longrightarrow(\widehat A_{\frakm})^{G\text{-fin}}
\]
exists because $A$ is a rational $G$-module and the completion
of $A^G$ maps into the invariants. After applying $M_V$, it becomes
\[
 M_V(A)\otimes_{A^G}R_{\mathrm{inv}}
 \ \cong\ \varprojlim_k M_V(A)/\frakn^k M_V(A)
 \ \xrightarrow{\ \sim\ }\ \varprojlim_n M_V(A)/M_V(\frakm^n).
\]
On the left use a module presentation of $R_{\mathrm{inv}}$,
exactness and commutation with direct sums, then finiteness of
$M_V(A)$ over $A^G$ (degree zero above). On the right, exactness
identifies each quotient with $M_V(A/\frakm^n)$, and a compatible
family of maps from $V$ has finite-dimensional algebraic image
in the completion. The middle comparison is cofinality.
Complete reducibility now gives the isomorphism $\Psi$, since maps
from all irreducibles detect both kernel and cokernel. This works
over $F_\eta$ even when $\End_G(V)$ is a nontrivial division algebra.
Taking $V$ trivial gives $R_{\mathrm{inv}}=(\widehat A_{\frakm})^G$.

Use $(A_0,\frakn_W,R)$ and $(C_0,\frakn_Z,S_{\mathrm{inv}})$ for
the respective triples $(A^G,\frakn,R_{\mathrm{inv}})$.
The formal isomorphism in Step~4 preserves locally finite parts,
so it restricts to
$C_Z\otimes_{C_0}S_{\mathrm{inv}}\xrightarrow{\sim}A_W\otimes_{A_0}R$
over $\widehat{\phi}_0^*:S_{\mathrm{inv}}\xrightarrow{\sim}R$.
Apply Artin's approximation theorem \cite[(1.10), Thm.~1.12]{Artin69} to the henselization $A_0^h$ of $(A_0)_{\frakn_W}$ (the local ring at $0$ of the finite-type $F_\eta$-scheme $W_\eta\git G_\eta$, whose $\frakn_W$-adic completion is $R$) for the functor $\calF(C):=\{(g^*:C_0\to C,\;\Phi^*:C\otimes_{C_0}C_Z\xrightarrow{\sim}_{G_\eta}C\otimes_{A_0}A_W)\}$ on $A_0^h$-algebras. This functor commutes with filtered colimits of algebras since $g^*$, $\Phi^*$, its inverse $(\Phi^*)^{-1}$ and the $G_\eta$-equivariance conditions use finitely many generators and relations. We obtain an exact solution in $\calF(A_0^h)$ agreeing modulo $\frakn_W^2$ with the formal solution in $\calF(R)$ induced by $(\widehat{\phi}_0^*,\widehat{\phi}^*)$. Since $A_0^h$ is the filtered colimit of coordinate rings of pointed affine \'etale neighborhoods of $0\in W_\eta\git G_\eta$ with residue field $F_\eta$, finite presentation descends this exact solution (including $\Phi^*$ and its inverse) to an affine \'etale neighborhood $(V_\eta,v_\eta)\to(W_\eta\git G_\eta,0)$ with $v_\eta\in V_\eta(F_\eta)$, agreeing with $(\widehat{\phi}_0^*,\widehat{\phi}^*)$ mod $\frakn_W^2$. Because $\widehat{g}^*:S_{\mathrm{inv}}\to\widehat{\OO}_{V_\eta,v_\eta}=R$ agrees with $\widehat{\phi}_0^*$ mod $\frakn_W^2 R$, completeness makes $\widehat{g}^*$ surjective. Composing with $(\widehat{\phi}_0^*)^{-1}$ gives a surjective endomorphism of the Noetherian ring $S_{\mathrm{inv}}$, which is automatically an isomorphism. Thus $\widehat{g}^*:S_{\mathrm{inv}}\xrightarrow{\sim}\widehat{\OO}_{V_\eta,v_\eta}$ is an isomorphism with unchanged residue field $F_\eta$, so $\bar{g}_\eta$ is \'etale at $v_\eta$ \cite[Prop.~17.6.3]{EGAIV4} (shrink $V_\eta$).

Since $\frakn_W^2(R\otimes_{A_0}A_W)$ maps into $\frakm_W^2\widehat{(A_W)}_{\frakm_W}$ and $\widehat{\OO}_{V_\eta\times_{W_\eta\git G_\eta}W_\eta,(v_\eta,0)}\cong\widehat{(A_W)}_{\frakm_W}$, $\Phi^*$ and $\widehat{\phi}^*$ induce the same map $C_Z\to A_W/\frakm_W^2$, so $\Phi_\eta$ fixes $(v_\eta,0)$ with $d\Phi_{\eta,(v_\eta,0)}=\psi_{1,\eta}$. Pulling back $\GL_N\times^{G_\eta}W_\eta\xrightarrow{\sim}(W_\eta\git G_\eta)\times_{K_{i,F_\eta}}U$ and composing with $\Phi_\eta^{-1}$ produces the bi-torsor $B_\eta:=\GL_N\times X_{1,\eta}$ and the equivariant frame isomorphism $\gamma_\eta:B_\eta|_{(v_\eta,0)}\xrightarrow{\sim}P_{E_\eta}$.
Explicitly, let $p:F_\eta^N\to H^0(E_\eta(d\Theta))$ be the chosen
frame and use it to realize $G_\eta\subset\GL_N$. The action on
$B_\eta$ is $(a,h)\cdot(g,z)=(hga^{-1},az)$ for
$(a,h)\in G_\eta\times\GL_N$. The frame over $(v_\eta,0)$ attached
to $g$ is $pg^{-1}$. Under this formula $a$ acts on the sheaf by
$pap^{-1}$ on sections, so the identification on scalar inertia is
the identity.
\end{proof}

For the split model of a geometric type $\tau$, write
$G_\tau=\prod_j\GL_{n_j}$, $H_\tau=G_\tau/\G_m$ and
$W_\tau$ for the trace-zero symplectic space of
Lemma~\ref{lem:strata}(3). Write $\calZ_\tau=\mu_{0,\tau}^{-1}(0)$
for its matrix slice, with generic fibre $Z_\tau$, and $\calM_\tau$
for the affine quotient by $G_\tau$ (the spectrum of invariants).
The superscript $\s$ on the matrix side denotes simple representations
and their quotient. Equivalently the matrices together with
$\Lambda$ act irreducibly on the ambient $i$-dimensional space
over an algebraic closure. Indeed a $\Lambda$-submodule splits into
the standard $k_j$-dimensional spaces tensored with subspaces of the
multiplicity spaces, and stability under the matrices is precisely
the subrepresentation condition. On each piece $U_\beta$ below, the subscript
$\beta$ on these data means descent along the cover
$\widetilde U_\beta\to U_\beta$ ordering the labels, with
$W_\tau^{\mathrm{perm}}$ acting by simultaneous permutations.

\begin{thm}[Integral atlas and Brauer classes on residue tubes]\label{thm:atlas}
Fix $i\mid m$ with $i\ge2$. There is a multiple $N_0>0$ of $N_1$ (hence of $m!$) such that
over $R_0=\OO_K[1/N_0]$ each $S$ has a finite smooth locally closed
partition $S=\bigsqcup_{\beta=1}^r U_\beta$ on every fibre.
For each piece there are \'etale maps
$\calK_i\times_{R_0}U_\beta\xleftarrow{\bar f_\beta}V_\beta
\xrightarrow{\bar g_\beta}\calM_\beta$ with affine $U_\beta,V_\beta,\calM_\beta$ and
section $v_\beta:U_\beta\to V_\beta$, where
$\calM_\beta=(\calM_{\tau,R_0}\times_{R_0}\widetilde U_\beta)/W_\tau^{\mathrm{perm}}$.
There is a $(G_\beta\times\GL_N)$-bi-torsor $B_\beta$ between
$X_{1,\beta}:=V_\beta\times_{\calM_\beta}\calZ_\beta$ and
$X_{2,\beta}:=(\calQ_{i,0}^\ssloc\times U_\beta)\times_{\calK_i\times U_\beta}V_\beta$,
with equivariant frame isomorphism
$\gamma_\beta:B_\beta|_{(v_\beta,0)}\xrightarrow{\sim}P_{\calE|_{U_\beta}}$.

Let $\frakp$ be any finite place of $R_0$, $F'/K_\frakp$ any finite
unramified extension (residue field $\F_{Q'}$, characteristic $P>m$),
and $x\in\calK_i(\F_{Q'})$ any point of type
$R=R(x)=((k_a,n_a,f_a))_a$. Put $g_R:=\gcd_a(n_a f_a)\mid i$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item \emph{(Lifting and invariants)} $x$ lifts to $s_1\in S_{1,x}(\F_{Q'})$, then to $s\in S_{s_1}(\F_{Q'})$ and to $\widetilde s\in U_\beta(\OO_{F'})$ on the piece containing $s$. The pulled-back quotient $\calM_{\widetilde{s}}:=\calM_\beta\times_{U_\beta,\widetilde{s}}\Spec\OO_{F'}$ satisfies $\OO(\calM_{\widetilde{s}})=\OO_{\OO_{F'}}(\calZ_{\widetilde{s}})^{G_{\widetilde{s}}}$, is flat over $\OO_{F'}$, and has geometrically normal, geometrically integral special fibre $\calM_{\widetilde{s},\F_{Q'}}$ satisfying $\OO(\calM_{\widetilde{s},\F_{Q'}})\xrightarrow{\sim}\OO(\calZ_{\widetilde{s},\F_{Q'}})^{G_{\widetilde{s},\F_{Q'}}}$.
\item \emph{(Coarse residue tubes)} Writing $T_x(\calK_i):=\{y\in\calK_i(\OO_{F'}):\bar{y}=x\}$ and $T_x(K_i^\s):=\{y\in T_x(\calK_i):y_{F'}\in K_i^\s(F')\}$ (and similarly for $V_{\widetilde{s}},\calM_{\widetilde{s}}$), the \'etale maps $\calK_{i,\OO_{F'}}\xleftarrow{\bar{f}_{\widetilde{s}}}V_{\widetilde{s}}\xrightarrow{\bar{g}_{\widetilde{s}}}\calM_{\widetilde{s}}$ induce $p$-adic analytic bijections
\[
 T_x(\calK_i)\xleftarrow{\;\sim\;}T_{\bar{v}_{\widetilde{s}}}(V_{\widetilde{s}})\xrightarrow{\;\sim\;}T_0(\calM_{\widetilde{s}}),\qquad
 T_x(K_i^\s)\xleftarrow{\;\sim\;}T_{\bar{v}_{\widetilde{s}}}(V_{\widetilde{s}}^\s)\xrightarrow{\;\sim\;}T_0(\calM_{\widetilde{s}}^\s),
\]
matching $V_{\widetilde{s}}^\s=\bar{f}_{\widetilde{s}}^{-1}(\calK_{i,\OO_{F'}}^\s)=\bar{g}_{\widetilde{s}}^{-1}(\calM_{\widetilde{s}}^\s)$ on both fibres. Moreover, $\calM_{\widetilde{s}}$ and $V_{\widetilde{s}}$ are flat and normal as $\OO_{F'}$-schemes, with equidimensional fibres of dimension $2i^2-2$.
\item \emph{(Band and Brauer classes)} On the connected component $V_{\widetilde{s}}^\circ\ni\bar{v}_{\widetilde{s}}$, the stack isomorphism $\alpha_{\widetilde{s}}:[X_{1,\widetilde{s}}/G_{\widetilde{s}}]\xrightarrow{\sim}\frakK_{i,\OO_{F'}}\times_{\calK_{i,\OO_{F'}}}V_{\widetilde{s}}$ induces $\id_{G_{\widetilde{s}}}$ at $(v_{\widetilde{s}},0)$ and $+1$-banded $\G_m$-gerbe isomorphisms on $V_{\widetilde{s},F'}^{\circ,\s}$. Put $H_{\widetilde{s}}:=G_{\widetilde{s}}/\G_m$. The connecting map $\delta:H^1(F',H_{\widetilde{s}})\xrightarrow{\sim}\Br(F')[g_R]$ is bijective. For $\alpha\in\Br(F')[g_R]$, let $H'$ and
$Z^{(\alpha)}$ be the twists of $H_{\widetilde s}$ and
$\calZ_{\widetilde s,F'}$ by the corresponding class, and $q$
the quotient map from the twisted slice. Superscript $(\alpha)$ on
a tube specifies points of gerbe class $\alpha$. The map $q$ gives a
principal $H'(F')$-bundle and the indicated sectors are nonempty, with
\[
 \bigl((Z^{(\alpha)})^\s(F')\cap q^{-1}(T_0(\calM_{\widetilde{s}}))\bigr)\big/H'(F')
 \xrightarrow{\;\sim\;}T_0(\calM_{\widetilde{s}}^\s)^{(\alpha)}
 \xleftarrow{\;\sim\;}T_x(K_i^\s)^{(\alpha)}.
\]
\end{enumerate}
\end{thm}

\begin{proof}
\emph{Quiver geometry.} For each geometric type $\tau$ consider
the full space
$\widetilde W_\tau:=\calA^{\oplus2}\oplus\calC^{\oplus2}=\A^4\times W_\tau$.
The four scalar coordinates disappear from all commutators and carry
trivial $G_\tau$-action. Over the splitting field, $\widetilde W_\tau$
is the doubled representation space of a quiver $Q_\tau$ of dimension
vector $\mathbf n=(n_1,\ldots,n_l)$. Indeed the first $\calA$ gives
$k_jk_{j'}$ arrows for each ordered pair $(j,j')$, including
$j=j'$. The first $\calC$ gives one additional loop at each vertex.
The other two copies give dual arrows via the trace pairing, which
scales the dual of the additional loop at $j$ by the unit $k_j$.
In the identification of $\calC^0$ with $(\frakg/\mathrm{scalars})^\vee$
by the ambient trace, the $j$-th block of the moment map accordingly
has factor $k_j$. Thus its zero scheme on the full space is
$\A^4\times\calZ_\tau$.

There are $k_j^2+1\ge2$ loops at vertex $j$ and $2k_jk_{j'}\ge2$
edges between distinct vertices before doubling. Write
$s(\alpha)=\sum_j k_j\alpha_j$. The Tits form is $q(\alpha)=-s(\alpha)^2$,
and its symmetrization $-2s(\alpha)s(\beta)$ is strictly negative
on every pair of nonzero nonnegative vectors. Thus the quiver is
totally negative. With $p=1-q$, every decomposition
$\mathbf n=\sum_{t=1}^r\alpha^{(t)}$ into $r\ge2$ nonzero
nonnegative vectors satisfies
\[
 p(\mathbf n)-\sum_t p(\alpha^{(t)})
 =2\sum_{t<u}s(\alpha^{(t)})s(\alpha^{(u)})-(r-1)
 \ \ge\ (r-1)^2.
\]
In particular, the exceptional configuration in Vernet's
Property~(P), two vertices joined by a single edge with vector
$(1,1)$, is absent. This also covers a single vertex with
arbitrary multiplicity. By \cite[Def.~2.2.1, Prop.~2.2.2,
Cor.~2.2.3]{Vernet26} and Crawley-Boevey
\cite[Thms.~1.1, 1.2]{CB01}, \cite[Thm.~1.1]{CB03}, there are
geometric simple points in characteristic zero, $\calZ_{\tau,K}$
is a geometrically integral complete intersection of codimension
$\sum_j n_j^2-1$ in $W_\tau$, and $\calM_{\tau,K}$ is geometrically
normal and geometrically integral of dimension
$2p(\mathbf n)-4=2i^2-2$. Here we removed the four scalar coordinates,
which do not affect simplicity. The same Property~(P) will give
rational singularities in Lemma~\ref{lem:frs}.

On the matrix side in characteristic zero, closed orbits represent semisimple modules,
and among these precisely the simple modules have only scalar
automorphisms. Indeed, passage to the associated graded of a composition
series is a one-parameter degeneration, and semisimple modules have
closed orbits by the usual affine quiver criterion. Thus the
bi-torsor matches simple and stable opens by the closed orbits and
their inertia. The simple open maps to its quotient as an $H_\tau$-torsor,
as follows in characteristic zero by applying Luna's slice theorem
to the effective action with trivial stabilizers.

\emph{Spreading the charts.} Over $K_{\mathrm{aux}}$ take the generic
point of each component of $S$. The data of Lemma~\ref{lem:rat-roof}
are over that point's own field. After shrinking to disjoint dense
smooth affine opens, finite presentation spreads the pointed charts
there, including the two torsor maps, their action isomorphisms
and the frame identification. For instance, the complement of an
\'etale locus has constructible image missing the generic point,
so we can remove its closure from the parameter space. Repeat on
the reduced closed complement. Noetherian induction, followed by
(E3), gives a finite partition $S_K=\bigsqcup_\beta U_{\beta,K}$
with the stipulated charts. No splitting of the label covers on these
pieces is required.

Over the Dedekind domain $R_1$, $\OO_{R_1}(\calZ_{\tau,R_1})$ is a finitely generated (Noetherian) $R_1$-algebra, so its $R_1$-torsion ideal is finitely generated and supported at only finitely many primes of $R_1$. Inverting these finitely many primes (for each of the finitely many types $\tau$) yields a localization $R'_1$ over which $\OO_{R'_1}(\calZ_{\tau,R'_1})$ is $R'_1$-torsion-free, hence $\calZ_{\tau,R'_1}$ is flat over $R'_1$. Its invariant subalgebra $\OO_{R'_1}(\calZ_{\tau,R'_1})^{G_{\tau,R'_1}}$ is then torsion-free over the Dedekind domain $R'_1$ and finitely generated \cite[Thm.~2]{Seshadri77}, so $\calM_{\tau,R'_1}$ is flat of finite presentation over $R'_1$.

To control normality on the special fibres, embed $\calM_{\tau,K}$ openly into the normalization $\overline{\calM}_{\tau,K}$ of a projective closure over the perfect field $K$ (which is projective and geometrically normal), spread the flat projective model $\overline{\calM}_\tau$ and open immersion $\calM_\tau\hookrightarrow\overline{\calM}_\tau$, apply \cite[Thm.~12.2.4(iii)--(iv)]{EGAIV3} to the \emph{proper} morphism $\overline{\calM}_\tau$, and restrict to $\calM_\tau$. Together with \cite[Thm.~8.8.2, 8.10.5, 9.7.7]{EGAIV3}, \cite[Prop.~17.7.8]{EGAIV4}, and \cite[Thm.~1.8.4]{EGAIV1}, inverting finitely many primes yields $N_0$ ($N_1\mid N_0$) over which $\calZ_{\tau,\kappa(\frakp)}$ is geometrically integral, $\calM_{\tau,\kappa(\frakp)}$ is geometrically normal and geometrically integral, $\calZ_{\tau,R_0}^\s\to\calM_{\tau,R_0}^\s$ is a fibrewise nonempty $H_{\tau,R_0}$-torsor, $S=\bigsqcup_\beta U_\beta$ holds fibrewise with smooth $U_\beta$, and all chart data, bi-torsor action isomorphisms and inverses, frame isomorphisms $\gamma_\beta$ and inverses, and $V_\beta^\s=\bar{f}_\beta^{-1}(\calK_i^\s\times U_\beta)=\bar{g}_\beta^{-1}(\calM_\beta^\s)$ spread over $R_0$.

In this localization we retain the dimensions of the quotient
fibres by flatness of the projective models and geometric integrality.
Taking the union of the excluded finite sets over the types and
$i\mid m$ gives one $N_0$ for the prescribed $m$. It can subsequently
be enlarged for the primitive models and log resolution in
Section~\ref{sec:prym-hodge}.

(1) By Lemma~\ref{lem:strata}(2), $x\in\calZ_{\tau,\alpha}(\F_{Q'})$ for a unique pair $(\tau,\alpha)$. Applying Lang's theorem \cite[Thm.~2]{Lang56} first to the connected smooth torsor $S_{1,x}/\F_{Q'}$ gives $s_1\in S_1(\F_{Q'})$, and a second time to the connected smooth torsor $S_{s_1}/\F_{Q'}$ gives $s\in S(\F_{Q'})$. Picking the unique smooth $U_\beta\ni s$, Hensel's lemma lifts $s$ to $\widetilde{s}\in U_\beta(\OO_{F'})$.

Pulling back along the flat ring map $R_0\to\OO_{F'}^\sh$ and descending gives $\OO(\calM_{\widetilde{s}})=\OO_{\OO_{F'}}(\calZ_{\widetilde{s}})^{G_{\widetilde{s}}}$. On the special fibre over $\bar{k}=\overline{\F}_{Q'}$, put $A_0:=\OO(\calM_{\widetilde{s},\bar{k}})$ and $A_1:=\OO(\calZ_{\tau,\bar{k}})^{G_{\tau,\bar{k}}}$. Because $[\calZ_{\tau,R_0}/G_{\tau,R_0}]\to\calM_{\tau,R_0}$ is an adequate moduli space over $R_0$, \cite[Prop.~5.2.9(3), Lem.~5.2.6, Def.~3.3.1]{Alper14} makes $\Spec A_1\to\Spec A_0$ an adequate homeomorphism, so $A_0\to A_1$ is integral with nilpotent kernel, hence injective (as $A_0$ is a normal domain). Integrality of $\calZ_{\tau,\bar{k}}$ makes $A_1$ a domain. Faithfully flat descent on the dense open simple $H_{\tau,\bar{k}}$-torsor $\calZ_{\tau,\bar{k}}^\s\to\calM_{\tau,\bar{k}}^\s$ gives $\operatorname{Frac}(A_0)=\operatorname{Frac}(A_1)$. Normality of $A_0$ forces $A_0=A_1$. Descending to $\F_{Q'}$ proves (1).

(2) Pointed \'etale morphisms over the complete DVR $\OO_{F'}$ lift every $\OO_{F'}$-point with prescribed residue uniquely \cite[Tag~04GG]{Stacks}, giving the coarse tube bijections (retaining the entire nullcone over the vertex). Testing closed orbits with $\G_m$-inertia matches $V_{\widetilde{s}}^\s$ on both fibres. Flatness over $\OO_{F'}$ plus normal generic and geometrically normal special fibres give $(R_1)+(S_2)$ normality of $\calM_{\widetilde{s}}$ \cite[Tag~031S]{Stacks} and hence of \'etale $V_{\widetilde{s}}$ \cite[Tag~033C]{Stacks}.

(3) Normality and flatness make $V_{\widetilde{s}}^\circ$ integral with irreducible generic fibre $V_{\widetilde{s},F'}^\circ$, so $\widetilde{X}_{F'}^\s\subset\widetilde{X}_{F'}:=V_{\widetilde{s},F'}^\circ\times_{\calM_{\widetilde{s},F'}}\calZ_{\widetilde{s},F'}$ is schematically dense and connected. For connectedness, the stable locus is a torsor under the geometrically connected $H_{\widetilde s,F'}$ over a nonempty open of the irreducible generic fibre. For density, $\widetilde X_{F'}\to\calZ_{\widetilde{s},F'}$ is \'etale by base change. Thus $\widetilde X_{F'}$ is reduced, and each of its generic points maps to the stable generic point of the integral slice. Write $\phi_\mat$ and $\phi_\geom$ for the scalar-matrix and scalar-sheaf inertia maps from $\G_m$. On the stable locus the band isomorphism has locally constant sign, hence constant sign. The equality $\phi_\mat=\phi_\geom^\epsilon$ ($\epsilon\in\{\pm 1\}$) extends by separatedness of $\underline{\Aut}_{\frakK_i}$ to $(v_{\widetilde{s},F'},0)$, where $\gamma_{\widetilde{s}}$ forces $\epsilon=+1$.

Every section in the pointed tube stays in this component, since
its source is connected and its closed point lies there.

We use the following convention for the identification
$H^2(F',\G_m)\simeq\Br(F')$. For matrix lifts $g_\sigma$ of a
projective cocycle, the class of the factor set
$g_\sigma\sigma(g_\tau)g_{\sigma\tau}^{-1}$ labels the matrix
algebra descended by $X\mapsto g_\sigma\sigma(X)g_\sigma^{-1}$.
Indeed the descended endomorphisms centralize the semilinear
operators $g_\sigma\sigma$, so this algebra has class opposite
to the crossed product of the factor set. We use this same
identification for scalar gerbes and for the Picard obstruction
in Section~\ref{sec:prym-hodge}. The invariant of an algebra is
normalized by the arithmetic Frobenius presentation of
Section~\ref{sec:descent}.

Write $L_f/F'$ for the unramified extension of degree $f$.
Projecting $H_{\widetilde{s}}\to\Res_{L_{f_a}/F'}(\PGL_{n_a})$ shows that $n_a$ kills the restriction of a boundary class
to $L_{f_a}$. Corestriction gives $\im(\delta)\subset\Br(F')[g_R]$.
Conversely, for $\alpha\in\Br(F')[g_R]$ of order $\delta_0\mid g_R$, let $D_\alpha$ be the central division algebra of Brauer class
$\alpha$ and degree $\delta_0$. Over $L_{f_a}$ its index is
$\delta_0/\gcd(f_a,\delta_0)$. For every $a$,
\[
 \delta_0/\gcd(f_a,\delta_0)\mid n_a
 \quad\Longleftrightarrow\quad \delta_0\mid n_af_a,
\]
so the index divides $n_a$ with no coprimality hypothesis. Thus
$M_{k_a}(L_{f_a})\otimes_{F'}D_\alpha^\op$ has a module of
$L_{f_a}$-dimension $k_a n_a\delta_0$ (a sum of simple modules).
Their direct sum has right $D_\alpha$-rank $i/\delta_0$, giving
$\Lambda:=\prod_a M_{k_a}(L_{f_a})\subset\calA:=M_{i/\delta_0}(D_\alpha)$.
Write $\calC=Z_{\calA}(\Lambda)$. Comparing this embedding with the
split model over $\overline{F'}$, Skolem--Noether yields $\xi_\alpha\in H^1(F',H_{\widetilde{s}})$ with $\delta(\xi_\alpha)=\alpha$, and Hilbert~90 for central simple algebras ($H^1(F',\calC^\times)=1$ on the simple factors by restriction of scalars) plus nonabelian twisting \cite[Ch.~I, \S5.3, \S5.7]{Serre97} gives $|\delta^{-1}(\alpha)|=1$.

For the sign, let $G_{\widetilde{s}}$ act on the left on $\calZ_{\widetilde{s},F'}$ by conjugation $g\cdot w=gwg^{-1}$ (factoring through $H_{\widetilde{s}}$). For $y\in\calM_{\widetilde{s}}^\s(F')$, choosing $w_0\in P_y(\overline{F'})$ ($P_y$ is the untwisted fibre over $y$) defines the left $1$-cocycle $a_\sigma\in Z^1(F',H_{\widetilde{s}})$ by $a_\sigma\cdot\sigma(w_0)=w_0$ ($\sigma\in\Gal(\overline{F'}/F')$), whose coboundary $\delta([P_y])\in\Br(F')[g_R]$ is the $+1$-banded $\G_m$-gerbe class of $[P_y/G_{\widetilde{s}}]$. Twisting $\calZ_{\widetilde{s},F'}$ by a left $1$-cocycle $\xi\in Z^1(F',H_{\widetilde{s}})$ representing $\xi_\alpha$ via $\sigma^{(\alpha)}(w):=\xi_\sigma\cdot\sigma(w)$ (and $H':={}_{\xi_\alpha}H_{\widetilde{s}}$ via $\sigma^{(\alpha)}(h):=\xi_\sigma\sigma(h)\xi_\sigma^{-1}$) makes $w_0\in P_y(\overline{F'})$ $\sigma^{(\alpha)}$-invariant iff $a_\sigma=\xi_\sigma$, so $y$ lifts to $(Z^{(\alpha)})^\s(F')$ precisely when $[P_y]=[\xi_\alpha]$, i.e.\ $\delta([P_y])=+\alpha$, and the lifts form an $H'(F')$-torsor.
Smoothness of this torsor gives local analytic sections at every
such lift by the implicit function theorem.

Finally, choosing a diagonal element with distinct entries on the multiplicity spaces of $\calC$ and an element with all entries nonzero of $\calA$ over $\overline{F'}$ gives a generating pair together with $\Lambda$ (use the diagonal spectral projectors and matrix units in $\Lambda$). Subtracting scalar traces divided by $i$ preserves generation.
Generation is open on $\calA^0\oplus\calC^0$ by the word-rank
criterion, so the open meets $F'$-points since $F'$ is infinite. Setting the dual coordinates to~$0$ and scaling into $q^{-1}(T_0(\calM_{\widetilde{s}}))$ witnesses nonemptiness of every allowed Brauer sector.
\end{proof}

\section{From residue tubes to sums over lattice chains}\label{sec:measure}

To compute the symplectic volume of $T_x(K_i^\s)^{(\alpha)}$,
we first compare volume forms on the two sides of the atlas.
Fourier inversion on the twisted moment fibre then expresses
the volume as a limit of finite signed sums.

\subsection{Integral Hartogs gauge comparison}\label{subsec:hartogs}

\begin{thm}[Integral Hartogs unit comparison]\label{thm:hartogs}
In the setting of Theorem~\ref{thm:atlas} (for any $i\mid m$, $i\ge 2$, any finite place $\frakp\nmid N_0$, and any finite unramified extension $F'/K_\frakp$), write $\omega_{\calK_i}$ for the Mukai form and
$\omega_\mat$ for the form induced by symplectic reduction of $\omega_W$.
Let $\Omega_{\calK_i}:=\omega_{\calK_i}^{[i^2-1]}$ and $\Omega_\mat:=\omega_\mat^{[i^2-1]}$ be the divided-power Pfaffians of the unimodular relative symplectic forms on $\calK_{i,\OO_{F'}}^\s$ and $\calM_{\widetilde{s}}^\s$. For a symplectic form $\omega$ of rank $2n$, $\omega^{[n]}$
denotes the integral Pfaffian, equal to $\omega^{\wedge n}/n!$
in characteristic zero. Then $u_{\widetilde{s}}:=\bar{f}_{\widetilde{s}}^*\Omega_{\calK_i}/\bar{g}_{\widetilde{s}}^*\Omega_\mat$ extends uniquely to $u_{\widetilde{s}}\in H^0(V_{\widetilde{s}},\OO_{V_{\widetilde{s}}}^\times)$. Use $|\cdot|_{F'}$ normalized by $|\pi|_{F'}=(Q')^{-1}$ for a uniformizer $\pi$, and write $\Omega_{K_i}$ for the generic fibre of $\Omega_{\calK_i}$. Consequently $|u_{\widetilde{s}}(v)|_{F'}=1$ for all $v\in T_{\bar{v}_{\widetilde{s}}}(V_{\widetilde{s}}^\s)$, and for every $\alpha\in\Br(F')[g_{R(x)}]$, $\Omega_\mat^{(\alpha)}=\Omega_\mat$ and
\[
 \int_{T_x(K_i^\s)^{(\alpha)}}|\Omega_{K_i}|_{F'}
 =\int_{T_0(\calM_{\widetilde{s}}^\s)^{(\alpha)}}|\Omega_\mat^{(\alpha)}|_{F'}.
\]
\end{thm}

\begin{proof}
Put $Z_{\widetilde{s}}:=V_{\widetilde{s}}\setminus V_{\widetilde{s}}^\s$. On both fibres ($\overline{F'}$ and $\overline{\F}_{Q'}$), Lemma~\ref{lem:strata}(2) bounds the dimension of every strictly polystable stratum $P_\tau$. For $l\ge 2$ labels, $\sum_{j=1}^l(2k_j^2+2)-4\le 2(i-l+1)^2+4l-6\le 2i^2-4$ (sharp dimension~$4$ in dimension~$6$ at $i=2$). For $l=1$ and $n_1\ge 2$, $2(i/n_1)^2-2\le 2(i/2)^2-2\le 2i^2-4$. Since $\bar{f}_{\widetilde{s}}$ is \'etale and $V_{\widetilde{s}}/\OO_{F'}$ is flat, $\codim_{V_{\widetilde{s}}}(Z_{\widetilde{s}})\ge 2$ and every horizontal and vertical codimension-$1$ point lies in $V_{\widetilde{s}}^\s$.

By Proposition~\ref{prop:rel-adj} and unimodularity of $\omega_W$ ($P>m\ge i,k_a$), the Mukai form restricts perfectly to the determinant kernel.
On the simple matrix locus the infinitesimal $H$-action
($H=G_{\widetilde s}/\G_m$) is fibrewise injective and the moment
differential is its symplectic adjoint. The kernel modulo the
orbit directions thus has a perfect alternating form over the
integer ring. Consequently both divided-power Pfaffians generate $\omega_{\calK_{i,\OO_{F'}}^\s/\OO_{F'}}$ and $\omega_{\calM_{\widetilde{s}}^\s/\OO_{F'}}$, so $u_{\widetilde{s}},u_{\widetilde{s}}^{-1}\in H^0(V_{\widetilde{s}}^\s,\OO_{V_{\widetilde{s}}^\s}^\times)$. By normality of $V_{\widetilde{s}}$ (Theorem~\ref{thm:atlas}(2)) and algebraic Hartogs \cite[\S5.10]{EGAIV2}, \cite[Tag~031T]{Stacks}, both extend to $H^0(V_{\widetilde{s}},\OO_{V_{\widetilde{s}}})$, giving $u_{\widetilde{s}}\in H^0(V_{\widetilde{s}},\OO_{V_{\widetilde{s}}}^\times)$ and $|u_{\widetilde{s}}(v)|_{F'}=1$ on every $\OO_{F'}$-point. Over the unramified splitting of the class $\xi_\alpha$ of Theorem~\ref{thm:atlas}(3), the twist acts by $H_{\widetilde{s}}$-conjugation, preserving the reduced trace $\Trd_{\calA}$, $\omega_W$, and $\Omega_\mat$, so Galois descent gives $\Omega_\mat^{(\alpha)}=\Omega_\mat$. Change of variables yields the integral equality.
\end{proof}

\subsection{Fourier inversion in characteristic zero}\label{subsec:frs}

Here (FRS) means flat with geometrically reduced fibres having
rational singularities. Use $\calA,\calC$ for the twisted matrix
algebra and the centralizer of $\Lambda$ in Theorem~\ref{thm:atlas}(3).
Put $J^0=\ker(\Trd_{\calA}|_J)$ for $J=\calA,\calC$, where
$\Trd_{\calA}$ is the reduced trace. Write $R_J$ for the radical
of a lattice-chain order as in Subsection~\ref{subsec:H1},
and $R_J^0=R_J\cap J^0$. For the twisted symplectic space
$W^{(\alpha)}=(\calA^0)^2\oplus(\calC^0)^2$, let
$\Omega_{W^{(\alpha)}}$ be its Pfaffian.

\begin{lem}[Rational singularities and Fourier inversion]\label{lem:frs}
In characteristic zero, for each geometric type $\tau$,
$Z_\tau=\mu_{0,\tau}^{-1}(0)$ is a reduced irreducible complete
intersection with rational (hence normal Gorenstein canonical)
singularities. The moment map $\mu_{0,\tau}:W_\tau\to\calC_\tau^0$
and all its Brauer twists $\mu_0:W^{(\alpha)}\to\calC^0$ are (FRS).

Let $F'$ be a characteristic-zero non-archimedean local field of
residue characteristic $P>m$, and $\psi$ an additive character of
conductor $\OO_{F'}$. Use the self-dual Haar measures $\mu_{J^0}$
and lattice duals $L^\vee$ for $\psi(\Trd_{\calA}(XY))$ on $J^0$.
For any radical box $K=(R_{\calA}^0)^2\times(R_{\calC}^0)^2$ let
$\rho_K=(\mu_0)_*(\mathbf{1}_K|\Omega_{W^{(\alpha)}}|_{F'})$.
Its Fourier transform is nonnegative and integrable. With $d\nu_Z$
the Leray residue measure on the smooth locus of $Z^{(\alpha)}$, we have
\begin{equation}\label{eq:frs-fourier}
 \int_{(Z^{(\alpha)})^\s(F')\cap K}d\nu_Z
 =\int_{\calC^0(F')}\widehat{\rho_K}(y)\,d\mu_{\calC^0}(y)<\infty.
\end{equation}
\end{lem}

\begin{proof}
There is no bound on the entries of the dimension vector in the
characteristic-zero argument. In the quiver of Theorem~\ref{thm:atlas},
the symmetric Euler pairing of two nonzero nonnegative vectors
$\alpha,\beta$ is $-2(\sum k_j\alpha_j)(\sum k_j\beta_j)<0$.
There are $k_j^2+1\ge2$ loops at vertex $j$ and $2k_jk_{j'}\ge2$
edges between distinct vertices. Thus the exceptional two-vertex,
one-edge support in Vernet's Property~(P) never occurs, even at
$\mathbf n=(1,1)$. By \cite[Def.~2.2.1, Prop.~2.2.2, Cor.~2.2.3
and Thm.~1.0.1]{Vernet26}, the full zero fibre
$\widetilde Z_\tau=\A^4\times Z_\tau$ contains simple points and
is a reduced irreducible complete intersection of the expected
dimension with rational singularities. These properties descend
through the smooth projection, since scalar coordinates do not
affect simplicity. The codimension is $\dim\calC_\tau^0$, so
miracle flatness gives flatness of $\mu_{0,\tau}$ along $Z_\tau$.
The (FRS) locus in the source is open
\cite[Cor.~2.1.1 in the preprint]{AA16}. It contains the origin
and is invariant under scaling, since
$\mu_{0,\tau}(tw)=t^2\mu_{0,\tau}(w)$. Every geometric point therefore
belongs to this locus. The assertion for twists follows after
geometric base change.

The continuous-density theorem of Aizenbud--Avni
\cite[Thm.~3.5.1 in the preprint]{AA16} applies to these smooth
affine source and target spaces and the locally constant compactly
supported function $\mathbf1_K$. A constant rescaling of the
coordinate Haar measure on the target rescales the Leray measure
inversely, so the assertion also holds for the specified self-dual
measure. Thus $\rho_K=f_K\,d\mu_{\calC^0}$ with $f_K$ continuous
of compact support. At zero the smooth-map locus is precisely the
smooth locus of the fibre by flatness. Simple points are smooth by
surjectivity of the moment differential, and their complement in
this locus has smaller geometric dimension, hence measure zero.
Consequently $f_K(0)=\int_{(Z^{(\alpha)})^\s(F')\cap K}d\nu_Z$.

Write $X_{\calA}=X_1$, $X_{\calC}=X_2$ and set $I'_J(y)=[R_J^0:\{z\in R_J^0:[y,z]\in(R_J^0)^\vee\}]$.
On each pair of dual coordinates the symplectic measure is the
product of the self-dual measures, by the basis calculation
in Step~1 of Theorem~\ref{thm:H1}, which is independent of inversion.
Integrating out $(Y_1,Y_2)$ in $\widehat{\rho_K}(y)=\int_K\psi(\Trd_{\calA}(y\cdot\mu_0(w)))\,d\mu_{\calA^0}^2 d\mu_{\calC^0}^2$ constrains $[y,X_J]\in(R_J^0)^\vee$, yielding
\[
 \widehat{\rho_K}(y)=\frac{\mu_{\calA^0}(R_{\calA}^0)^2\,\mu_{\calC^0}(R_{\calC}^0)^2}{I'_{\calA}(y)\,I'_{\calC}(y)}\ge 0.
\]
Choose any full $\OO_{F'}$-lattice $L\subset\calC^0(F')$ and uniformizer $\pi$. For every $N\ge 1$, self-duality of $\mu_{\calC^0}$ gives $\widehat{\mathbf{1}_{\pi^{-N}L}}(t)=\mu_{\calC^0}(\pi^{-N}L)\mathbf{1}_{\pi^N L^\vee}(t)=\mu_{\calC^0}(\pi^N L^\vee)^{-1}\mathbf{1}_{\pi^N L^\vee}(t)$. Applying Fubini's theorem on the compact set $(\pi^{-N}L)\times\Supp(f_K)$ and using continuity of $f_K$ at~$0$,
\[
 \int_{\pi^{-N}L}\widehat{\rho_K}(y)\,d\mu_{\calC^0}(y)
 =\frac{1}{\mu_{\calC^0}(\pi^N L^\vee)}\int_{\pi^N L^\vee}f_K(t)\,d\mu_{\calC^0}(t)
 \xrightarrow{\;N\to\infty\;}f_K(0).
\]
Nonnegativity and monotone convergence give \eqref{eq:frs-fourier}.
\end{proof}

\subsection{Exact $p$-adic measure identity and lattice-chain unfolding}\label{subsec:H1}

Fix $i\mid m$ ($s:=i$), $\frakp\nmid N_0$, a finite unramified extension $F'/K_\frakp$ with uniformizer $\pi$ and residue field $\kappa_1=\F_{Q'}$ ($P=\operatorname{char}\F_{Q'}>m$), and an arithmetic type $R=((k_a,n_a,f_a))_a$ of weighted size $s=\sum_a k_a n_a f_a$ and $g_R=\gcd_a(n_a f_a)$. Inside field and ring expressions $L_f/F'$ denotes the unramified extension of degree $f$, whereas $L_r$ in a chain denotes a lattice. Fix $\alpha\in\Br(F')[i]$ of exact order $\delta\mid i$. Set $Z_\alpha(N;R,Q'):=0$ if $\delta\nmid g_R$. If $\delta\mid g_R$, let $D_\alpha$ be the central division $F'$-algebra of class $\alpha$ (maximal order $\OO_{D_\alpha}$, uniformizer $\Pi$ with $\Pi^\delta=\pi$), $\calA=M_{s/\delta}(D_\alpha)\supset\Lambda=\prod_a M_{k_a}(L_{f_a})$, $\Lambda_\OO=\prod_a M_{k_a}(\OO_{L_{f_a}})$, $\calC=Z_{\calA}(\Lambda)$, and $H'(F')=\calC^\times/(F')^\times$. Put $\kappa_d:=\F_{(Q')^d}$, $g_a:=\gcd(\delta,f_a)$, $h_a:=f_a/g_a$, and
\[
 \calR:=\kappa_\delta\otimes_{\kappa_1}(\Lambda_\OO/\pi\Lambda_\OO)
 \cong\prod_a\prod_{\gamma=1}^{g_a}M_{k_a}(\kappa_{\delta h_a}).
\]
Let $\sigma=\{L_r\}_{r\in\Z}$ be a strictly decreasing periodic
chain of $\Lambda_\OO$-stable right $\OO_{D_\alpha}$-lattices
in $D_\alpha^{s/\delta}$, with $L_{r+l}=L_r\Pi$.
For $J=\calA,\calC$, the chain order $B_{\sigma,J}$ consists
of $z\in J$ preserving every $L_r$ and its radical $R_{\sigma,J}$
of those carrying each $L_r$ into $L_{r+1}$. Put
\[
 I_{\sigma,J}(y):=[R_{\sigma,J}:\{z\in R_{\sigma,J}:
 [y,z]\in B_{\sigma,J}\}].
\]
With a base vertex $L_0$, the ordered profile
$\mathbf b=(\mathbf b_1,\ldots,\mathbf b_l)$ records in
$\mathbf b_j=(b_{j,\eta})_\eta$ the multiplicities of the simple
$\calR$-modules on $L_{j-1}/L_j$, indexed by $\eta=(a,\gamma)$.
Write $r_j$ for its $\kappa_\delta$-dimension and $c_j$ for its length.
\begin{equation}\label{eq:flag-profile}
 \begin{aligned}
 r_j&:=\sum_\eta k_a h_a b_{j,\eta}, &
 c_j&:=\sum_\eta b_{j,\eta}, &
 \sum_{j,\gamma}b_{j,(a,\gamma)}&=\frac{n_a g_a}{\delta},\\
 a_0&:=\delta\sum_{j=1}^l r_j^2, &
 G_{\mathbf b}&:=\prod_{j,\eta}\GL_{b_{j,\eta}}(\kappa_{\delta h_a}), &
 U_{\mathbf b}&:=\prod_{j,\eta}(Q')^{\delta h_a\binom{b_{j,\eta}}{2}}.
 \end{aligned}
\end{equation}
For each such profile ($b_{j,\eta}\ge0$, $c_j>0$) choose a
representative chain $\sigma_{\mathbf b}$. Existence and conjugacy
are proved in Step~2 below. For integers $N\ge1$ define
\begin{equation}\label{eq:flags}
 Z_\alpha(N;R,Q'):=\frac{1}{\delta}\sum_{\mathbf b}\frac{(-1)^{\sum_{j=1}^l c_j-l}}{l}\,\frac{(Q')^{-a_0}U_{\mathbf b}}{|G_{\mathbf b}|}
 \sum_{y\in\pi^{-N}R_{\sigma_{\mathbf b},\calC}/B_{\sigma_{\mathbf b},\calC}}\frac{1}{I_{\sigma_{\mathbf b},\calA}(y)\,I_{\sigma_{\mathbf b},\calC}(y)},
\end{equation}
where the outer sum runs over all ordered profiles satisfying
\eqref{eq:flag-profile}.

\begin{thm}[The measure of a Brauer sector]\label{thm:H1}
For the local data above, every
$x\in\calK_i(\F_{Q'})$ of type $R=R(x)$ and every
$\alpha\in\Br(F')[i]$ satisfy
\begin{equation}\label{eq:H1-alpha}
 (Q')^{2i^2-2}\int_{T_x(K_i^\s)^{(\alpha)}}|\Omega_{K_i}|_{F'}
 =(Q'-1)(Q')^{i^2}\lim_{N\to\infty}(Q')^{1-N}Z_\alpha\bigl(N;R(x),Q'\bigr)
 =:M_{R(x),\alpha}(Q').
\end{equation}
\end{thm}

\begin{proof}
At $i=1$, Lemma~\ref{lem:strata} gives $R=((1,1,1))$, $\delta=1$, $G_{\mathbf b}=\F_{Q'}^\times$, $a_0=1$, $U_{\mathbf b}=1$, and $Q'^{N-1}$ scalar cosets with $I_{\calA}=I_{\calC}=1$, so both sides of \eqref{eq:H1-alpha} equal~$1$. For $i\ge2$ write $Q=Q'$, $F=F'$ and suppress $\sigma$ on
the orders, radicals and indices when the chain is fixed. If $\delta\nmid g_R$, both sides vanish by Theorem~\ref{thm:atlas}(3). Assume $\delta\mid g_R$ and pass to $\int_{T_0(\calM_{\widetilde{s}}^\s)^{(\alpha)}}|\Omega_\mat^{(\alpha)}|_F$ by Theorem~\ref{thm:hartogs}.

\emph{Step~1 (Self-dual measures and coarea).} Fix an additive character $\psi:F\to\C^\times$ of conductor $\OO_F$. Because $s\in\OO_F^\times$, $\calA=F\cdot 1\oplus^\perp\calA^0$ and $\calC=F\cdot 1\oplus^\perp\calC^0$ orthogonally under $\langle X,Y\rangle:=\Trd_{\calA}(XY)$. Use the self-dual Haar measures $\mu_{\calA^0},\mu_{\calC^0}$ for $\psi(\Trd_{\calA}(XY))$ (on either space $V$ of dimension $r$, in a basis with Gram matrix $G$, $\mu_V=|\det G|_F^{1/2}|dx_1\cdots dx_r|_F$, obeying $\mu_V(L)\mu_V(L^\vee)=1$ for every trace discriminant). Dual $F$-bases $(e_r),(e_r^*)$ of $\calA^0$ form a Darboux basis of $(\calA^0)^{\oplus 2}$ on which $|\det G_{\calA^0}|_F^{1/2}|\det G_{\calA^0}^{-1}|_F^{1/2}=1$, and similarly on $(\calC^0)^{\oplus 2}$, so $|\Omega_{W^{(\alpha)}}|_F=\mu_{\calA^0}^2\times\mu_{\calC^0}^2$ with exact constant~$1$.

Put $h:=\dim_F\calC^0$ and let $\mu_{H'}$ be the Haar measure on $H'(F)=\calC^\times/F^\times$ with tangent measure $\mu_{\calC^0}$ on its Lie algebra $\frakh'=\calC^0$. At $w\in(Z^{(\alpha)})^\s(F)$, pick dual $F$-bases $(z_r),(z_r^*)$ of $\calC^0$ and extend $E_r:=[z_r,w]$ to a Darboux basis $(E_1,\dots,E_h;P_1,\dots,P_{2s^2-2};F_1,\dots,F_h)$ of $(T_w W^{(\alpha)},\omega_W)$. Differentiating $\frac12\omega_W([z_r,w],w)=\Trd_{\calA}(z_r\mu_0(w))$ (using conjugation invariance of $\omega_W$, which cancels the factor of~$2$) gives $\Trd_{\calA}(z_r\,d\mu_{0,w}(F_t))=\omega_W([z_r,w],F_t)=\delta_{rt}$, hence $d\mu_{0,w}(F_t)=z_t^*$. With coordinates $e,f$ along $E_r,F_t$, respectively, $d\mu_0^*(\mu_{\calC^0})=|\det G_{\calC^0}|_F^{-1/2}|df|_F$ cancels the orbit density $d\mu_{H'}=|\det G_{\calC^0}|_F^{1/2}|de|_F$ identically, giving $d\nu_Z=q^*|\Omega_\mat^{(\alpha)}|_F\cdot d\mu_{H'}$ with exact constant~$1$.

\emph{Step~2 (The vertex criterion and the chain indicator).}
For $w\in(Z^{(\alpha)})^\s(F)$ we claim that $q(w)\in T_0(\calM_{\widetilde s})$
exactly when every word in its four components and elements of
$\Lambda_\OO$ involving at least one component has reduced trace
in $\pi\OO_F$. Call these words positive. Necessity follows because
their traces are positive-degree integral invariants, by
Theorem~\ref{thm:atlas}(1) and invariance under twisting.

Conversely, simplicity means $w$ and $\Lambda$ generate $\calA$.
Pair the $\OO_F$-algebra $\OO_w$ they generate integrally
(using $\Lambda_\OO$) against an $F$-basis of words. All products
have integral trace, so $\OO_w$ lies in the dual lattice.
Acting on any right $\OO_{D_\alpha}$-lattice gives an invariant
lattice $L$. Choose $L_\delta\subset D_\alpha$ as in Subsection~\ref{subsec:inc-weights}. As a right $\OO_{L_\delta}$-module $L$ has rank $s$,
and the trace in this splitting representation is the reduced trace.
The filtration of $L/\pi L$ by $L\Pi^c$ has $\delta$ conjugate
layers, each a Frobenius twist of $V_0=L/L\Pi$ of
$\kappa_\delta$-dimension $s/\delta$. Equivalently their sum over
$\bar k=\overline{\F}_Q$ is $V_0\otimes_{\F_Q}\bar k$.
The first $s$ power traces of every positive word vanish modulo
$\pi$, so Newton's identities ($P>s$) give nilpotence on all
layers. In particular each positive word has trace zero on $V_0$.

Newton's identities on $V_0$ apply to any $\kappa_\delta$-linear
combination of positive words, since its powers expand in such
words. They therefore span a nil ideal $I$ in the finite-dimensional
algebra generated by $\calR$ and the reduced components of $w$.
It is nilpotent, being contained in the Jacobson radical.
The nonzero terms of $V_0\supset IV_0\supset I^2V_0\supset\cdots$
form, with zero, a strict $\calR$-flag lowered by $w$. Concatenating
the conjugate flags on the split space and splitting them as
modules over the split reduction of $\Lambda_\OO$ gives a cocharacter of the geometric
special fibre of $G_{\widetilde s}$ contracting the reduction to zero.
To see that this tests the integral quotient, put
$\breve F=\widehat{F^\nr}$ and identify
$L\otimes_{\OO_{L_\delta}}\OO_{\breve F}$ after unramified
splitting with the standard $\Lambda_\OO$-module. Each split
matrix factor has a free multiplicity lattice of the prescribed
generic rank. Two generic identifications respecting $\Lambda$
differ by the centralizer, hence give the same invariant values.
Thus every positive-degree quotient function vanishes modulo $\pi$
after unramified splitting, hence over $F$ by
$\pi\OO_{\widehat{F^\nr}}\cap F=\pi\OO_F$.
This proves the criterion. Conversely, if a chain is strictly lowered,
the same filtration gives the trace condition.

Assume for now that $q(w)$ lies in the vertex tube.
Fix an invariant lattice $L_0$ and normalize the invariant lattices
by $L\subseteq L_0$, $L\not\subseteq L_0\Pi$. Since $\OO_w$ spans
$\calA$, it contains $\pi^a\End_{\OO_{D_\alpha}}(L_0)$ for some $a$.
Applying these operators to a primitive vector of $L_0$ lying in $L$
gives $\pi^a L_0\subseteq L$. Thus the complex of invariant lattice
classes modulo $\Pi^\Z$ is finite. Its simplices are periodic
invariant chains. Insert normalized lattices by increasing colength.
For $L\ne L_0$ its link in the earlier complex is the flag complex
of nonzero invariant subspaces of $\ker(L/L\Pi\to L_0/L_0\Pi)$.
Indeed, for a normalized neighbour $M$ choose $a\in\Z$ with
$L\Pi\subsetneq M\Pi^a\subsetneq L$. The inclusion
$M\Pi^a\subseteq L_0$ forces $a\ge0$ by normalization of $M$,
and $L\Pi\not\subseteq L_0\Pi^2$ forces $a\le1$.
At $a=0$ the colength increases. Thus the earlier neighbours
are exactly the overlattices $L\subsetneq M\subseteq L_0$ with
$M\Pi\subseteq L$, and there are no ties along edges.
The correspondence $M\mapsto M\Pi/L\Pi$ preserves inclusions,
with inverse given by taking the preimage in $L$ and multiplying
by $\Pi^{-1}$. The kernel is proper by normalization and nonzero
since otherwise Nakayama gives $L=L_0$. Being a cone with this
kernel as vertex, each link has Euler characteristic one, and so
does the complex.

For each invariant chain $\tau$, the induced operators on each grade
are jointly nilpotent with $\calR$-insertions by the trace argument.
Apply the finite flag identity \eqref{eq:flag-inverse} to each grade.
It replaces $1$ by the sum over refinements $\sigma$ strictly lowered
by $w$, with product weight $(-1)^{\sum_j c_j-l}U_{\mathbf b}$.
On regrouping the Euler sum by $\sigma$, every nonempty face
$\tau\subseteq\sigma$ is invariant, and
$\sum_{\emptyset\ne\tau\subseteq\sigma}(-1)^{l(\tau)-1}=1$.
Thus the product weight alone remains. Outside the tube there
are no strictly lowered chains.

Every profile in \eqref{eq:flag-profile} is realized by taking
$b_{j,(a,\gamma)}$ copies of
$\OO_{L_{\delta h_a}}^{k_a}\otimes_{\OO_{L_\delta}}\OO_{D_\alpha}$
for each index, using the embedding of $\OO_{L_{f_a}}$ corresponding
to $\gamma$, then lifting the prescribed flag. The total rank on
each factor agrees with the given embedding of $\Lambda$, so the
models are conjugate by Skolem--Noether. For equal profiles, lift
an isomorphism of the residue flags and project to the centralizer
using the separability idempotent $e_\sep$ of Lemma~\ref{lem:cyc}(5).
Projection preserves the reduction, hence invertibility. This proves
$\calC^\times$-conjugacy of pointed chains and, by lifting graded
automorphisms, $B_{\sigma,\calC}^\times\twoheadrightarrow G_{\mathbf b}$.

\emph{Step~3 (Unfolding the orbits).}
The free action on the $\delta l$ pointings modulo $\pi^\Z$ in
Lemma~\ref{lem:haar-weight}(2) uses only the conjugacy just proved.
It gives, for each $H'(F)$-orbit $[\sigma]$,
\[
 \frac{1}{\mu_{H'}(\Stab_{H'(F)}(\sigma))}
 =\frac{1}{\delta l}\sum_{\mathbf b\text{ representing }[\sigma]}
 \frac{1}{\mu_{H'}(B_{\sigma,\calC}^\times/\OO_F^\times)}.
\]

For each profile $\mathbf b$, put $K_\sigma=(R_{\calA}^0)^2\times(R_{\calC}^0)^2$. After unramified splitting, blockwise trace duality
gives $R_{\calA}^\vee=\pi^{-1}B_{\calA}$ and the same formula for
$\calC$ (the multiplicity-space traces have unit factors $k_a$). Since $k_a,s\in\OO_F^\times$, the trace-orthogonal splittings preserve $R_J,B_J$ ($R_J=(\pi\OO_F\cdot 1)\oplus^\perp R_J^0$, $B_J=(\OO_F\cdot 1)\oplus^\perp B_J^0$), giving $(R_J^0)^\vee=\pi^{-1}B_J^0$ ($J=\calA,\calC$). Put $u:=\mu_{\calA^0}(R_{\calA}^0)$, $v:=\mu_{\calC^0}(R_{\calC}^0)$. Self-duality and $[B_{\calA}:R_{\calA}]=Q^{a_0}=Q[B_{\calA}^0:R_{\calA}^0]$ give $u^2=Q^{2-s^2-a_0}$ and $Q^h\mu_{\calC^0}(B_{\calC}^0)=1/v$. By Lemma~\ref{lem:frs}, setting $t=\pi y$ ($d\mu_{\calC^0}(y)=Q^h d\mu_{\calC^0}(t)$) and summing over $B_{\calC}^0$-cosets gives
\[
 \int_{(Z^{(\alpha)})^\s(F)\cap K_\sigma}d\nu_Z
 =u^2 v^2\cdot Q^h\mu_{\calC^0}(B_{\calC}^0)\sum_{t\in\calC^0(F)/B_{\calC}^0}\frac{1}{I_{\calA}(t)I_{\calC}(t)}
 =u^2 v\sum_{t\in\calC^0(F)/B_{\calC}^0}\frac{1}{I_{\calA}(t)I_{\calC}(t)}<\infty.
\]
The additive self-dual measure $\mu_{\calC}$ restricts to Haar
measure on $B_{\calC}^\times$ since left multiplication preserves
the lattice $B_{\calC}$. Dividing by $|dx|_F$ on $\OO_F^\times$
gives $\mu_{H'}$ by the orthogonal splitting in Step~1, since
$\Trd_{\calA}(1)=s$ is a unit. Each element of $G_{\mathbf b}$
lifts to one coset of $R_{\calC}$ by Step~2. The scalar summand
of $R_{\calC}$ is $\pi\OO_F$, so
\[
 \mu_{H'}(B_{\calC}^\times/\OO_F^\times)
 =\frac{|G_{\mathbf b}|\mu_{\calC}(R_{\calC})}{1-Q^{-1}}
 =\frac{|G_{\mathbf b}|v}{Q-1}.
\]
Multiplication by $Q^{2s^2-2}$ gives
\[
 Q^{2s^2-2}\frac{u^2 v}{|G_{\mathbf b}|v/(Q-1)}=\frac{(Q-1)Q^{s^2-a_0}}{|G_{\mathbf b}|}.
\]
For each orbit the sum of translates of $\mathbf1_{K_\sigma}$
is the integral of $\mathbf1_{K_\sigma}(g^{-1}w)$ over $g\in H'(F)$
divided by the stabilizer volume. Tonelli and Step~1 identify its
integral on the quotient with the unsigned box integral above divided
by that volume, finite by Lemma~\ref{lem:frs}. Finally, $\pi^{-N}R_{\calC}/B_{\calC}=(\pi^{1-N}\OO_F/\OO_F)\oplus(\pi^{-N}R_{\calC}^0/B_{\calC}^0)$ restores $Q^{N-1}$ scalar cosets. Taking the finite signed sum over $\mathbf b$ and letting $N\to\infty$ proves \eqref{eq:H1-alpha}.
\end{proof}

\section{Weighted lattice-chain descent}\label{sec:descent}

We separate the terms of minimum depth zero in \eqref{eq:flags}.
At positive depth $j/e$ in lowest terms, a contribution can survive
summation only if the eigenvalues of $\varpi^jT^e$ form one nonzero
Frobenius orbit (Lemma~\ref{lem:multi}). Its degree $b$ and
the denominator $e$ give the residue and ramification degrees
in \eqref{eq:descent}.

Let $F$ be a characteristic-zero non-archimedean local field with integers
$\OO_F$, uniformizer $\pi$, $v_F(\pi)=1$, residue field $k=\kappa_1=\F_Q$
of characteristic $P_{\rm res}>m$, and additive character $\psi_F$ of conductor
$\OO_F$. Write $\kappa_d=\F_{Q^d}$ and $L_d/F$ for the unramified
extension of degree $d$. The local calculation uses $m$ only as a size
bound. We use the finite sum \eqref{eq:flags} over any such $F$,
including ramified extensions of a field used at an earlier step.
No realization by a point of a moduli space is required.
Take a marked type $R=((k_a,n_a,f_a))_{a=1}^r$ of size
$s=\sum_a k_a n_a f_a\le m$, $g_R=\gcd_a(n_a f_a)$, and
$\alpha\in\Br(F)[s]$ of order $\delta$ with
$\inv_F(\alpha)=a_*/\delta\bmod\Z$ in lowest terms.
Each triple records a distinct orbit, even when its three entries
agree with those of another orbit.

Let $F_0$ denote Frobenius on the named slots of $R$, with cycle $a$
of length $f_a$ and multiplicity function $\alpha_R$ equal to $n_a$ there. For $b\mid x\mid s$
let $\calB_{x,b}(R)$ consist of the $F_0^b$-invariant nonnegative
integral functions $\beta$ with
$\frac{x}{b}\sum_{j=0}^{b-1}\beta\circ F_0^j=\alpha_R$.
On cycle $a$ the $a_a:=\gcd(f_a,b)$ new cycles have length
$f'_a:=f_a/a_a$ and multiplicities summing to $n_a a_a/x$ (no choices
if nonintegral). The row $R_\beta$ lists $(k_a,t_{a,\nu},f'_a)$ for
their positive multiplicities $t_{a,\nu}$, retaining the original
slot names and the permutation $F_0^b$. Its size is
$\sum_a k_a f'_a\sum_\nu t_{a,\nu}=s/x$.
On row functions $G$ set
$(U_{x,b}G)(R;Q):=\sum_{\beta\in\calB_{x,b}(R)}G(R_\beta;Q^b)$. Then
\begin{equation}\label{eq:U-comp}
 U_{1,1}=\id,\qquad U_{x,b}U_{y,c}=U_{xy,bc}\qquad(b\mid x,\;c\mid y,\;xy\mid s).
\end{equation}
Indeed, a final assignment $\gamma$ determines the unique intermediate
$F_0^b$-invariant vector
$\beta=(y/c)\sum_{j=0}^{c-1}\gamma\circ F_0^{bj}$.
Summing its $b$ translates gives the required $bc$ translates of
$\gamma$ with total prefactor $xy/(bc)$. Nonnegativity forces
$\gamma$ to vanish on every omitted slot of $\beta$, so zero extension
and restriction here are inverse operations. This proves the composition
law with no permutation factor, also for repeated prime divisors.

\subsection{Lattice functions and Haar measures}\label{subsec:inc-weights}

Assume $\delta\mid g_R$ and set $n:=s/\delta$. Let $\breve{F}:=\widehat{F^\nr}$ (residue field $\bar{k}=\overline{\F}_Q$, arithmetic Frobenius $\sigma_F$). Choose $c\in\Z$ with $ca_*\equiv 1\pmod\delta$ ($c=1$ if $\delta=1$). The division algebra $D=D_\alpha$ admits the cyclic presentation
\[
 D=\bigoplus_{r=0}^{\delta-1}L_\delta\Pi^r,\qquad \Pi^\delta=\pi,\qquad \Pi a=\sigma_F^c(a)\Pi\quad(a\in L_\delta),
\]
with valuation $v_D(\sum a_r\Pi^r)=\min_r(v_F(a_r)+r/\delta)$.
Indeed conjugation by $\Pi^{a_*}$ induces arithmetic Frobenius and
$v_D(\Pi^{a_*})=a_*/\delta$, fixing the invariant convention
\cite[IV, \S4]{MilneCFT}.

On the free right $D$-module $V_D=D^n$ ($\calA=\End_D(V_D)\supset\Lambda=\prod_a M_{k_a}(L_{f_a})$, $\calC=Z_{\calA}(\Lambda)$), a \emph{$\Lambda_\OO$-stable right $\OO_D$-lattice function} $\calL=\{\calL_t\}_{t\in\R}$ is a decreasing, left-continuous ($\calL_t=\bigcap_{s<t}\calL_s$), $\Pi$-periodic ($\calL_{t+1/\delta}=\calL_t\Pi$) family of full $\Lambda_\OO$-stable right $\OO_D$-lattices, with $\calL_{t+}:=\bigcup_{u>t}\calL_u$, $\Gr_t(\calL):=\calL_t/\calL_{t+}$ and $\Supp(\calL):=\{t\in\R:\Gr_t(\calL)\neq 0\}$. Parametrizing the jumps of a chain $\sigma=\{L_r\}_{r\in\Z}$ ($L_0\supsetneq\cdots\supsetneq L_l=L_0\Pi$) by \emph{strictly increasing} weights
\begin{equation}\label{eq:inc-weights}
 x_1<x_2<\cdots<x_l<x_1+\frac{1}{\delta},\qquad x_{r+l}=x_r+\frac{1}{\delta},
\end{equation}
gives $\calL_t=L_{r-1}$ for $x_{r-1}<t\le x_r$. For $J=\calA,\calC$ and $v\in\R$, define $J_{\ge v}(\calL):=\{z\in J:z(\calL_t)\subset\calL_{t+v}\ \forall t\}$, $J_{>v}(\calL):=\{z\in J:z(\calL_t)\subset\calL_{(t+v)+}\ \forall t\}$, $\deg_{\calL}(z):=\sup\{v:z\in\calA_{\ge v}(\calL)\}$, and $h_y(\calL):=\max(0,-\deg_{\calL}(y))$. Write $\Gr_v(J)=J_{\ge v}/J_{>v}$, suppressing $\calL$ when understood.
The open simplex $\sigma^\circ$ consists of \eqref{eq:inc-weights}
modulo simultaneous translation. Its closure $\bar\sigma$ allows
coincident jumps, hence coarser chains. In its interior we have
$B_{\sigma,J}=J_{\ge 0}(\calL)$ and $R_{\sigma,J}=J_{>0}(\calL)$.
For $y\in\calC$ one has
\[
 \min_{\bar{\sigma}}h_y<N
 \iff h_y<N\text{ at some interior point}
 \iff y\in\pi^{-N}R_{\sigma,\calC}.
\]
Indeed, in a basis adapted to the chain, each nonzero matrix
entry contributes its valuation plus the target weight minus
the source weight to the minimum defining $\deg_{\calL}(y)$.
Thus $h_y$ is continuous up to all faces. Adding $B_{\sigma,\calC}$
leaves $h_y$ and any positive-depth leading operator
$T=T_{\calL,y}:=\Gr_{-\eta}(y)$ at $\eta=h_y(\calL)>0$ unchanged.

\begin{lem}[Haar conversion and pointings]\label{lem:haar-weight}
Let $\mu_J^{(F)}$ be the field-level self-dual Haar measure on $J=\calA,\calC$ for $\psi_F(\Trd_{\calA}(XY))$, and set $b_J:=\mu_J^{(F)}(B_{\sigma,J})$, $r_J:=\mu_J^{(F)}(R_{\sigma,J})$, $h_{\calC}:=\dim_F\calC$, $C_0^{(F)}:=(1-Q^{-1})Q^{-s^2-h_{\calC}}$, $K(\sigma):=\Stab_{H'(F)}(\sigma)$, $K_0(\sigma):=B_{\sigma,\calC}^\times/\OO_F^\times\triangleleft K(\sigma)$, and $Q(\sigma):=K(\sigma)/K_0(\sigma)$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item For $D_\sigma^{(F)}(y):=\prod_{J=\calA,\calC}(r_J^2/I_{\sigma,J}(y))=\prod_{J=\calA,\calC}\int_{R_{\sigma,J}^2}\psi_F(\pi^{-1}\Trd_{\calA}(y[z,z']))\,dz\,dz'$,
\begin{equation}\label{eq:density-conv}
 \frac{\int_{y+B_{\sigma,\calC}}D_\sigma^{(F)}(t)\,d\mu_{\calC}^{(F)}(t)}{\vol_{\mu_{H'}}(K_0(\sigma))}
 =C_0^{(F)}\cdot\frac{Q^{-a_0(\sigma)}}{|G_{\mathbf b(\sigma)}|\,I_{\sigma,\calA}(y)\,I_{\sigma,\calC}(y)},
\end{equation}
where $\mathbf b(\sigma)$ is any pointing profile of $\sigma$
and $a_0(\sigma)$ its exponent in \eqref{eq:flag-profile}.
For every face incidence $\tau\subset\sigma$, $[K(\sigma):K(\sigma)\cap K(\tau)]/\vol(K(\sigma))=[K(\tau):K(\sigma)\cap K(\tau)]/\vol(K(\tau))$.
\item Writing $l(\sigma)=l$ for the period length, $Q(\sigma)$ acts freely on the $\delta l(\sigma)$ pointings $\{(\sigma,L_r)\bmod\pi^\Z\}_{r=0}^{\delta l(\sigma)-1}$, whose $Q(\sigma)$-orbits biject with the ordered profiles $\mathbf b$ representing $[\sigma]$; equivalently $\Stab_{H'(F)}(\calL\bmod\pi^\Z)=K_0(\sigma(\calL))$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) Character orthogonality in $z'$ gives the index formula for
$D_\sigma^{(F)}$. Self-duality and $R_{\sigma,J}^\vee=\pi^{-1}B_{\sigma,J}$ give $r_J b_J=Q^{-\dim_F J}$ and $r_{\calA}^2=Q^{-s^2-a_0}$. From $R_{\sigma,\calC}=(\pi\OO_F\cdot 1)\oplus^\perp R_{\sigma,\calC}^0$, $r_{\calC}=Q^{-1}\mu_{\calC^0}^{(F)}(R_{\sigma,\calC}^0)$, so $\vol_{\mu_{H'}}(K_0(\sigma))=|G_{\mathbf b}|r_{\calC}/(1-Q^{-1})$, giving \eqref{eq:density-conv}. The incidence identity follows from Haar invariance.

(2) If $h\in\calC^\times$ preserves $\sigma$ and satisfies $h(L_r)=\pi^k L_r$, then $\pi^{-k}h$ fixes every lattice in $\sigma$, so its class lies in $K_0(\sigma)$; two pointings give the same ordered profile iff they are $\calC^\times$-conjugate, iff some $h\in K(\sigma)$ maps one to the other mod $\pi^\Z$.
\end{proof}

\paragraph{Interchanging faces and cofaces.}
Use Lemma~\ref{lem:haar-weight}(1) backwards in \eqref{eq:flags}
and (2) to unpoint the chains. This replaces the coset sum by a
$D_\sigma^{(F)}(y)$-integral with factor
$1/(C_0^{(F)}\vol(K(\sigma)))$. In either order of summation over
incidences $\tau\preceq\sigma$, the stabilizer factor for one orbit
is $1/\vol(K(\sigma)\cap K(\tau))$ by (1). Indeed conjugation
transports the integrals and preserves the trace pairing. The
indices are finite since cofaces refine flags in finite residue
spaces. All cutoffs give compact $y$-domains and finitely many
polyhedral cells at fixed $N$.

To restore pointings, insert invariant weights summing to one over
jumps modulo $1$ and constant on $y+B_{\tau,\calC}$. Each orbit of pointings of $\tau$
then contributes $[K(\tau):K_0(\tau)]$ equal integrals by (2), with
the chosen jump translated to $0$. This restores $1/\vol(K_0(\tau))$,
so (1) recovers the coset sum with the full finite group and cancels
the factor $1/C_0^{(F)}$.

\subsection{M\"obius inversion at the minimum}\label{subsec:zero-mobius}

\paragraph{One inversion for both minima.}
Let $L$ be the lattice of $\calR$-submodules of a finite module $V$,
$N_0$ a tuple of linear operators (possibly not $\calR$-linear), and
$L_N$ its sublattice of $N_0$-stable objects. Let $I$ be the ideal
generated by $N_0$ in $\langle\calR,N_0\rangle$. Thus $I$ is spanned
by words containing a digit of $N_0$, allowing arbitrary insertions
from $\calR$. Each factor from $I$ lowers a strictly lowered
$\calR$-flag by at least one step, so such a flag forces $I$ to act
nilpotently. For instance, with $\calR=M_2(k)$ acting on $k^2$,
the digit $E_{12}$ squares to zero but $I$ contains $E_{11}=E_{12}E_{21}$. Conversely, for
nilpotent $I$ the respective M\"obius functions satisfy
\begin{equation}\label{eq:flag-inverse}
 \mu_{L_N}(U,W)=\mathbf1_{IW\subseteq U}\,\mu_L(U,W)
 \qquad (U\le W\text{ in }L_N).
\end{equation}
Indeed the right side summed in its second variable over $[U,W]$
is $\sum_{U\le X\le K}\mu_L(U,X)$ in $L$, where
$K/U=\operatorname{Ann}_{W/U}I$. The space $K$ is a submodule
because $I\calR\subseteq I$. All these $X$ are $N_0$-stable
since $N_0X\subseteq IK\subseteq U$. Also $K>U$ if $W>U$,
as the last nonzero power image $I^a(W/U)$ is killed by $I$.
This gives the defining row
sums. The same proof works for graded submodules stable under an
additional operator $T$ whenever $K$ is again such a submodule.

Inverting \eqref{eq:flag-inverse} by the finite geometric series for
a unitriangular matrix gives total weight $1$ over strictly lowered
flags from $0$ to $V$, and the sum is empty for nonnilpotent $I$.
Indeed, on stable steps $IW\subseteq U$ iff $N_0W\subseteq U$,
since every inserted word preserves $U$ and $W$ and a single
digit takes $W$ into $U$ under the latter condition. Each strict
step therefore contributes $-\mu_L(U,W)$. For the ordinary
$\calR$-submodule lattice this is equal on a semisimple quotient
to $(-1)^{\sum b_\eta-1}\prod_\eta q_\eta^{\binom{b_\eta}{2}}$
by the Gaussian binomial identity, with simple multiplicities $b_\eta$
and endomorphism field sizes $q_\eta$.

\begin{lem}[Minimum-zero contribution]\label{lem:flag-zero}
The contribution $Z_\alpha^0$ to \eqref{eq:flags} from $y$ with $\min_{\bar{\sigma}}h_y=0$ is independent of $N\ge 1$ and of the numerator of $\inv_F(\alpha)$, and satisfies $Z_\alpha^0=\delta^{-1}U_{\delta,\delta}Z_1^0$ (zero if $\delta\nmid g_R$), where $Z_1^0(R;Q)$ depends only on $(R,Q)$.
\end{lem}

\begin{proof}
Minimum zero means that $y$ preserves some vertex of $\bar\sigma$.
In fact $h_y$ vanishes in the interior of a face precisely when
$y$ preserves every lattice of that face.
Inclusion--exclusion gives each nonempty face $\tau$ preserved by $y$
the sign $(-1)^{l(\tau)-1}$. Regroup by $\tau$ as above. For
$y\in B_{\tau,\calC}$ the phase of $D_\sigma^{(F)}$ sees only
the degree-zero digits $N_0=(a,b,a',b')\in
\End_{\kappa_\delta}(V)^2\times\End_{\calR}(V)^2$ on each
grade $V$ of $\tau$. Their cosets of $R_{\tau,J}$ have common
product measure $D_\tau^{(F)}(y)=r_\calA^2 r_\calC^2$ at $\tau$.
The cofaces are refining flags strictly lowered by these digits.
Their weight $(-1)^{\sum c_j-l(\sigma)}U_{\mathbf b(\sigma)}$
factors by grade, so \eqref{eq:flag-inverse} leaves precisely the
jointly nilpotent tuples with $\calR$-insertions, each with weight one.
Averaging over $B_{\tau,\calC}/R_{\tau,\calC}$ imposes
$\tr_{V/\kappa_\delta}(Y([a,b]+[a',b']))=0$ for all
$Y\in\End_{\calR}(V)$ by trace duality. Indeed the reduced trace on degree zero is the sum
of the grade traces followed by $\Tr_{\kappa_\delta/k}$, and we
may vary $Y$ on one grade through all its $\kappa_\delta$-multiples.
If $N_{\mathbf b_j}$
counts the surviving tuples on grade $j$, the signed count is
$(-1)^{l(\tau)-1}\prod_j N_{\mathbf b_j}$. Restore pointings with
uniform weights $1/(\delta l(\tau))$. Now
$Q^{-a_0}=(Q^\delta)^{-\sum r_j^2}$, and \eqref{eq:flag-profile}
over $\kappa_\delta$ gives $g_a$ cycles of length $h_a=f_a/g_a$
with multiplicities summing to $n_a g_a/\delta$. This is the split
calculation over $\kappa_\delta$ summed over $\calB_{\delta,\delta}(R)$
with the sole extra factor $1/\delta$.
If $\delta\nmid g_R$, the slot sum is empty since
$\delta\mid n_a\gcd(f_a,\delta)$ would imply $\delta\mid n_a f_a$
for every $a$.
\end{proof}

We write $d\chi_c$ for integration against compactly supported Euler
characteristic. We use finite polyhedral subdivisions, weighting each
relatively open cell of dimension $d$ by $(-1)^d$. In particular,
for a piecewise affine map we may integrate first along its fibres.
To see this, subdivide into relatively open simplices on which the
map is affine. Each maps onto the relative interior of a polytope.
Each nonempty fibre therein is a relatively open bounded convex
polytope of dimension the difference of dimensions. The signs multiply
and the assertion follows by additivity.

\begin{lem}[Positive minima and pointing weights]\label{lem:flag-mobius}
Write $Z_\alpha^+=Z_\alpha-Z_\alpha^0$. For $\eta=h_y(\calL)>0$
let $\mu(T)$ be the bottom-to-top M\"obius number of the lattice
of graded $\calR$-submodules stable under $T=T_{\calL,y}$, with
arrows twisted across periods by $\Pi$-conjugation. Only semisimple
graded $(T,\calR)$-modules contribute. Let $\calS$ be any constructible
condition on these leading operators and $w(\calL,y;t)$ a constructible
weight depending only on $\calL,T$ and a jump $t$ modulo $1$, summing
to one over those jumps. Both data must be invariant under $H'(F)$
and simultaneous real shifts. The $\calS$-part of $Z_\alpha^+$ is
\begin{equation}\label{eq:star}
 \begin{aligned}
 Z_{\alpha,\calS}^+(N;R,Q)
 =\sum_{\mathbf b}\frac{Q^{-a_0(\mathbf b)}}{|G_{\mathbf b}|}
  \sum_{y\in\pi^{-N}R_{\sigma_{\mathbf b},\calC}/B_{\sigma_{\mathbf b},\calC}}
  &\frac{1}{I_{\sigma_{\mathbf b},\calA}(y)\,I_{\sigma_{\mathbf b},\calC}(y)}\\
  &\times\int_{\substack{\calL\in\Delta(\sigma_{\mathbf b},L_0)\\ 0<h_y(\calL)<N,\,\calS}}
  w(\calL,y;0)\,\bigl(-\mu(T_{\calL,y})\bigr)\,d\chi_c(\calL),
 \end{aligned}
\end{equation}
where $\Delta(\sigma_{\mathbf b},L_0):=\{0=x_1<x_2<\cdots<x_l<1/\delta\}$.
\end{lem}

\begin{proof}
In the unpointed integral, $h_y$ on $\bar\sigma$ is a maximum of
affine functions by the lattice inequalities. Its minimum set
$P_\sigma$ is a nonempty compact polytope. Integrate over the relative
interior $P_\sigma^\circ$ with sign $(-1)^{\dim P_\sigma}$, of total
Euler weight one. The $\calS$-part means inserting the indicator
of $\calS$ at the integration point before regrouping; for a condition
defined only on the semisimple locus, we extend its indicator by~$0$
outside that locus before regrouping (the remaining terms will receive
zero weight below). Regroup by the open face $\tau^\circ$ containing
the integration point $x$, represented by $\calL$. The cutoff there
is precisely $0<\eta=h_y(x)<N$.

A coface corresponds to decreasing refining flags $\calF$ in the
grades of $\tau$. By \eqref{eq:inc-weights} the tangent cone to
$h_y\le\eta$ consists of displacements weakly increasing along each
flag and from source to target along each nonzero block of $T$.
Their superlevel sets are the $T$-stable graded cuts of $\calF$,
forming the lattice $L_\calF$ of upper sets of the resulting preorder
after identifying blocks forced to have equal displacement. For any finite lattice the M\"obius number
is the alternating sum over subsets of atoms joining to the top, since
summing up to any nonzero element gives $(1-1)^a=0$ for its $a$
atoms. In the upper-set lattice these atoms are singleton maximal elements. Thus $\mu(L_\calF)$ vanishes unless the contracted poset is
discrete, when it is $(-1)^c$ for $c$ elements. Exactly then the
cone is linear, of dimension $c-1$ modulo translation. By convexity
this is equivalent to $x\in P_\sigma^\circ$ (linearity precludes
strict descent). Hence the signed indicator is $-\mu(L_\calF)$.

\smallskip\noindent
\emph{Translation in the phase.}
For $J=\calA,\calC$, $R_{\sigma,J}/R_{\tau,J}\subset
B_{\tau,J}/R_{\tau,J}$ consists of the digits strictly lowering
$\calF$. Fix the four digits $N_0$ as in the zero case. Their
cosets of $R_{\tau,J}$ and measures are common to all compatible
cofaces. In a pair $(z,z')$ translate $z'$ by
$u\in J_{\ge\eta}(\calL)\subset R_{\tau,J}$. Cyclicity of trace
multiplies the phase by
\[
 \psi_F\bigl(\pi^{-1}\Trd_{\calA}([y,z]u)\bigr).
\]
Changing $z$ by $R_{\tau,J}$ changes the trace by an element of
$\pi\OO_F$, since every positive-degree operator has trace zero
modulo $\pi$. The multiplier is therefore constant on the box and
pairs $[T,z_0]\in\Gr_{-\eta}(J)$ with $u_\eta\in\Gr_\eta(J)$.
This residue pairing is perfect. After the unramified splitting
of Lemma~\ref{lem:cyc}(4), each block between two grades pairs
with the reverse block by matrix trace, with unit factor $k_a$
on the multiplicity blocks of $\calC$. Perfectness descends to $k$.
Thus a nonzero commutator admits a translation with nontrivial
multiplier. Testing both partners in both pairs leaves only
$[T,N_0]=0$.

\smallskip\noindent
\emph{Two flag sums.}
Expand $-\mu(L_\calF)$ in strict chains of cuts from $0$ to $V$,
where $V$ is the sum of the grades over $[0,1/\delta)$.
A chain of $d$ steps has sign $(-1)^{d+1}$. Its cuts are
$T$-stable and must be $N_0$-stable for a compatible refinement.
Any contributing tuple generates a nilpotent ideal on each grade.
Conversely, for such a tuple and such cuts, omit repetitions in
each grade and refine independently on each successive quotient.
Here the flags need only be $\calR$-flags strictly lowered by
the digits. Their product weights sum to one by
\eqref{eq:flag-inverse}. The scalar integral of the common digit box
may depend on the tuple and $y$, but is independent of the refining
flags and cuts. Thus the signed combinatorial weight of that box is
$-\mu_{L_N}(0,V)$, now with $L$ the lattice of \emph{graded,
$T$-stable} $\calR$-submodules and $L_N$ its $N_0$-stable part.

To apply \eqref{eq:flag-inverse} again, include the grade projections
in the coefficient algebra. Then $I=\prod_i I_i$
with $I_i$ the digit ideal on grade $i$. For an arrow from
$x_i$ to $x_i-\eta=x_h+q/\delta$, identify the target with
grade $h$ by right multiplication by $\Pi^{-q}$. The resulting
map intertwines corresponding digits and transports coefficients
by the automorphism $\sigma_F^{cq}\otimes\id$ of $\calR$,
since $a\Pi^{-q}=\Pi^{-q}\sigma_F^{cq}(a)$ for $a\in L_\delta$.
Thus every word in $I_h$ applied after the arrow is the arrow
applied after a word in $I_i$. Namely, pull back each insertion by
$\sigma_F^{-cq}\otimes\id$ and keep the digits, using $[T,N_0]=0$.
This works even when the automorphism permutes simple factors,
without requiring an isomorphism between the represented ideals.
On every stable interval $U\le W$,
$\operatorname{Ann}_{W/U} I$ is therefore graded and $T$-stable.
The second inversion gives
\[
 -\mu_{L_N}(0,V)=-\mathbf1_{IV=0}\,\mu_L(0,V).
\]
Only the zero tuple survives, giving $D_\tau^{(F)}(y)$ times
$-\mu(T)$. By the atom formula the simple subobjects must span
for $\mu(T)\ne0$ (hence $\mu(T)=0$ outside the semisimple locus, so
any extension of the indicator of $\calS$ there yields the same final
sum), and then each simple of multiplicity $a$ with
endomorphism field of order $q$ contributes $(-1)^a q^{\binom a2}$.
Restore pointings with $w$ as above. Adding $B_{\tau,\calC}$ to $y$
preserves the positive leading class, giving \eqref{eq:star}.
\end{proof}

\subsection{Cyclic splitting, canonical Hensel lift, and multi-sector vanishing}\label{subsec:cyc-hensel}

We first split the division algebra while retaining its Frobenius
action. This lets us diagonalize the normalized leading operator
without changing the integral centralizers in the mass.
Let $t_0\in\{0,\dots,\delta-1\}$ satisfy $ct_0\equiv -1\pmod\delta$ ($t_0=0$ if $\delta=1$), and put $\gamma:=t_0/\delta$.

\begin{lem}[Coordinate-free cyclic splitting]\label{lem:cyc}
Set $V:=V_D\otimes_{L_\delta}\breve{F}$ ($\dim_{\breve{F}}V=s$, $\calA\otimes_F\breve{F}\xrightarrow{\sim}\End_{\breve{F}}(V)$) and define the $\sigma_F$-semilinear bijection $P:V\to V$ by $P(v\otimes\alpha):=(v\cdot\Pi^{t_0})\otimes\sigma_F(\alpha)$. For an embedding $\varphi$ of an unramified subfield of $\calA$
into $\breve F$, let $e_\varphi$ be the corresponding summand
projector on $V$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item $PZP^{-1}=(\id_{\calA}\otimes\sigma_F)(Z)$ for all $Z\in\End_{\breve{F}}(V)$, so $\calA=\End_{\breve{F}}(V)^{P\text{-}\mathrm{inv}}$, $\calC=Z_{\End_{\breve{F}}(V)}(\Lambda\otimes_F\breve{F})^{P\text{-}\mathrm{inv}}$, and $Pe_\varphi P^{-1}=e_{\sigma_F\circ\varphi}$.
\item $P^\delta=\pi^{t_0}(\id_{V_D}\otimes\sigma_F^\delta)$, so $V^{\pi^{-t_0}P^\delta=1}=V_D$. When $\delta>1$, choosing $c'>0,k_0\in\Z$ with $c't_0-k_0\delta=1$, right multiplication by $\Pi$ on $V_D$ equals $\pi^{-k_0}P^{c'}|_{V_D}$.
\item $\calL\mapsto\widetilde{\calL}$ ($\widetilde{\calL}_t:=\calL_t\otimes_{\OO_{L_\delta}}\OO_{\breve{F}}$) and $\calM\mapsto\calL$ ($\calL_t:=\calM_t\cap V_D$) are strict mutual inverses between $\Lambda_\OO$-stable right $\OO_D$-lattice functions on $V_D$ and $(\Lambda_\OO\otimes_{\OO_F}\OO_{\breve{F}})$-stable $\OO_{\breve{F}}$-lattice functions $\calM$ on $V$ obeying $\calM_{t+1}=\pi\calM_t$ and $P(\calM_t)=\calM_{t+\gamma}$.
\item With $\widetilde J=J\otimes_F\breve F$ filtered by $\widetilde{\calL}$, for all $v\in\R$ and $J=\calA,\calC$, $J_{\ge v}(\calL)=(\widetilde{J}_{\ge v})^{P\text{-}\mathrm{inv}}$ and $\widetilde{J}_{\ge v}=J_{\ge v}(\calL)\otimes_{\OO_F}\OO_{\breve{F}}$ and likewise for $>v$. In particular, for $d_t:=\dim_{\bar k}\Gr_t(\widetilde{\calL})$ one has $\dim_k\Gr_v(\calA)=\sum_{0\le t<1}d_td_{t+v}$.
\item On $\Gr(\widetilde{\calL})=\bigoplus_{t\in\R}\Gr_t(\widetilde{\calL})$ over $R_F=\bar{k}[\varpi,\varpi^{-1}]$ ($\varpi$ multiplication by $\pi$) with $\bar{\Lambda}=(\Lambda_\OO/\pi\Lambda_\OO)\otimes_k\bar{k}$: $\Aut_{\mathrm{gr}}(\Gr(\widetilde{\calL}),P,\bar{\Lambda})\cong G_{\mathbf b}$, $P$-stable graded $(\bar{\Lambda},\varpi,T)$-submodules correspond bijectively to graded $\calR$-submodules stable under the $\Pi$-twisted arrows of $T$, and every graded $(\bar{\Lambda},\varpi,P)$-isomorphism $\Gr(\widetilde{\calL}^{(1)})\xrightarrow{\sim}\Gr(\widetilde{\calL}^{(2)})$ lifts to $U\in\calC^\times$ carrying $\calL^{(1)}$ to $\calL^{(2)}$ (via the separability idempotent $e_\sep\in\Lambda_\OO\otimes_{\OO_F}\Lambda_\OO^\op$).
\end{enumerate}
\end{lem}

\begin{proof}
Since $\Pi^{t_0}a=\sigma_F^{-1}(a)\Pi^{t_0}$ for $a\in L_\delta$, $P$ is well-defined and satisfies (1)--(2) by direct evaluation. For (3), descend each lattice by $\pi^{-t_0}P^\delta$.
Indeed one can bound it between two powers of $\pi$ times a fixed
coordinate lattice. In this finite truncation its generators are
defined at a finite unramified level, where ordinary Galois descent
applies. Take the inverse image and use (2) to recover the right
$\Pi$-action (for $\delta=1$ simply use $\pi$). This preserves
inclusions and jumps. The same argument for conjugation by $P$,
which preserves each endomorphism threshold, gives (4). In (5), $\gcd(t_0,\delta)=1$ (for $\delta>1$) implies $P$-translates of the jumps in $[0,1/\delta)$ cover all jumps modulo $1$, giving $\Aut_{\mathrm{gr}}\cong G_{\mathbf b}$ and the submodule correspondence. Lifting a graded isomorphism to a chain-preserving right $\OO_D$-isomorphism $u:L_0^{(1)}\xrightarrow{\sim}L_0^{(2)}$ and projecting by the separability idempotent $e_\sep=\sum_i x_i\otimes y_i=\sum_{a,q,t}(u_{a,t}E^{(a)}_{q1})\otimes(u_{a,t}^*E^{(a)}_{1q})\in\Lambda_\OO\otimes_{\OO_F}\Lambda_\OO^\op$ (using $\Tr_{L_{f_a}/F}$-dual $\OO_F$-bases of unramified $\OO_{L_{f_a}}$) produces $U=\sum x_i u y_i\in\calC^\times$ by Nakayama's lemma.
\end{proof}

On each simple graded summand of a nonzero semisimple leading
operator $T\in\Gr_{-\eta}(\calC)$, its kernel is a subobject.
Thus $T$ is zero or invertible there, by periodicity. On an
invertible summand, translation by $-\eta$ permutes the jumps
modulo $1$, of which there are at most $s$. Hence $\eta=j/e$
in lowest terms with $1\le e\le s<P_{\rm res}$. The degree-zero
operator $S:=\varpi^jT^e$ acts in each simple endomorphism field,
so it is semisimple over $k$. Its eigenvalue orbits under
$\Frob_Q$ form the set $\calS$ of sectors, the nonzero ones
called moving. For $\OO\in\calS$ write $g_\OO\in k[X]$ for its
monic irreducible polynomial and
$\widetilde g_\OO(X)=\prod_{\lambda\in\OO}(X-[\lambda])\in\OO_F[X]$
for the polynomial of Teichm\"uller lifts ($[0]=0$).
Suppress the chain subscript on $B_J,R_J,I_J$.
Call $H_*\in\calC_{\ge-\eta}(\calL)$ a \emph{canonical lift} of $T$
if $\Gr_{-\eta}(H_*)=T$ and there are orthogonal idempotents
$e_\OO\in B_\calC$ summing to one, commuting with $H_*$ and lifting
the primary projectors $\pi_\OO\in k[S]$, such that
$e_{\{0\}}H_*=0$ if present and
$e_\OO\widetilde{g}_\OO(\pi^jH_*^e)=0$ on every moving sector
(evaluation in the corner $e_\OO B_{\calC}e_\OO$ with identity $e_\OO$).

\begin{lem}[Canonical lifts and elimination by conjugation]\label{lem:hensel}
Use the induced filtrations on all subspaces, writing $B_J=J_{\ge0}$ and $R_J=J_{>0}$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item A canonical lift $H_*\in\calC_{\ge-\eta}(\calL)$ of $T$ exists.
\item With $J':=\ker(\ad_{H_*}|_J)$ and $J'':=\im(\ad_{H_*}|_J)$ ($J=\calA,\calC$), for every $v\in\R$:
\[
 J_{\ge v}(\calL)=J'_{\ge v}(\calL)\oplus J''_{\ge v}(\calL),\qquad
 J_{>v}(\calL)=J'_{>v}(\calL)\oplus J''_{>v}(\calL),
\]
and $\ad_{H_*}:J''_{\ge v}(\calL)\xrightarrow{\sim}J''_{\ge v-\eta}(\calL)$ and $\ad_{H_*}:J''_{>v}(\calL)\xrightarrow{\sim}J''_{>v-\eta}(\calL)$ are isomorphisms.
\item Let $\Delta_J:=\sum_{0<v<\eta}\dim_k\Gr_v(J'')$ and let $0<v_1<\cdots<v_r<\eta$ be the jumps of $\calC''$ in $(0,\eta)$ with representatives for $\Gr_{v_q}(\calC'')$ chosen in sets $\Sigma_q\subset\calC''_{\ge v_q}(\calL)$. Putting $g(u_1,\dots,u_r):=(1+u_1)\cdots(1+u_r)\in 1+R_{\calC}$, the conjugation map $(u_1,\dots,u_r;y'+B_{\calC'})\mapsto g(H_*+y')g^{-1}+B_{\calC}$ bijects $\Sigma_1\times\cdots\times\Sigma_r\times(\calC'_{>-\eta}/B_{\calC'})\xrightarrow{\sim}(H_*+\calC_{>-\eta})/B_{\calC}$ with $I_J(g(H_*+y')g^{-1})=Q^{\Delta_J}I_{J'}(y')$, giving
\begin{equation}\label{eq:comp-elim}
 \sum_{y\in(H_*+\calC_{>-\eta})/B_{\calC}}\frac{1}{I_{\calA}(y)\,I_{\calC}(y)}
 =Q^{-\Delta_{\calA}}\sum_{y'\in\calC'_{>-\eta}/B_{\calC'}}\frac{1}{I_{\calA'}(y')\,I_{\calC'}(y')}.
\end{equation}
\item Any two canonical lifts of $T$ are conjugate by an element of $1+R_{\calC}$. Hence $B_{\calC'}^\times/(1+R_{\calC'})\xrightarrow{\sim}\Stab_{G_{\mathbf b}}(T)=\Aut_{\mathrm{gr}}(\Gr(\widetilde{\calL}),T,P,\bar{\Lambda})$.
\item With $a_0:=\dim_k\Gr_0(\calA)$ and $a'_0:=\dim_k\Gr_0(\calA')$, one has the collision-invariant identity
\begin{equation}\label{eq:exp-id}
 a_0+\Delta_{\calA}=a'_0+\frac{j}{e}\bigl(\dim_F\calA-\dim_F\calA'\bigr).
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
(1) Pick any lift $y_0\in\calC_{\ge-\eta}(\calL)$ of $T$ and set $z_0:=\pi^j y_0^e\in B_{\calC}$. Set $R_{z_0}=\OO_F[z_0]$ and $I=R_{z_0}\cap R_{\calC}$.
This finite $\OO_F$-algebra is $I$-adically complete. Indeed
$\pi R_{z_0}\subseteq I$, and $I/\pi R_{z_0}$ is nilpotent since
powers of $R_{\calC}$ tend to zero and $\pi R_{z_0}$ is open
in $R_{z_0}$. Its reduction modulo $I$ is
$k[S]\cong\prod_\OO k[X]/(g_\OO)$. Hensel lifting gives orthogonal
idempotents $e_\OO$ lifting the primary projectors. In the corner
$e_\OO R_{z_0}$, with identity $e_\OO$, lift $e_\OO z_0$ modulo
$e_\OO I$ to a root $\zeta_\OO$ of $\widetilde g_\OO$.
On a moving sector this root is a unit. Put
$u_\OO=\zeta_\OO^{-1}e_\OO z_0$ and take the unique $e$-th root
of $u_\OO^{-1}$ congruent to $e_\OO$ by Hensel's lemma ($P_{\rm res}>e$).
All these elements commute with $y_0$. Hence
\[
 H_*=\sum_{\OO\ne\{0\}}(e_\OO y_0)u_\OO^{-1/e},
 \qquad e_\OO\pi^jH_*^e=\zeta_\OO\quad(\OO\ne\{0\}).
\]
This preserves the leading operator, which vanishes on the zero
sector. No inverse is taken there.

(2) Pass to $K:=\breve{F}(\pi^{1/e})$ ($\varpi_K:=\pi^{1/e}$), $V_K:=V\otimes_{\breve{F}}K$, and $\calL^K_t:=\sum_{q=0}^{e-1}\varpi_K^q\widetilde{\calL}_{t-q/e}$. Then $\widetilde{H}:=\varpi_K^j H_*$ stabilizes every $\calL^K_t$ and is annihilated by $X^{\epsilon_0}\prod_{\lambda\neq 0}(X^e-[\lambda])\in\OO_K[X]$, where $\epsilon_0$ indicates the presence of the zero sector. Its distinct roots have pairwise \emph{unit} differences ($e\in\OO_F^\times$). Hence its Lagrange eigenprojectors lie in $\OO_K[\widetilde{H}]$ and split $\calA^K_{\ge v}$ integrally, with $\ad_{\widetilde{H}}$ multiplying each off-diagonal block by a unit. Keep $v(\pi)=1$ on $K$, so multiplication by $\varpi_K^j$
shifts filtration by $\eta$. The displayed sum defining
$\calL_t^K$ is direct over $\OO_{\breve F}$, with intersection
$\widetilde{\calL}_t$ on $V$. Testing on each summand gives
$\calA^K_{\ge v}\cap\calA=\calA_{\ge v}$, also for strict
thresholds. The projection onto the kernel of $\ad_{H_*}$ and
the inverse of $\ad_{H_*}$ on its image (extended by zero on the kernel) descend
as $F$-polynomials in $\ad_{H_*}$ by semisimplicity. The latter
operator over $K$ is $\varpi_K^j(\ad_{\widetilde H})^{-1}$ on
the image, hence raises the threshold by $\eta$. Both operators
preserve $\calC$, proving (2).

(3) We eliminate the complement in increasing order of filtration degree,
using the splitting and shift in (2). For $y-H_*\in\calC_{>-\eta}$
and $u\in\calC''_{\ge v}$, $v>0$,
\[
 (1+u)^{-1}y(1+u)=y+(1+u)^{-1}[y,u]
 \equiv y+[H_*,u]\pmod{\calC_{>v-\eta}} .
\]
At $v=v_q$ choose $u_q\in\Sigma_q$ by (2) to kill the
$\calC''$-component of degree $v_q-\eta$, leaving earlier
degrees unchanged. This proves surjectivity. The map is bijective
since $|\calC''_{>-\eta}/B_{\calC''}|=[R_{\calC''}:\calC''_{\ge\eta}]
=Q^{\Delta_{\calC}}=\prod_q|\Sigma_q|$.
Conjugation by $g$ preserves the filtrations, and $\ad_{y'}$
preserves both summands since $[H_*,y']=0$. For a nonzero
$z\in R_{J''}$ of degree $v$, $[H_*,z]$ has degree $v-\eta$
and $[y',z]$ has higher degree. Thus the condition that the commutator
be integral on this summand is $z\in J''_{\ge\eta}$, of index
$Q^{\Delta_J}$. On $J'$ it gives exactly $I_{J'}(y')$.
The factor $Q^{\Delta_{\calC}}$ from the representatives cancels
the corresponding index, giving \eqref{eq:comp-elim}.

(4) Continue the conjugations over all positive jumps. By
completeness their product belongs to $1+R_{\calC}$ and takes a
second canonical lift into $H_*+\calC'_{>-\eta}$. It now commutes
with $H_*$. Over $K$, multiplying both lifts by $\varpi_K^j$
gives commuting operators killed by the same split squarefree
polynomial of (2). They are simultaneously diagonalizable.
Their difference has positive filtration, hence is topologically
nilpotent by periodicity. Any nonzero eigenvalue would be a unit
by (2), so the lifts agree.
Lifting $\bar{h}\in\Stab_{G_{\mathbf b}}(T)$ to $h_0\in B_{\calC}^\times$ (Lemma~\ref{lem:cyc}(5)) and conjugating $h_0^{-1}H_*h_0$ back to $H_*$ by $g\in 1+R_{\calC}$ places $h_0 g\in B_{\calC'}^\times$. The reduction map has kernel $1+R_{\calC'}$.

(5) By (2), $\ad_{H_*}:\Gr_v(\calA'')\xrightarrow{\sim}\Gr_{v-j/e}(\calA'')$ and $\pi:\Gr_v(\calA'')\xrightarrow{\sim}\Gr_{v+1}(\calA'')$. Since $\gcd(j,e)=1$, $v\mapsto\dim_k\Gr_v(\calA'')$ is $1/e$-periodic, so summing over the $j$ intervals $[q/e,(q+1)/e)$ forming $[0,j/e)$ yields $a_0+\Delta_{\calA}-a'_0=\frac{j}{e}(\dim_F\calA-\dim_F\calA')$.
\end{proof}

\begin{lem}[Multi-sector vanishing]\label{lem:multi}
For every depth $\eta=j/e>0$ ($\gcd(j,e)=1$, $1\le j<eN$) and every sector-type $\calS$ with $|\calS|\ge 2$ (including one moving sector plus the zero sector), $Z_{\alpha,\calS,\eta}^+(N;R,Q)=0$.
\end{lem}

\begin{proof}
Choose a moving sector $\OO_1\in\calS$ and put $e_1=e_{\OO_1}$,
$e_2=1-e_1$. In \eqref{eq:star} use
$w_1(\calL,T;t)=\dim_{\bar k}\Gr_t(e_1\widetilde{\calL})/
\dim_{\breve F}(e_1V)$. The numerator sums to the denominator
over $0\le t<1$ by periodicity, counting only the first block at
shared jumps. Here $\calX_\up^{\calS}$ denotes the pairs
$(\calL\bmod\pi^\Z,H_*)$ of this type pointed at a first-block jump.
Grouping $T$ into $G_{\mathbf b}$-orbits leaves the
reciprocal stabilizer order. By Lemma~\ref{lem:hensel}(3)--(5)
we integrate over pairs $(\calL\bmod\pi^\Z,H_*)$ with
$0\in\Supp(e_1\widetilde{\calL})$, modulo $H'(F)$. Splitting
by $e_1,e_2$ decomposes $R=R^{(1)}+R^{(2)}$ with
$\delta\mid g_{R^{(i)}}$ and block centralizers $\calC_i$, giving
\[
 \calX_{\up}^{\calS}/H'(F)\cong\bigsqcup_{R=R^{(1)}+R^{(2)}}
 \Bigl(\bigl\{(\calL^{(1)},H_*^{(1)}):0\in\Supp(\calL^{(1)})\bigr\}\big/\calC_1^\times\Bigr)
 \times
 \Bigl(\bigl\{(\calL^{(2)},H_*^{(2)})\bigr\}\big/\calC_2^\times\Bigr).
\]
Here one splits each original multiplicity $n_a$ into two, retaining
the labels and dropping zero summands only after the split.
The two blocks are required to have sector sets $\{\OO_1\}$ and
$\calS\setminus\{\OO_1\}$ respectively. The second set may consist
of the zero sector alone, in which case $H_*^{(2)}=0$.
Indeed the projectors give a direct sum of integral lattice
functions, and two splittings of the same multiplicities are
conjugate by $\calC^\times$ by the classification of
$(\Lambda\otimes_F D^{\op})$-modules. Any isomorphism of pairs
respects these projectors. Conversely the direct sum reconstructs
the pair since the spectra are disjoint. Powers of $\pi$ are already
included in the raw block groups.

Translate the second block by $\calL^{(2)}[u]_t=\calL^{(2)}_{t-u}$
for $u\in\R$. This preserves periodicity and the shifts by $P$
and the filtration condition for $H_*^{(2)}$ (an exact shift on
each moving summand). It commutes with linear isomorphisms. Its stabilizer
\[
 \Lambda_{\mathrm{per}}=\{u:\exists g\in\calC_2^\times,\
 gH_*^{(2)}g^{-1}=H_*^{(2)},\ g\calL^{(2)}=\calL^{(2)}[u]\}
\]
contains $\Z$ via powers of $\pi$. Modulo $\Z$ it acts faithfully
by translations of the finite nonempty jump set, so $\Lambda_{\mathrm{per}}/\Z$
is finite cyclic. Each translation orbit is therefore a circle
$\R/\Lambda_{\mathrm{per}}$.

For clarity, the map to translation classes can be realized by
finite piecewise affine data. Keep the first block pointed. In the
second block translate any one jump modulo $1$ to zero and record
the pointed profile, the leading orbit and the remaining jump
coordinates. For a zero block record the zero operator. These data
determine the pointed pair by Lemmas~\ref{lem:cyc}(5)
and~\ref{lem:hensel}(4). They are finite labels and affine coordinates
on cells obtained by fixing the order of jumps and all incidences
under shifts by $-\eta$ and by periods. Choose the lexicographically
least record among the finitely many choices of jump, using fixed
orders on the finite labels. Comparisons impose only linear
conditions on each cell. Two pairs have the same resulting data
exactly when they differ by second-block translation up to isomorphism.
In each fibre the circle parameter is piecewise affine in the
combined jump coordinates, cutting at coincidences $t_i=t'_j+u$
modulo $1$ and retaining the endpoints as separate strata.

The integrand is constant on the entire circle. Even at collisions
the degree-zero projectors in $k[\varpi^jT^e]$ identify the
$T$-stable graded lattice of subobjects with the product of the
two block lattices. Translation preserves the periodic and semilinear
identifications within a block, hence also the product M\"obius
number. Operators commuting with $H_*$ are block diagonal by the
sector projectors. In either $\calA'$ or $\calC'$ the filtration
therefore splits, and shifting source and target together preserves
every weak and strict threshold. This fixes $a'_0$, the residual
quotient and both indices in \eqref{eq:comp-elim}, and the full
finite stabilizer in Lemma~\ref{lem:hensel}(4). The exponent
$a_0+\Delta_{\calA}$ is constant by \eqref{eq:exp-id}, and $w_1$
uses only the first block.

For example, take two split lines with $j=e=1$,
$H_*=\pi^{-1}\operatorname{diag}(1,[2])$ using the Teichm\"uller
lift of the residue of $2$, $P_{\rm res}>2$ and
jumps $0,u$ with $0\le u<1$. At $u=0$ the two off-diagonal
pieces contribute $2$ to $a_0$. Otherwise their degrees are
$u,1-u$, contributing $2$ to $\Delta_{\calA}$. The stabilizer
order $(Q-1)^2$ and M\"obius number $1$ are unchanged.

Thus the fibre integral vanishes by
$\chi_c(\R/\Lambda_{\mathrm{per}})=0$, counting open intervals
and endpoints with opposite signs.
\end{proof}

\subsection{Tame descent in a single sector}\label{subsec:single-sector}

Fix depth $\eta=j/e>0$ in lowest terms, $1\le j<eN$, and a
single moving sector $\OO\subset\bar k^\times$ of degree $b$.
Here $eb\mid s$ because $P$ cycles the $b$ eigenvalue components
of $S$, and within each component $T$ permutes jumps in cycles
of length $e$ with equal dimensions. For $\lambda\in\OO$, realize
the unramified field $F_b:=L_b$ as $F[\zeta_\OO]=
F[X]/(\widetilde g_\OO(X))\hookrightarrow\breve F$ by
$\zeta_\OO\mapsto[\lambda]$, and put
\[
 E:=F_b[H]/(H^e-\pi^{-j}\zeta_\OO),
\]
a tamely ramified degree-$eb$ extension of $F$ with ramification index $e$, residue field $\kappa_b=\F_{Q^b}$, and uniformizer $\pi_E:=\pi^{u_0}H^{v_0}$ where $eu_0-jv_0=1$ ($u_0=1,v_0=0$ if $e=1$), so $\pi=\zeta_\OO^{-v_0}\pi_E^e$ and $H=\zeta_\OO^{u_0}\pi_E^{-j}$.
Indeed $\pi_E$ satisfies the Eisenstein equation
$\pi_E^e=\pi\zeta_\OO^{v_0}$ over $F_b$ and generates the same algebra.
The centre of $\Lambda_\OO$ is finite
\'etale over $\OO_F$, so even for ramified $E/F$ we have
\[
 \Lambda'_{\OO_E}:=\OO_E\otimes_{\OO_F}\Lambda_\OO
 \cong\prod_{a=1}^r\prod_{\nu=1}^{a_a}M_{k_a}(\OO_{E_{f'_a}}),
 \qquad a_a=\gcd(f_a,b),\quad f'_a=f_a/a_a.
\]
Here $E_d/E$ is the unramified extension of degree $d$. Its occurrence
for $d=f'_a$ follows by decomposing the embeddings of $L_{f_a}$ into
orbits under the $b$-th power of Frobenius, with precisely the labels
of $\calB_{eb,b}(R)$. The different of $E/F$ is
$\mathfrak{d}_{E/F}=\pi_E^{e-1}\OO_E$ and its discriminant is
$(\pi^{b(e-1)})$ (see the Supplement). Write
$\alpha':=\operatorname{res}_{E/F}(\alpha)$, $D':=D_{\alpha'}$.
The local invariant satisfies
$\inv_E(\alpha')=eb\,\inv_F(\alpha)$ even for non-Galois $E/F$
\cite[III, \S2, (29)]{MilneCFT}, so the new order is
$\delta'=\delta/\gcd(\delta,eb)$.

\begin{lem}[Tame nonsplit single-sector integral equivalence]\label{lem:D-nonsplit}
Take $\delta\mid g_R$. In the action on a module we write
$\Lambda'_{\OO_E}$ and $\Lambda'=E\otimes_{\OO_E}\Lambda'_{\OO_E}$
for the images, omitting factors of multiplicity zero. Downstairs
notation refers to the data of $R_\beta$ over $E$. In particular
$V'_{D'}=(D')^{s'/\delta'}$ for $s'=s/(eb)$ whenever an embedding exists.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item \emph{(Embedding classification)} $\calC^\times$-conjugacy classes of $F$-algebra embeddings $\iota:E\hookrightarrow\calC$ biject with $\beta=(t_{a,\nu})\in\calB_{eb,b}(R)$ satisfying $\delta'\mid f'_a t_{a,\nu}$ for all $a,\nu$. For each such $\beta$, fix a representative $\iota_\beta:E\hookrightarrow\calC$ ($H_*:=\iota_\beta(H)$, $\calA'=Z_{\calA}(E)$, $\calC'=Z_{\calC}(E)$); then $\delta'\mid s'$ and there is an $E$-algebra isomorphism $\phi:(\calA',\Lambda')\xrightarrow{\sim}(\End_{D'}(V'_{D'}),\Lambda'_{\down})$ mapping $\Lambda'_{\OO_E}\xrightarrow{\sim}\Lambda'_{\OO_E,\down}$ and $\calC'\xrightarrow{\sim}\calC'_{\down}$.
\item \emph{(Skolem--Noether Frobenius intertwining)} Under $V=\bigoplus_{r=0}^{b-1}V^{(r)}$ ($V^{(r)}=e_{\lambda^{Q^r}}V$), $V^{(0)}=e_\lambda V$ is an $s'$-dimensional $\breve{E}$-vector space ($\breve{E}=\breve{F}(\pi_E)$, Frobenius $\sigma_E=\sigma_F^b\otimes\id_E$). Putting $\gamma_E:=eb\gamma$, $m_E:=\lfloor\gamma_E\rfloor$, $t'_0:=\delta'(\gamma_E-m_E)\in\{0,\dots,\delta'-1\}$, and $\widetilde{P}_E:=\pi_E^{-m_E}P^b|_{V^{(0)}}$, there exists a $\breve{E}$-linear isomorphism $\theta:V^{(0)}\xrightarrow{\sim}V'_{\breve{E}}$ (for the downstairs splitting $(V'_{\breve{E}},P_{D'})$ of Lemma~\ref{lem:cyc} over~$E$) obeying $\theta Z\theta^{-1}=\phi_{\breve{E}}(Z)$ ($\forall Z\in\calA'\otimes_E\breve{E}$) and $\theta\circ\widetilde{P}_E=P_{D'}\circ\theta$.
\item \emph{(Mutual-inverse lattice-function bijections)} Let $\mathfrak{L}_{\up}(\iota_\beta):=\{\calL:H_*(\calL_t)=\calL_{t-j/e}\ \forall t\}$ and let $\mathfrak{L}_{\down}(\beta)$ be the set of $\Lambda'_{\OO_E}$-stable right $\OO_{D'}$-lattice functions on $V'_{D'}$. Then
\[
 \Phi(\calL)_\tau:=\theta\bigl(e_\lambda\widetilde{\calL}_{\tau/e}\bigr)^{\pi_E^{-t'_0}P_{D'}^{\delta'}=1},\qquad
 \Psi(\calL')_t:=\Biggl(\bigoplus_{r=0}^{b-1}P^r\bigl(\theta^{-1}(\calL'_{e(t-r\gamma)}\otimes_{\OO_{E_{\delta'}}}\OO_{\breve{E}})\bigr)\Biggr)^{\pi^{-t_0}P^\delta=1}
\]
are strict mutual-inverse $\calC'^\times$-equivariant bijections $\Phi:\mathfrak{L}_{\up}(\iota_\beta)\rightleftarrows\mathfrak{L}_{\down}(\beta):\Psi$.
\item \emph{(Filtration scaling, cutoff, indices, and M\"obius transport)} For $\calL'=\Phi(\calL)$ with downstairs profile $\mathbf b'$: $\phi(\calA'_{\ge v}(\calL))=(\calA'_{\down})_{\ge ev}(\calL')$ and $\phi(\calC'_{\ge v}(\calL))=(\calC'_{\down})_{\ge ev}(\calL')$ for every $v\in\R$ (and likewise for $>v$); hence $\phi(B_{J'})=B_{J'_{\down}}$, $\phi(R_{J'})=R_{J'_{\down}}$, $\calC'_{>-j/e}/B_{\calC'}\xrightarrow{\sim}\pi_E^{-j}R_{\calC'_{\down}}/B_{\calC'_{\down}}$, $I_{J'}(y')=I_{J'_{\down}}(\phi(y'))$, $a'_0=b\cdot a_0^{\down}(\mathbf b')$, $B_{\calC'}^\times/(1+R_{\calC'})\xrightarrow{\sim}G_{\mathbf b'}$, and $\mu(T)=(-1)^{\sum c'_q}U_{\mathbf b'}$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) An embedding $\iota:E\hookrightarrow\calC$ makes $V_D$ a module over
\[
 (E\otimes_F\Lambda)\otimes_F D^{\op}
 \cong\prod_{a,\nu}M_{k_a}(E_{f'_a}\otimes_E M_{\delta/\delta'}((D')^{\op})).
\]
The algebra in a first diagonal corner has degree $\delta$ over
$E_{f'_a}$ and index $\delta'/\gcd(\delta',f'_a)$ by restriction.
Its simple module thus has dimension
$\delta\delta'/\gcd(\delta',f'_a)$ over that field. Consequently
the possible $E$-dimensions of $e_{a,\nu,1}V_D$, where $e_{a,\nu,1}$
is the first diagonal matrix unit, are exactly
$\delta f'_a t_{a,\nu}$ with $\delta'\mid f'_a t_{a,\nu}$.
On summing and restricting scalars to $F$ one obtains
$eb\sum_\nu\delta f'_a t_{a,\nu}=\delta f_a n_a$, hence
$\sum_\nu t_{a,\nu}=n_a a_a/(eb)$, matching $\calB_{eb,b}(R)$.
Conversely these multiplicities recover the prescribed
$\Lambda$-action upon restriction, up to a right $D$-linear
isomorphism. Two such extensions are thus equivalent exactly up to
$\calC^\times$. By the double centralizer theorem $\calA'$ has
degree $s'$ over $E$ and class $\alpha'$. Its named matrix factors
of $\Lambda'$ have the indicated multiplicities. Conjugating the
factor idempotents and then applying Skolem--Noether in each corner
matches the two actions of the same abstract $\Lambda'$ pointwise
under $\phi$, hence also their images of $\Lambda'_{\OO_E}$.

(2) The $F_b$-projectors are cyclically permuted by $P$, giving
$\dim_{\breve E}V^{(0)}=s/(be)$. Since restriction multiplies
invariants by $eb$, $t'_0/\delta'\equiv eb\gamma\equiv
-\inv_E(\alpha')\pmod\Z$ as in Lemma~\ref{lem:cyc}. Choose $\theta_0$ inducing
$\phi_{\breve E}$ by Skolem--Noether. As both Frobenius maps induce
coefficient Frobenius on the same $E$-form,
$\theta_0\widetilde P_E\theta_0^{-1}=c_*P_{D'}$ for a scalar $c_*$.
Both maps have twist $\sigma_E$.

For any invertible $\sigma_E^r$-semilinear map $S$ ($r\in\Z$)
on either space let $\ell(S)=v_E(\det S_{\rm lin})/s'$,
where $S_{\rm lin}$ is its coefficient matrix and $v_E(\pi_E)=1$. Frobenius
preserves valuations, so $\ell$ is basis-independent, additive
under composition and zero on full lattice automorphisms.
By Lemma~\ref{lem:cyc}(2), $\pi^{-bt_0}P^{b\delta}$ fixes the
ambient coordinate lattice, hence also the $\OO_{\breve E}$-span
of its intersection with $V^{(0)}$, a full lattice. Thus
\[
 \ell(\widetilde P_E)=\delta^{-1}v_E(\pi_E^{-\delta m_E}\pi^{bt_0})
 =eb\gamma-m_E=t'_0/\delta'=\ell(P_{D'}),
\]
using the same cyclic formula downstairs. Here $P^b$ returns the selected
summand to itself and fixes $\pi_E$ as a scalar, so
$(\widetilde P_E)^\delta=\pi_E^{-\delta m_E}P^{b\delta}$ and
$v_E(\pi)=e$. Hence $v_E(c_*)=0$.
Lift a solution of $\sigma_E(\mu)/\mu=c_*$ in $\OO_{\breve E}^\times$
by solving $\bar\mu^{Q^b-1}=\bar c_*$ and successively $x^{Q^b}-x=a$ over
$\bar k$ at each higher digit. Completeness gives $\mu$, and
$\theta=\mu\theta_0$ intertwines Frobenius.

(3) For a canonical lift the inclusions $H_*\calL_t\subseteq
\calL_{t-j/e}$ are equalities since $H_*^e=\pi^{-j}\zeta_\OO$
and $\zeta_\OO$ preserves the lattices invertibly.
On $V^{(0)}$, the relation $\pi_E=\pi^{u_0}H_*^{v_0}$
shifts the restricted function by $1/e$ and makes its lattices
$\OO_{\breve E}$-modules. Reindexing by $\tau=et$ gives shifts
$1$ and $t'_0/\delta'$ for $\pi_E$ and $P_{D'}$, respectively;
Lemma~\ref{lem:cyc}(3) over $E$ gives $\Phi$.

Conversely, for $M_\tau=\theta^{-1}\widetilde{\calL}'_\tau$ we
have $P^bM_\tau=M_{\tau+eb\gamma}$. Hence its translates
$P^rM_{e(t-r\gamma)}$ form a cyclically compatible tuple for $P$,
including the last-to-first transition. Multiplication by $\pi$
and $H_*$ gives shifts $1$ and $-j/e$ in $t$, on every summand
since both commute with $P$. The integral $\Lambda$-action is
transported by the same cycle. Lemma~\ref{lem:cyc}(3) over $F$
descends the tuple, giving $\Psi$; taking the selected summand
and reconstructing by the cycle are inverse operations.

(4) Commutation with $P$ reduces the filtration condition
for $Z\in\calA'$ to the condition on the $\lambda$-summand,
where replacing $t$ by $\tau=et$ multiplies every threshold by
$e$. The implication holds for strict thresholds as well
because the reindexing preserves right limits. In particular,
the strict cutoff $>-j/e$ upstairs becomes $>-j$ downstairs,
which is equivalent to membership in $\pi_E^{-j}R_{\calC'_{\down}}$.
The isomorphism
matches both radical lattices and the sets of $z$ in them
satisfying $[y',z]\in B_{J'}$, so the two indices are
equal as cardinalities, independently of Haar measures.
It also matches the entire unit quotient modulo the radical.
The grade-zero dimension over $\kappa_1$ is $b$ times the
downstairs dimension over $\kappa_b$.

For the subobject assertion, the spectral projectors for
$\varpi^jT^e$ split every stable graded subobject into its
eigenvalue components over $\bar k$. The operator $P$
transports these components cyclically. On any such subobject
$T$ is invertible, since it is injective and the sum of the
grades modulo $\varpi$-periodicity is finite dimensional. Thus
negative powers of $T$ are allowed. On the selected
component the graded operator $\varpi^{u_0}T^{v_0}$ is
invertible and shifts by $1/e$; it is multiplication by
$\varpi_E$ after the reindexing. Conversely $T$ on this
component is the scalar $\lambda^{u_0}$ times
$\varpi_E^{-j}$, and $P^b$ becomes the normalized downstairs
Frobenius followed by multiplication by $\varpi_E^{m_E}$.
Thus the single-component description preserves all the
periodic stability conditions in both directions. By
Lemma~\ref{lem:cyc}(5) over $E$ the subobject lattice
is the product of the downstairs residue subspace lattices,
giving $\mu(T)=(-1)^{\sum c'_q}U_{\mathbf b'}$. Conversely, every
downstairs lattice function gives a semisimple leading module,
since each downstairs residue submodule admits a complement.
\end{proof}

Set $\widetilde{\mathfrak{L}}_{\up,0}(\iota_\beta):=\{\calL\in\mathfrak{L}_{\up}(\iota_\beta):0\in\Supp(e_\lambda\widetilde{\calL})\}$, $\widetilde{\mathfrak{L}}_{\down,0}(\beta):=\{\calL'\in\mathfrak{L}_{\down}(\beta):0\in\Supp(\calL')\}$, and $\calX_{\up}^{\{\OO\}}:=\{(\calL\bmod\pi^\Z,H_*):H_*\text{ canonical lift of type }\{\OO\},\;0\in\Supp(e_\lambda\widetilde{\calL})\}$.

\begin{prop}[Orbit sets, projective stabilizers and finite groups]\label{prop:seam-groupoid}
Under $\Phi:\widetilde{\mathfrak{L}}_{\up,0}(\iota_\beta)\rightleftarrows\widetilde{\mathfrak{L}}_{\down,0}(\beta):\Psi$:
\begin{enumerate}[leftmargin=1.8em,nosep]
\item \emph{(Raw lattice-function groupoids)} $\Stab_{\calC'^\times}(\calL)=B_{\calC'}(\calL)^\times\xrightarrow[\sim]{\phi}B_{\calC'_{\down}}(\calL')^\times=\Stab_{\calC'^\times_{\down}}(\calL')$, so $[\widetilde{\mathfrak{L}}_{\up,0}(\iota_\beta)/\calC'^\times]\xrightarrow{\sim}[\widetilde{\mathfrak{L}}_{\down,0}(\beta)/\calC'^\times_{\down}]$ is an equivalence of raw action groupoids.
\item \emph{(Orbit sets, fibre size~$1$)} Passing to $H'_F=\calC'^\times/F^\times$ on $\pi^\Z$-classes and $H'_E=\calC'^\times_{\down}/E^\times$ on $\pi_E^\Z$-classes yields an exact bijection of orbit sets ($\pi_0$, fibre size~$1$):
\begin{equation}\label{eq:orbit-set-bij}
 \calX_{\up}^{\{\OO\}}/H'(F)
 \xrightarrow{\;\sim\;}\bigsqcup_\beta\widetilde{\mathfrak{L}}_{\up,0}(\iota_\beta)/\calC'^\times
 \xrightarrow[\;\sim\;]{\;\Phi\;}\bigsqcup_\beta\widetilde{\mathfrak{L}}_{\down,0}(\beta)/\calC'^\times_{\down}
 =\bigsqcup_\beta\bigsqcup_{\mathbf b'}\Delta'(\sigma'_{\mathbf b'},L'_0),
\end{equation}
where the central scalar action on the $\pi^\Z$-classes factors through
$E^\times/(F^\times\OO_E^\times)\cong \Z/e\Z$ via $v_E$. This effective
cyclic action is free, with the $e$ translates of each class mapping
to one $\pi_E^\Z$-class downstairs. We do not identify it with a
subgroup of $H'_F$.
\item \emph{(Projective stabilizers)} For the two projective actions
in (2) the stabilizers are respectively $B_{\calC'}^\times/\OO_F^\times$
and $B_{\calC'_{\down}}^\times/\OO_E^\times$. The induced map between
them is onto with compact kernel $\calK_{E/F}:=\OO_E^\times/\OO_F^\times$
in the exact sequence
\begin{equation}\label{eq:unit-kernel}
 1\longrightarrow\frac{1+\pi_E\OO_E}{1+\pi\OO_F}
  \longrightarrow\frac{\OO_E^\times}{\OO_F^\times}
  \longrightarrow\frac{\kappa_b^\times}{\kappa_1^\times}
  \longrightarrow 1.
\end{equation}
The reduction quotient has size $(Q^b-1)/(Q-1)$ and the principal
unit kernel is pro-$P_{\rm res}$ of $F$-dimension $eb-1$. For
$eb>1$ the resulting comparison is not an equivalence of
groupoids with $p$-adic analytic stabilizers, since their dimensions
differ by $eb-1$.
\item \emph{(Full finite groups)} Summing over the orbit of $T$ in
\eqref{eq:star} replaces $1/|G_{\mathbf b}|$ by
$1/|\Stab_{G_{\mathbf b}}(T)|$. Lemmas~\ref{lem:hensel}(4)
and~\ref{lem:D-nonsplit}(4) give
\[
 \Stab_{G_{\mathbf b}}(T)\xleftarrow{\;\sim\;}\frac{B_{\calC'}^\times}{1+R_{\calC'}}\xrightarrow[\;\sim\;]{\;\phi\;}\frac{B_{\calC'_{\down}}^\times}{1+R_{\calC'_{\down}}}=G_{\mathbf b'}.
\]
Hence no correction factor from $\calK_{E/F}$ enters $Z_\alpha$ (the conversion to the dimension-normalized masses $M_{R,\alpha}$ introduces the reciprocal residue-unit index $(Q-1)/(Q^b-1)$ exactly once in $V^{(r)}_{d,b}(Q)$).
\end{enumerate}
\end{prop}

\begin{proof}
The centralizer of the named lift $H_*$ is $\calC'^\times$,
since $E=F[H_*]$. By equivariance the raw orbit and stabilizer
computations are the same on both sides. On this common pointed
lattice-function space the scalar action of $E^\times$ is translation
of the parameter by $v_E(\cdot)/e$ in upstairs units. The $1/e$-periodicity of the selected jumps preserves the pointing. A
nonzero translation cannot fix a lattice function: monotonicity
would make it constant, contrary to
$\calL_{t+1}=\calL_t\pi$. Thus there are exactly $e$ shifts modulo
$\pi^\Z$, with units acting trivially. Both projective orbit sets equal
the raw $\calC'^\times$-orbit set.

More generally, for $L=F$ or $E$, a raw group element fixing a class
modulo powers of $\pi_L$ is a product of a power of $\pi_L$ and
an element of the raw stabilizer. Its projective stabilizer is
therefore $B_{\calC'}^\times/\OO_L^\times$ (using $\phi$ over $E$).
This yields \eqref{eq:unit-kernel} by reduction. The raw stabilizers
are open in $\calC'^\times$, so quotienting lowers their $F$-dimension
by $1$ upstairs and $eb$ downstairs.
Part~(4) follows by orbit--stabilizer with the full finite quotient.
\end{proof}

\begin{thm}[Single-sector weighted-mass descent with exact coefficient $i_b(Q)/e$]\label{thm:flag-descent}
For $N\ge1$, every marked row $R$ of weighted size $s\le m$, every characteristic-$0$ local field $F$ of residue cardinality $Q$ ($P_{\rm res}>m$), and every $\alpha\in\Br(F)[s]$ of exact order $\delta\mid s$:
\begin{equation}\label{eq:descent}
 Z_\alpha(N;R,Q)=Z_\alpha^0(R;Q)+\sum_{eb\mid s}\frac{i_b(Q)}{e}
 \sum_{\substack{1\le j<eN\\ (j,e)=1}}
 Q^{-(j/e)(s^2-s^2/(eb))}\,\bigl(U_{eb,b}Z_{\delta'}\bigr)(j;R,Q),
\end{equation}
where $\delta':=\delta/\gcd(\delta,eb)$ and $Z_{\delta'}(j)$ is evaluated over residue size $Q^b$. In particular, for fixed $N$ the sum depends only on $(R,Q,\delta)$, independently of the local field and invariant numerator. Write it as $Z_\delta(N;R,Q)$ and the corresponding mass as $M_{R,\delta}(Q)$. For arbitrary marked rows Proposition~\ref{prop:mobius} gives convergence of the normalized limit, which inherits this independence.
\end{thm}

\begin{proof}
If $\delta\nmid g_R$, $Z_\alpha=Z_\alpha^0=0$. A contributing
$\beta$ would satisfy $\delta'\mid f'_at_{a,\nu}$ for every
$a,\nu$. Summing over $\nu$ gives $\delta'\mid n_af_a/(eb)$,
hence $\operatorname{lcm}(eb,\delta)\mid n_af_a$, a contradiction.

For $\delta\mid g_R$, Lemma~\ref{lem:multi} leaves single moving
orbits $\OO$ of degree $b$ at depths $\eta=j/e$. Fix $\lambda\in\OO$.
A canonical lift generates $E$ as in Lemma~\ref{lem:D-nonsplit}(1).
Insert
$w_\lambda(\calL,T;t):=\dim_{\bar k}(e_\lambda\Gr_t(\widetilde{\calL}))/(es')$
in \eqref{eq:star}. The projector on the graded space is determined
by the eigenvalue of $\varpi^jT^e$, hence this weight is invariant
under conjugation. Its numerator sums over one period to
$\dim_{\breve F}V^{(0)}=es'$ by part~(2) of that lemma.

For fixed profile $\mathbf b$ the finite coset set in \eqref{eq:star}
cuts $\Delta(\sigma_{\mathbf b},L_0)$ by affine hyperplanes into
relatively open cells with constant admissible $y$'s at the given
depth and type, and constant $T,w_\lambda,-\mu(T)$ for each.
Exchange the finite coset sum with Euler integration and group
$T$ into $G_{\mathbf b}$-orbits $[T]$. The contributing triples
$(\mathbf b,\calL,[T])$ have $0\in\Supp(e_\lambda\widetilde{\calL})$
and form $\calU_\up\cong\calX_\up^{\{\OO\}}/H'(F)$. By
Proposition~\ref{prop:seam-groupoid}(4) and
Lemma~\ref{lem:hensel}(3)--(5) the integrand is
\[
 F_{\up}(\calL,[T])
 =w_\lambda(\calL,T;0)\,\frac{-\mu(T)}{|B_{\calC'}^\times/(1+R_{\calC'})|}\,
  Q^{-a'_0(\calL,H_*)-\frac{j}{e}(s^2-s^2/(eb))}
  \sum_{y'\in\calC'_{>-j/e}/B_{\calC'}}\frac{1}{I_{\calA'}(y')\,I_{\calC'}(y')}.
\]

Here $\dim_F\calA'=[E:F](s')^2=s^2/(eb)$, since $s=ebs'$.
In particular the exponent contributed by the change of algebra
has integral magnitude
\[
 \frac{j}{e}\bigl(s^2-s^2/(eb)\bigr)=jb(eb-1)(s')^2.
\]
The separate factor $1/e$ below comes from the pointing weight.

By Proposition~\ref{prop:seam-groupoid}(2), $\Phi$ identifies
$\calU_{\up}$ with the disjoint union of the pointed downstairs
simplices. This is a piecewise affine identification. Indeed,
$\Psi$ places each downstairs jump $\tau_q$ at the translates
$\tau_q/e+r\gamma+k/(e\delta')$ modulo $\delta^{-1}\Z$
($0\le r<b$, $k\in\Z$).
Cut a downstairs simplex wherever two translated jumps coincide
modulo $\delta^{-1}\Z$, including coincidence with the marked jump
$0$. Only finitely many cuts occur. On a relatively open cell
$C_q$, all residues, orders, and coincidences are given by fixed
affine formulas in fixed slots. The shift $-j/e$ permutes
the offsets by $k\mapsto k-j\delta'$. Thus the upstairs chain,
profile and leading orbit $[T]$ are fixed, and one conjugator to
the chosen representative serves on the entire cell. To invert
this map use the selected summand: if $x_{i(m)}$ is the residue of
$\tau_m/e$ and $k_m=\lfloor\delta\tau_m/e\rfloor$ on the cell, then
\begin{equation}\label{eq:collision-affine}
 \tau_m=e\!\left(x_{i(m)}+\frac{k_m}{\delta}\right).
\end{equation}
Thus each cell, including its possible lower-dimensional collision
strata treated as separate cells, has the same compactly supported
Euler characteristic as its image; the images partition $\calU_{\up}$.

With $w_{\down}(\calL';\tau):=\dim_{\bar{k}}\Gr_\tau(\widetilde{\calL}')/s'$, $e_\lambda\Gr_0(\widetilde{\calL})=\Gr_0(\widetilde{\calL}')$ yields $w_\lambda(\calL,T;0)=\frac{1}{e}w_{\down}(\mathbf b';0)$. By Lemma~\ref{lem:D-nonsplit}(4) and Proposition~\ref{prop:seam-groupoid}(4), $F_{\up}$ is constant across all cells $\Psi(C_q)$ of $\Delta'(\sigma'_{\mathbf b'},L'_0)$ and equals
\[
 \begin{aligned}
 F_{\down}(\beta,\mathbf b')
 =\frac{1}{e}Q^{-\frac{j}{e}(s^2-s^2/(eb))}\,w_{\down}(\mathbf b';0)\,&
  \frac{-(-1)^{\sum c'_m}U_{\mathbf b'}}{|G_{\mathbf b'}|}\,(Q^b)^{-a_0^{\down}(\mathbf b')}\\
  &\times\sum_{y''\in\pi_E^{-j}R_{\calC'_{\down}}/B_{\calC'_{\down}}}
  \frac{1}{I_{\calA'_{\down}}(y'')\,I_{\calC'_{\down}}(y'')}.
 \end{aligned}
\]
Summing $\chi_c(\Psi(C_q))=\chi_c(C_q)$ gives $\chi_c(\Delta'(\sigma'_{\mathbf b'},L'_0))=(-1)^{l'-1}$, converting $-(-1)^{\sum c'_m}U_{\mathbf b'}$ into $(-1)^{\sum c'_m-l'}U_{\mathbf b'}$. Every other factor depends only on the unpointed orbit $[\sigma']$, and Lemma~\ref{lem:haar-weight}(2) over~$E$ gives the algebraic weight reversal
\[
 \sum_{\mathbf b'\text{ rep. }[\sigma']}w_{\down}(\mathbf b';0)
 =\frac{1}{|Q(\sigma')|}\sum_{r=0}^{\delta' l'-1}\frac{\dim_{\kappa_{b\delta'}}(L'_r/L'_{r+1})}{s'}
 =\frac{1}{|Q(\sigma')|}
 =\sum_{\mathbf b'\text{ rep. }[\sigma']}\frac{1}{\delta' l'},
\]
yielding
\[
 Z_{\alpha,\OO,j/e}^+(N;R,Q)=
 \frac{1}{e}Q^{-\frac{j}{e}(s^2-s^2/(eb))}
 \sum_{\beta\in\calB_{eb,b}(R)}Z_{\alpha'}(j;R_\beta,Q^b).
\]
The sum includes zero terms when an embedding is impossible.
The scalar shifts of Proposition~\ref{prop:seam-groupoid}(2) have
already been identified on the orbit set. The displayed factor
$1/e$ comes solely from the pointing weight.

We now induct simultaneously over all such local fields and marked
rows in lexicographic order on $(s,N)$. Write $x=eb$. Every step has
\[
 (s,\delta,Q,N)\longmapsto
 (s/x,\delta/\gcd(\delta,x),Q^b,j),\qquad 1\le j<eN .
\]
The new order divides $s/x$ since $\operatorname{lcm}(\delta,x)\mid s$.
The residue characteristic is unchanged, so the arguments above
apply over $E$, with a character of conductor $\OO_E$ if needed.
If $x>1$ the size decreases even when $j>N$. If $x=1$, then $j<N$.
There is no positive-depth step at $(1,1)$.
Together with Lemma~\ref{lem:flag-zero}, this proves independence
of the local field and of the numerator of its Brauer invariant.
In particular the displayed contribution depends on $\OO$ only
through $b$. The identity $Q^b-1=\sum_{h\mid b}h i_h(Q)$ counts
the nonzero elements of $\kappa_b$ by their exact degrees.
Thus summing over the $i_b(Q)$ orbits of degree~$b$ proves
\eqref{eq:descent} for arbitrary descent length.
\end{proof}

\section{M\"obius convolution, period matrices and global transfer}\label{sec:mobius}

\subsection{M\"obius convolution over squarefree auxiliary divisors}\label{subsec:mobius-row}

First take a size bound $m$ and any non-archimedean characteristic-zero local
field of residue cardinality $Q$ and residue characteristic $>m$.
Theorem~\ref{thm:flag-descent} gives finite sums depending on the
order of the Brauer class, the marked row and $Q$ alone, even for
rows arising recursively over ramified extensions. The conversion
to a count on the moduli spaces will use the original unramified fields
in Subsection~\ref{subsec:global-master}.
For a marked row $R'$ of size $r$, write $M_{R',c}(Q)$ for the normalized
limit in \eqref{eq:H1-alpha} at order $c\mid r$, and put
$L_r(R';Q):=\sum_{c\mid r}\mu(c)M_{R',c}(Q)$.

\begin{prop}[M\"obius row convolution]\label{prop:mobius}
Let $R$ have size $m$ and let $\operatorname{char}\F_Q>m$.
The limits defining the masses exist for every such row.
For $d\mid m$, $r=m/d$ and $b\mid d$, the function $F^r_{d,b}(N;t)$
of \eqref{eq:F-rec} has a unique finite expansion
$\sum_{a\le1}z^{(r)}_{d,b,a}(t)t^{a(N-1)}$ with integer exponents
and coefficients in $\Q(t)$ regular for real $t>1$. The masses satisfy
\begin{align}
 d\sum_{c\mid(m/d)}\mu(c)\,M_{R,cd}(Q)
 &=\sum_{b\mid d}V^{(m/d)}_{d,b}(Q)\,\bigl(U_{d,b}L_{m/d}\bigr)(R;Q),\label{eq:MC-d}\\
 \sum_{a\mid m}\bigl(\varphi(a)-\mu(a)\bigr)\,M_{R,a}(Q)
 &=\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}V^{(m/d)}_{d,b}(Q)\,\bigl(U_{d,b}L_{m/d}\bigr)(R;Q).\label{eq:MC-tot}
\end{align}
\end{prop}

\begin{proof}
\emph{The finite expansion.}
This part uses only \eqref{eq:F-rec}. Put $s=dr$ and induct on $d$
starting with $F^r_{1,1}(N;t)=t^{N-1}$.
For $d>1$ abbreviate $F_N=F^r_{d,b}(N;t)$ and write $x=eh$.
In $F_{N+1}-F_N$ the $x=1$ term is $(t-1)F_N$.
For $x>1$, the new indices are $j=eN+l$ with $0\le l<e$ and $(l,e)=1$.
A lower exponent $a\le1$ gives $g=xa-s^2(1-1/x)$, divisible by $x$
since $x\mid s$, and $g\le 2x-x^2\le0$.
Thus $F_{N+1}-tF_N=\sum_{g\le0}c_g(t)t^{gN}$ with
\begin{equation}\label{eq:forcing}
 c_g(t)=\sum_{\substack{h\mid b,\ e\mid(d/b),\ x=eh>1\\ a\le1:\ xa-s^2(1-1/x)=g}}
 \frac{i_h(t)}{e}\,z^{(r)}_{d/x,b/h,a}(t^h)
 \sum_{\substack{0\le l<e\\(l,e)=1}}t^{lg/e-ha}.
\end{equation}
Writing $z_a=z^{(r)}_{d,b,a}(t)$, this gives
$z_g=c_g(t)/(1-t^{1-g})$ for $g\le0$ and $z_1=F_1-\sum_{g\le0}z_g$.
All contributions with the same $g$ enter a single $c_g$.
None has the homogeneous exponent $1$. Distinct exponentials
are linearly independent by the Vandermonde determinant.
These coefficients are regular for real $t>1$ by induction, and there
$t^{1-N}F^r_{d,b}(N;t)\to z^{(r)}_{d,b,1}(t)$.

\emph{Convolution.}
At size $s=dr$, define
$\widetilde\Delta_d(N):=\sum_{c\mid r}\mu(c)Z_{cd}(N)$ and
$D_r:=\sum_{c\mid r}\mu(c)Z_c^0$ at size $r$, suppressing row and field
arguments. Substitute \eqref{eq:descent} with $x=eh\mid s$.
If $x\nmid d$, choose a prime $\ell$ with $v_\ell(x)>v_\ell(d)$.
Then $\ell\mid r$.
For fixed $e,h,j$, the factor outside the smaller $Z$ and the
operator $U_{x,h}$ are independent of $c$. Only the auxiliary divisor
$c\mid r$ with $\mu(c)\ne0$ is restricted to be squarefree (never $m$,
$d$, or $r$); pair those squarefree $c\mid r$ by toggling $\ell$.
The index $cd/\gcd(cd,x)$ has $\ell$-adic valuation zero on both
sides and all other valuations agree. Hence the terms cancel by
opposite M\"obius signs, even if $\ell^2\mid r$ or $\ell\mid d$.

For $x\mid d$ the index is $c(d/x)$, giving
$U_{x,h}\widetilde\Delta_{d/x}(j)$ after summation.
The minimum-zero term is
\[
 \sum_{c\mid r}\frac{\mu(c)}{cd} U_{cd,cd} Z_1^0
 =\frac{1}{d}U_{d,d}\left(\sum_{c\mid r}\mu(c) Z_c^0\right)
 =\frac{1}{d}U_{d,d}D_r
\]
by Lemma~\ref{lem:flag-zero} and \eqref{eq:U-comp}. Thus
$\widetilde\Delta_1(N)=D_r+(Q-1)\sum_{1\le j<N}\widetilde\Delta_1(j)
=Q^{N-1}D_r$, and induction on $(d,N)$ gives
\[
 \widetilde\Delta_d(N)=\sum_{b\mid d}F^r_{d,b}(N;Q)\,U_{d,b}D_r.
\]
Indeed, $U_{x,h}U_{d/x,b/h}=U_{d,b}$ by \eqref{eq:U-comp}.
For a fixed final $b$, the conditions $h\mid b$ and $b/h\mid d/x$
are exactly $h\mid b$, $e\mid d/b$. The factor on the smaller row
is evaluated at $Q^h$, as in \eqref{eq:F-rec}. If $x=1$, then
$j<N$, and otherwise $d/x<d$, regardless of $j$.

Consequently each $Q^{1-N}\widetilde\Delta_d(N)$ converges,
as does $Q^{1-N}Z_d(N)$ by inversion
$Z_d(N)=\sum_{c\mid r}\widetilde\Delta_{cd}(N)$ at fixed size $s$.
For $d=1$ the normalization in \eqref{eq:H1-alpha} gives
$L_r=(Q-1)Q^{r^2}D_r$. Multiply the expansion of $\widetilde\Delta_d$
by $d(Q-1)Q^{s^2+1-N}$ and pass to the limit, using this last identity
at $Q^b$ inside $U_{d,b}$. In particular the normalized coefficient is
\[
 \frac{d(Q-1)Q^{s^2}}{(Q^b-1)Q^{br^2}}\,z^{(r)}_{d,b,1}(Q).
\]
The factor $(Q-1)/(Q^b-1)$ occurs here just once, after descent
with the full finite stabilizers in Proposition~\ref{prop:seam-groupoid}(4).
Formula~\eqref{eq:V-kernel} gives
\eqref{eq:MC-d}. Summing over $1<d\mid m$ gives \eqref{eq:MC-tot}
since $\sum_{1<d\mid a}d\mu(a/d)=\varphi(a)-\mu(a)$.
\end{proof}

\subsection{The period matrix and the prime coefficients}\label{subsec:compat-proof}

\begin{proof}[Proof of Theorem~\ref{thm:compat}]
Part~(1) follows from Proposition~\ref{prop:primitive} and
Corollary~\ref{cor:kummer}. For part~(2), fix $d\ge2$ and $r\ge1$,
and put $K=r^2$. We compare two polynomial recursions at finite
cutoff before passing to the coefficient of $t^{N-1}$. This proof
of \eqref{eq:kernel-period} uses no realization of a row by sheaves.

\emph{Step~1 (Normalization).}
In this proof $s$ denotes a divisor of $d$ and the first subscript
of $F^r_{s,b}$, so the corresponding row size would be $sr$.
Put
\[
 A_{s,b}(N;t)=s\,t^{K(s^2N-b)} F^r_{s,b}(N;t),\qquad
 D_{c,h}(t)=\sum_{c\mid l\mid h}\mu(h/l)(t^l-1)\quad(c\mid h).
\]
At $s=1$ we have $A_{1,1}=t^{(K+1)(N-1)}$. For every $b\mid s$,
\begin{equation}\label{eq:A-finite}
\begin{aligned}
 A_{s,b}(N;t)
 &=\mathbf1_{b=s}t^{K(s^2N-s)}\\
 &\quad+\sum_{\substack{h\mid b,\ e\mid s/b}}D_{1,h}(t)
   \sum_{\substack{1\le j<eN\\(j,e)=1}}
   t^{Ks^2(N-j/e)}A_{s/(eh),b/h}(j;t^h).
\end{aligned}
\end{equation}
Indeed, in \eqref{eq:F-rec} the scalar becomes
$(eh)i_h(t)/e=D_{1,h}(t)$ and the exponent divided by $K$ becomes
\[
 s^2N-b-\frac{js^2}{e}\left(1-\frac{1}{eh}\right)
      -h\left(\frac{s^2j}{(eh)^2}-\frac{b}{h}\right)
 =s^2(N-j/e).
\]
For $s=1$ the same identity follows by a geometric sum. The
exponents are nonnegative integers since $e\mid s$ and $j<eN$,
so induction on $(s,N)$ gives $A_{s,b}(N;t)\in\Z[t]$.

\emph{Step~2 (A finite identity for the digit matrices).}
For $f\mid d$ and states $(a,c)$ of Subsection~\ref{subsec:compat-cor},
start a column at $U^{(f)}_0(a,c;t)=\mathbf1_{f\mid a}$.
Here $U^{(f)}_J$ denotes a column, distinct from the row operators
$U_{x,b}$. At depth $J\ge1$ leave the entry unchanged when
$c\nmid J$. For $c\mid J$ and $k=\gcd(a,J)$ put
\begin{equation}\label{eq:U-digit}
 U^{(f)}_J(a,c;t)=t^{Ka}\left(
 U^{(f)}_{J-1}(a,c;t)+
 \frac{t^a-1}{t^k-1}\sum_{c\mid h\mid k}
 D_{c,h}(t)U^{(f)}_{J-1}(k,h;t)\right).
\end{equation}
These are polynomials. Entries with $f\nmid a$ stay zero since
$k\mid a$. For $f\mid s\mid d$ and $N\ge1$ we claim
\begin{equation}\label{eq:finite-kernel}
 U^{(f)}_{sN-1}(s,1;t)
 =\sum_{f\mid b\mid s}\frac{t^s-1}{t^b-1}\,A_{s,b}(N;t).
\end{equation}

Read the recursion from depth $sN-1$ down to $1$, calling the
first term in parentheses a zero digit and each summand in the
second term a nonzero digit, even for a diagonal contribution.
Choosing only zero digits gives $t^{Ks(sN-1)}$, precisely the
first term of \eqref{eq:A-finite} with $b=s$. Otherwise let $l$ be
the largest depth at which a nonzero digit occurs. Write
$k=\gcd(s,l)=s/e$ and $l=kj$, so $(j,e)=1$ and $1\le j<eN$.
Only $f\mid k$ contributes. For a transition to $(k,h)$,
$h\mid k$, its contribution including all higher and lower depths is
\[
 t^{Ks(sN-l)}\frac{t^s-1}{t^k-1}\,D_{1,h}(t)
 U^{(f)}_{kj-1}(k,h;t).
\]
The remaining column satisfies
\[
 U^{(f)}_{kj-1}(k,h;t)
 =U^{(f/\gcd(f,h))}_{(k/h)j-1}(k/h,1;t^h).
\]
Indeed, all subsequent states have both indices divisible by $h$,
so only depths divisible by $h$ change these entries. Dividing
such depths and both indices by $h$ takes greatest common divisors
to the corresponding ones, replaces $D_{hc',hh'}(t)$ by
$D_{c',h'}(t^h)$ and changes $f\mid ha'$ to
$f/\gcd(f,h)\mid a'$. This gives the same recursion and initial
column on the smaller states.

Apply induction in \eqref{eq:finite-kernel} at $(k/h,j)$, since
$k/h<s$ or $eh=1$ and $j<N$. Set $b=hb'$ for the resulting index
$b'$. The conditions $h\mid k$, $f\mid k$ and
$f/\gcd(f,h)\mid b'\mid k/h$ give exactly $f\mid b\mid s$,
$h\mid b$ and $e\mid s/b$. The ratio $(t^k-1)/(t^b-1)$ cancels
the intermediate denominator, and $sN-l=s(N-j/e)$. Summing
therefore gives \eqref{eq:A-finite} with the required weights.
The all-zero term alone suffices at $(s,N)=(1,1)$, proving the claim.

\emph{Step~3 (Passing to the leading coefficient).}
Set $v_J=t^{-KdJ-\lfloor J/d\rfloor}U_J^{(f)}$.
Then $v_J=L_J^{(K)}v_{J-1}$ by \eqref{eq:U-digit}, extending the
digit matrices periodically modulo $d$. Write $s_x=a/c$ for
$x=(a,c)$ and order the states by decreasing $s_x$, breaking ties
arbitrarily. Every off-diagonal transition replaces $s_x$ by a
proper divisor, since $c\mid h\mid k\mid a$. Thus the matrices
are upper triangular and a strict path has length at most $\Omega(d)$.
A nonzero digit returns to $x$ only for $a\mid J$ and $h=c$,
then with added coefficient $t^c-1$. This gives
\begin{equation}\label{eq:period-diagonal}
 (L_J^{(K)})_{xx}
 =t^{K(a\mathbf1_{c\mid J}-d)+c\mathbf1_{a\mid J}-\mathbf1_{d\mid J}},
 \qquad
 P^{(K)}_{xx}=\prod_{J=1}^d(L_J^{(K)})_{xx}=t^{-H^{(K)}_{s_x}}.
\end{equation}
Each digit matrix fixes $e_o$, the first coordinate vector.
For $x\ne o$, $n=d/s_x\ge2$ gives
$H^{(K)}_{s_x}=(n-1)(Kn s_x^2-1)\ge1$.

The left fixed row $wP^{(K)}=w$ with $w_o=1$ is determined by
\begin{equation}\label{eq:fixed-row}
 w_y=\frac{\sum_{x<y}w_x P^{(K)}_{xy}}{1-t^{-H^{(K)}_{s_y}}}
 \qquad(y\ne o),
\end{equation}
where $x<y$ means $x$ comes first in the chosen order.
For real $t>1$, all eigenvalues on the invariant complement
$\ker w$ of $\R e_o$ have modulus $<1$, even when they repeat.
Thus $(P^{(K)})^N\to e_o w$ and
\[
 v_{dN-1}=L_{d-1}^{(K)}\cdots L_1^{(K)}
 (P^{(K)})^{N-1}v_0\longrightarrow e_o(wv_0).
\]
At $s=d$, multiply \eqref{eq:finite-kernel} by
$t^{-(Kd^2+1)(N-1)}/[d]$. The resulting equality is
\[
 \frac{t^{Kd(d-1)}}{[d]}v_{dN-1}(o)
 =\sum_{f\mid b\mid d}
 \frac{d\,t^{K(d^2-b)}}{[b]}\,t^{1-N} F^r_{d,b}(N;t).
\]
By back-substitution in \eqref{eq:fixed-row}, $wv_0$ sums the strict
path weights with endpoint first coordinate divisible by $f$,
including the empty path. The finite expansion proved in
Proposition~\ref{prop:mobius} and \eqref{eq:V-kernel} now give
\[
 \sum_{f\mid b\mid d}W^{(r^2)}_{d,b}(t)
 =\sum_{f\mid b\mid d}V^{(r)}_{d,b}(t)
 \qquad (f\mid d).
\]
Inversion over multiples proves \eqref{eq:kernel-period} for all
real $t>1$, hence in $\Q(t)$.

\emph{Step~4 (Prime coefficients).}
For $d=p$ prime, only $(x,a)=(p,1)$ occurs in \eqref{eq:forcing}.
Thus $g=p-A_p=1-h_p$ in both cases and
$z_1=F^r_{p,b}(1;t)-c_g(t)/(1-t^{h_p})$.
\begin{itemize}[leftmargin=1.8em,nosep]
\item For $b=p$ use $(e,h)=(1,p)$.
Then $F^r_{p,p}(1;t)=1/p$ and $c_g=i_p(t)t^{-p}=(1-t^{1-p})/p$.
Hence
\[
 z_1=\frac{t^{1-p}(1-t^{A_p})}{p(1-t^{h_p})},
 \qquad V^{(r)}_{p,p}(t)=\frac{t^{h_p}[A_p]}{[p][h_p]}=a_p(t).
\]
\item For $b=1$ use $(e,h)=(p,1)$. Here
$c_g=F^r_{p,1}(1;t)=\frac{t-1}{pt}\sum_{l=1}^{p-1}t^{-l(R_p-1)}$,
so $z_1=c_g t^{h_p}/(t^{h_p}-1)$.
Reversing this sum and using
$(p^2-1)r^2-1-(p-1)(R_p-1)=A_p-(p-2)(R_p-1)$ gives
\[
 V^{(r)}_{p,1}(t)=p\,t^{(p^2-1)r^2}z_1
 =\frac{t^{A_p+h_p-(p-2)(R_p-1)}[p-1]_{t^{R_p-1}}}{[h_p]}=b_p(t).
\]
\end{itemize}
At $p=2,r=1$, $R_2=h_2=1$, $A_2=2$, giving $t$ and $t^3$.
At $r=1$ the path sum $W^{(1)}_{m,g}$ is the endpoint function $V_g$.
\end{proof}

\subsection{Transfer over finite fields}\label{subsec:global-master}

Return to a fixed $m\ge1$ and the model over $R_0=\OO_K[1/N_0]$
of Section~\ref{sec:atlas}. Take any finite place $\frakp\nmid N_0$
and any finite unramified extension $F'/K_\frakp$ with residue
field $\F_{Q'}$. We have $P=\operatorname{char}\F_{Q'}>m$, and
$B[m]$ remains split by \textnormal{(E2)} and good reduction.
For $i\mid m$ set
\[
 \begin{aligned}
 \calI_0(K_i;Q')&:=\sum_{x\in\calK_i(\F_{Q'})}\sum_{c\mid i}\varphi(c)\,M_{R(x),c}(Q'),\\
 \calI_1(K_i;Q')&:=\sum_{x\in\calK_i(\F_{Q'})}\sum_{c\mid i}\mu(c)\,M_{R(x),c}(Q')
 =\sum_{x\in\calK_i(\F_{Q'})}L_i(R(x);Q').
 \end{aligned}
\]
The local invariant identifies the Brauer classes of order $c$
with the fractions of exact denominator $c$ modulo $\Z$. Their
number is $\varphi(c)$, whereas the sum of their exponentials
$\exp(2\pi\sqrt{-1}\inv_{F'}(\alpha))$ is $\mu(c)$, by inversion
of the sum over all $c$-th roots of unity. For fixed $R(x)$ and
$Q'$ the mass depends only on the order by
Theorem~\ref{thm:flag-descent}. Thus $\calI_0$ sums the ordinary volumes in
\eqref{eq:H1-alpha} and $\calI_1$ sums the volumes with this
character, with the same dimension normalization.

In particular the coefficient of a mass of order $c$ in the
difference is $\varphi(c)-\mu(c)$. It vanishes at $c=1$ and is
$2$ at $c=2$. Formula~\eqref{eq:MC-tot} expresses this difference
one row at a time. To sum it over the coarse fibre we must count
the possible determinant values of a smaller row and show that
they all give the same weighted sum. These are separate steps
because surjectivity of the norm alone gives no rational lift
under multiplication by $r$.

\begin{prop}[Transfer of both determinants on $B=A\times\dual$]\label{prop:transfer}
For every $1<d\mid m$, $b\mid d$, and $r:=m/d$,
\begin{equation}\label{eq:transfer}
 \sum_{x\in\calK_m(\F_{Q'})}\bigl(U_{d,b}L_r\bigr)\bigl(R(x);Q'\bigr)
 =\left(\frac{d}{b}\right)^8\frac{\#B(\F_{(Q')^b})}{\#B(\F_{Q'})}\,\calI_1\bigl(K_r;(Q')^b\bigr),
\end{equation}
and the weighted sum gives
\begin{equation}\label{eq:MI}
 \calI_0(K_m;Q')
 =\calI_1(K_m;Q')+\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}
  V^{(m/d)}_{d,b}(Q')\left(\frac{d}{b}\right)^8
  \frac{\#B(\F_{(Q')^b})}{\#B(\F_{Q'})}\,\calI_1\bigl(K_{m/d};(Q')^b\bigr).
\end{equation}
\end{prop}

\begin{proof}
\emph{From marked assignments to targets.}
Write $F=\Frob_{Q'}$ for the $Q'$-power Frobenius and
$N_b=1+F+\cdots+F^{b-1}$ on geometric points of $B$.
By Lemmas~\ref{lem:humbert} and~\ref{lem:strata}(2),
$x\in\calK_m(\F_{Q'})$ corresponds to an $F$-invariant multiplicity
function $\alpha$ on the labels
$S\in\bigsqcup_{k=1}^m\calM_k^\s(\overline{\F}_{Q'})$.
Write $k(S)$ for the index of $S$. For a finitely supported multiplicity
function $\beta$ with values in $\Z_{\ge0}$, define its size as
$\sum_S k(S)\beta(S)$, and put $t(\beta)=\sum_S\beta(S)\lambda_{k(S)}(S)$.
By additivity of both coordinates of \eqref{eq:two-det},
$\alpha$ has size $m$ and $t(\alpha)=0$. Conversely, any such
$F$-invariant function determines a unique rational coarse point
by the geometric direct-sum classification and Frobenius descent.

For $\beta$ of size $r$ fixed by $F^b$, the formula
\[
 \alpha=\frac{d}{b}\sum_{j=0}^{b-1}\beta\circ F^j
 \quad\text{gives}\quad
 t(\alpha)=\frac{d}{b}N_b(t(\beta)).
\]
Indeed, $\alpha$ is $F$-invariant of size $dr=m$,
$t(\beta\circ F^j)=F^{-j}t(\beta)$ and $F^b$ fixes $t(\beta)$.
For each $x$ choose a Frobenius-equivariant identification of its
marked slots with the distinct labels of $\Supp\alpha$. A choice
in $\calB_{d,b}(R(x))$ extends by zero to a function $\beta$ as
above, since summing the defining equality with weights $k(S)$
gives size $r$. In the reverse direction nonnegativity gives
$\Supp\alpha=\bigcup_{j=0}^{b-1}F^{-j}\Supp\beta$.
Changing the identification permutes the choices, with no
division by a permutation group. Thus pairs $(x,\beta)$ with
$\beta\in\calB_{d,b}(R(x))$ correspond
bijectively to such $\beta$ with target in
\[
 T_{d,b}=N_b^{-1}(B[d/b])\subset B(\F_{(Q')^b}).
\]
\emph{Counting the targets.}
Use the commuting identities on geometric points
$N_b(F-1)=(F-1)N_b=F^b-1$.
The endomorphism $F^b-1$ is surjective since its kernel is finite
on the abelian variety (also Lang's theorem \cite{Lang56}).
Thus $N_b$ is surjective on geometric points, and every preimage
of an $F$-fixed point is $F^b$-fixed. Restriction gives a surjection
$B(\F_{(Q')^b})\to B(\F_{Q'})$. Since $B[d/b]$ is split,
$P\nmid d/b$ and $\dim B=4$, we obtain
\[
 |T_{d,b}|=(d/b)^8\,\#B(\F_{(Q')^b})/\#B(\F_{Q'}).
\]

\emph{Transporting the mass.}
For $\eta\in T_{d,b}$ choose any geometric $z$ with $rz=\eta$,
possible since $[r]$ is an isogeny. Then
\[
 (m/b)N_b(z)=(d/b)N_b(\eta)=0.
\]
Consequently $N_b(z)\in B[m/b]\subseteq B[m]$ is $F$-fixed
by \textnormal{(E2)}, so $(F^b-1)z=(F-1)N_b(z)=0$.
This is where the larger split torsion group enters. No
coprimality of $r$ with $b$ or $d$ is needed, and in fact $[r]$
on the finite group has nontrivial kernel for $r>1$.

Act on each label by $T_{\Phi_{\mathrm{pol}}^{-1}(z)}$.
Lemma~\ref{lem:shear} gives the increment $k(S)z$ for a label
$S$, hence total increment $\sum_S k(S)\beta(S)z=rz=\eta$.
This invertible operation commutes with $F^b$, so it transports
the zero-target functions to the target-$\eta$ functions with
all $F^b$-orbit lengths and multiplicities unchanged. These are
precisely the data in $R_\beta$ evaluated at $(Q')^b$. The
original $F$-orbits need not be preserved. Thus the sum of
$L_r(R_\beta;(Q')^b)$ for each target is $\calI_1(K_r;(Q')^b)$,
using Theorem~\ref{thm:flag-descent} to evaluate the row over
the unramified extension of $F'$ of degree $b$. This proves
\eqref{eq:transfer}. Summing \eqref{eq:MC-tot} over $x$
gives \eqref{eq:MI}.
\end{proof}

\section{Dual Pryms, orbifold counts and Hodge realization}\label{sec:prym-hodge}

On smooth supports we use fibrewise integration and Tate orthogonality
as in \cite[\S6]{GWZ20} and \cite[Thm.~4.6]{GS26}. We compute the
dual Prym torsor, the obstruction character and the two fibre volumes
with both determinants fixed. This identifies $\calI_1(K_i;Q')$ in
\eqref{eq:MI} with the orbifold count of $[K'_i/\dual[i]]$.
A log resolution computes $\calI_0(K_m;Q)$. The birational models of
Section~\ref{sec:primitive} enter only after Hodge realization.

\subsection{Prym duality and the orbifold count}\label{subsec:H3}

For $i\mid m$ let $h_i$ and $h'_i$ be the Fitting-support maps of
$K_i$ and $K'_i$ to $|i\Theta|$, and let $\bar h'_i$ be the induced
map on $K'_i/\dual[i]$. We use geometric irreducibility as in
Section~\ref{par:geom-fibres}. In particular, for $i\ge2$ both
varieties have dimension $2i^2-2$ and the primitive fibre is smooth
projective \cite[Thm.~0.2]{Yoshioka01}.

For this fixed $m$, spread out each $K'_i$ with its prescribed
determinants, $h'_i$, the action of $\widehat{\calA}[i]$ and the
Mukai form defined using the same $\sigma_A$ as on $\calK_i$.
After enlarging $N_0$ the models $\calK'_i$ are smooth projective
and the relative symplectic forms are invariant and unimodular.
Indeed these are finitely many data and identities on the generic
fibres, and the bad loci for smoothness or nondegeneracy have closed
image missing the generic point by properness. The fixed loci of
the finitely many group elements are smooth in characteristic zero
by linearization at fixed points. We take them smooth over the same
localization, with the pieces of each relative dimension open and
closed. Thus the divided powers
$\Omega_{\calK'_i}:=\omega_{\calK'_i}^{[i^2-1]}$ are volume forms
even when $(i^2-1)!$ is not a unit. All these choices persist under
unramified extension. Only the generic fibres need the description
in terms of line bundles below.

Fix $i\mid m$, $i\ge 2$, and let $U\subset|i\Theta|\cong\PP^{i^2-1}$ parametrize smooth curves of genus $i^2+1$. For $\iota:C\hookrightarrow A$ in $U$, let $\Alb_C:\Jac(C)\to A$ take a degree-zero divisor class to its sum in $A$. Write $\jmath:P_C:=\ker\Alb_C\hookrightarrow\Jac(C)$ for the inclusion and $\widehat\jmath$ for its dual, using the principal polarization of the Jacobian. The index $\ind(C)$ is the gcd of the degrees of closed points over the ground field.

As in Proposition~\ref{prop:primitive}, $U$ is nonempty. Its curves
are geometrically connected by ampleness. Over $U$
the Fitting ideal annihilates the sheaf, and purity and multiplicity
one give a torsion-free rank-one sheaf on the smooth support,
hence a line bundle. This identification works in families by
flatness and the fibrewise criterion for local freeness. On $C$
the two stacks before imposing the transformed determinant are
therefore the Picard stacks of degrees $i^2$ and $i^2+1$.
Fixing the transformed determinant cuts out a fibre on the
Picard scheme, with the pullback of its scalar gerbe. In
particular, rational points of this fibre are rational classes
and may have a Brauer obstruction.

\begin{lem}[The dual Prym and the curve index]\label{lem:prym-ind}
Let $F'/K_\frakp$ be a finite unramified extension at a finite place $\frakp\nmid N_0$, with residue field $\F_{Q'}$ and uniformizer $\pi$. For every $C\in U(F')$ the following hold.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item $\iota^*:\dual\hookrightarrow\Jac(C)$ is a closed immersion and $P_C$ is connected of dimension $i^2-1$ with dual $\widehat{P_C}=\Jac(C)/\iota^*(\dual)$. We have $\Alb_C\circ\iota^*=-i\varphi_{\widehat{\Theta}}$. The induced polarization $\phi_C=\widehat\jmath\circ\jmath:P_C\to\widehat{P_C}$ is symmetric with constant kernel $\iota^*(\dual[i])\cong(\Z/i\Z)^4$. Tensoring by $\dual[i]$ acts symplectically on $K'_i$, freely over $U$, and gives an isomorphism
\[
 K'_i|_C/\dual[i]\xrightarrow{\sim}\Pic^{i^2+1}(C)/\iota^*(\dual)
\]
of $\widehat{P_C}$-torsors of class $(i^2+1)\widehat{\jmath}_*([\Pic^1(C)])$.
\item $\ind(C)\mid i$, hence $i[\Pic^1(C)]=0$ and $[K'_i|_C/\dual[i]]=\widehat{\jmath}_*([\Pic^1(C)])\in H^1(F',\widehat{P_C})$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) Kodaira vanishing and duality give $H^0(A,L(-C))=H^1(A,L(-C))=0$ for $L\in\dual$. Restriction is therefore injective on geometric points and tangents, hence a closed immersion. Duality gives the connected kernel $P_C$ and the stated quotient for its dual. Choose $M$ of degree $i^2+1$ over $\overline{F'}$ and put
$S'=\iota_*M$. We have $v(\Phi_A(S'))=(1,-i\widehat{\Theta},0)$, so $\Phi_A(S'\otimes L)=t_L^*\Phi_A(S')$ shifts $\det\Phi_A$ by $-i\varphi_{\widehat{\Theta}}(L)$. For $N\in\Jac(C)$, writing $N$ as a divisor class gives
\[
 \det\Phi_A(\iota_*(M\otimes N))\otimes\det\Phi_A(\iota_*M)^{-1}=\Alb_C(N).
\]
Indeed each skyscraper at $z\in C$ contributes $\calP_{\iota(z)}$
to the transformed determinant. This argument applies in both
degrees, so the fibres with both determinants fixed are
$P_C$-torsors. In particular $h_i^{-1}(U)\subset K_i^\s$ and
$(h'_i)^{-1}(U)$ are dense opens, since these line bundles are
stable and the torsors are geometrically nonempty.
Taking $N=\iota^*L$ gives the composition formula and $\ker\phi_C=P_C\cap\iota^*(\dual)=\iota^*(\dual[i])$. The tensor action preserves both determinants, $h'_i$ and the Mukai form, and is free over $U$ by injectivity of restriction. Forgetting the transformed determinant modulo $\iota^*(\dual)$ gives the displayed map over $F'$. Indeed, over $\overline{F'}$ the isogeny $\Alb_C\circ\iota^*$
adjusts every class to the prescribed transformed determinant.
Two adjusted classes in one $\iota^*(\dual)$-orbit differ by
$\iota^*(\dual[i])$. The resulting map is equivariant for the
isomorphism $P_C/\iota^*(\dual[i])\simeq\widehat{P_C}$, so it
is an isomorphism over $F'$ by descent. This uses no rational
choice of $M$ or rational lift of the target. Pushing the class of $\Pic^{i^2+1}(C)$ along $\widehat\jmath$ gives the asserted torsor class.

(2) Extend the point of the projective linear system over
$\OO_{F'}$, giving the flat Cartier closure
$\calC\subset\calA_{\OO_{F'}}$. Its special fibre
$C_0=\sum_a n_a\sum_{s=1}^{f_a}D_{a,s}$ is grouped by Frobenius
orbits of geometric components. Unless $C_0$ is geometrically
integral, each reduced component has $\Theta$-degree strictly less
than $2i\le2m$. Lemma~\ref{lem:humbert} then gives
$D_{a,s}\equiv k_a\Theta$ with $k_a\ge1$ and $\sum_a k_a n_a f_a=i$.
For a geometrically integral $C_0$ this follows from its given class.
It suffices to prove $\ind(C)\mid n_a f_a$ for every $a$.

Fix $D_a=D_{a,1}$ and choose large coprime integers $d_1,d_2$. For $r=1,2$ the smooth locus of $D_a$ away from all other components has a point $p_r$ over $\F_{(Q')^{f_a d_r}}$ by the Weil bound on the normalization. Over the corresponding unramified extension $F_r/F'$ of degree $f_a d_r$, $3\Theta$ is very ample with $h^0=9$ and $H^1=0$. Among the $\PP^7$ of sections through $p_r$, tangency to $D_a$ cuts out a $\PP^6$ and containment of any other component cuts out a proper linear subspace by very ampleness. For large $d_r$ a rational section avoids their finite union. Lift it to a divisor $\calH_r$ over $\OO_{F_r}$. Its intersection with $\calC_{\OO_{F_r}}$ is finite by properness and zero-dimensional special fibre.

In the completed local ring $\OO_{F_r}[\![x,y]\!]$ at $p_r$, choose $y=0$ for $\calH_r$ and $x=0$ for $D_a$ in the special fibre. An equation $f$ of $\calC$ satisfies $f(x,y)\equiv u(x,y)x^{n_a}\pmod{\pi}$ for a unit $u$. Thus $f(x,0)$ is a unit times a monic distinguished polynomial of degree $n_a$ by Weierstrass preparation. Hensel's lemma splits off this local factor of the finite intersection, giving a divisor on $C_{F_r}$ of degree $n_a$. Its norm has degree $n_a f_a d_r$ over $F'$. Taking the gcd for $r=1,2$ proves the divisibility, hence $\ind(C)\mid i$ and $i[\Pic^1(C)]=0$.
\end{proof}

The class $\rho_C=\widehat\jmath_*([\Pic^1(C)])$ obstructs a point
on the dual quotient torsor. On the original fibre we construct one
line bundle over $F'$ and use $\rho_C$ to compute the obstruction
for every other rational Picard class.

\begin{lem}[Rational points, Brauer obstructions and fibre volumes]\label{lem:basept-vol}
In the setting of Lemma~\ref{lem:prym-ind}, write $\beta_C(x)\in\Br(F')$ for the obstruction to representing a rational Picard class $x$ by a line bundle on $C$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item There is an $x_0\in K_i|_C(F')$ with $\beta_C(x_0)=0$.
If $\rho_C=0$ in $H^1(F',\widehat{P_C})$, then $\beta_C(x)=0$
for every $x\in K_i|_C(F')$.
\item For any nonzero $\omega_{\mathrm{base}}\in\det(T_C^*|i\Theta|)$, the induced forms $\omega_{P_C}$ (from $\Omega_{K_i}$) and $\omega_{\widehat{P_C}}$ (from $\Omega_{[K'_i/\dual[i]]}$) satisfy $\phi_C^*(\omega_{\widehat{P_C}})=\pm\omega_{P_C}$ and $\vol(P_C(F'),|\omega_{P_C}|_{F'})=\vol(\widehat{P_C}(F'),|\omega_{\widehat{P_C}}|_{F'})$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) Put $J:=\Jac(C)$, $X:=\Pic^1(C)$, and $\rho_C:=\widehat{\jmath}_*([X])$. The canonical Abel morphism $\alpha:C\to X$ is defined over $F'$ without assuming $C(F')\neq\emptyset$. Since translations on $J$ act trivially on $\Pic^0$, we have $\Pic^0_{X/F'}\cong\widehat{J}$ canonically over $F'$, and pullback $\alpha^*:\widehat{J}\cong\Pic^0_{X/F'}\xrightarrow{\sim}\Pic^0_{C/F'}=J$ agrees up to a sign with the inverse of the symmetric principal polarization $\varphi_J:J\xrightarrow{\sim}\widehat{J}$ by Jacobian autoduality (checked geometrically after choosing a basepoint on $C_{\overline{F'}}$).
For $w\in\widehat{J}(F')\cong\Pic^0_{X/F'}(F')$, the Leray boundary
$\beta_X(w)\in\Br(F')$ is, up to sign, the coboundary of $[X]$
along the Barsotti--Weil extension of $J$ by $\G_m$ attached to
$w$ \cite[\S2.1]{AntieauAuel}. Indeed, identify $X$ with $J$ at
a geometric point. The descent maps on $J$ are twisted by the
translations of a cocycle representing $[X]$. Lifting these
translations to the rigidified line bundle representing $w$ amounts
to lifting the cocycle to the extension. The resulting scalar
$2$-cocycle measures the failure of descent of this line bundle.
Hence
$\inv_{F'}\beta_X(w)=\pm\langle w,[X]\rangle_{\mathrm{Tate},J}$
by \cite[I, Thm.~3.2, Cor.~3.4]{Milne06}
(cf.\ \cite{Lichtenbaum69}). Pullback along $\alpha$ gives
$\beta_C\circ\alpha^*=\beta_X$. Taking
$w=\varphi_J(\jmath z)$ and using symmetry of $\varphi_J$
and functoriality of Tate duality for $\jmath$ gives
\begin{equation}\label{eq:prym-pairing}
 \inv_{F'}\beta_C(z)=\pm\langle z,\rho_C\rangle_{\mathrm{Tate},P_C}\qquad(z\in P_C(F')),
\end{equation}
with a common sign independent of $z$.

On $\Pic^{i^2}(C)$ write $\lambda(M)=\det\Phi_A(\iota_*M)\otimes
\delta_*^{-i}$ in $A$ via $\kappa$. This class is unchanged by a
base line. By Lemma~\ref{lem:prym-ind}(2) choose an $F'$-divisor
$D=\sum_P n_P P$ of degree $i$, allowing negative coefficients, and
put $a=\sum_P n_P\Tr_{F'(P)/F'}\iota(P)\in A(F')$.
By Remark~\ref{rem:det-compare} and the skyscraper calculation in
Lemma~\ref{lem:prym-ind}(1),
\[
 \lambda(\OO_C(iD))=ia-i^2p_0.
\]
Represent $L=\varphi_\Theta(a-ip_0)$ by the corresponding restriction
of $\calP$ over $F'$. Then
$x_0=\OO_C(iD)\otimes\iota^*L$ has degree $i^2$ and
$\det(\iota_*x_0)=\OO_A(C)$. Its transformed coordinate vanishes
since $\Alb_C(\iota^*L)=-i(a-ip_0)$ by the same lemma.
Thus $\beta_C(x_0)=0$. Every rational class in the fibre is
$x_0+z$ for $z\in P_C(F')$, so additivity and
\eqref{eq:prym-pairing} prove (1).

(2) In the local-to-global $\Ext$ sequence for $\iota_*M$, the vertical Lagrangian $H^1(\OO_C)$ pairs with $H^0(N_{C/A})$ by cup product into $H^1(N_{C/A})$, independently of $M$ since $\mathcal{E}nd(M)=\OO_C$. Here $N_{C/A}$ is the normal bundle. Indeed the two sheaf
$\mathcal{E}xt$ terms in degrees $0,1$ are $\OO_C,N_{C/A}$
by a local Cartier resolution. Their product is multiplication
and the trace $H^1(N_{C/A})\to H^2(\OO_A)$ is dual to restriction
of $\sigma_A$, by adjunction. Fixing the ordinary determinant restricts the base directions to
\[
 T_C|i\Theta|=\ker\bigl(H^0(N_{C/A})\longrightarrow H^1(\OO_A)\bigr)
\]
by the divisor sequence. Under Serre duality against $\sigma_A$
the transpose of this boundary map is restriction, so the
annihilator is $\iota^*H^1(\OO_A)$. In both degrees the
transformed determinant has vertical differential $d\Alb_C$,
which is surjective. Thus every allowed base direction lifts
with both determinants fixed, and the remaining vertical space
is $T_0P_C$. The pairing on the vertical quotient gives $T_0\widehat{P_C}\simeq(T_C|i\Theta|)^\vee$. Restricting to $T_0P_C$ composes this pairing with $d\phi_C$. These fibre forms are translation invariant after any
geometric choice of origin and hence are defined on the acting
abelian varieties even for a torsor without a rational point.
Indeed, in a basis adapted to the vertical Lagrangian the
Pfaffian is, up to sign, the determinant of the mixed pairing,
independent of the choice of horizontal lifts. The passage from
the primitive fibre to its quotient uses the differential
$d\phi_C$ since its quotient map is equivariant for $\phi_C$.
Dividing both Pfaffians by $\omega_{\mathrm{base}}$ therefore gives $\phi_C^*\omega_{\widehat{P_C}}=\pm\omega_{P_C}$, so
\[
 \frac{\vol(\widehat{P_C}(F'))}{\vol(P_C(F'))}
 =\frac{|\coker\phi_C(F')|}{|\ker\phi_C(F')|}.
\]
For the symmetric isogeny $\phi_C$ with constant kernel $H=\iota^*(\dual[i])\cong(\Z/i\Z)^4$, local Tate duality \cite[I, Cor.~3.4]{Milne06} identifies the last term in
\[
 0\longrightarrow \coker\phi_C(F')\longrightarrow H^1(F',H)
 \longrightarrow\ker H^1(F',\phi_C)\longrightarrow0
\]
with the dual of $\coker\phi_C^\vee(F')$. By symmetry,
$|\coker\phi_C(F')|^2=|H^1(F',H)|$. Since $P>m\ge i$ and $\mu_i\subset\OO_{F'}^\times$ by (E2), Kummer theory gives
$|H^1(F',\Z/i\Z)|=|F'^\times/F'^{\times i}|=i^2$.
The valuation and the residue units each contribute $i$, and
raising to the $i$-th power is bijective on principal units. Both orders in the ratio are thus $i^4$.
\end{proof}
\newpage
\begin{prop}[Tame abelian symplectic orbifold integration]\label{prop:H3}
For every finite place $\frakp\nmid N_0$, every finite unramified extension $F'/K_\frakp$ (residue cardinality $Q'$), and every $i\mid m$,
\begin{equation}\label{eq:H3}
 \calI_1(K_i;Q')=\#_\orb\bigl([K'_i/\dual[i]]\bigr)(\F_{Q'})
 :=\sum_{\gamma\in\dual[i]}\sum_{c\ge 0}(Q')^c\,\#\bigl(((K'_i)^\gamma_{\age=c})/\dual[i]\bigr)(\F_{Q'}).
\end{equation}
\end{prop}

\begin{proof}
At $i=1$ both sides are~$1$. For $i\ge 2$ let $X=\calK'_i$ over $\OO_{F'}$, of relative dimension $2n=2i^2-2$, and $\Gamma=\dual[i]$. By (E2), $\Gamma$ is constant, $P>i$ and $\mu_i\subset\OO_{F'}^\times$. The generic fibre of the free locus $X^\circ$ contains $h_i^{\prime\,-1}(U)$ by Lemma~\ref{lem:prym-ind}(1). Write $(X/\Gamma)^\circ=X^\circ/\Gamma$, with volume form $\Omega_{X/\Gamma}$ descending from $\Omega_X$.

Choose an arithmetic Frobenius lift $\sigma$ fixing compatible tame roots of the uniformizer $\pi$, and a tame inertia generator $\tau$ with $\tau(\pi^{1/d})=\zeta_d\pi^{1/d}$ for primitive roots $\zeta_d$ ($d\mid i$). Every $\Gamma$-torsor is tame. Its homomorphism $\rho:\Gal((F')^\tame/F')\to\Gamma$ is specified by $(g,\gamma)=(\rho(\sigma),\rho(\tau))$, since $\Gamma$ is abelian and $\sigma\tau\sigma^{-1}=\tau^{Q'}$ imposes no restriction when $i\mid Q'-1$. Let $X^{(g)}$ be the unramified twist corresponding to $\sigma(z)=g z$, with free locus $(X^{(g)})^\circ$. For $d=\ord\gamma$ and $E_\gamma=F'(\pi^{1/d})$, put
\[
 \calU_{g,\gamma}
 :=\bigl\{z\in X^{(g)}(\OO_{E_\gamma}):z_{E_\gamma}\in(X^{(g)})^\circ(E_\gamma)\text{ and }\tau(z)=\gamma\cdot z\bigr\}.
\]
Each $y\in(X/\Gamma)^\circ(F')$ has $|\Gamma|$ geometric lifts with the same pair $(g,\gamma)$. After twisting they are defined over $E_\gamma$ and extend uniquely by properness to $\calU_{g,\gamma}$. Thus $\Pi:\bigsqcup_{g,\gamma}\calU_{g,\gamma}\to(X/\Gamma)^\circ(F')$ has constant fibre size $|\Gamma|$.

Each lift reduces to some $\bar x\in(X^{(g)})^\gamma(\F_{Q'})$. Smoothness of the fixed locus gives a fixed integral lift of $\bar x$. Averaging in characters of $\gamma$ (as $d$ is a unit) gives formal coordinates $z_1,\ldots,z_{2n}$ about this lift with $\gamma^*z_j=\zeta_d^{w_j}z_j$ and $0\le w_j<d$. In the residue disc of $\bar x$ the equation $\tau(z)=\gamma z$ has coordinates $z_j=u_j\in\pi\OO_{F'}$ for $w_j=0$ and $z_j=\pi^{w_j/d}u_j$ with $u_j\in\OO_{F'}$ otherwise. Symplectic pairing of the moving eigenvalues, including even multiplicity of $-1$ when $2\mid d$, gives $c:=\sum_j w_j/d=\frac12\codim_{X,\bar x}(X^\gamma)=\age(\gamma,\bar x)$ on this component. The nonfree locus pulls back to a null set in $(\pi\OO_{F'})^{2n-2c}\times\OO_{F'}^{2c}$, since it is proper closed in irreducible $X$ and hence locally contained in the zero set of a nonzero convergent power series. In these coordinates $\Omega_X$ is an integral
unit times $dz_1\cdots dz_{2n}$. The unit is invariant under
$\gamma$ since the form is invariant and $\sum_j w_j=dc$.
It therefore evaluates in $\OO_{F'}^\times$ on the twisted disc.
Substitution contributes precisely $\pi^c$ to the Jacobian of the
pullback of $\Omega_{X/\Gamma}$, as may be checked after extension
to $E_\gamma$. Thus $\Pi$ is locally an analytic isomorphism on the
free generic locus. Its pulled-back density is
$(Q')^{-c}|du_1\cdots du_{2n}|_{F'}$, with integral $(Q')^{-(2n-c)}$. Summing and dividing by $|\Gamma|$ gives
\[
 \begin{aligned}
 (Q')^{2n}\int_{(X/\Gamma)^\circ(F')}|\Omega_{X/\Gamma}|_{F'}
 &=\sum_{\gamma,c}(Q')^c\left(\frac{1}{|\Gamma|}\sum_{g\in\Gamma}\#(X^{(g)})^\gamma_{\age=c}(\F_{Q'})\right)\\
 &=\sum_{\gamma,c}(Q')^c\,\#\bigl((X^\gamma_{\age=c})/\Gamma\bigr)(\F_{Q'}),
 \end{aligned}
\]
since a rational orbit with stabilizer $\Gamma_y$ has $|\Gamma|/|\Gamma_y|$ geometric lifts, each fixed under $|\Gamma_y|$ twists of Frobenius.

We next identify the integral on the original fibre. For a
stable coarse point $y$ write $\alpha_i(y)$ for its scalar gerbe
class, with the band of Theorem~\ref{thm:atlas}(3). Set
$\chi_0=1$ and $\chi_1(\alpha)=\exp(2\pi\sqrt{-1}\inv_{F'}(\alpha))$.
On a tube of type $R$, the possible classes lie in
$\Br(F')[g_R]\subseteq\Br(F')[i]$. At each order $a\mid i$ the
local invariant identifies the classes of order $a$ in
$\Br(F')[i]$ with the primitive fractions of denominator $a$
modulo $1$. The two character sums are $\varphi(a)$ and $\mu(a)$,
respectively, by divisor inversion. Since the mass per class
depends only on the order, including zero mass for excluded orders,
Theorems~\ref{thm:H1} and~\ref{thm:flag-descent} give
\[
 \calI_j(K_i;Q')=(Q')^{2n}\int_{K_i^\s(F')}
 \chi_j(\alpha_i(y))|\Omega_{K_i}|_{F'}\qquad(j=0,1).
\]
Properness partitions all stable points into these finitely many
tubes according to reduction on the coarse space. The integrals
converge absolutely by Proposition~\ref{prop:mobius} applied to
the unweighted sector masses.

On $h_i^{-1}(U)$ we can integrate first along the smooth fibres,
using a common local base form for both fibrations, as in
Lemma~\ref{lem:basept-vol}. Here $U$ is taken over $F'$.
Removing the complement discards a proper closed subset of the
generic fibre of measure zero and retains smooth curves with
singular reduction. On the fibre over $C$, pushforward takes a
Picard class $x$ to $y$ with the same scalar gerbe, so
$\alpha_i(y)=\beta_C(x)$. For the line bundle $x_0$ of
Lemma~\ref{lem:basept-vol}(1) the constant phase is $1$.
By \eqref{eq:prym-pairing} the phase at $x_0+z$ is
\[
 \exp\bigl(\pm2\pi\sqrt{-1}\langle z,\rho_C\rangle_{\mathrm{Tate},P_C}\bigr).
\]
The unweighted fibre integral is always $\vol(P_C(F'))$.
For $\rho_C\ne0$ local duality makes the character in $z$
nontrivial, so the weighted integral vanishes by orthogonality.
Precisely in this case the dual fibre
$\bar h_i^{\prime\,-1}(C)$ has no $F'$-point by
Lemma~\ref{lem:prym-ind}. For $\rho_C=0$ the phase is identically
$1$, so the weighted integral equals the dual fibre volume by
Lemma~\ref{lem:basept-vol}(2). Integrating over $U(F')$ and discarding the null
complement of $\bar h_i^{\prime\,-1}(U)$ in the free quotient
proves \eqref{eq:H3}.
\end{proof}

\subsection{Canonical singularities, log resolution, and proof of Theorem~\ref{thm:main}}\label{subsec:H4}

\begin{lem}[The Batyrev--Denef identity]\label{lem:H4}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,nosep]
\item Over $K$, $K_m$ has rational, Gorenstein, canonical singularities with $\omega_{K_m}\cong\OO_{K_m}\cdot\Omega_{K_m}$.
\item Put $Z=K_m\setminus K_m^\s$. Let $\pi:\widetilde K_m\to K_m$
be the base change to $K$ of the strong log resolution of the
pair chosen in \textnormal{(E4)}. It is an isomorphism over $K_m^\s$, with simple normal crossings divisor $(\pi^{-1}(Z))_{\red}=\bigcup_{j\in I}D_j$. The components are exceptional and geometrically irreducible by the codimension bound and \textnormal{(E4)}, with discrepancies $a_j\ge 0$. Write $\calD_J^\circ$ for the stratum of the integral model defined as in \eqref{eq:snc}. After enlarging $N_0$ by finitely many primes, every finite place $\frakp\nmid N_0$ of norm $Q$ satisfies
\begin{equation}\label{eq:dag}
\begin{aligned}
 \sum_{J\subseteq I}\#\calD_J^\circ(\F_Q)\prod_{j\in J}\frac{Q-1}{Q^{a_j+1}-1}
 =\;&\#_\orb\bigl([K'_m/\dual[m]]\bigr)(\F_Q)\\
 &+\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}V^{(m/d)}_{d,b}(Q)\left(\frac{d}{b}\right)^8
 \frac{\#B(\F_{Q^b})}{\#B(\F_Q)}\,\#_\orb\bigl([K'_{m/d}/\dual[m/d]]\bigr)(\F_{Q^b}).
\end{aligned}
\end{equation}
\item There is a common denominator $D(Q)=C\,Q^M\prod_{s=1}^h(Q^{k_s}-1)\in\Z[Q]$ with $C,k_s\ge 1$ and $M\ge 0$ such that $D(Q)\prod_{j\in J}\frac{Q-1}{Q^{a_j+1}-1}$ and $D(Q)V^{(m/d)}_{d,b}(Q)$ lie in $\Z[Q]$ for all $J\subseteq I$, $1<d\mid m$ and $b\mid d$.
\end{enumerate}
\end{lem}

\begin{proof}
For $m=1$ the fibre is a point, with identity resolution and
$D(Q)=1$. Suppose $m\ge2$.

(1) Lemma~\ref{lem:rat-roof} and the covering charts of Theorem~\ref{thm:atlas} model $K_m$ \'etale locally by $\calM_\tau=Z_\tau\git G_\tau$. Rational singularities of $Z_\tau$ (Lemma~\ref{lem:frs}) descend by Boutot's theorem \cite{Boutot87}, so $K_m$ is normal and Cohen--Macaulay. The form $\Omega_{K_m}$ generates $\omega_{K_m^\s}$ and the complement has codimension at least two. Thus $\omega_{K_m}$ is trivial and $K_m$ is Gorenstein. For any resolution $\pi:\widetilde K_m\to K_m$, Kempf's criterion \cite[p.~50]{Kempf73}, \cite[Lem.~5.12]{KM98} gives $\pi_*\omega_{\widetilde K_m}=\omega_{K_m}$. Hence $\pi^*\omega_{K_m}\hookrightarrow\omega_{\widetilde K_m}$ and the discrepancies are nonnegative integers.

(2) To spell out the order of choices, the characteristic-zero
pair is already defined over $K_{\mathrm{aux}}$ after (E1)--(E2).
Its stable open is smooth there by simplicity, the vanishing of
trace-free obstructions on the abelian surface and the surjective
differential of the shear. Hence resolution and principalization
\cite{Hironaka64} give a projective log resolution over
$K_{\mathrm{aux}}$ by smooth centres above $Z$, independently of
any integral model or discrepancy bound. Split its finitely many
boundary components in (E4) at the same time as the data in (E3).
Every $D_j$ is exceptional since $\codim Z\ge 2$ by the stratum
dimension estimate in the proof of Theorem~\ref{thm:hartogs}. By resolution independence
\cite{Batyrev98} this resolution computes \eqref{eq:snc}.

Spread the resolution over $R_0$ and enlarge $N_0$ so that
$\widetilde{\calK}_m$ is smooth projective, $\bigcup_j\calD_j$
is relative simple normal crossings, and its complement maps
isomorphically to $\calK_m^\s$. In detail, spread the isomorphism
and its inverse, and require each closed intersection to be smooth
of the expected relative codimension, allowing empty intersections.
These finitely many conditions hold after localization by finite
presentation and properness of the closed intersections. The divisor
of the rational top form $\pi^*\Omega_{K_m}$ has horizontal part
$\sum_j a_j\calD_j$ by (1). Inverting the finitely many primes
under its vertical part makes the remaining local factor a unit.
This last enlargement is simultaneous with the ones for all
primitive models. It need not be uniform as $m$ varies.

Over $F=K_\frakp$, Theorems~\ref{thm:H1} and~\ref{thm:flag-descent}, change of variables and properness give
\[
 Q^{2-2m^2}\calI_0(K_m;Q)
 =\int_{K_m^\s(F)}|\Omega_{K_m}|_F
 =\int_{\widetilde{\calK}_m(\OO_F)\setminus\bigcup_j D_j(F)}|\pi^*\Omega_{K_m}|_F .
\]
On a residue disc over $\calD_J^\circ(\F_Q)$ the density is $\prod_{j\in J}|t_j|_F^{a_j}$ in local parameters, with a uniformizer $\pi_F$. Each complementary coordinate ranges over $\pi_F\OO_F$ of measure $Q^{-1}$, while decomposing $\pi_F\OO_F$ into valuation shells $\pi_F^n\OO_F^\times$ ($n\ge 1$) of measure $(1-Q^{-1})Q^{-n}$ shows that each divisor coordinate $j\in J$ contributes
\[
 Q\int_{\pi_F\OO_F}|t|_F^{a_j}\,|dt|_F
 =Q(1-Q^{-1})\sum_{n\ge 1}Q^{-n(a_j+1)}
 =\frac{Q-1}{Q^{a_j+1}-1}
\]
after normalization (which also gives $1$ when $a_j=0$). Summing over $J\subseteq I$ gives the left side of \eqref{eq:dag} for $\calI_0$ (cf.\ \cite{Denef87}). Applying Proposition~\ref{prop:H3} over $F$ and its unramified degree-$b$ extensions in \eqref{eq:MI} gives the right side.

(3) For each $d\mid m$ and $b\mid d$, apply the finite expansion
of Proposition~\ref{prop:mobius} over $\Q(t)$. At $N=1$ the term
$eh=1$ of \eqref{eq:F-rec} is empty. Thus the initial value uses
only smaller first indices, rational constants and Laurent
monomials. The remaining divisions in \eqref{eq:forcing} and its
solution introduce only integer factors, powers of $t$ and
$1-t^{1-g}$ for $g\le0$, a list of forms preserved by
$t\mapsto t^h$. Include the factors in \eqref{eq:V-kernel} and
the $Q^{a_j+1}-1$ in (2), with repetitions as needed. The product
clears all denominators. This argument makes no assertion about
the reduced denominator of the sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $m=1$, $K_1=\Spec K$ and \eqref{eq:unified} reads $1=1$. Fix $m\ge2$. With $K$ and the finite set of excluded
places now fixed, \eqref{eq:dag} holds at every remaining finite
place of $K$. Following the arithmetic comparison method of
Ito \cite{Ito04}, we lift this identity to virtual Galois
representations and separate $u$ and $v$ by the weight and
Hodge--Tate gradings. Here the extension fields in the transfer
require Adams operations and a polynomial realization of the ratio
of abelian point counts.

Choose a rational prime $\ell\nmid N_0\operatorname{disc}(K/\Q)$ and a place $\lambda\mid\ell$ of $K$, so $K_\lambda/\Q_\ell$ is unramified. Let $S$ consist of the finite places over $\ell N_0$ and let $G_{K,S}$ be the Galois group of the maximal extension of $K$ unramified outside $S$ at finite places. Write $\calC_\ell^\ssloc$ for the category of finite-dimensional continuous semisimple $\Q_\ell$-representations of $G_{K,S}$ that are Hodge--Tate at the local absolute Galois group $G_{K_\lambda}$ and whose simple summands $W$ are pure of integral weights $w(W)$. Chevalley--Serre semisimplicity of tensor products \cite{Chevalley55,Serre94} and closure of Hodge--Tate representations under subquotients, sums, tensor and exterior powers \cite{Fontaine82} make $K_0(\calC_\ell^\ssloc)$ a $\lambda$-ring. With $\C_\ell$ the completed algebraic closure of $\Q_\ell$, define on simple objects
\[
 \HD(W;u,v):=\sum_{p\in\Z}\bigl(\dim_{K_\lambda}(W\otimes_{\Q_\ell}\C_\ell(p))^{G_{K_\lambda}}\bigr)\,u^p v^{w(W)-p}.
\]
The weight decomposition is canonical and compatible with tensor and exterior powers. So is the Hodge--Tate grading by exactness and tensor compatibility of the Hodge--Tate functor \cite{Fontaine82}. Thus $\HD$ is a $\lambda$-ring map to $\Z[u^{\pm1},v^{\pm1}]$ with $\HD(\Q_\ell(\mp1))=(uv)^{\pm1}$ and $\HD(\psi_b W;u,v)=\HD(W;u^b,v^b)$ for the $b$-th Adams operation $\psi_b$.

For $X/K$ with smooth projective model over $R_0$, write $H^k(X)=H^k_{\text{\'et}}(X_{\overline K},\Q_\ell)$ and use superscript $\ssloc$ for semisimplification. Deligne's Weil~I \cite{Deligne74} and Faltings--Tsuji comparison \cite{Faltings89,Tsuji99} give $H^k(X)^\ssloc\in\calC_\ell^\ssloc$ of pure weight $k$ with $\HD(H^k(X)^\ssloc)=\sum_{p+q=k}h^{p,q}(X_\C)u^p v^q$, since algebraic Hodge numbers are unchanged by extension to $K_\lambda$ or $\C$. In particular, restricting a global composition series at $\lambda$
and using exactness shows that semisimplification preserves the
local Hodge--Tate multiplicities. For $P(Q)=\sum c_r Q^r\in\Z[Q]$, set $\calT(P)=\sum c_r[\Q_\ell(-r)]$. Its trace at geometric Frobenius $\Frob_\frakp^\geom$ is $P(Q)$ for $\frakp\notin S$ of norm $Q$, and $\HD(\calT(P))=P(uv)$.

For each finite place outside $S$ we use geometric Frobenius
on cohomology, the inverse of the arithmetic generator used to
label finite-field orbits. We first multiply \eqref{eq:dag} by the
auxiliary $D(Q)$ of Lemma~\ref{lem:H4}(3). This clears the scalar
weights. The remaining ratio of point counts of $B$ will be the
trace of a virtual representation, so no quotient in the
representation ring is needed. We now construct the two classes in
$K_0(\calC_\ell^\ssloc)$.
\begin{itemize}[leftmargin=1.8em,nosep]
\item Write $D_L=\bigcap_{j\in L}D_j$ with $D_\emptyset=\widetilde K_m$. Put $P_J(Q)=D(Q)\prod_{j\in J}\frac{Q-1}{Q^{a_j+1}-1}\in\Z[Q]$ and
\[
 \calL:=\sum_{J\subseteq I}\calT(P_J)\cdot\sum_{L\supseteq J}(-1)^{|L\setminus J|}\sum_{k\ge 0}(-1)^k[H^k(D_L)^\ssloc].
\]
The closed intersections $D_L$ are smooth projective, including
the empty-index case. Their components need not be individually
defined over $K$ since we take the cohomology of each whole
intersection with its Galois action. Inclusion--exclusion and Grothendieck--Lefschetz
give trace $D(Q)$ times the left side of \eqref{eq:dag}. The
same inclusion--exclusion computes $E_c(D_J^\circ)$ by additivity
of compactly supported mixed Hodge structures. Thus
$\HD(\calL)=D(uv)\Est(K_m;u,v)$.
\item For $r\mid m$, write $\Gamma=\dual[r]$, constant over $R_0$ and hence commuting with Frobenius. Put
\[
 \calH_r:=\sum_{\gamma\in\Gamma}\sum_{c,k\ge 0}(-1)^k
 \bigl[(H^k((K'_r)^\gamma_{\age=c})^\Gamma(-c))^\ssloc\bigr].
\]
Then $\Tr(\Frob_\frakp^\geom|\psi_b(\calH_r))=\#_\orb([K'_r/\Gamma])(\F_{Q^b})$ and $\HD(\psi_b(\calH_r))=\Eorb([K'_r/\Gamma];u^b,v^b)$.
Indeed, the point count on each quotient of a fixed locus of given age is the average of the $\Gamma$-twisted counts as in Proposition~\ref{prop:H3}. Twisted Grothendieck--Lefschetz identifies this average with the alternating trace of the $b$-th power of Frobenius on invariants, since $|\Gamma|^{-1}\sum_{g\in\Gamma}g^*$ projects onto them. Hodge--Tate comparison is functorial for this projector.
For a complex fixed-age locus $X$, pullback identifies
$H^k(X/\Gamma,\Q)$ with $H^k(X,\Q)^\Gamma$ as mixed Hodge
structures. Indeed, for the finite quotient map $f$ the higher
direct images of $\Q$ vanish by proper base change, and
$(f_*\Q)^\Gamma=\Q$ by transitivity on each geometric fibre.
Averaging is exact and pullback respects mixed Hodge structures.
Thus comparison is needed only on the smooth projective fixed
loci. The twist $(-c)$ supplies the age factor. The Adams
operation raises eigenvalues to their $b$-th powers and is
additive on virtual classes, so the sign $(-1)^k$ persists
also for even $b$.
\item Let $W_B=H^1(B)^\ssloc$. For its eight Frobenius eigenvalues
$x_s$, the exterior algebra description of cohomology gives
\[
 \frac{\#B(\F_{Q^b})}{\#B(\F_Q)}
 =\prod_{s=1}^8[b]_{x_s}=R_b(e_1,\ldots,e_8),
\]
where $e_j$ are the elementary symmetric functions and $R_b$ has
integer coefficients. Thus
$\calB_b=R_b([\Lambda^1 W_B],\ldots,[\Lambda^8 W_B])$
has the required trace. Under $\HD$ the eight variables specialize
to four copies each of $u$ and $v$, since $\dim B=4$ and
$\HD(W_B)=4u+4v$. This gives $\HD(\calB_b)=[b]_u^4[b]_v^4$.
\item With $Q_{d,b}(Q):=D(Q)V^{(m/d)}_{d,b}(Q)\in\Z[Q]$, define
\[
 \calR:=\calT(D)\cdot\calH_m+\sum_{\substack{d\mid m\\ d>1}}\sum_{b\mid d}\left(\frac{d}{b}\right)^8\calT(Q_{d,b})\cdot\calB_b\cdot\psi_b(\calH_{m/d}),
\]
whose trace is $D(Q)$ times the right side of \eqref{eq:dag}.
Applying the complex calculation of Proposition~\ref{prop:primitive}
to the Hodge realization gives $\Eorb([K'_r/\dual[r]])=B_r$, so $\HD(\calR)$ is $D(uv)$ times the right side of \eqref{eq:unified}.
\end{itemize}
Write $\calL-\calR=[M^+]-[M^-]$ with $M^\pm\in\calC_\ell^\ssloc$. By \eqref{eq:dag} their traces agree on $\Frob_\frakp^\geom$ for every $\frakp\notin S$. These conjugacy classes are dense in $G_{K,S}$ by Chebotarev. Continuity gives equality of characters on the whole group, so Brauer--Nesbitt over $\Q_\ell$ yields $M^+\cong M^-$. Applying $\HD$ to $\calL=\calR$ and dividing by $D(uv)\ne 0$ in $\Q(u,v)$ proves the theorem.
\end{proof}

\section{Exact denominators and Euler formulas}\label{sec:patterns}

Only the kernels in \eqref{eq:unified} can contribute poles.
Subsection~\ref{subsec:poles-general} gives a common denominator
for arbitrary $m$ and a criterion for detecting poles in the
two-variable invariant. We apply the criterion to compute the
reduced denominators of Theorems~\ref{thm:poles-euler}
and~\ref{thm:mixed}. Subsection~\ref{subsec:euler} returns to
arbitrary $m$ and derives the Euler recursion.

\subsection{Common denominators and detection of poles}\label{subsec:poles-general}

\begin{lem}[Cyclotomic denominator support and regularity at $t=0,1$]\label{lem:V-regular}
For every $d\ge 2$, $r\ge 1$, and $g\mid d$, the rational function $V^{(r)}_{d,g}(t)=W^{(r^2)}_{d,g}(t)\in\Q(t)$ is regular at $t=0$ and at $t=1$, and its monic reduced denominator in $\Q[t]$ is a product of cyclotomic polynomials $\Phi_j(t)$ with $j\ge 2$. The divisibilities in \eqref{eq:common-bound} hold for every $m$.
\end{lem}

\begin{proof}
Fix $1<d\mid m$, $r=m/d$, $K=r^2$. At a strict step $x\to y=(a',c')$
of \eqref{eq:period-paths}, put $s=a'/c'$, $E=d/s$ and
$H=H^{(K)}_s=Kd(d-s)-E+1=h_m(E)$. In each trajectory contributing
to $P^{(K)}_{xy}$, a row $(a,c)$ visited at depth $j$ has $a'\mid a$,
$c\mid c'$. Hence $a\mathbf1_{c\mid j}\ge a'\mathbf1_{c'\mid j}$.
The scalings contribute exponent at least $K(a'd/c'-d^2)-1=-H-E$.
The unscaled digits are polynomial and $L_j^{(K)}(1)=I$, so
$M=t^{H+E}P^{(K)}_{xy}$ is polynomial with $M(1)=0$. The edge is
\[
 \frac{P^{(K)}_{xy}}{1-t^{-H}}=t^{-E}\frac{M/(t-1)}{[H]} .
\]
Arrival indices $E>1$ increase strictly by divisibility along
a path. Thus $\sum E\le d(d-1)\le Kd(d-1)$, so the prefactor
removes all negative powers. Since $[d]\mid[m]$, this proves
regularity at $0,1$ and $\calL_m\mid\calU_m$.

Every $\Phi_j(uv)$ is irreducible in $\Q[u,v]$. In the quotient by
this polynomial $uv$ is a unit, so $v=t/u$ identifies the quotient
with the domain $(\Q[t]/(\Phi_j))[u,u^{-1}]$. All factors multiplying
the kernels in \eqref{eq:unified} are polynomials in $u,v$.
Consequently the reduced denominator has the form $\calD_m(uv)$
with $\calD_m\mid\calL_m$. At $m=1$ both divisibilities are immediate.
\end{proof}

This gives an exact calculation for any specified $m$. Form the
polynomial $P_m(u,v)=\calU_m(uv)\Est(K_m;u,v)$ from
\eqref{eq:unified} and \eqref{eq:kernel-period}. Then
\[
 \calD_m(uv)=\frac{\calU_m(uv)}
 {\gcd_{\Q[u,v]}\bigl(\calU_m(uv),P_m(u,v)\bigr)}
\]
with monic normalization. The next lemma often avoids this
two-variable gcd by testing one Laurent coefficient at a time.

\begin{lem}[Maximal poles in two variables]\label{lem:laurent-pole}
Let $j>1$, $\zeta$ a primitive $j$-th root and $t=\zeta\exp X$.
Suppose the largest kernel pole order at $\Phi_j$ is $e>0$.
Let $\calI$ consist of the pairs $(d,b)$ attaining it, and put
$r=m/d$, $N_{r,b}=2b(r^2+1)$, $\nu(d,b)=N_{r,b}-4$.
Then $\Phi_j(uv)$ occurs to order $e$ in $\calD_m(uv)$ iff
\begin{equation}\label{eq:max-residue}
 \sum_{(d,b)\in\calI}(d/b)^8
 \bigl([X^{-e}]V^{(r)}_{d,b}(\zeta\exp X)\bigr)
 (Z^2 B_r)(u^b,(\zeta/u)^b)\ne0 .
\end{equation}
In particular a unique largest $\nu$ on $\calI$ suffices.
Each factor $(Z^2B_r)(u^b,(\zeta/u)^b)$ is supported on $b\Z$, with coefficients
$1,-4(1+\zeta^b)$ at $N_{r,b},N_{r,b}-b$ respectively.
\end{lem}

\begin{proof}
Set $v=t/u$, keeping $u$ indeterminate. Reduction after multiplication
by $\Phi_j(t)^e$ is extraction of $[X^{-e}]$ times
$(\zeta\Phi'_j(\zeta))^e$. In the domain of Lemma~\ref{lem:V-regular}
multiplication by the nonzero $Z^2$ preserves nonvanishing, and
$Z^2 T_b\psi_b B_r=\psi_b(Z^2 B_r)$. This gives both implications.
By the length bound in Lemma~\ref{lem:prim-band} only the partition
$1^{r^2}$ reaches the first two degrees before the Adams operation.
It contributes $Z S_{r^2}$. In \eqref{eq:S-J4} only fixed points can
lower a cycle product's degree by one, each contributing $-2(1+t)$.
Their mean number is one, and $Z$ gives the same correction, including
when $r=1$. This proves the coefficient assertion and the unique
maximum criterion.
\end{proof}

\subsection{Comparing poles across divisors}\label{subsec:blocks}

Fix $n>1$, a primitive $n$-th root $\zeta$ and $t=\zeta\exp X$.
Use $H_E=h_m(E)$, including $H_1=0$. These heights increase strictly
with $E\mid m$, since $H_V-H_U=(V-U)(m^2/(UV)-1)$ for $U<V$.
For $1<d\mid m$ the \emph{block} of size $d$ uses $K=(m/d)^2$.
Write $w^{[d]}$ for its fixed row \eqref{eq:fixed-row}. The index of
$(A,c)$ is $E=dc/A$. Thus
\begin{equation}\label{eq:block-sum}
 [d]V^{(m/d)}_{d,b}=t^{Kd(d-1)}\sum_{c\mid b}w^{[d]}_{(b,c)}.
\end{equation}
A state is terminal if $E=d$. We count regular functions as having
pole order zero.

\begin{lem}[Maximal order and removable factors]\label{lem:block-max}
If $n\nmid m$, the largest kernel order is the maximum of zero and
the orders in blocks of resonant size. Among kernels of this order,
if positive, every maximizer of $N_{m/d,b}$ has resonant size $d$.
In a block with $(d,n)=1$,
a strict period entry increasing the index by a factor whose primes
are all $1\bmod n$ vanishes at $\zeta$.
For $\Omega(m)\le3$, every kernel is regular if $n\mid m^2$ or $n=2$.
\end{lem}

\begin{proof}
We first compare individual entries. Put
$D_{c,b}(t)=\sum_{c\mid i\mid b}\mu(b/i)(t^i-1)$.
Start a period with its initial state's full diagonal product.
A strict digit $(A,c)\to(k,b)$ at depth $J$, $k=(A,J)$,
$c\mid b\mid k$, multiplies this product by
\begin{equation}\label{eq:jump-factor}
 \frac{t^A-1}{t^k-1}D_{c,b}(t)\,
 t^{K((k/b-A/c)J+A-k)+b(J/k-1)-c\lfloor J/A\rfloor}.
\end{equation}
Indeed, replace the diagonal at $J$ by the jump and all lower
diagonals by those of the new state. In \eqref{eq:period-diagonal}
the counts below $J$ at multiples of $b,c,k$ are $J/b-1,J/c-1,J/k-1$.
The lost returns at multiples of $A$ include $J$ itself when $A\mid J$.
Successive replacements in descending depth give the full trajectory.

For $d=\lambda E$, paths to $(\lambda c,c)$ correspond to paths to
$(c,c)$ in size $E$ by dividing first coordinates and strict depths
by $\lambda$. Indeed the former are all multiples of $\lambda$,
the gcd rule scales, and each new second coordinate divides the
scaled-down first coordinate since it divides the final $c$.
Conversely multiplication by $\lambda$ restores the original jumps,
with all intervening diagonals prescribed. Indices, full diagonals
and path denominators agree. Relative to size $E$ with weight
$K\lambda^2$, a jump with smaller first coordinates $A,k$ gains
$f(A)/f(k)$ by \eqref{eq:jump-factor}, where
$f(A)=[\lambda]_{t^A}t^{K\lambda(1-\lambda)A}$. Hence
\begin{equation}\label{eq:row-scale}
 w^{[d]}_{(\lambda c,c)}=\frac{f(E)}{f(c)}w^{[E]}_{(c,c)} .
\end{equation}
Take the size-one row to be $1$. The quotient is a unit when
$n\nmid m$. It is also a unit for resonant $E$, since $(E,n)=1$
by the two factors of $H_E$, and then $n\mid\lambda E$ iff
$n\mid\lambda c$, with simple zeros in both brackets if present.

Suppose $n\nmid m$. Since $[d]$ is a unit, no kernel order exceeds
the maximum row order $e$. If $e>0$, among entries of order $e$ maximize
$N_{r,A}/2=A(1+r^2)$, $r=m/d$. If $\lambda=A/c>1$, passage to
$(c,c)$ in size $d/\lambda$ by \eqref{eq:row-scale} preserves
the order and increases this value by
\[
 c(1+\lambda^2r^2)-\lambda c(1+r^2)
 =c(\lambda-1)(\lambda r^2-1)>0.
\]
Thus every maximizer is terminal. If its size did not resonate,
\eqref{eq:fixed-row} would require a nonterminal predecessor of order
$e$ with first coordinate a multiple of $A$, contradicting maximality
after scaling. Each maximizer contributes
alone at order $e$ in its sum \eqref{eq:block-sum}. Conversely any
order-$e$ sum needs an order-$e$ entry with the same first coordinate.
Thus both successive maxima agree for entries and kernels.

For the vanishing assertion, fix all strict digits except the depth
of the last jump. Its index quotient $(A/k)(b/c)$ divides the
total quotient. If $b>c$, all powers in $D_{c,b}$ agree at $\zeta$,
so it vanishes. Otherwise $i=A/k>1$. The preceding jump, if any,
was at a multiple of $A$. Thus in each block of length $A$ the
eligible offsets are exactly $kj$ with $1\le j<i$, $(j,i)=1$.
The upper endpoint is never eligible. In \eqref{eq:jump-factor}
the only varying factor at $\zeta$ is $\zeta^{cj}$ since $i\equiv1\bmod n$.
Its sum is zero by inclusion--exclusion. For each $\delta\mid i$
the multiples of $\delta$ give $i/\delta-1$ terms, a multiple of $n$,
of ratio $\zeta^{c\delta}=\zeta^c\ne1$.

Now let $\Omega(m)\le3$ and $n\mid m^2$. Each resonant $E$ is proper,
$n\mid(m/E)^2$, and $E\equiv1\bmod n$. In size $E$ either every
prime is $1\bmod n$, so the vanishing just proved offsets every
possible pole, or $E$ is a pair with neither prime $1\bmod n$.
In the latter case $E$ is isolated since $H_Y\equiv1-Y\bmod n$
for $Y\mid E$. At $\zeta$ the digits agree with those for $K=0$.

For this last comparison, in any size $d$ the digits with $K=0$
have the common fixed row
\begin{equation}\label{eq:zero-row}
 w^0_{(A,c)}=\mu(d/A)\mu(c)\frac{t^d-1}{t^A-1}.
\end{equation}
Indeed the added contribution to $(k,b)$ before row scaling uses
$\sum_{c\mid b}\mu(c)D_{c,b}=\mu(b)(t-1)$ by inversion and
$\sum_{A\mid d,\ (A,J)=k}\mu(d/A)$.
For $d\nmid J$, fix a prime $L\mid d$ with $v_L(J)<v_L(d)$.
Toggling $L$ in the squarefree divisor $d/A$ preserves $(A,J)$
and reverses the sign, cancelling the latter sum. For $d\mid J$
it is $\mu(d/k)$, so the row is multiplied by $t$ before scaling
by $t^{-1}$. This proves \eqref{eq:zero-row}. Whenever a period
specializes to this one and $d$ is isolated, its proper-index
entries are regular and uniquely determined at $\zeta$ by
\eqref{eq:fixed-row}. They agree there with \eqref{eq:zero-row},
so every terminal numerator vanishes, cancelling its simple denominator.
This argument requires no equality of the terminal values.

Thus all resonant entries are regular by \eqref{eq:row-scale}, then
all others by triangularity. If $n\mid d$, every resonant state lies
in $S=\{(A,c):n\mid A\}$. At $\zeta$ no digit leaves $S$, by the
geometric quotient in \eqref{eq:jump-factor}. Hence $w^{[d]}$ is
supported there by \eqref{eq:fixed-row}. In each row of $S$ all
counts added at an eligible depth have the same first coordinate
and sum to $t^A-1=0$ by inversion. On $S$ the indicator column of
first coordinate $b$ is therefore multiplied by
$\zeta^{-\mathbf1_{d\mid J}}$ at each digit. Pairing with the fixed
row gives $\zeta^{-1}$ times the same pairing, hence zero. This
cancels $[d]$ in \eqref{eq:block-sum}. Finally if $n=2$ and $m$ is
odd every prime is $1\bmod n$, so the vanishing assertion suffices.
\end{proof}

\subsection{Residues at isolated indices}\label{subsec:isolated}

Here is the arithmetic test in Theorem~\ref{thm:mixed}. It uses the
coefficient recursion of Section~\ref{sec:mobius} and also handles
collisions among the other frequencies. Put
\[
 U_h(t)=t^{-h}h i_h(t),\qquad
 C_e^\times(w)=\sum_{\substack{0\le l<e\\(l,e)=1}} w^l,\qquad C_1^\times=1.
\]
For $E\mid d\mid m$, $b\mid d$, $R=m/d$, define
\[
 Q^m_{d,b}(E;t)=d\,t^{H_E}z^{(R)}_{d,b,1-H_E}(t),\qquad
 Z^m_{d,b}=Q^m_{d,b}(1;t),\qquad
 V^{(R)}_{d,b}=t^{m^2-bR^2}Z^m_{d,b}/[b].
\]
Here $Z^m_{d,b}$ is a scalar coefficient, distinct from the
polynomial $Z$ in \eqref{eq:S-J4}. Missing coefficients are zero.

\begin{lem}[Forcing and the simple-pole test]\label{lem:isolated}
For $E>1$ we have
\begin{equation}\label{eq:Q-force}
 (t^{-H_E}-1)Q^m_{d,b}(E;t)=
 \sum_{\substack{h\mid b,\ e\mid d/b\\1<x=eh\mid E}}
 U_h(t) C_e^\times(t^{(1-H_E)/e})
 Q^{m/x}_{d/x,b/h}(E/x;t^h).
\end{equation}
For $E=d$ this ends at $Q^{m/d}_{1,1}(1;t)=1$.
For isolated $d$ let $A^m_{d,b}(\zeta)$ be the right side for $E=d$
evaluated at $\zeta$ by this recursion. Each kernel in size $d$
has at most a simple pole and
\begin{equation}\label{eq:isolated-res}
 [X^{-1}]V^{(R)}_{d,b}(\zeta\exp X)
  =\frac{\zeta^{m^2-bR^2}}{[b](\zeta)H_d}\,A^m_{d,b}(\zeta).
\end{equation}
Clear the nonvanishing denominators of each $A^m_{d,b}$ separately
as described below, writing its numerator as $P_b(t)=\sum_i p_{bi}t^i$.
The largest pole order in this block equals
\begin{equation}\label{eq:trace-test}
 I_n^m(d)=\mathbf1\left\{
 \sum_{b\mid d}\sum_{i,j}p_{bi}p_{bj}
 \sum_{\delta\mid\gcd(n,i-j)}\delta\,\mu(n/\delta)>0\right\}.
\end{equation}
\end{lem}

\begin{proof}
In \eqref{eq:forcing} a lower exponent $1-h_{m/x}(Y)$ gives
$x(1-h_{m/x}(Y))-m^2(1-1/x)=1-H_{xY}$. Thus the listed frequencies
exhaust the expansion and strict increase identifies $Y=E/x$.
Multiplication by $d$ leaves $h i_h$ after normalizing the child
by $d/x$. Its power of $t$ combines with $t^{-h(1-h_{m/x}(Y))}$
to give $t^{-h}$. This proves \eqref{eq:Q-force}, including
integrality of $(1-H_E)/e$ since $E\mid1-H_E$.

For the terminal coefficient, each recursion path has ordered
factors $x_i=e_i h_i>1$, $\prod e_i=d/b$, $\prod h_i=b$.
After a proper nonempty prefix of product $D$, with $c=\prod h_i$
over that prefix, the denominator is
$t^{-c(H_d-H_D)/D}-1$, since $H_d-H_D=D h_{m/D}(d/D)$.
It is a unit by isolation and $(d,n)=1$. Thus $Q^m_{d,b}(d;t)$
has at most a simple pole with coefficient $-A^m_{d,b}(\zeta)/H_d$.

For any $d$, let $S$ advance the cutoff $N$ by one. Every polynomial
$W$ with Laurent polynomial coefficients gives a regular value
\begin{equation}\label{eq:shift-filter}
 \left.W(S/t)\,dF^R_{d,b}(N;t)\right|_{N=1}
   =\sum_{E\mid d}W(t^{-H_E})t^{-H_E}Q^m_{d,b}(E;t)
\end{equation}
by the finite recursion \eqref{eq:F-rec}. Take
$W(Y)=\prod_{1<E<d,\ E\mid d}(Y-t^{-H_E})$ for isolated $d$.
Only $1,d$ remain with equal nonzero weights at $\zeta$. Their
residues are opposite, proving \eqref{eq:isolated-res}.

For exact integer arithmetic reduce exponents modulo $n$. At a call
$C_e^\times(\zeta^i)$ use $\varphi(e)$ if $n\mid i$ (including $i=0$),
and otherwise use
\[
 (1-\zeta^{ei})\sum_{\delta\mid e}\frac{\mu(\delta)}{1-\zeta^{\delta i}}
\]
by inclusion--exclusion. All these denominators are units since
$(n,e)=1$. Multiply each sum by a common product of the indicated
binomials, retaining multiplicities. With integer coefficients the
sum in \eqref{eq:trace-test} equals
$\sum_b\sum_{k\in(\Z/n)^\times}|P_b(\zeta^k)|^2$ by inclusion--exclusion.
It vanishes exactly when every $A^m_{d,b}(\zeta)$ vanishes.
For $l=n/\gcd(n,i-j)$ the inner sum equals
$\mu(l)\varphi(n)/\varphi(l)$ by evaluation at prime powers.
\end{proof}

For distinct primes $p,q,r$, the numbers of ordered factorizations of
$pq,p^2q,pqr$ before splitting the $x_i$ are $3,8,13$, respectively.
For $p^3$ the number is $4$. Sum only over nonzero support in
\eqref{eq:trace-test}. Include \emph{all} admissible splits.
There are at most $13$ split lists per label for three factors,
by distributing three distinguished prime occurrences into nonempty
ordered groups, marking in advance those belonging to $b$, and then
forgetting distinctions between identical occurrences of the same kind.
Thus the expression has bounded length per index and label using
the divisor sums over $e,h$ and the Ramanujan sum in \eqref{eq:trace-test}.
This bound does not cover factorization, bit costs or enumeration of $n$.

\subsection{Prime and two-factor blocks}\label{subsec:poles-lower}

For a prime $x\mid m$ both kernels in size $x$ have denominator
$[H_x]/[x-1]$. Indeed $x\mid A_x$, $\gcd(A_x,H_x)=x-1$ and
$H_x=x(R_x-1)+1$ in \eqref{eq:ad-bd}, so both $x$ and $R_x-1$
are coprime to $H_x$. This includes $x=2$, $m=2$.

For the diagonal label $b=d$, first coordinates stay equal to $d$,
so every strict digit occurs at depth $d$. By \eqref{eq:jump-factor}
the period entry from $(d,c)$ to $(d,E)$ is $t^{-H_E-E}D_{c,E}$.
Hence for $u_E=w^{[d]}_{(d,E)}$,
\begin{equation}\label{eq:diagonal-block}
 u_1=1,\qquad u_E=\frac{\sum_{c\mid E,\ c<E} u_c\,t^{-E}D_{c,E}}
 {t^{H_E}-1},\qquad
 V^{(m/d)}_{d,d}=\frac{t^{Kd(d-1)}}{[d]}\sum_{E\mid d}u_E .
\end{equation}

\begin{lem}[Weighted squares and distinct pairs]\label{lem:pair-score}
Suppose $\Omega(m)\le3$ and $\Omega(d)=2$.
\begin{enumerate}[leftmargin=1.8em,nosep]
\item For $d=p^2$ the diagonal kernel realizes the least common
multiple of the denominators in this block and its prime subblock,
namely $[H_p][H_d]/([p-1][G])$, where
$G=(p-1)\gcd(K,p+1)$.
\item For $d=xy$ with distinct primes and $n\mid H_d$, the largest
order through sizes $x,y,d$ equals $I_n^m(d)$ if isolated and
$\epsilon_x+\epsilon_y$ otherwise.
\end{enumerate}
\end{lem}

\begin{proof}
Put $S_j^*=1-t^{-j}$. For $d=p^2$, write $a=p-1$, $H=H_p$, $J=H_d$,
$U=H+a$, $V=J+pa$. In \eqref{eq:diagonal-block} one has
$u_p=S_a^*/(t^H-1)$ and $u_d=(1+u_p)S_{pa}^*/(t^J-1)$. Thus
\[
 V^{(m/d)}_{d,d}=\frac{t^{Kd(d-1)}}{[d]}
                 \frac{S_U^* S_V^*}{S_H^* S_J^*}.
\]
Dividing $U,V,H,J$ by $a$ gives respectively
$p^3K,(p^3+p^2)K-1,p^3K-1,(p+1)(p^2K-1)$.
Consequently $(U,H)=(V,H)=(V,J)=a$, $(U,J)=G$, and
$d\mid U$, $p\nmid HJ$. Counting zeros with multiplicity gives
the asserted denominator.

At $n\mid m^2$ regularity holds by Lemma~\ref{lem:block-max}.
At $n\mid a$ every strict entry vanishes at $\zeta$. Elsewhere
the two possible arrivals $p,d$ suffice for the upper bound except
when $n\mid G$, $n\nmid a$. Then $n\mid J$, $n\nmid H$ and
$n\mid Ka$. The period specializes to that for $K=0$.
Indeed all first coordinates and ratios are powers of $p$, so
their differences are divisible by $a$ in \eqref{eq:jump-factor}
and the same holds for $d-s$ in \eqref{eq:period-diagonal}.
Since $d$ is isolated, \eqref{eq:zero-row} cancels the terminal poles.

For $d=xy$ an isolated resonance is covered by Lemma~\ref{lem:isolated}.
If $x\equiv1\bmod n$, then $H_y\equiv H_d\bmod n$. Thus $y$ is
resonant, and Lemma~\ref{lem:block-max} removes the pole of every
step using only $x$. This gives the asserted maximum whether one
or both primes are $1\bmod n$, also with $x,y$ exchanged.
If both $\epsilon$'s are one and a prime resonates, the coefficient
of $X^{-2}$ in $\sum_{E\mid d}u_E$ is
\begin{equation}\label{eq:pair-double}
 \frac1{H_d}\sum_{\substack{i\in\{x,y\}\\n\mid H_i}}
       \frac{S_{i-1}^*(\zeta) S_{d-i}^*(\zeta)}{H_i}.
\end{equation}
Each numerator is nonzero since $(d,n)=1$. If both occur, their
absolute field norms agree, since multiplying an exponent by $x$
or $y$ acts by Galois conjugation on the corresponding factor.
Cancellation would force $H_x=H_y$ by taking norms, impossible.
Two steps are the most possible.
\end{proof}

\subsection{The two-factor formula and its exceptional roots}\label{subsec:two-proof}

\begin{proof}[Proof of Theorem~\ref{thm:poles-euler}(1) up to isolated semiprime roots]
For $m=1$ the sum is empty. For a prime and its square the prime
calculation and Lemma~\ref{lem:pair-score} with $K=1$ give
\eqref{eq:den-lower}, since in each block the diagonal realizes
its maximal order. For $m=pq$ the same degree argument applies to
the prime blocks. Indeed $\nu(d,d)+4=2(m^2/d+d)$ decreases strictly
for $d\mid m$ in increasing order, and degrees within a block are
distinct. Thus in all these cases Lemma~\ref{lem:laurent-pole}
gives $\calD_m=\calL_m$.

Let $m=pq$, $p<q$, $a=p-1$, $b=q-1$, $h=(m-1)^2$. The prime blocks
give the lcm in \eqref{eq:den-lower}. Away from $n\mid h$ this is
exact by Lemma~\ref{lem:block-max}. At $n\mid h$ we have
$H_d=h-d(m/d-1)^2$ and $(m,n)=1$. Thus either both primes resonate
or neither does, since
\[
 n\mid a^2\ \Longleftrightarrow\ n\mid b^2\
 \Longleftrightarrow\ n\mid ab .
\]
Indeed for $L^j\parallel n$ we have $b\equiv-qa\bmod L^{\lceil j/2\rceil}$,
so the valuations agree up to that cutoff. With both resonant,
Lemma~\ref{lem:pair-score} gives exactly one further factor iff
$n\nmid a$ and $n\nmid b$. With neither resonant, these last two
conditions hold and we need a simple pole. For $p=2$ both conditions
hold at every $n>1$ dividing $h$, since $(q-1,2q-1)=1$.
\end{proof}

For the remaining isolated case let $t$ now denote a primitive
$\ell$-th root with $\ell\mid h$, $\ell>1$, $\ell\nmid a^2$.
Write $V_g=V^{(1)}_{m,g}$ and set
\[
 x=t^{m-1},\quad s=t^a,\quad z=t^b,\quad y=sz/x=t^{-ab},
 \quad X_d=t^{-H_d}\quad(d=p,q).
\]
Here $X_p,X_q,y\ne1$. From \eqref{eq:diagonal-block} the value of
$[m]t^{-m(m-1)}(1-t^{-h})V_m$ at the root is
\begin{equation}\label{eq:poles-big}
 1-t^{p-m}-t^{q-m}+t^{1-m}
 +\sum_{d=p,q}\frac{(1-t^{1-d})X_d}{1-X_d}(1-t^{d-m}).
\end{equation}
Put $Y_0=x^a$, $Z_0=x^b$, $\alpha=Z_0/x$, $\beta=Y_0/x$, so
$X_p=\alpha sz$ and $X_q=\beta sz$. Multiplying \eqref{eq:poles-big}
by $x(1-X_p)(1-X_q)$ gives
\begin{equation}\label{eq:poles-six}
 P_*:=(1+x)(1-\alpha\beta s^2z^2)-(1+Y_0)s-(1+Z_0)z+\beta(1+Z_0)s^2z+\alpha(1+Y_0)sz^2.
\end{equation}

\begin{lem}\label{lem:poles-exception}
If $P_*=0$, then $Y_0=Z_0=1$, $z=-s$, and either $x=-1$ or $y=-1$. In particular, $\ell$ is even, $\ell\ge 6$, and both $p,q$ are odd.
\end{lem}

\begin{proof}
Every prime factor of $\ell$ divides $m-1$, so $t\mapsto tx^j$ is a Galois automorphism for every $j\in\Z$, fixing $x$ since $t^h=1$. Let $N:=\ord(Y_0)$. Since $b=m-1-qa$, we have $Z_0=Y_0^\nu$ with $\nu\equiv -q\pmod N$ a unit. Conjugating replaces $(s,z)$ by $(sY_0^j,zZ_0^j)$, so Fourier inversion in $j\in\Z/N\Z$ forces the sum of terms at each frequency modulo $N$ in \eqref{eq:poles-six} to vanish. In the order $1,s,z,s^2z,sz^2,s^2z^2$, the frequencies modulo $N$ are $0,1,\nu,2+\nu,1+2\nu,2+2\nu$.

For $N>2$, all six coefficients are nonzero. Frequency~$0$ requires a partner, so $\nu\equiv -2$, $2\nu\equiv -1$, or $2(\nu+1)\equiv 0\pmod N$. The first two swap under exchanging $s,z$ and require $N$ odd. For $\nu\equiv -2$, frequency~$1$ is isolated unless $N=3$. For $\nu\equiv -1$, frequency~$1$ forces $sz=x$, contradicting $y\neq 1$. The remaining case $\nu\equiv N/2-1$ requires $4\mid N$ (as $\nu$ is a unit), leaving $1,\nu,-\nu,-1$ distinct unless $N=4$.
\begin{itemize}[leftmargin=1.6em,nosep]
\item If $N=3,\nu=1$, frequency~$0$ gives $1+x=sz(s+z)/x$. Taking moduli yields $s/z=x^{\pm1}$. Substituting and cancelling
$1+x\ne0$ gives $s^3=1$ or $z^3=1$. Since $3\mid\ord(x)\mid m-1$,
this forces $Y_0=s^{m-1}=1$ or $Z_0=z^{m-1}=1$, a contradiction.
\item If $N=4,\nu=1$, frequency~$1$ gives $s=-z$, and frequency~$0$ gives $y^2=-1$. Since $\nu\equiv-q\pmod4$ and
$4\mid m-1$, both $p,q\equiv -1\pmod 4$. Thus $v_2(ab)=2$
and $v_2(\ell)=4$. Since $a-b\equiv\ell/2\pmod\ell$, we get $p\equiv q\pmod 8$ and $8\mid m-1$, contradicting $4\mid\ord(x)$.
\item If $N=2$, \eqref{eq:poles-six} collapses to $(1+x)(1-y^2)=0$. If $x=-1$, then $\ell$ is even and $p,q$ are odd, forcing $Y_0=x^a=1$, contradicting $N=2$. Hence $y=-1$, and $x^a=x^b=-1$ gives $c:=v_2(a)=v_2(b)\ge 1$, $v_2(\ell)=2c+1$, and $v_2(m-1)=c$, impossible since $m-1=a+b+ab$.
\item If $N=1$, cancelling $1-y$ gives $(1+x)(1+y)=2(s+z)$, with $x\neq 1$ (else $(1-s)(1-z)=0$). Suppose $x,y\neq -1$. At a $2$-adic valuation normalized by $v(2)=1$, any root of unity $\xi\neq\pm 1$ satisfies $v(1+\xi)\le\frac12$ with equality iff $\ord(\xi)=4$. Indeed, $1+\xi$ is a unit if the order has a nontrivial odd part, and $\Phi_{2^k}(-1)=2$ gives valuation $2^{1-k}$ for order $2^k$ with $k\ge2$. Thus $v((1+x)(1+y))\le 1$ while $v(2(s+z))\ge 1$, forcing $\ord(x)=\ord(y)=4$, hence $|s+z|=1$ and $s/z$ is a primitive cube root of unity. Writing $k:=v_2(\ell)$ gives $v_2(m-1)=v_2(ab)=k-2$, $4\mid a,b$, and $2^k\mid(a-b)$, hence $v_2(a)=v_2(b)=c\ge 2$ and $v_2(a+b+ab)=c+1<2c$, contradiction.
\end{itemize}
Therefore $N=1$, $x=-1$ or $y=-1$, and $s+z=0$. Evenness of $\ell$ forces $p,q$ odd, and $\ell\in\{2,4\}$ was excluded by $\ell\nmid a^2$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:poles-euler}(1)]
If $P_*\ne0$ then $V_m$ detects the simple pole. Otherwise we show
that $V_1$ does. By Lemma~\ref{lem:poles-exception},
$a-b\equiv\ell/2\bmod\ell$, so $4\mid\ell$ since $a,b$ are even.
Then $t^{a^2}=t^{b^2}=y^{-1}$, $U=s^2=-xy$, and $w=t^{2-m}=t/x$
has order $\ell$, with $w^m=t$.

In \eqref{eq:Q-force} for $A^m_{m,1}(t)$ the direct step gives
$U_1(t)C_m^\times(w)$. The two chains through sizes $d=p,q$ add
$U_1(t) C_{m/d}^\times(w^d)U_1(t)C_d^\times(t^{2-d})/(y-1)$ each.
For $c=t^{d-1}=\pm s$ we have $w^d=tc/x$,
$C_d^\times(t^{2-d})=t(1-cy)/(c-t)$ and $C_{m/d}^\times(w^d)=(w^d-t)/(1-w^d)$.
Subtracting both $C_{m/d}^\times(w^d)$ from $(w-t)/(1-w)$ gives
$C_m^\times(w)$ by inclusion--exclusion. Hence
\begin{equation}\label{eq:poles-small}
 R:=\frac{A^m_{m,1}(t)}{t U_1(t)}
 =\frac{1-x}{x-t}+\frac{ty-1}{y-1}
       \sum_{c=\pm s}\frac{(c-x)(1-c)}{(x-tc)(c-t)} .
\end{equation}
All denominators are nonzero since $y\ne1$, $w,w^d\ne1$ and
$4\mid\ell$ excludes $t^{d-2}=1$ for odd $d$.
The automorphism $t\mapsto-t$ fixes $x,y,s$. Multiply $R$ by
$(x-t)(y-1)(x^2-t^2U)(U-t^2)$. Expanding with $U=-xy$, its even part is
\[
 \begin{cases}
 2y(y-1)(t^2-1)^2 & (x=-1),\\
 4x^2(t^2-1)(t^2+x) & (y=-1).
 \end{cases}
\]
The first is nonzero. In the second case $x=U=t^{2a}$, so
$x=-t^2$ would give $2a-2\equiv\ell/2\equiv ab\bmod\ell$,
impossible modulo $4$. Thus $R\ne0$, proving the claim by
\eqref{eq:isolated-res}.
\end{proof}

\begin{rem}[Concrete illustration at $m=21$]\label{rem:m21}
At $m=21$ and a primitive eighth root $t$, we have $x=y=-1$,
$z=-s$ and $Y_0=Z_0=1$. Thus $P_*=0$ in \eqref{eq:poles-six},
so $V_{21}$ misses $\Phi_8$ while $V_1$ detects it. So does $V_7$.
Indeed, for $(d,b,r)=(21,7,1)$, the terms $(e,h)=(3,7),(3,1),(1,7)$
in \eqref{eq:forcing} give, using $t^4=-1$,
\[
 42c_{-399}(t)=(1-t^2)\bigl(2(t^3-t^2)-t(t-1)^2-t(1-t^2)\bigr)=4t^3.
\]
Thus the pole from $1-t^{400}$ survives, as all other coefficients
below exponent $1$ are regular. At order $4$, \eqref{eq:pair-double} gives the double
pole $\Phi_4^2$ of $V_{21}$ since $4\mid a^2$.
\end{rem}

\subsection{Prime cubes}\label{subsec:poles-cubic}

\begin{proof}[Proof of Theorem~\ref{thm:poles-euler}(2)]
Write $r=p^3/d=p^i$ and $b=p^j$. The prime-to-$p$ part of
$(\nu(d,b)+4)/2=p^j(1+p^{2i})$ increases strictly with $i=0,1,2$.
It starts at $2$ for odd $p$ and $1$ for $p=2$, then equals
$1+p^{2i}$. Hence the degree determines $i$ and then $j$.
Lemma~\ref{lem:laurent-pole} applies at every factor of $\calL_m$.
\end{proof}

\begin{rem}[Four triple poles at $m=27$]\label{rem:four-poles}
At a primitive fourth root, put $P=P^{(1)}$ for $d=27$.
A path with three strict steps must visit ratios $27,9,3,1$.
The successive indices are $3,9,27$, with heights $H_3,H_9,H_{27}$
equal to $484,640,676$, and $[27]$
is nonzero. Order states within each ratio by increasing first
coordinate. Evaluating the three successive blocks of $P$ by the
digit formula in Subsection~\ref{subsec:compat-cor} gives
\[
 \begin{pmatrix}-2&2\end{pmatrix}
 \begin{pmatrix}6&6&0\\0&2&2\end{pmatrix}
 \begin{pmatrix}-18&18&0&0\\0&-6&6&0\\0&0&-2&2\end{pmatrix}
 =\begin{pmatrix}216&-168&-56&8\end{pmatrix}.
\]
These are the path numerators after removing the common prefactor
and the three common simple pole factors. Shorter paths have
order at most two. Thus each of the four kernels $V^{(1)}_{27,b}$
has a triple pole. Among the kernels with a triple pole at $\Phi_4$,
only $(27,27)$ attains the highest Laurent degree, $\nu(27,27)=104$.
For comparison, $\nu(3,3)=488$, but $V^{(9)}_{3,3}$ has only a simple
pole there since its reduced denominator is $[242]_{t^2}$ by \eqref{eq:ad-bd}.
\end{rem}

\subsection{Mixed triples}\label{subsec:mixed-proof}

\begin{prop}[Maximal kernel order]\label{prop:mixed-kernel}
For both shapes in Theorem~\ref{thm:mixed}, its $e_n$ is the
multiplicity of $\Phi_n$ in $\calL_m$.
\end{prop}

\begin{proof}
Lemma~\ref{lem:block-max} proves the first rule. In the remaining
cases, if $n\nmid H_m$, it suffices to maximize over zero and the
resonant proper blocks. Other blocks can inherit the same order. The prime
calculation and Lemma~\ref{lem:pair-score} give exactly the second
rule, since a square block realizes the prime contribution or higher and
incomparable blocks enter by maximum.

Suppose $n\mid H_m=(m-1)^2$. Then $(m,n)=1$, and $n\mid z^2$
iff $s\mid z$ for $s$ in the third rule. Since
$H_m-H_E=E(m/E-1)^2$, resonance for $E>1$ is equivalent to
$m/E\equiv1\bmod s$, or $E\equiv1\bmod s$. Two prime occurrences
equal to $1\bmod s$ force the third. With none, $m$ is isolated
and Lemma~\ref{lem:isolated} applies.

With three, all indices $E>1$ resonate. Each step gaining an order
must use at least one occurrence with $\epsilon_x=1$ by
Lemma~\ref{lem:block-max}. Let $k$ count these occurrences.
If $k>0$ take their product $d$. In \eqref{eq:diagonal-block}
the coefficient of $X^{-k}$ in $\sum_{E\mid d}u_E$ is
\[
 \prod_{i=1}^k(1-\zeta^{1-x_i})
 \sum_{\text{distinct orders of }x_1,\ldots,x_k}
       \ \prod_{j=1}^k H_{x_1\cdots x_j}^{-1}.
\]
Indeed only complete chains contribute. From a prefix $C$ the next
numerator is $1-\zeta^{-C(x_i-1)}=1-\zeta^{1-x_i}$ since
$n\mid s^2$ and $s\mid C-1,x_i-1$. The common product is nonzero
and the sum positive. For $k=0$ the upper bound suffices.

\smallskip\noindent
\emph{One occurrence.}
Write $m=aD$ with $a\equiv1\bmod s$. The other two occurrences
form $D$, possibly a square, and $(a,D)=1$. Precisely $a,D,m$
resonate. The index $D$ is isolated both here and at multiplier
$D$ itself, by the same complement criterion since $s\mid D-1$.
At multiplier $D$, Theorem~\ref{thm:poles-euler}(1) supplies a
simple pole. Indeed for a distinct pair neither prime is $1\bmod n$,
and for $D=p^2$ the factor $[h_D(D)]/[p-1]$ survives since
$n\mid(D-1)^2$ and $n\nmid p-1$. Thus $A^D_{D,g}(\zeta)\ne0$ for some $g\mid D$ by
\eqref{eq:isolated-res}.

At most two resonances occur along a chain. If $\epsilon_a=0$,
a chain through $a$ loses its incoming pole and a chain through
$D$ loses the outgoing one by Lemma~\ref{lem:block-max}. The
isolated numerator in size $D$ agrees at $\zeta$ with that for
multiplier $D$ since $a^2\equiv1\bmod n$ in \eqref{eq:Q-force}
and each $e\mid D$ is invertible modulo $n$. This gives order one.

Suppose $\epsilon_a=1$. For $f\mid m$, $E=a,D$, put $g_E=(f,E)$,
$j_E=E/g_E$ and
\[
 T_E'=A^m_{E,g_E}(\zeta)\,
       A^{m/E}_{m/E,f/g_E}(\zeta^{g_E}).
\]
Both $a$ and $D$ are isolated at multiplier $m$. For $E=a$ the
cofactor is $D$, possibly a square, isolated at multiplier $D$ as
shown above. For $E=D$ the cofactor is the prime $a$, isolated at
multiplier $a$ since $n\mid(a-1)^2$. As $(m,n)=1$, $\zeta^{g_E}$
is still primitive. Thus both factors are isolated numerators. We claim
\begin{equation}\label{eq:one-prime}
 [X^{-2}] Z^m_{m,f}=\frac1{H_m}
                \sum_{E=a,D}\frac{j_E T_E'}{H_E}.
\end{equation}
Indeed, as rational functions,
\[
 Q^m_{m,f}(E;t)=Q^m_{E,g_E}(E;t)\,Z^{m/E}_{m/E,f/g_E}(t^{g_E}).
\]
In \eqref{eq:Q-force} the steps consuming $E$ have total $h$-product
$g_E$ and $e$-product $j_E$ because $(E,m/E)=1$. Conversely every
such split for $(E,g_E)$ is allowed for $(m,f)$. The weights up
to that cut coincide, and all paths leave the same last factor.
This includes every allocation within a square.
The two simple coefficients have opposite signs in the formulas
for $Q$ and $Z$ in Lemma~\ref{lem:isolated}, and the second uses
$g_E X$. Since $H_m-H_E=E h_{m/E}(m/E)$, we get
\[
 [X^{-2}]Q^m_{m,f}(E;t)=-\frac{j_E T_E'}{H_E(H_m-H_E)} .
\]
Now use \eqref{eq:shift-filter} with
$W(Y)=(Y-t^{-H_m})\prod_{1<J\mid m,\ n\nmid H_J}(Y-t^{-H_J})$.
This kills the terminal term and every nonresonant term exactly.
At $1,a,D$ the product after the first factor specializes to the
same nonzero scalar. The first factor has linear term
$(H_m-H_E)X$. All three coefficients have order at most two,
so the vanishing of the $X^{-1}$ coefficient gives
\eqref{eq:one-prime}.

Compare $f=g,ag$ for the $g$ chosen above. For $L=m$ or $a$ and
a primitive $n$-th root $\xi$, \eqref{eq:Q-force} gives
\[
 A^L_{a,1}(\xi)=(1-\xi^{-1})\frac{\xi^{1/a}-\xi}{1-\xi^{1/a}},
 \qquad A^L_{a,a}(\xi)=1-\xi^{1-a},
\]
where $1/a$ is the inverse modulo $n$. Apply the Galois automorphism
$\sigma(\xi)=\xi^{-1/a}$ factor by factor. We have
$1-\xi^{1/a}=\sigma(1-\xi^{-1})$ and
$\xi^{1/a}-\xi=\xi^{1/a}\sigma(1-\xi^{1-a})$.
Since roots of unity have absolute norm one, the two numerators
have equal absolute norms, nonzero since $\epsilon_a=1$.
In the $E=a$ summand the pair factor is $A^D_{D,g}(\zeta)$ or its
conjugate, while $j_a$ changes from $a$ to $1$. Thus the absolute
norm drops by $a^{\varphi(n)}$. In the $E=D$ summand both $j_D$
and the pair factor are fixed and the prime factors at $\zeta^g$
have equal norms. The two sums cannot both vanish, even if the
second summand is zero. The unit relating $Z^m_{m,f}$ to the
kernel preserves this double pole.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
By Proposition~\ref{prop:mixed-kernel} it remains to prove
\eqref{eq:max-residue} for $e=e_n>0$. Thus $n\ne2$ and $n\nmid m$.
Write $(w,b)$ for $(m/d,b)$ in this proof. Let $N$ be the largest
$N_{w,b}$ among terms of order $e$. A unique maximizer suffices.
In a tie containing $b=1$, exactly one maximizer has this label.
Its Laurent factor has coefficient $-4(1+\zeta)\ne0$ at $N-1$
by Lemma~\ref{lem:laurent-pole}. Lower tops are even, and every
other tied factor has support in $b\Z$ with $b>1$ dividing $N$.

Consider a tie with all maximizing labels greater than one, say
$b(w^2+1)=f(v_0^2+1)$ with $w>v_0$, hence $b<f$.
The smaller size $d=m/w$ cannot use $b=d$, since the diagonal
half-degree $m^2/d+d$ decreases strictly with $d$. Nor can it be
a prime or a square, as their diagonals attain the block maximum.
Thus $w=x$ is prime and $d$ is a distinct pair with $b$ prime.

Write $b=z$, $d=yz$, $m=xyz$ with $y\ne z$. Since $v_0<x$,
$v_0\mid yz$. If $z\mid v_0$, the tie forces $z\mid f$, impossible
since $fv_0\mid m$ and then $z\ne x$. If $v_0=y$, then
$f\mid\gcd(xz,z(x^2+1))=z$. Hence $v_0=1$.

Both $yz$ and $m$ resonate by Lemma~\ref{lem:block-max}, so
$s\mid x-1$ by the complement criterion above. Since $s>1$, $x$ is odd.
The tie gives $(x^2+1)/2=f/z\mid xy$, coprime to $x$ and greater
than one, hence equal to $y$. Now $y-1=(x-1)(x+1)/2$ is divisible
by $s$, so all three occurrences are $1\bmod s$.
Proposition~\ref{prop:mixed-kernel} and Lemma~\ref{lem:pair-score}(2)
applied to the maximizing pair give
\[
 0<e=\epsilon_x+\epsilon_y+\epsilon_z\le\epsilon_y+\epsilon_z.
\]
Thus $n\mid x-1$, hence $n\mid y-1$. This leaves $\epsilon_z=e=1$.
The prime diagonal of size $z$ therefore has order $e$ at a strictly
larger degree, a contradiction.
\end{proof}

\begin{rem}[Degree collisions]\label{rem:nu-collisions}
At $m=12$, $(d,b)=(4,1),(6,2)$ share degree $\nu=16$.
So do $(10,2),(20,5)$ at $m=20$, and $(10,1),(30,5)$ at $m=30$,
where $(10,2),(30,10)$ also share degree $36$. A collision need
not be at the largest degree among the maximal poles.
The supplement checks this distinction on six examples.
\end{rem}

\subsection{Euler values at $t=1$}\label{subsec:euler}

\begin{prop}[Exact $t\to 1$ limit recurrence for $z^{(r)}_{d,b,a}(1)$]\label{prop:euler-limit}
For every $r\ge 1$, $d\ge 1$, $b\mid d$, and every exponent $a\le 1$ appearing in the expansion $F^r_{d,b}(N;t)=\sum_{a\le 1}z^{(r)}_{d,b,a}(t)\,t^{a(N-1)}$ of Proposition~\ref{prop:mobius}, the rational function $z^{(r)}_{d,b,a}(t)\in\Q(t)$ is regular at $t=1$. Its values at $t=1$ are determined recursively by $z^{(r)}_{1,1,1}(1)=1$ and, for $d>1$ ($s:=dr$),
\begin{align}
 z^{(r)}_{d,b,g}(1)&=-\frac{1}{1-g}\sum_{\substack{h\mid b,\ e\mid(d/b),\ x:=eh>1\\ a\le 1:\ xa-s^2(1-1/x)=g}}\frac{\varphi(h)\varphi(e)}{x}\,z^{(r)}_{d/x,b/h,a}(1)\qquad(g\le 0),\label{eq:z-lim-g}\\
 z^{(r)}_{d,b,1}(1)&=\frac{\mathbf{1}_{b=d}}{d}+\sum_{\substack{h\mid b,\ e\mid(d/b)\\ x:=eh>1}}\frac{\varphi(h)\varphi(e)}{x}\sum_{a\le 1}\frac{z^{(r)}_{d/x,b/h,a}(1)}{1+s^2(1-1/x)-xa}.\label{eq:z-lim-1}
\end{align}
Consequently, $V^{(r)}_{d,b}(t)$ is regular at $t=1$ with $V^{(r)}_{d,b}(1)=\frac{d}{b}\,z^{(r)}_{d,b,1}(1)$, and \eqref{eq:euler-general} holds for every $m\ge 1$ under the hypotheses of Theorem~\ref{thm:main}.
\end{prop}

\begin{proof}
For $d=1$ the sole coefficient is $1$. Induct on $d$ and use
$z^{(r)}_{d,b,g}(t)=c_g(t)/(1-t^{1-g})$ from \eqref{eq:forcing} for $g\le0$.
Here $i_h(1)=0$ and $i'_h(1)=h^{-1}\sum_{k\mid h}\mu(h/k)k=\varphi(h)/h$.
The inner sum over $l$ at $t=1$ is $\varphi(e)$, and the lower coefficients
are regular by induction. Dividing by the simple zero of $1-t^{1-g}$
gives \eqref{eq:z-lim-g}. Since $F^r_{d,b}(1;1)=\mathbf1_{b=d}/d$
by \eqref{eq:F-rec}, subtracting the terms for $g\le0$ gives \eqref{eq:z-lim-1}.
Now \eqref{eq:V-kernel} gives the stated limit. Substituting it,
$T_b(1,1)=b^8$ and $B_i(1,1)=\beta_i$ (Lemma~\ref{lem:prim-band})
into \eqref{eq:unified} yields \eqref{eq:euler-general}.
\end{proof}

In particular, the recursion proves the general part of
Corollary~\ref{cor:euler-all} without a bound on path length
independent of~$m$.
At $m=1$ the sum is empty and $\beta_1=1$.

\begin{prop}[Positive divisor recursion]\label{prop:positive-euler}
Fix $m\ge1$. Put $J_2(n)=\sum_{a\mid n}\mu(n/a)a^2$,
$h_m(E)=(E-1)(m^2/E-1)$ for $1<E\mid m$, and set
\[
 C_m(1)=1,\qquad
 C_m(E)=\frac{1}{h_m(E)}\sum_{\substack{D\mid E\\D<E}}
 C_m(D)\,D\,J_2(E/D).
\]
Then
\begin{equation}\label{eq:positive-euler}
 \sum_{b\mid d} V^{(m/d)}_{d,b}(1)=\frac1d\sum_{E\mid d} C_m(E),
 \qquad
 e_{\st}(K_m)=\sum_{d\mid m}d^7\beta_{m/d}\sum_{E\mid d}C_m(E)
\end{equation}
under the hypotheses of Theorem~\ref{thm:main}, with $V^{(m)}_{1,1}=1$.
\end{prop}

\begin{proof}
Fix $d>1$ dividing $m$ and put $K=(m/d)^2$. In a strict step
$(a,c)\to(k,b)$ write $D=dc/a$, $i=a/k$, $j=b/c$ and
$E=db/k=Dij$. The derivative of the denominator in
\eqref{eq:period-paths} at $1$ is $H^{(K)}_{k/b}=h_m(E)>0$.
Since each digit matrix at $1$ is the identity, the off-diagonal
derivative of $P^{(K)}$ counts just one strict digit.
There are $(d/a)\varphi(i)$ possible depths, the geometric sum
at such a depth evaluates to $i$, and the divisor sum
$D_{c,b}(t)$ of Section~\ref{subsec:compat-proof} has derivative
$c\varphi(j)$. The numerator derivative is therefore
\[
 (d/k)c\,\varphi(i)\varphi(j)=D i\varphi(i)\varphi(j).
\]
For fixed $E/D=n>1$ dividing $a/c$, every factorization $ij=n$
occurs exactly once. The total numerator derivative for this
arrival index is $D J_2(n)$, since
$\sum_{i\mid n}i\varphi(i)\varphi(n/i)=J_2(n)$ by multiplicativity
and evaluation at prime powers. This sum is independent of the
source state with index $D$. Thus, before the prefactor $1/d$,
all path weights ending at index $E$ sum to $C_m(E)$ by induction
on $E$, starting with the empty path. This proves the first
identity. In \eqref{eq:unified} the factor
$(d/b)^8 T_b(1,1)=d^8$ is independent of $b$, giving the second
identity with the primitive term at $d=1$.
\end{proof}

For example, at $m=d=16$ the path of indices
$1,2,4,8,16$ contributes
\[
 \frac{3\cdot6\cdot12\cdot24}{16\cdot127\cdot189\cdot217\cdot225}
 =\frac{4}{14{,}468{,}475}
\]
to the kernel sum. Truncation after three strict steps loses this term.

\begin{proof}[Closed Euler values in Corollary~\ref{cor:euler-all}]
For each prime $d\mid m$, put $h_d=h_m(d)$. Its contribution in
\eqref{eq:positive-euler} is
\[
 d^7\beta_{m/d}\left(1+\frac{d^2-1}{h_d}\right)
 =d^8\frac{(m/d)^2+1}{d(m/d)^2-1}\,\beta_{m/d}.
\]
For $m=p$ this and Lemma~\ref{lem:prim-band} give
$e_{\st}(K_p)=p^7(p^3+p+1)+2p^8/(p-1)$, including
$1{,}408+256+256=1{,}920$ at $p=2$.

For $\Omega(m)=2$ put $h=(m-1)^2$. Every proper divisor greater
than one is prime, so the same recursion gives
\[
 S(m):=\sum_{E\mid m}C_m(E)
 =1+\frac{J_2(m)}{h}+\sum_{d\in\Pi(m)}\frac{d^2-1}{h_d}
 \left(1+\frac{d((m/d)^2-1)}{h}\right).
\]
Adding the terms for $1$ and $m$ gives
\begin{equation}\label{eq:compeuler}
 \boxed{\displaystyle
 e_{\st}(K_m)=\beta_m+\sum_{d\in\Pi(m)}d^8\frac{(m/d)^2+1}{d(m/d)^2-1}\,\beta_{m/d}+m^7 S(m).}
\end{equation}
In particular, simplifying the rational sum at $m=p^2$ gives $S(p^2)=\frac{2p^5}{(p^2-1)(p^3-1)}$, while for $m=pq$,
\[
 S(pq)=1+\sum_{d\in\{p,q\}}\frac{d^2-1}{h_d}+\frac{(p^2-1)(q^2-1)}{h}\left(1+\sum_{d\in\{p,q\}}\frac{d}{h_d}\right).
\]
Here $J_2(p^2)=p^2(p^2-1)$ and $J_2(pq)=(p^2-1)(q^2-1)$ for $p<q$.
\end{proof}

\section*{Supplementary material and software}
The supplement gives divisor blocks and term counts for the six
factorizations with $1\le\Omega(m)\le3$, tests further cases, tabulates stringy
Euler numbers for $m\le100$, and gives an independent verification of
the Haar normalization. The source archive contains eight verification
scripts, additional algebra checks and exact Euler data for
$m\le210$. The checks use only the Python standard library.
The proofs are independent of the computations.

\section*{AI Declaration}
AI tools assisted with checking the local and global arguments,
running symbolic and arithmetic consistency checks, and preparing
the manuscript. During revision, OpenAI Codex (GPT-6) assisted
with the literature comparison, drafting and editing the exposition,
making the common denominator bound explicit, checking proof steps,
deriving and checking the mixed denominator arguments, and testing
the arithmetic of the formulas and tables.

\clearpage
\setcounter{section}{0}
\setcounter{table}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\thetable}{S\arabic{table}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theHtable}{supp.\arabic{table}}

\section*{Supplementary material}
We study the ordinary stringy $E$-function with both determinant
classes fixed. We retain the number-field and geometric $\NS=\Z\Theta$
hypotheses of Theorem~\ref{thm:main}. The formula and Euler recursions
apply to each fixed $m\ge1$, with the field extension and excluded
primes allowed to depend on $m$.

The bound \eqref{eq:common-bound} holds for every $m$.
Theorems~\ref{thm:poles-euler} and~\ref{thm:mixed} give the reduced
denominator through three prime factors with multiplicity.
For mixed triples the integer test \eqref{eq:trace-test} decides
isolated simple poles. Table~\ref{tab:cubic-den} checks six multipliers.
The longer examples test the formula and Euler recursions.
The Euler catalog runs through $m=100$.
Unprefixed numbers refer to the article. Supplementary numbers carry the prefix S.
\section{The six factorization patterns}\label{subsec:six-patterns}

Here we illustrate Theorem~\ref{thm:main} for
$1\le\Omega(m)\le3$, counting prime factors with multiplicity.
Theorem~\ref{thm:main} and Corollary~\ref{cor:euler-all} also apply
to the longer factorizations in Section~\ref{sec:sup-long}.
We write $t=uv$, $T_b=[b]_u^4[b]_v^4$ with $[b]_x=\sum_{j=0}^{b-1}x^j$,
and $B_r$ for the primitive quotient polynomial \eqref{eq:Br}.
Write $\Est(K_m)$ for the ordinary stringy $E$-function and
$V^{(r)}_{d,b}$ for the rational kernel \eqref{eq:V-kernel}.
Each $d\mid m$ contributes one term per $b\mid d$ to \eqref{eq:unified}.
This gives $\tau_3(m)=\sum_{d\mid m}\tau(d)$ terms, where $\tau(d)$
counts divisors and $(d,b)=(1,1)$ gives $B_m$. For prime $d$ the
coefficients $a_d,b_d$ in \eqref{eq:ad-bd} use $r=m/d$ by
Theorem~\ref{thm:compat}(2).

For a Frobenius orbit of stable factors, $(k,n,f)$ records the multiplier,
multiplicity and orbit length. A type $R=((k_a,n_a,f_a))_a$ has size
$\sum_a k_an_af_a=m$. We call it active if $g_R=\gcd_a(n_af_a)>1$,
the divisibility condition for a nontrivial Brauer order.
This is a classification of formal types. No existence of a
residue point of a given type is implied.
An exponent on a triple counts copies of that orbit type.

\begin{enumerate}[leftmargin=1.8em]
\item \emph{Prime multiplicity $m=p$ ($p\ge 2$, $\tau_3(p)=3$ terms).} The only divisor $d>1$ is $d=p$ ($r=1$, $b\in\{p,1\}$).
\[
 \Est(K_p;u,v)=B_p(u,v)+a_p(t)\,T_p(u,v)+p^8 b_p(t).
\]
At $p=2$, $a_2(t)=t$ and $b_2(t)=t^3$, yielding the polynomial $\Est(K_2;u,v)=B_2(u,v)+tT_2(u,v)+256t^3$ as on the O'Grady resolution (Proposition~\ref{prop:og6}). The only active types are $((1,p,1))$ and $((1,1,p))$ (both with $g_R=\delta=p$ for nontrivial order).

\item \emph{Prime square $m=p^2$ ($p\ge 2$, $\tau_3(p^2)=6$ terms).} The divisors $d>1$ are $d\in\{p,p^2\}$.
\[
 \Est(K_{p^2};u,v)=B_{p^2}(u,v)+a_p(t)\,T_p(u,v)\,B_p(u^p,v^p)+p^8 b_p(t)\,B_p(u,v)+\sum_{b\mid p^2}(p^2/b)^8 T_b(u,v)\,V^{(1)}_{p^2,b}(t),
\]
where $a_p,b_p$ use $r=p$ ($R_p=(p-1)p^2$, $A_p=p^3(p-1)$, $h_p=(p-1)(p^3-1)$). Order $\delta=p$ permits both single-orbit and multi-orbit centres, whereas $\delta=p^2$ permits only the three single-orbit types $((1,p^2/f,f))$ ($f\mid p^2$).

\item \emph{Semiprime $m=pq$ ($p<q$ primes, allowing $p=2$, $\tau_3(pq)=9$ terms).} The divisors $d>1$ are $d\in\{p,q,pq\}$.
\[
 \begin{aligned}
 \Est(K_{pq};u,v)&=B_{pq}(u,v)+\sum_{d\in\{p,q\}}\bigl(a_d(t)\,T_d(u,v)\,B_{m/d}(u^d,v^d)+d^8 b_d(t)\,B_{m/d}(u,v)\bigr)\\
 &\quad+\sum_{b\mid pq}(pq/b)^8 T_b(u,v)\,V^{(1)}_{pq,b}(t).
 \end{aligned}
\]
Both $\delta=p$ and $\delta=q$ admit multi-orbit centres, while $\delta=pq$ permits only the four single-orbit types $((1,pq/f,f))$ ($f\mid pq$).

\item \emph{Prime cube $m=p^3$ ($p\ge 2$, $\tau_3(p^3)=10$ terms).} The divisors $d>1$ are $d\in\{p,p^2,p^3\}$.
\begin{align*}
 \Est(K_{p^3};u,v)
 &=B_{p^3}(u,v)+a_p(t)\,T_p(u,v)\,B_{p^2}(u^p,v^p)+p^8 b_p(t)\,B_{p^2}(u,v)\\
 &\quad+\sum_{b\mid p^2}(p^2/b)^8 V^{(p)}_{p^2,b}(t)\,T_b(u,v)\,B_p(u^b,v^b)
  +\sum_{b\mid p^3}(p^3/b)^8 V^{(1)}_{p^3,b}(t)\,T_b(u,v).
\end{align*}
Two features first occur at three factors, namely the intermediate composite-divisor kernel $V^{(p)}_{p^2,b}(t)=W^{(p^2)}_{p^2,b}(t)$ with $r=p>1$, and multi-orbit active centres of \emph{composite} Brauer order $\delta=p^2$, such as $((1,p^2,1)^{p-1},(1,p,p))$ (total weight $p^3$, $g_R=p^2$).

\item \emph{Mixed case $m=p^2q$ ($p\neq q$ primes, $\tau_3(m)=18$ terms).}
The primes $p,q$ contribute two terms each, with $r=pq,p^2$ respectively.
The divisors $p^2,pq$ contribute three terms with $V^{(q)}_{p^2,b}$
and four with $V^{(p)}_{pq,b}$. The last six use $V^{(1)}_{m,b}$.
Multi-orbit centres of orders $p^2$ and $pq$ include
$((1,p^2,1)^{q-1},(1,p,p))$ and $((1,pq,1)^{p-1},(1,p,q))$,
respectively, with $g_R$ equal to the indicated order.

\item \emph{Three distinct primes $m=pqr$ ($p<q<r$, $\tau_3(m)=27$ terms).}
The three primes contribute six terms. The divisors $pq,pr,qr$
contribute twelve with $r'=m/d>1$ and
$V^{(r')}_{d,b}=W^{((r')^2)}_{d,b}$ by \eqref{eq:kernel-period}.
The last eight have $d=m$ and $r'=1$.
Every $\delta\in\{pq,pr,qr\}$ admits multi-orbit centres.
For instance at $m=105=3\cdot5\cdot7$, the type
$((1,3,5),(1,6,15))$ has $g_R=\gcd(15,90)=15$
and permits $\delta\in\{3,5,15\}$.
\end{enumerate}

Even examples are $2,4,6,8,12,30$, respectively. Either prime in
$p^2q$ may be $2$. Since $m!\mid N_0$, the residue characteristic
exceeds $m$. The other good-reduction conditions still apply.

\section{Notation and arithmetic checks}\label{app:diagnostics}

\subsection{Notation}\label{subsec:dict}

Table~\ref{tab:dict} puts the transformed determinant first.
Relative to $\delta_*^i$, the target $\Delta_i$ has coordinate
$-i^2p_0$, zero for even $i$. The lift $(0,\varphi_\Theta(ip_0))$
in \eqref{eq:shear-intro} is defined over the field of (E1).
For this calculation and $\Sigma c_2$ see
Remark~\ref{rem:det-compare}. Proposition~\ref{prop:og6}
and Corollary~\ref{cor:kummer} are independent of the proof of
Theorem~\ref{thm:main}.

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.78\linewidth}@{}}
\toprule
Symbol & Meaning for arbitrary fixed $m$\\
\midrule
$(A,\Theta),\dual,B$ & Principally polarized abelian surface over a number field $K_0$ with $\NS(A_{\overline{K_0}})=\Z\Theta$, dual $\dual=\Pic^0(A)$, and product $B=A\times\dual$.\\
$\lambda_{i,s}=(\delta,b)$ & Additive two-determinant morphism $\frakM_{i,s}\to B$, \eqref{eq:two-det}; both entries are line bundle classes with no frames fixed.\\
$K_i,\frakK_i$ & The stack $\frakK_i=\lambda_i^{-1}(0)$ has coarse fibre $K_i$ of dimension $2i^2-2$.\\
$K'_r,X_{r,-1},Y_r$ & The smooth projective fibres $K'_r$ and $X_{r,-1}$ at $\chi=1,-1$ carry symplectic $\dual[r]$-actions. Write $Y_r=X_{r,-1}/\dual[r]$.\\
$B_r(u,v),\beta_r$ & Primitive polynomial \eqref{eq:Br} satisfying $B_r=\Eorb([K'_r/\dual[r]])=\Est(Y_r)$, with Euler value $\beta_r=B_r(1,1)=r^6\sum_{c\mid r}J_4(c)\sigma_1(r^2/c^2)$.\\
$t,T_b,\psi_b$ & $t=uv$, fourfold shift $T_b=[b]_u^4[b]_v^4$, and Adams operator $(\psi_b F)(u,v)=F(u^b,v^b)$.\\
$R,g_R,M_{R,d}(Q)$ & Frobenius orbit type $R=((k_a,n_a,f_a))_a$, common period-multiplicity gcd $g_R=\gcd_a(n_a f_a)$, and normalized mass per Brauer class of order $d\mid g_R$.\\
$U_{d,b},L_r$ & Orbit-splitting operator \eqref{eq:U-comp} ($b\mid d\mid m$, $r=m/d$) and alternating M\"obius row combination $L_r(R';Q)=\sum_{c\mid r}\mu(c)M_{R',c}(Q)$.\\
$V^{(r)}_{d,b}(t),W^{(K)}_{d,g}(t)$ & Universal M\"obius kernel \eqref{eq:V-kernel} and generalized $K$-parameter period-matrix path sum \eqref{eq:period-paths}; equal at $K=r^2$ in $\Q(t)$ (Theorem~\ref{thm:compat}(2)).\\
$\tau_3(m)$ & Number $\sum_{d\mid m}\tau(d)$ of terms in \eqref{eq:unified}, including $B_m$.\\
$\calD_m,\calL_m,\calU_m$ & Reduced denominator in $\Q[u,v]$, least common multiple of reduced kernel denominators, and common bound in \eqref{eq:common-bound}.\\
\bottomrule
\end{tabular}
\caption{Notation for the divisor sum.}\label{tab:dict}
\end{table}

\clearpage
\subsection{One or two prime factors ($\Omega(m)\le 2$)}\label{subsec:diag-lower}

Table~\ref{tab:lower} gives values from \eqref{eq:unified},
\eqref{eq:den-lower} and \eqref{eq:compeuler}.
At $m=3$ the Euler value is integral despite a pole along
$\Phi_4(t)=1+t^2=0$. Table~\ref{tab:lower-phi} lists the factors of
$\calD_m(t)$, writing $j^{(e)}$ for $\Phi_j(t)^e$ and omitting exponent $1$.

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$m$ & Pattern & $\dim K_m$ & $\deg_t\calD_m$ & $\calD_m(1)$ & $B_m(1,1)$ & $e_{\st}(K_m)$\\
\midrule
$2$ & $p$ & $6$ & $0$ & $1$ & $1{,}408$ & $1{,}920$\\
$3$ & $p$ & $16$ & $2$ & $2$ & $67{,}797$ & $74{,}358$\\
$5$ & $p$ & $48$ & $12$ & $4$ & $10{,}234{,}375$ & $20{,}859{,}375/2$\\
$7$ & $p$ & $96$ & $30$ & $6$ & $289{,}063{,}593$ & $872{,}955{,}580/3$\\
$11$ & $p$ & $240$ & $90$ & $10$ & $26{,}171{,}270{,}653$ & $131{,}070{,}712{,}146/5$\\
\midrule
$4$ & $p^2$ & $30$ & $14$ & $63$ & $1{,}540{,}096$ & $38{,}797{,}312/21$\\
$9$ & $p^2$ & $160$ & $112$ & $832$ & $4{,}060{,}740{,}681$ & $441{,}271{,}936{,}971/104$\\
$25$ & $p^2$ & $1{,}248$ & $1{,}064$ & $17{,}856$ & $100{,}128{,}173{,}828{,}125$ & $150{,}257{,}110{,}595{,}703{,}125/1{,}488$\\
\midrule
$6$ & $pq$ & $70$ & $60$ & $4{,}675$ & $95{,}458{,}176$ & $30{,}424{,}564{,}224/275$\\
$10$ & $pq$ & $198$ & $200$ & $75{,}411$ & $14{,}410{,}000{,}000$ & $133{,}800{,}460{,}000{,}000/8{,}379$\\
$14$ & $pq$ & $390$ & $420$ & $442{,}611$ & $407{,}001{,}538{,}944$ & $65{,}932{,}012{,}012{,}719{,}104/147{,}537$\\
$15$ & $pq$ & $448$ & $510$ & $159{,}544$ & $693{,}859{,}921{,}875$ & $14{,}435{,}744{,}397{,}890{,}625/19{,}943$\\
$21$ & $pq$ & $880$ & $1{,}052$ & $905{,}200$ & $19{,}597{,}644{,}414{,}621$ & $1{,}149{,}267{,}199{,}140{,}373{,}572/56{,}575$\\
\bottomrule
\end{tabular}
\caption{Exact invariants for representative multipliers with $\Omega(m)\le 2$.}\label{tab:lower}
\end{table}

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{.84\linewidth}@{}}
\toprule
$m$ & Exact cyclotomic indices $j^{(e)}$ of $\calD_m(t)=\prod \Phi_j(t)^e$\\
\midrule
$3$ & $4$\\
$5$ & $8, 16$\\
$7$ & $4, 9, 12, 18, 36$\\
$11$ & $4, 20, 25, 50, 100$\\
\midrule
$4$ & $3, 7, 9$\\
$6$ & $5, 11, 17, 22, 25$\\
$9$ & $4^{(2)}, 8, 13, 16, 26, 32, 52, 64$\\
$10$ & $3, 7, 9, 19, 27, 38, 49, 76, 81$\\
$14$ & $9, 13, 18, 27, 54, 81, 97, 162, 169$\\
$15$ & $4, 7, 8, 11, 14, 16, 22, 28, 37, 44, 49, 74, 88, 98, 148, 176, 196$\\
$21$ & $4^{(2)}, 5, 8, 10, 12, 16, 20, 25, 31, 40, 50, 62, 73, 80, 93, 100, 124, 146, 186, 200, 292, 372, 400$\\
$25$ & $3, 6, 8^{(2)}, 9, 12, 16^{(2)}, 18, 24, 31, 32, 36, 48, 62, 64, 72, 96, 124, 144, 192, 248, 288, 496, 576$\\
\bottomrule
\end{tabular}
\caption{Exact reduced cyclotomic denominators $\calD_m(t)$ for $\Omega(m)\le 2$ (Theorem~\ref{thm:poles-euler}(1)). At $m=21$, $\Phi_4^2$ is seen by $V_{21}$ while $\Phi_8$ is missed by $V_{21}$ and detected by $V_1,V_7$ (Remark~\ref{rem:m21}).}\label{tab:lower-phi}
\end{table}

\clearpage
\subsection{Three prime factors ($\Omega(m)=3$)}\label{subsec:diag-cubic}

Table~\ref{tab:cubic-meta} presents the structural counts and primitive Euler numbers for ten multipliers spanning all three patterns $p^3$ ($8,27$), $p^2q$ ($12,18,20,45,50$), and $pqr$ ($30,42,105$), including both even and odd multipliers. The column ``Active $R$'' counts arithmetic Frobenius orbit types $R=((k_a,n_a,f_a))_a$ of weighted size $m=\sum_a k_a n_a f_a$ with $g_R=\gcd_a(n_a f_a)>1$, while ``Even $g_R$'' counts those with $2\mid g_R$; every active type with $\ge 2$ orbits is a multi-orbit centre (e.g.\ at $m=8$, $47$ of the $56$ active types are multi-orbit; at $m=105$, only $26$ of the $20{,}967{,}926{,}841$ active types are single-orbit).

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$m$ & Fact. & $\dim K_m$ & $\tau_3(m)$ & Active $R$ ($g_R>1$) & Even $g_R$ & $B_m(1,1)$\\
\midrule
$8$ & $2^3$ & $126$ & $10$ & $56$ & $56$ & $1{,}602{,}224{,}128$\\
$12$ & $2^2\cdot 3$ & $286$ & $18$ & $362$ & $316$ & $104{,}413{,}888{,}512$\\
$18$ & $2\cdot 3^2$ & $646$ & $18$ & $3{,}508$ & $3{,}192$ & $5{,}717{,}522{,}878{,}848$\\
$20$ & $2^2\cdot 5$ & $798$ & $18$ & $6{,}752$ & $6{,}704$ & $15{,}761{,}920{,}000{,}000$\\
$27$ & $3^3$ & $1{,}456$ & $10$ & $4{,}089$ & $0$ & $240{,}159{,}249{,}187{,}677$\\
$30$ & $2\cdot 3\cdot 5$ & $1{,}798$ & $27$ & $199{,}848$ & $191{,}320$ & $976{,}954{,}770{,}000{,}000$\\
$42$ & $2\cdot 3\cdot 7$ & $3{,}526$ & $27$ & $7{,}092{,}676$ & $6{,}951{,}592$ & $27{,}593{,}483{,}335{,}786{,}368$\\
$45$ & $3^2\cdot 5$ & $4{,}048$ & $18$ & $285{,}765$ & $0$ & $41{,}559{,}142{,}907{,}109{,}375$\\
$50$ & $2\cdot 5^2$ & $4{,}998$ & $18$ & $63{,}220{,}282$ & $63{,}211{,}164$ & $140{,}980{,}468{,}750{,}000{,}000$\\
$105$ & $3\cdot 5\cdot 7$ & $22{,}048$ & $27$ & $20{,}967{,}926{,}841$ & $0$ & $200{,}569{,}642{,}055{,}886{,}796{,}875$\\
\bottomrule
\end{tabular}
\caption{Orbit-type counts and primitive Euler numbers for selected $\Omega(m)=3$ multipliers.}\label{tab:cubic-meta}
\end{table}

For the ten examples, \eqref{eq:euler-general} and
Proposition~\ref{prop:euler-limit} give the following Euler values
and sums $V_{\mathrm{top}}(m):=\sum_{b\mid m}V^{(1)}_{m,b}(1)$.
\begin{small}
\begin{align*}
 m&=8:   & e_{\st}(K_8)&=\frac{2{,}818{,}303{,}852{,}544}{1{,}519},
          & V_{\mathrm{top}}(8)&=\frac{1{,}408}{4{,}557},\\
 m&=12:  & e_{\st}(K_{12})&=\frac{7{,}976{,}967{,}030{,}784{,}917{,}504}{65{,}008{,}097},
          & V_{\mathrm{top}}(12)&=\frac{12{,}809{,}520}{65{,}008{,}097},\\
 m&=18:  & e_{\st}(K_{18})&=\frac{100{,}819{,}398{,}126{,}570{,}301{,}440}{15{,}521{,}527},
          & V_{\mathrm{top}}(18)&=\frac{1{,}910{,}088}{15{,}521{,}527},\\
 m&=20:  & e_{\st}(K_{20})&=\frac{43{,}731{,}568{,}344{,}842{,}240{,}000{,}000}{2{,}434{,}695{,}549},
          & V_{\mathrm{top}}(20)&=\frac{798{,}666{,}320}{7{,}304{,}086{,}647},\\
 m&=27:  & e_{\st}(K_{27})&=\frac{40{,}828{,}508{,}892{,}670{,}811{,}193}{163{,}592},
          & V_{\mathrm{top}}(27)&=\frac{25{,}515}{327{,}184},
\end{align*}
\begin{align*}
 m&=30:  & e_{\st}(K_{30})&=\frac{122{,}877{,}428{,}391{,}615{,}044{,}263{,}139{,}280{,}000{,}000}{110{,}686{,}048{,}357{,}516{,}177},
         & V_{\mathrm{top}}(30)&=\frac{342{,}520{,}601{,}824{,}862}{4{,}812{,}436{,}885{,}109{,}399},\\
 m&=45:  & e_{\st}(K_{45})&=\frac{5{,}374{,}089{,}242{,}971{,}069{,}707{,}440{,}859{,}375}{123{,}620{,}205{,}632},
         & V_{\mathrm{top}}(45)&=\frac{813{,}104{,}055}{17{,}660{,}029{,}376},\\
 m&=50:  & e_{\st}(K_{50})&=\frac{635{,}654{,}907{,}304{,}574{,}023{,}437{,}500{,}000{,}000}{4{,}098{,}709{,}858{,}089},
         & V_{\mathrm{top}}(50)&=\frac{507{,}496{,}111{,}000}{12{,}296{,}129{,}574{,}267},
\end{align*}
\begin{align*}
 m&=42:  & e_{\st}(K_{42})&=\frac{53{,}777{,}107{,}337{,}920{,}174{,}917{,}921{,}414{,}113{,}759{,}232}{1{,}724{,}584{,}658{,}059{,}699{,}475},\\
  &      & V_{\mathrm{top}}(42)&=\frac{85{,}821{,}466{,}339{,}968{,}134}{1{,}724{,}584{,}658{,}059{,}699{,}475},\\
 m&=105: & e_{\st}(K_{105})&=\frac{212{,}610{,}873{,}262{,}937{,}862{,}573{,}401{,}673{,}475{,}551{,}796{,}875}{1{,}016{,}153{,}235{,}798{,}200{,}929},\\
  &      & V_{\mathrm{top}}(105)&=\frac{4{,}002{,}883{,}896{,}904{,}889}{206{,}881{,}497{,}108{,}615{,}758}.
\end{align*}
\end{small}

\clearpage
Theorems~\ref{thm:poles-euler}(2) and~\ref{thm:mixed} give
$\calD_m=\calL_m$ for all three shapes. For each cyclotomic factor
in Table~\ref{tab:cubic-den}, compare the kernels
with maximal pole order at that factor. Among these the largest Laurent
$u$-degree $\nu(d,b)=2b((m/d)^2+1)-4$ occurs once.
Lemma~\ref{lem:laurent-pole} explains why this suffices even when some
degrees coincide (Remark~\ref{rem:nu-collisions}). For $8$ and $27$
all degrees are distinct by Theorem~\ref{thm:poles-euler}(2).
At $m=27$ all four $V^{(1)}_{27,b}$ have a triple pole at $\Phi_4$.
Their degrees $0,8,32,104$ distinguish the unique highest term
(Remark~\ref{rem:four-poles}).

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrc>{\raggedright\arraybackslash}p{.40\linewidth}@{}}
\toprule
$m$ & $\deg_t\calD_m$ & $\calD_m(1)$ & $\#\Phi$ & $\max e_j$ & Repeated degrees and pole tests\\
\midrule
$8$ & $122$ & $68{,}355$ & $8$ & $1$ & All distinct. $\calD_8=[31][45][49]$.\\
$12$ & $494$ & $325{,}040{,}485$ & $13$ & $1$ & $(4,1)$ and $(6,2)$ share degree $16$.\\
$18$ & $1{,}186$ & $1{,}319{,}329{,}795$ & $20$ & $1$ & All degrees distinct.\\
$20$ & $1{,}490$ & $21{,}912{,}259{,}941$ & $17$ & $1$ & $(10,2)$ and $(20,5)$ share degree $16$.\\
$27$ & $1{,}794$ & $26{,}174{,}720$ & $26$ & $3$ & All distinct. At $\Phi_4^3$ the highest degree is $104$ at $(27,27)$.\\
$30$ & $4{,}952$ & $110{,}686{,}048{,}357{,}516{,}177$ & $23$ & $1$ & Degrees $16$ and $36$ repeat. All $23$ factors pass the test.\\
\bottomrule
\end{tabular}
\caption{Reduced denominators for six multipliers. In this sample each highest degree among terms of maximal pole order occurs once. The mixed theorem allows ties.}\label{tab:cubic-den}
\end{table}

In the lists below, $j^{(e)}$ denotes $\Phi_j^e$ in $\calD_m(t)$.
We omit the exponent when $e=1$.
\begin{itemize}[leftmargin=1.8em,nosep]
\item $m=8$ gives $3$, $5$, $7$, $9$, $15$, $31$, $45$, $49$.
\item $m=12$ gives $5$, $7$, $11$, $15$, $21$, $23$, $35$, $47$, $71$, $94$, $105$, $115$, $121$.
\item $m=18$ gives $5$, $7$, $10$, $14$, $17$, $20$, $23$, $28$, $35$, $40$, $53$, $56$, $70$, $107$, $140$, $161$, $214$, $265$, $280$, $289$.
\item $m=20$ gives $3$, $9$, $11$, $13$, $19$, $27$, $33$, $39$, $79$, $99$, $117$, $158$, $199$, $297$, $316$, $351$, $361$.
\item $m=27$ gives $4^{(3)}$, $5$, $8$, $10$, $11$, $13$, $16$, $20$, $22$, $26$, $32$, $40$, $44$, $52$, $64$, $80$, $121$, $128$, $160$, $169$, $242$, $320$, $338$, $484$, $640$, $676$.
\item $m=30$ gives $7$, $13$, $14$, $23$, $26$, $29$, $46$, $59$, $89$, $118$, $149$, $179$, $267$, $299$, $358$, $413$, $449$, $598$, $716$, $745$, $801$, $826$, $841$.
\end{itemize}

\subsection{Reproducing the counts}\label{subsec:nonproof}

For Table~\ref{tab:cubic-meta} let $M_h(m)$ count formal types
of size $m$ with $h\mid g_R$. It is the coefficient of $z^m$ in
\[
 \prod_{k,n,f\ge1,\ h\mid nf}(1-z^{knf})^{-1}.
\]
Indeed each triple is allowed with an arbitrary multiplicity.
Even types have count $M_2(m)$, and the active count is
$-\sum_{1<h\mid m}\mu(h)M_h(m)$ by inclusion--exclusion.
The count includes all possible Frobenius lengths at the level
of the row data.

For Table~\ref{tab:cubic-den} the script
\texttt{verify\_deep\_profiles.py} evaluates \eqref{eq:fixed-row}
over integer Laurent polynomials after clearing
\[
 [d]\prod_{\substack{s\mid d\\s<d}}(1-t^{-H_s^{(K)}}).
\]
This suffices because each ratio occurs at most once on a strict
path. Here $K=(m/d)^2$ and $H_s^{(K)}=h_m(d/s)$, as in
\eqref{eq:common-bound}. This product supplies candidate poles
before reduction. For a candidate $\Phi_j$ of multiplicity $a$, apply
$(t\,d/dt)^i$, $0\le i<a$, to the cleared numerator. Reduce
powers modulo $j$ and take remainders modulo $\Phi_j$.
The first nonzero remainder gives the order of vanishing, since
the roots are nonzero and simple. If they all vanish, the factor
cancels. The script then compares degrees among the kernels with
maximal pole order at each surviving factor.

For $m=12,18,20,30$, \texttt{verify\_mixed.py} compares the exponents from
Theorem~\ref{thm:mixed} with those from the period matrix. It prints the indices with positive
exponent for comparison with the lists after Table~\ref{tab:cubic-den}.
Neither script reads the \TeX{} lists.

\subsection{Mixed examples and cancellation}\label{subsec:mixed-checks}

Each label in \eqref{eq:trace-test} contributes a nonnegative trace.
For this test \texttt{verify\_mixed.py} stops at the first positive trace
and checks every label before returning zero.

For $18=3^2\cdot2$ both $4,8$ divide $H_9=280$ but also
$G=2\gcd(4,4)=8$, so neither contributes. For $28=2^2\cdot7$,
$n=9$ gives $s=3$. Only $7$ is $1\bmod3$ and $9\nmid6$, giving
order two. At $m=63,231$ and $n=4$, all three occurrences are
$1\bmod2$ and none is $1\bmod4$, giving order three.
The script checks eight of the nine orders here by both methods and
$(231,4)$ by the rule alone.

At $m=63$, $n=8$, only labels $1,7$ of the isolated pair $21$
give nonzero residues in \eqref{eq:isolated-res}. The square $9$
also gives order one. At $m=66$, the only resonant index for
$n=8,16$ is $33$. All four residues vanish at $8$ and all survive
at $16$. Thus $\Phi_8$ cancels completely and $\Phi_{16}$ occurs once.

At $(105,8)$ the resonant indices are $5,21,105$. In size $105$ the
script checks by the period matrix which labels have order two
($1,5,7,35$, cf.\ \eqref{eq:one-prime}). It prints all eight orders,
including simple poles at $3,15,21,105$ without separate assertions.
For survival in two variables see Subsection~\ref{subsec:mixed-proof}.

\subsection{Additional exact Euler values}\label{subsec:euler-expanded}

Tables~\ref{tab:expanded-euler-i} and~\ref{tab:expanded-euler-ii}
give additional stringy Euler numbers as reduced numerators and denominators.
These examples illustrate the six patterns of Section~\ref{subsec:six-patterns}. An Euler value
does not test regularity away from $uv=1$.

We compute each kernel at $t=1$ both by Proposition~\ref{prop:euler-limit}
and by the path formula \eqref{eq:period-paths}. In the latter, $L_j^{(K)}(1)=I$,
and the limiting factor of a strict edge $(a,c)\to(k,b)$ is
\[
 \frac{(d/k)c\,\varphi(a/k)\varphi(b/c)}
 {Kd(d-k/b)-d/(k/b)+1}.
\]
This ratio of derivatives follows from the digit count in Section~\ref{subsec:euler}.
For label $g$, sum the weights of all paths from $(d,1)$ whose final
first coordinate is $g$, including the empty path of weight $1$ for
$g=d$. Divide this sum by $d$. The two evaluations give a consistency check.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrr@{}}
\toprule
$m$ & Pattern & Numerator & Denominator\\
\midrule
$13$ & $p$ & $833{,}237{,}557{,}243$ & $6$ \\
$17$ & $p$ & $16{,}194{,}015{,}729{,}945$ & $8$ \\
$19$ & $p$ & $55{,}357{,}476{,}796{,}270$ & $9$ \\
$22$ & $pq$ & $20{,}454{,}266{,}528{,}588{,}879{,}360$ & $507{,}787$ \\
$26$ & $pq$ & $764{,}061{,}109{,}357{,}229{,}255{,}936$ & $3{,}580{,}625$ \\
$28$ & $p^2q$ & $20{,}548{,}649{,}644{,}602{,}656{,}030{,}720$ & $40{,}760{,}577$ \\
$33$ & $pq$ & $520{,}439{,}867{,}134{,}092{,}589{,}167$ & $283{,}808$ \\
$44$ & $p^2q$ & $66{,}484{,}052{,}302{,}649{,}572{,}820{,}268{,}351{,}488$ & $1{,}460{,}916{,}209{,}725$ \\
$49$ & $p^2$ & $672{,}533{,}187{,}523{,}417{,}526{,}551$ & $8{,}208$ \\
$63$ & $p^2q$ & $227{,}099{,}070{,}863{,}566{,}761{,}444{,}691{,}993{,}551$ & $185{,}879{,}639{,}462$ \\
$66$ & $pqr$ & $388{,}867{,}014{,}882{,}157{,}953{,}887{,}386{,}488{,}874{,}899{,}366{,}912$ & $138{,}087{,}133{,}534{,}895{,}260{,}625$ \\
\bottomrule
\end{tabular}
\caption{Additional exact stringy Euler values.}
\label{tab:expanded-euler-i}
\end{table}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlrr@{}}
\toprule
$m$ & Pattern & Numerator & Denominator\\
\midrule
$70$ & $pqr$ & $1{,}642{,}009{,}588{,}433{,}283{,}236{,}785{,}612{,}921{,}759{,}840{,}000{,}000$ & $357{,}521{,}638{,}847{,}183{,}656{,}263$ \\
$75$ & $p^2q$ & $15{,}238{,}127{,}471{,}484{,}006{,}319{,}427{,}490{,}234{,}375$ & $2{,}156{,}954{,}300{,}512$ \\
$98$ & $p^2q$ & $13{,}881{,}733{,}097{,}311{,}728{,}477{,}067{,}075{,}262{,}343{,}680$ & $110{,}300{,}263{,}198{,}359$ \\
$99$ & $p^2q$ & $3{,}876{,}053{,}808{,}468{,}842{,}898{,}969{,}902{,}004{,}045{,}531$ & $35{,}118{,}744{,}347{,}680$ \\
$110$ & $pqr$ & $2{,}987{,}331{,}790{,}431{,}624{,}559{,}140{,}464{,}712{,}842{,}476{,}880{,}000{,}000$ & $7{,}200{,}243{,}390{,}564{,}289{,}727{,}571$ \\
$121$ & $p^2$ & $2{,}853{,}399{,}604{,}540{,}034{,}626{,}132{,}529$ & $4{,}200$ \\
$125$ & $p^3$ & $47{,}352{,}018{,}989{,}622{,}592{,}926{,}025{,}390{,}625$ & $48{,}034{,}624$ \\
$130$ & $pqr$ & $873{,}543{,}285{,}451{,}771{,}693{,}103{,}008{,}775{,}135{,}626{,}160{,}000{,}000$ & $397{,}299{,}112{,}159{,}562{,}764{,}371$ \\
$147$ & $p^2q$ & $1{,}919{,}881{,}729{,}771{,}319{,}565{,}043{,}200{,}895{,}802{,}902{,}965$ & $334{,}827{,}073{,}885{,}876$ \\
$165$ & $pqr$ & $48{,}250{,}730{,}460{,}315{,}293{,}832{,}292{,}693{,}564{,}733{,}167{,}212{,}421{,}875$ & $2{,}552{,}586{,}411{,}222{,}663{,}622{,}352$ \\
\bottomrule
\end{tabular}
\caption{Additional exact stringy Euler values.}
\label{tab:expanded-euler-ii}
\end{table}

\clearpage
\section{Longer factorizations}\label{sec:sup-long}

The five partitions of four give the first five distinct types
in Table~\ref{tab:long}. The example $84$ repeats the type of $60$
with a different prime. We include $32$ to test a chain of five
strict steps. Throughout this section the finite tests concern
the arithmetic of the formula. The geometric identification is
proved in the article.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rlrrrr@{}}
\toprule
$m$ & Factorization & $\Omega(m)$ & $\tau_3(m)-1$ & $(2,3)$ & $(4,3/2)$\\
\midrule
$16$ & $2^4$ & 4 & 14 & 157456380 & 386170714\\
$24$ & $2^3\cdot 3$ & 4 & 29 & 238717256 & 467150580\\
$36$ & $2^2\cdot 3^2$ & 4 & 35 & 314529049 & 794544298\\
$60$ & $2^2\cdot3\cdot5$ & 4 & 53 & 666573118 & 67965794\\
$210$ & $2\cdot3\cdot5\cdot7$ & 4 & 80 & 100779333 & 98846686\\
$84$ & $2^2\cdot3\cdot7$ & 4 & 53 & 825249272 & 424103242\\
$32$ & $2^5$ & 5 & 20 & 514609038 & 980269870\\
\bottomrule
\end{tabular}
\caption{Correction terms and evaluations of \eqref{eq:unified}
at two pairs with $uv=6$, reduced modulo $10^9+7$.}\label{tab:long}
\end{table}

\subsection*{Exact checks}
For each of the $284$ correction terms the coefficient recurrence
at $1$ agrees with the derivative path sum. Grouping paths by
their ratio recovers \eqref{eq:positive-euler}. At $m=d=32$
the paths of length five contribute $32/1298772304025$ to
$\sum_b V^{(1)}_{32,b}(1)$. The complete Euler value is
$902956986412171573036318720/467558029449$.
For every $1<d\mid m$ and $f\mid d$ the two sides of
\eqref{eq:finite-kernel} at $s=d$, $r=m/d$, $N=1,2$ and $t=2,3$
agree in $1136$ integer comparisons.

\subsection*{Two-variable checks}
The script \texttt{verify\_bivariate.py} evaluates the partition
sum without listing the partitions of $210^2$. Write
\[
 C(z)=\prod_{j\ge1}\sum_{a\ge0} S_a(u,v)\,t^{-a}z^{ja},
 \qquad [z^h]\frac{zC'(z)}{C(z)}
 =\sum_{a\mid h}\frac{h}{a}\,(\psi_a Z)t^{-a}.
\]
The second formula follows from \eqref{eq:S-J4}. For $N=r^2$,
the partitions with every part divisible by $c$ contribute
$t^N[z^{N/c}]C(z)$ before division by $Z$ and the component
weight in \eqref{eq:Br}. Inversion over multiples isolates the
partitions with gcd exactly $c$. All series divisions by positive
integers here use indices at most $44100$. In the field of
Table~\ref{tab:long}, the script also checks symmetry under
interchanging $u,v$ and the duality relation
$E(2,3)=6^{2m^2-2}E(1/2,1/3)$ for $E=\Est(K_m)$.
The two evaluations in each row distinguish the two-variable
expression from a function of $uv$ alone.

\subsection*{Local checks}
The script \texttt{verify\_deep\_profiles.py} tests
\eqref{eq:kernel-period} at two modular evaluation points for
each kernel. It also enumerates flags on five and six distinct
simple modules with coefficient insertions. In split cyclic examples
with $(e,b,Q)=(8,2,17),(16,2,37)$ the full finite centralizer
has size $Q^2-1$ on both sides of descent. Dividing by the
respective residue scalar groups would give $Q+1$ and $1$.
Eight further examples compare direct and composite assignments on
marked slots, including repeated orbit types and an empty assignment
set. For $m=16$ and $d=b=r=4$, a model with $F$ acting by $17$
on the prime-to-$17$ torsion in $\Q/\Z$ tests all fourth roots of
targets killed by $N_4$.
None of the evaluation points is a hypothesis about good reduction.

For a nonsplit example, take $R=((1,24,1))$, invariant $5/12$,
$P_{\rm res}>24$, $N=e=b=2$ and $j=3$. The new size, order and
cutoff are $6,3,3$. As the second downstairs jump passes through
$1/12,1/6,1/4$, the grade counts in
\texttt{verify\_cyclic\_division\_descent.py} give
$(a_0,\Delta_{\calA})=(24,636),(48,612),(24,636)$, respectively.
The sum stays $660$ as in \eqref{eq:exp-id}. This tests the exponents.
The identification of the full finite stabilizers uses
Proposition~\ref{prop:seam-groupoid}.

\clearpage
\section{Exact Euler catalog through 100}
The table gives $e_{\mathrm{st}}(K_m)$ in lowest terms for every $1\le m\le100$. Both recursions and the full CSV for $1\le m\le210$ are included in the source archive.\par
\medskip\begingroup\fontsize{8.2}{11.6}\selectfont\centering
\renewcommand{\arraystretch}{1.89}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrr@{}}\toprule
$m$ & Exact numerator & Exact denominator\\\midrule
$1$ & $1$ & $1$\\
$2$ & $1920$ & $1$\\
$3$ & $74358$ & $1$\\
$4$ & $38797312$ & $21$\\
$5$ & $20859375$ & $2$\\
\addlinespace[4pt]
$6$ & $30424564224$ & $275$\\
$7$ & $872955580$ & $3$\\
$8$ & $2818303852544$ & $1519$\\
$9$ & $441271936971$ & $104$\\
$10$ & $133800460000000$ & $8379$\\
\addlinespace[4pt]
$11$ & $131070712146$ & $5$\\
$12$ & $7976967030784917504$ & $65008097$\\
$13$ & $833237557243$ & $6$\\
$14$ & $65932012012719104$ & $147537$\\
$15$ & $14435744397890625$ & $19943$\\
\addlinespace[4pt]
$16$ & $245975648691413843968$ & $130216275$\\
$17$ & $16194015729945$ & $8$\\
$18$ & $100819398126570301440$ & $15521527$\\
$19$ & $55357476796270$ & $9$\\
$20$ & $43731568344842240000000$ & $2434695549$\\
\addlinespace[4pt]
$21$ & $1149267199140373572$ & $56575$\\
$22$ & $20454266528588879360$ & $507787$\\
$23$ & $456668808253428$ & $11$\\
$24$ & $64800909004063278347820264849408$ & $506113025882689225$\\
$25$ & $150257110595703125$ & $1488$\\
\bottomrule\end{tabular*}\par\endgroup
\clearpage\noindent\textit{Euler catalog (continued)}\par
\medskip\begingroup\fontsize{8.2}{11.6}\selectfont\centering
\renewcommand{\arraystretch}{1.89}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrr@{}}\toprule
$m$ & Exact numerator & Exact denominator\\\midrule
$26$ & $764061109357229255936$ & $3580625$\\
$27$ & $40828508892670811193$ & $163592$\\
$28$ & $20548649644602656030720$ & $40760577$\\
$29$ & $5897646460665555$ & $14$\\
$30$ & $122877428391615044263139280000000$ & $110686048357516177$\\
\addlinespace[4pt]
$31$ & $12308483250522736$ & $15$\\
$32$ & $902956986412171573036318720$ & $467558029449$\\
$33$ & $520439867134092589167$ & $283808$\\
$34$ & $14548238944883707922688$ & $4677739$\\
$35$ & $1528852581882995468750$ & $511241$\\
\addlinespace[4pt]
$36$ & $944122041901331667642610209229111296$ & $128856636221605166875$\\
$37$ & $86622964586934175$ & $18$\\
$38$ & $9327498330977017789952$ & $987049$\\
$39$ & $25736519378842684467237$ & $2648657$\\
$40$ & $107599200057072703710617927680000000$ & $5713812642703922757$\\
\addlinespace[4pt]
$41$ & $268624764718337181$ & $20$\\
$42$ & $53777107337920174917921414113759232$ & $1724584658059699475$\\
$43$ & $454103977175909698$ & $21$\\
$44$ & $66484052302649572820268351488$ & $1460916209725$\\
$45$ & $5374089242971069707440859375$ & $123620205632$\\
\addlinespace[4pt]
$46$ & $197186115115618686063616$ & $3091725$\\
$47$ & $1210363164635744040$ & $23$\\
$48$ & $20867759263590580489893944825862225395712$ & $158434750364530200766205$\\
$49$ & $672533187523417526551$ & $8208$\\
$50$ & $635654907304574023437500000000$ & $4098709858089$\\
\bottomrule\end{tabular*}\par\endgroup
\clearpage\noindent\textit{Euler catalog (continued)}\par
\medskip\begingroup\fontsize{8.2}{11.6}\selectfont\centering
\renewcommand{\arraystretch}{1.89}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrr@{}}\toprule
$m$ & Exact numerator & Exact denominator\\\midrule
$51$ & $1456771563628423985916819$ & $10283750$\\
$52$ & $759090016228591402507829248$ & $3147939045$\\
$53$ & $4548785783634081783$ & $26$\\
$54$ & $38161277784433699995753211109461765632$ & $99586335573819215225$\\
$55$ & $452630509892335628046875$ & $1675647$\\
\addlinespace[4pt]
$56$ & $2985125837670081082439340991327502336$ & $5641698694371822225$\\
$57$ & $22821551564668067104281$ & $53018$\\
$58$ & $9032250953392144554576640$ & $13957343$\\
$59$ & $14826862929739790010$ & $29$\\
$60$ & $240813956892796466542205644563246343618560000000$ & $192036860486591399307593191781$\\
\addlinespace[4pt]
$61$ & $21406324558874474371$ & $30$\\
$62$ & $369420597476887941527121920$ & $293069681$\\
$63$ & $227099070863566761444691993551$ & $185879639462$\\
$64$ & $5784233421484073449608328897498185728$ & $2926165859088959025$\\
$65$ & $4175438330820349625703125$ & $2916864$\\
\addlinespace[4pt]
$66$ & $388867014882157953887386488874899366912$ & $138087133534895260625$\\
$67$ & $60167653854728029270$ & $33$\\
$68$ & $761004702813817025821965025280$ & $216475906493$\\
$69$ & $68582959556683452045427116$ & $23605231$\\
$70$ & $1642009588433283236785612921759840000000$ & $357521638847183656263$\\
\addlinespace[4pt]
$71$ & $113957089741676233116$ & $35$\\
$72$ & $24138941421326934712223355450379914770610313494528$ & $3138668681510866601635510307335$\\
$73$ & $154744766599074843853$ & $36$\\
$74$ & $44397118305287710535124736$ & $6005783$\\
$75$ & $15238127471484006319427490234375$ & $2156954300512$\\
\bottomrule\end{tabular*}\par\endgroup
\clearpage\noindent\textit{Euler catalog (continued)}\par
\medskip\begingroup\fontsize{8.2}{11.6}\selectfont\centering
\renewcommand{\arraystretch}{1.89}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrr@{}}\toprule
$m$ & Exact numerator & Exact denominator\\\midrule
$76$ & $254507518483727890528551706820608$ & $23825537321625$\\
$77$ & $103962184293268744005031700$ & $13692369$\\
$78$ & $25291617155013559228390516476412200619008$ & $1694810419162733710915$\\
$79$ & $369324200527293763480$ & $39$\\
$80$ & $27583355933850488615792001456405563310080000000$ & $1421914227017040175696630353$\\
\addlinespace[4pt]
$81$ & $14749715132236967854002983553033$ & $1001313913600$\\
$82$ & $8239837221343753700230554880$ & $399377547$\\
$83$ & $636253397527280405838$ & $41$\\
$84$ & $29997560165217255611387485830343475754115155546341376$ & $851202624611158209805684780278625$\\
$85$ & $156536883083778814670859375$ & $7500136$\\
\addlinespace[4pt]
$86$ & $50572542502338261835835879936$ & $1522517025$\\
$87$ & $68739518854168841757937869$ & $2331589$\\
$88$ & $3363595939245092606942702034188257722368$ & $70378672997041078761$\\
$89$ & $1372174769593504075365$ & $44$\\
$90$ & $140019040138329105110158257008694320584067375682240000000$ & $2097383031536093457646732433080972159$\\
\addlinespace[4pt]
$91$ & $16051736247069511979840122$ & $398925$\\
$92$ & $7974113433500959662166343277346816$ & $110596357044537$\\
$93$ & $6084878191226875339143330384$ & $105958171$\\
$94$ & $64164236401826336897616386048$ & $793765819$\\
$95$ & $453783128856629497551953125$ & $7154951$\\
\addlinespace[4pt]
$96$ & $5605641380376629149593475920206280782781210693492604403712$ & $41515192106162677376925496216871940625$\\
$97$ & $3540023721659435070865$ & $48$\\
$98$ & $13881733097311728477067075262343680$ & $110300263198359$\\
$99$ & $3876053808468842898969902004045531$ & $35118744347680$\\
$100$ & $1233406474481965330185954400000000000000000$ & $7035429928054641816087$\\
\bottomrule\end{tabular*}\par\endgroup

\clearpage
\section{Haar measures and the different}
We check the normalization directly over the tame extension $E/F$ of
Section~\ref{sec:descent}. Theorem~\ref{thm:flag-descent} does not use
this calculation. Let $e$ be the ramification index, $b$ the residue
degree, $Q$ the residue cardinality of $F$, $\kappa_i=\F_{Q^i}$ and $s$ the degree
of $\calA$. Put $s'=s/(eb)$, $\calA'=Z_{\calA}(E)$ and
$\calC'=Z_{\calC}(E)$. For depth $j/e$ take $eu_0-jv_0=1$ as in
Lemma~\ref{lem:D-nonsplit}, so $\pi_E^e=\zeta_\OO^{v_0}\pi$.
Here $\zeta_\OO$ is the Teichm\"uller lift for the chosen moving orbit
$\OO$ and $\pi,\pi_E$ are uniformizers of $F,E$.
Use $H'_K=\calC'^\times/K^\times$ for $K=F,E$. Superscript $0_K$
denotes the orthogonal complement of $K\cdot1$ under the corresponding
trace pairing. For $J'=\calA',\calC'$, the order $B_{J'}$, its radical $R_{J'}$ and the index
$I_{J'}$ refer to the corresponding lattice chains of
Proposition~\ref{prop:seam-groupoid}.

\begin{prop}[Change of self-dual measures]\label{prop:haar-crosscheck}
For an additive character $\psi_F$ of conductor $\OO_F$, set $\psi_E(x):=\psi_F(\Tr_{E/F}(\zeta_\OO^{v_0}\pi_E^{-(e-1)}x)):E\to\C^\times$. For $J'=\calA',\calC'$, let $\mu_{J'}^{(F)}$ and $\mu_{J'}^{(E)}$ be the self-dual Haar measures for $\psi_F(\Trd_{\calA/F}(XY))$ and $\psi_E(\Trd_{\calA'/E}(XY))$, let $\mu_{H'_F}$ and $\mu_{H'_E}$ have tangent measures $\mu_{(\calC')^{0_F}}^{(F)}$ and $\mu_{(\calC')^{0_E}}^{(E)}$, and set
\[
 C_{0,\calA'}^{(F)}:=(1-Q^{-1})Q^{-eb((s')^2+h'_{\calC})},\qquad
 C_{0,\calA'}^{(E)}:=(1-Q^{-b})(Q^b)^{-((s')^2+h'_{\calC})}\qquad(h'_{\calC}:=\dim_E\calC').
\]
For $y'\in\calC'$ and $z,z'\in J'$ the following formulas hold.

\smallskip\noindent
(1)~$\Trd_{\calA/F}|_{\calA'}=\Tr_{E/F}\circ\Trd_{\calA'/E}$, the different is $\mathfrak{d}_{E/F}=\pi_E^{e-1}\OO_E$, $\psi_E$ has exact conductor $\OO_E$, and $\psi_F(\pi^{-1}\Trd_{\calA/F}(y'[z,z']))=\psi_E(\pi_E^{-1}\Trd_{\calA'/E}(y'[z,z']))$.

\smallskip\noindent
(2)~$\mu_V^{(F)}=Q^{-\frac{1}{2}b(e-1)\dim_E V}\mu_V^{(E)}$ for a nondegenerate $E$-quadratic space $V$, using its form over $E$ and the trace of the form over $F$.

\smallskip\noindent
(3)~$\vol_{\mu_{E^{0_F}}^{(F)}}(\OO_E^\times/\OO_F^\times)=\frac{1-Q^{-b}}{1-Q^{-1}}Q^{-\frac{1}{2}b(e-1)}$ and
\[
 \frac{\vol_{\mu_{H'_F}}(B_{\calC'}^\times/\OO_F^\times)}{\vol_{\mu_{H'_E}}(B_{\calC'}^\times/\OO_E^\times)}
 =\frac{1-Q^{-b}}{1-Q^{-1}}\,Q^{-\frac{1}{2}b(e-1)h'_{\calC}}.
\]
\noindent(4)~With $D'^{(K)}(y'):=\prod_{J'=\calA',\calC'}\bigl(\mu_{J'}^{(K)}(R_{J'})^2/I_{J'}(y')\bigr)$,
\[
 \frac{\int_{y'+B_{\calC'}}D'^{(F)}(t)\,d\mu_{\calC'}^{(F)}(t)\,\big/\,\vol_{\mu_{H'_F}}(B_{\calC'}^\times/\OO_F^\times)}
      {\int_{y'+B_{\calC'}}D'^{(E)}(t)\,d\mu_{\calC'}^{(E)}(t)\,\big/\,\vol_{\mu_{H'_E}}(B_{\calC'}^\times/\OO_E^\times)}
 =\frac{1-Q^{-1}}{1-Q^{-b}}\,Q^{-b(e-1)((s')^2+h'_{\calC})}
 =\frac{C_{0,\calA'}^{(F)}}{C_{0,\calA'}^{(E)}}.
\]
\end{prop}

\begin{proof}
Splitting over $\overline{F}$ embeds $\calA'\otimes_F\overline{F}\cong\prod_\sigma M_{s'}(\overline{F})$ block-diagonally in $M_s(\overline{F})$, giving (1) via $\mathfrak{d}_{E/F}^{-1}=\pi_E^{-(e-1)}\OO_E$ ($\operatorname{char}\F_Q\nmid e$) and $\pi^{-1}=(\zeta_\OO^{v_0}\pi_E^{-(e-1)})\pi_E^{-1}$. For a full $\OO_E$-lattice $L$ in $V$, the duals satisfy
$L^{\vee_F}=\pi_E^{-(e-1)}L^{\vee_E}$. The index of $L^{\vee_E}$
in $L^{\vee_F}$ is $Q^{b(e-1)\dim_E V}$. Since the volumes of a
lattice and its dual multiply to one, the measure ratio in (2)
is the inverse square root of this index. 

As in Theorem~\ref{thm:H1}, units preserve their orders, so additive
measures restrict to Haar measures. Orthogonality gives the quotient
normalizations since $eb,s,s'$ are units. By (2) the principal units
of $E$ modulo $1+\pi\OO_F$ have volume $Q^{1-b-b(e-1)/2}$.
Multiply by $(Q^b-1)/(Q-1)$ for the first formula in (3).
For the second, divide the ratio $Q^{-b(e-1)h'_{\calC}/2}$ on
$B_{\calC'}^\times$ by $(1-Q^{-1})/(1-Q^{-b})$ for the scalars.
Dividing $Q^{-b(e-1)((s')^2+3h'_{\calC}/2)}$ from (2) by this
quotient proves (4).
\end{proof}

\end{document}